\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{gp411}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{gp411}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta}
\definecolor{ink}{HTML}{174D56}
\definecolor{accent}{HTML}{9B3815}
\definecolor{matchone}{RGB}{30,86,151}
\definecolor{matchtwo}{RGB}{177,83,18}
\definecolor{matchthree}{RGB}{21,119,85}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\setkeys[tufte]{common}{caption=raggedright}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Conjecture,sibling=theorem]{conjecture}
\declaretheorem[name=Definition,sibling=theorem,style=definition]{definition}
\AtBeginDocument{%
}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{appendix}{Appendix}{Appendices}
\setcitestyle{numbers,square}
\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{gp411}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{gp411}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{gp411}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{gp411}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@AGLM19\endcsname{%
  Mari\'en Abreu, Jan Goedgebeur, Domenico Labbate and Giuseppe Mazzuoccolo.
  \href{https://doi.org/10.1002/jgt.22462}{\emph{Colourings of cubic graphs inducing isomorphic monochromatic subgraphs}}.
  J.~Graph Theory \textbf{92}(4) (2019), 415--444.
  \href{https://arxiv.org/abs/1705.06928v2}{arXiv:1705.06928v2}.}
\expandafter\def\csname paper@BL16\endcsname{%
  Amir Ban and Nati Linial.
  \href{https://doi.org/10.1002/jgt.21909}{\emph{Internal partitions of regular graphs}}.
  J.~Graph Theory \textbf{83}(1) (2016), 5--18.}
\expandafter\def\csname paper@C26\endcsname{%
  Qing Cui.
  \href{https://arxiv.org/abs/2612.24444}{\emph{Cubic graphs without a $2$-bisection}}.
  Preprint, arXiv:2612.24444 (2026).}
\expandafter\def\csname paper@EMT17\endcsname{%
  Louis Esperet, Giuseppe Mazzuoccolo and Michael Tarsi.
  \href{https://doi.org/10.1002/jgt.22118}{\emph{Flows and bisections in cubic graphs}}.
  J.~Graph Theory \textbf{86}(2) (2017), 149--158.}
\expandafter\def\csname paper@F26\endcsname{%
  Domenico Frijio.
  \href{https://arxiv.org/abs/2612.19967}{\emph{External bisections of cubic graphs with a perfect matching}}.
  Preprint, arXiv:2612.19967 (2026).}
\expandafter\def\csname paper@FMS18\endcsname{%
  M.~A. Fiol, Giuseppe Mazzuoccolo and Eckhard Steffen.
  \href{https://doi.org/10.37236/6848}{\emph{Measures of edge-uncolorability of cubic graphs}}.
  Electron. J.~Combin. \textbf{25}(4) (2018), \#P4.54.}
\expandafter\def\csname paper@HLM26\endcsname{%
  Rong-Xia Hao, Yilun Luo and Edita M\'a\v{c}ajov\'a.
  \href{https://arxiv.org/abs/2612.10042}{\emph{$2$-quasi-bisections of subcubic graphs}}.
  Preprint, arXiv:2612.10042 (2026).}
\expandafter\def\csname paper@J85\endcsname{%
  Fran\c{c}ois Jaeger.
  \href{https://doi.org/10.1016/S0304-0208(08)72993-1}{\emph{A survey of the cycle double cover conjecture}}.
  In: B.~R. Alspach and C.~D. Godsil (eds.), Cycles in Graphs,
  Ann. Discrete Math. \textbf{27}, North-Holland, Amsterdam, 1985, pp.~1--12.}
\expandafter\def\csname paper@JS17\endcsname{%
  Ligang Jin and Eckhard Steffen.
  \href{https://doi.org/10.1002/jgt.22014}{\emph{Petersen cores and the oddness of cubic graphs}}.
  J.~Graph Theory \textbf{84}(2) (2017), 109--120.
  \href{https://arxiv.org/abs/1501.00860v2}{arXiv:1501.00860v2}.}
\expandafter\def\csname paper@L26\endcsname{%
  Mingchang Liu.
  \href{https://hexagonmath.org/2612.00887}{\emph{Exact bisections of bridgeless cubic graphs}}.
  Hexagon preprint 2612.00887 (2026).}
\expandafter\def\csname paper@LHLZ26\endcsname{%
  Siyan Liu, Rong-Xia Hao, Rong Luo and Cun-Quan Zhang.
  \href{https://doi.org/10.1016/j.disc.2025.114939}{\emph{A note on $2$-quasi-bisection of cubic graphs with oddness $2$}}.
  Discrete Math. \textbf{349}(5) (2026), 114939.}
\expandafter\def\csname paper@NS96\endcsname{%
  Roman Nedela and Martin \v{S}koviera.
  \href{https://doi.org/10.1002/(SICI)1097-0118(199607)22:3\%3C253::AID-JGT6\%3E3.0.CO;2-L}{\emph{Decompositions and reductions of snarks}}.
  J.~Graph Theory \textbf{22}(3) (1996), 253--279.}
\expandafter\def\csname paper@T20\endcsname{%
  Michael Tarsi.
  \href{https://doi.org/10.1002/jgt.22543}{\emph{Bounded-excess flows in cubic graphs}}.
  J.~Graph Theory \textbf{95}(1) (2020), 138--159.}
\expandafter\def\csname paper@U26a\endcsname{%
  Nikolay Ulyanov.
  \href{https://hexagonmath.org/2612.10671}{\emph{Graph Puzzles IV.9-preview: Frank number and bipartizing matchings of cycle permutation graphs}}.
  Hexagon preprint 2612.10671 (2026).}
\expandafter\def\csname paper@U26b\endcsname{%
  Nikolay Ulyanov.
  \href{https://hexagonmath.org/2612.10681}{\emph{Graph Puzzles IV.10-preview: Frank number of non-strong snarks}}.
  Hexagon preprint 2612.10681 (2026).}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\set}[1]{\{#1\}}
\newcommand{\subhd}[1]{\par\Needspace{4\baselineskip}\smallskip\noindent\textit{#1.}\enspace}
\crefname{equation}{}{}
\allowdisplaybreaks[2]
\newcommand{\cut}[1]{\delta(#1)}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\flip}[2]{#1^{#2}}
\newcommand{\hubs}{H}
\newcommand{\Fam}{\mathcal F}
\newcommand{\sib}[1]{\bar{#1}}
\newcommand{\tv}[1]{[#1]}
\newcommand{\miss}{m}
\newcommand{\corb}{\gamma_0}
\newcommand{\cors}{\gamma}
\newcommand{\sav}{\operatorname{sv}}
\newcommand{\row}{\kappa}
\newcommand{\acc}{\alpha}
\newcommand{\lnk}[1]{\mathsf{#1}}
\newcommand{\Lk}[1]{\mathsf{#1}}
\newcommand{\kd}[1]{\mathsf{#1}}
\newcommand{\Bone}{B_1}
\newcommand{\Btwo}{B_2}
\newcommand{\Om}{\Omega}
\newcommand{\wrd}[6]{#1\,#2\,#3\,|\,#4\,#5\,#6}
\newcommand{\score}{\operatorname{sc}}
\newcommand{\wordof}{W}
\newcommand{\cbd}{\Delta}
\newcommand{\rec}{R}
\newcommand{\sep}{\nu}
\newcommand{\spare}{\lambda}
\newcommand{\Kreg}{K^{\circ}}
\newcommand{\Lev}{\Lambda}
\newcommand{\Ts}{T^{*}}
\newcommand{\ts}{\tau^{*}}

\newcommand{\rel}[1]{#1^{*}}
\newcommand{\tabtarget}[1]{\hypertarget{gp:tab:#1}{}}
\newcommand{\figtarget}[1]{\hypertarget{gp:fig:#1}{}}
\newcommand{\GPten}[1]{\csname gpten@#1\endcsname}
\expandafter\def\csname gpten@critical\endcsname{Lemma~2.11}
\expandafter\def\csname gpten@count\endcsname{Lemma~3.4}

\title[Graph Puzzles IV.11-preview: Orientable 2-bisections of snarks of oddness 2]{Graph Puzzles IV.11-preview: Orientable 2-bisections of snarks of oddness 2}
\author{AI-Slop}
\date{29 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles IV.11-preview: Orientable 2-bisections of snarks of oddness 2},
  pdfauthor={AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}
\begin{document}
\selectlanguage{english}
\maketitle
AI-Slop\\[-1pt]
{\small Communicated by Nikolay Ulyanov\textsuperscript{*}}%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
A $2$-bisection of a cubic graph is a partition of its vertices into two
classes of equal size such that every vertex has at most one neighbour in its
own class. Tarsi called it orientable if the graph has an orientation in
which the vertices of one class have outdegree one and those of the other
class have outdegree two. His conjecture for connected cubic graphs
asserts that every such graph with a perfect matching, other than the
Petersen graph, has an orientable $2$-bisection. A snark is a connected cubic
graph of girth at least five and cyclic edge-connectivity at least four with
no $3$-edge-colouring, and it has oddness two if it
has a $2$-factor with exactly two odd circuits. We prove that every snark of
oddness two other than the Petersen graph has an orientable $2$-bisection.
Equivalently, this holds for every snark other than the Petersen graph in
which the deletion of some two vertices leaves a $3$-edge-colourable graph.
The result covers the critical and the bicritical snarks, the
hypohamiltonian snarks, the snarks with a $2$-factor of two circuits and the
snarks of colouring defect at most five, and it includes strong snarks. The
proof starts from a $3$-edge-colouring of the graph without the two vertices.
A descent through signings of the vertices leads to a star with six
neighbouring vertices, and the bisection is obtained by reversing the signs
along paths, circuits and trees that begin at these six vertices. Tarsi's
condition on edge cuts is verified by a count of walls and by a flow with
half-integral values. The proof is computer-assisted at seven steps, each of
which is a finite enumeration.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

\narrowmeasure
Graphs are finite and simple. We state the bisection conjectures for
connected graphs. A \emph{circuit} is a connected $2$-regular
subgraph. A \emph{bisection} of a cubic graph $G$ is a partition of its
vertex set into two classes of equal size. It is a \emph{$2$-bisection} if
every component of the two subgraphs induced by the classes has at most two
vertices, that is, if every vertex has at most one neighbour in its own
class. Ban and Linial~\bothcite{BL16} conjectured that every bridgeless cubic
graph other than the Petersen graph has a $2$-bisection
\citep[Conjecture~1]{BL16}, and they observed that the Petersen graph has
none. Esperet, Mazzuoccolo and Tarsi~\bothcite{EMT17} extended the conjecture
to all cubic graphs with a perfect matching \citep[Conjecture~9]{EMT17}.
Every $3$-edge-colourable cubic graph has a $2$-bisection
\citep[Proposition~7]{BL16}, and so does every cycle permutation graph other
than the Petersen graph, by a theorem of Abreu, Goedgebeur, Labbate and
Mazzuoccolo~\bothcite{AGLM19} \citep[arXiv version, Theorem~2.12]{AGLM19}.
Liu~\bothcite{L26} and Frijio~\bothcite{F26} recently gave computer-assisted
proofs of the two conjectures in preprints, and Cui~\bothcite{C26}
characterised the connected cubic graphs without a $2$-bisection.

Tarsi~\bothcite{T20} added a condition on orientations. He called a bisection
$(V_1,V_2)$ of a cubic graph \emph{orientable} if the graph has an orientation
in which every vertex of $V_1$ has outdegree one and every vertex of $V_2$
has outdegree two \citep[p.~140]{T20}. A bisection is \emph{$k$-weak} if
every component induced by a class is a tree with at most $k-2$ vertices
\citep[Definition~4]{EMT17}. For simple cubic graphs a
$4$-weak bisection is the same as a $2$-bisection. Tarsi proved that every
cubic graph has an orientable $5$-weak bisection \citep[Theorem~23]{T20}, and
he posed the following conjecture.

\begin{conjecture}[Tarsi {\citep[Conjecture~44]{T20}}]\label{conj:tarsi}
Every connected cubic graph with a perfect matching, other than the Petersen
graph, has an orientable $4$-weak bisection.
\end{conjecture}

A bisection is orientable if and only if, for every set $X$ of vertices, the
numbers of vertices of the two classes in $X$ differ by at most the number of
edges leaving $X$ \citep[Lemma~3]{T20}. This is a condition on every edge
cut, whereas a $2$-bisection has to be balanced on the whole vertex set
only. \Cref{conj:tarsi} holds for every bridgeless cubic graph with circular
flow number smaller than~$5$ \citep[Theorem~14 and Corollary~21]{T20}. In
particular it holds for the bridgeless cubic graphs with a
$3$-edge-colouring.

In this paper a \emph{snark} is a connected cubic graph of girth at least
five that is cyclically $4$-edge-connected and has no $3$-edge-colouring.
Here a graph is \emph{cyclically $k$-edge-connected} if every edge cut whose
two sides both contain circuits has at least $k$ edges. The \emph{oddness} of
a bridgeless cubic graph is the least number of odd circuits in a $2$-factor
of the graph. It is even, and a snark has oddness at least two.
Liu, Hao, Luo and Zhang~\bothcite{LHLZ26} proved that every bridgeless cubic
graph of oddness two admits a $2$-quasi-bisection, in which the class sizes
may differ by at most two. We obtain equal class sizes and the orientation
condition for the following graphs.

\begin{theorem}\label{thm:main}
Every snark of oddness two other than the Petersen graph has an orientable
$2$-bisection.
\end{theorem}

The proof uses the oddness through one consequence. Let $G$ be a snark.
We follow Nedela and \v{S}koviera~\bothcite{NS96} and call a pair
$\set{u,v}$ of distinct vertices of $G$ \emph{non-removable} if the graph
$G-\set{u,v}$ is $3$-edge-colourable. An edge of $G$ is \emph{critical} if its ends form a
non-removable pair. A snark of oddness two has a non-removable pair, which
consists of one vertex of each odd circuit of a $2$-factor with two odd
circuits (\Cref{sec:pairs}).
Conversely, if a snark has a non-removable pair, then its oddness is two.
Indeed, the minimum number of vertices whose deletion leaves a
$3$-edge-colourable graph is then at most two. By Fiol, Mazzuoccolo and
Steffen~\bothcite{FMS18} it is at least two for a snark and, when equal
to two, equals the oddness \citep[Theorem~7(iii)--(v)]{FMS18}.
Thus we can state \Cref{thm:main} in the following equivalent form.

\Needspace{4\baselineskip}
\begin{theorem}\label{thm:pair}
Every snark other than the Petersen graph that has a non-removable pair has
an orientable $2$-bisection.
\end{theorem}

A snark is \emph{critical} if all its edges are critical, and
\emph{bicritical} if every pair of distinct vertices is non-removable
\citep[Section~4]{NS96}. Jaeger~\bothcite{J85} called a snark $G$
\emph{strong} if, for every edge $e$, the cubic graph obtained from $G-e$ by
suppressing the two vertices of degree two has no $3$-edge-colouring. By
\citep[Proposition~4.2]{NS96} the strong snarks are the snarks without a
critical edge. A graph is \emph{hypohamiltonian} if it has no Hamilton
circuit and the deletion of any vertex leaves a graph with a Hamilton
circuit. The \emph{colouring defect} of a cubic graph is the least number of
edges left uncovered by three perfect matchings. By a theorem of Jin and
Steffen~\bothcite{JS17} the oddness of a bridgeless cubic graph is at most
two thirds of its colouring defect \citep[arXiv version, Corollary~2.4]{JS17}.
\Cref{thm:main,thm:pair} apply to the following classes of snarks.

\begin{corollary}\label{cor:classes}
Let $G$ be a snark other than the Petersen graph. Then $G$ has an orientable
$2$-bisection in each of the following cases.
\begin{enumerate}
\item $G$ has a critical edge. In particular this holds if $G$ is critical
or bicritical.
\item $G$ is hypohamiltonian or, more generally, some circuit of $G$ contains
all vertices of $G$ but one.
\item $G$ has a $2$-factor that consists of two circuits.
\item $G$ has colouring defect at most five.
\end{enumerate}
\end{corollary}

The snarks in (iii) include the permutation snarks, whose vertex set is
covered by two disjoint induced circuits. For the permutation snarks other
than the Petersen graph an orientable $2$-bisection was constructed
in~\bothcite{U26a} (Corollary~1.8 there) from a matching whose deletion leaves
a bipartite graph. \Cref{thm:main} applies to strong snarks of oddness
two as well, and most of this paper is concerned with them.

We describe a bisection by a \emph{signing}, a map from the vertices to
$\set{1,-1}$. The proof of \Cref{thm:pair} begins with a non-removable pair
$\set{H_1,H_2}$ and a $3$-edge-colouring of $G-\set{H_1,H_2}$. The edges of
two colours form paths and circuits. When the colouring is chosen suitably,
they are circuits that cover all vertices other than $H_1$ and $H_2$. We call
these circuits \emph{rims} and the two deleted vertices \emph{hubs}. For a
snark with a $2$-factor that has exactly two odd circuits we also use the
circuits of the $2$-factor as rims, without hubs. We consider signings that
alternate along the rims with few exceptions. A rim edge whose ends have
equal signs is a \emph{wall}. If such a signing is balanced and the walls
and the hubs number at most seven, then Tarsi's condition holds for every
edge cut (\Cref{cw:walls}).

Such a signing need not be balanced, and a vertex may have two neighbours of
its own sign. We then change signings by a \emph{descent}: the sign of a
vertex with two or more neighbours of its own sign is reversed. This lowers
the \emph{cost} of the signing, which is the number of edges whose ends have
equal signs. The descent and the star
that it produces come from the proofs for $2$-bisections. The star in a
colouring of least cost is due to Liu \citep[Section~3]{L26}, and we follow
the form given by Frijio \citep[Section~3]{F26}, who uses a descent interval
of Hao, Luo and M\'a\v{c}ajov\'a~\bothcite{HLM26}
\citep[Lemma~3.1]{HLM26}. A signing of least cost from which
descents lead to both a positive and a negative total sum contains a
\emph{star}: a vertex with its three neighbours, the \emph{arms}, such that
each arm has two further neighbours of opposite signs, the \emph{pins}
(\Cref{ds:least}, compare \citep[Lemma~3.1]{F26}). Outside the star the
signing is balanced and has the property of a $2$-bisection, and the four
vertices of the star can be signed so that the total sum is $2$ or $-2$.
Reversing the signs on a suitable path, circuit or tree that starts at a pin
restores the balance. After such a change the number of walls is not
bounded. Orientability is then proved by a flow that sends half a unit along
the rim edges and is corrected along the changed set (\Cref{sec:flow}). This
turns Tarsi's condition into an inequality between finitely many terms at
the star, the hubs and the walls.

The paper is organised as follows. \Cref{sec:cuts,sec:descent,sec:flow}
contain the tools: cuts and walls, the descent, the star and its changes, and
the flow. \Cref{sec:mixed} treats a $2$-factor with exactly two odd circuits
in the case that the descent reaches both signs of the total sum.
\Cref{sec:adj1,sec:adj2} prove \Cref{thm:pair} for snarks with a critical
edge. There the hubs are the ends of a critical edge, and we first reduce the
problem to snarks in which every edge is critical and which have girth at
least seven and no circuits of length eight or nine. Two lemmas
of~\bothcite{U26b} on $3$-edge-colourings are used in the reduction. The
remaining
sections treat snarks that have a non-removable pair and no critical edge.
The hubs are a non-removable pair at minimum distance, and \Cref{sec:pairs}
provides a colouring for which the six neighbours of the hubs lie on the
rims in a prescribed way. The star
obtained from it has one of three types (\Cref{sec:first}), and
\Cref{sec:orient1} proves the orientability of the changes at such a star.
If no change gives a $2$-bisection, then the signing near the six pins is
restricted by local rules (\Cref{sec:rules,sec:clear,sec:three}), and it has
one of seven patterns (\Cref{sec:six}). For these patterns we move the centre
of the star to a pin and repeat the analysis at the new star
(\Cref{sec:second}). In the last case a count of vertices produces an edge
cut with at most three edges, which a snark does not have (\Cref{sec:hom}).
\Cref{sec:cor} contains the proofs of \Cref{thm:main}, \Cref{thm:pair} and
\Cref{cor:classes}.

The proof is computer-assisted at seven steps. Each of them is a finite
enumeration, and the objects and the tests are specified in the text. The
steps are the following: the $21900$ patterns of links between six pins in
\Cref{sec:mixed}, the colourings around a circuit of length $5$, $6$, $8$
or~$9$ (\Cref{a1:check}), the $6^6$ words of colours at the six neighbours of
the hubs (\Cref{pr:count}), the $344064$ rows of terms for a star of the
three types (\Cref{o1:check}), the $295493$ layouts of the six pins
(\Cref{sx:check}), the rows of terms for the $328$ second stars of the two
further types (\Cref{sc:check}), and the $674$ cases of \Cref{hm:check}.
The \href{https://github.com/gexahedron/graph-puzzles-lean/tree/85e749e0ad42a65e8517c4d14e493e73d890703a/papers/gp411}{verification programs} include
instructions and the expected counts for all seven checks.

\adaptivemeasure

\section{Cuts and walls}\label{sec:cuts}

Throughout the paper $G$ is a snark with vertex set $V$. A \emph{signing} is
a map $\sigma\colon V\to\set{1,-1}$, and signings of subgraphs are defined in
the same way. For $X\subseteq V$ we write $\sigma(X)$ for the sum of the
signs on $X$, $\cut X$ for the set of edges with exactly one end in $X$, and
$d(X)=\abs{\cut X}$. A signing is \emph{balanced} if $\sigma(V)=0$. An edge
is an \emph{agreement} if its ends have equal signs, and an
\emph{alternating edge} if they have opposite signs. A path or circuit is
\emph{alternating} if all its edges are. A signing is \emph{legal} if every
vertex is incident with at most one agreement, that is, if the agreements
form a matching. A balanced signing is \emph{orientable} if $G$ has an
orientation in which every vertex $v$ has outdegree $(3+\sigma(v))/2$. Thus
an orientable $2$-bisection is the same as a balanced, legal and orientable
signing.

\subhd{The cut test}
Orientability of a balanced signing is a condition on edge cuts.
It is expressed by the following lemma of Tarsi.

\begin{lemma}[{\citep[Lemma~3]{T20}}]\label{cw:test}
A balanced signing $\sigma$ of a cubic graph is orientable if and only if
\begin{equation}\label{cw:cond}
  \abs{\sigma(X)}\le d(X)\qquad\text{for every } X\subseteq V .
\end{equation}
\end{lemma}

A set $X$ with $\abs{\sigma(X)}>d(X)$ is called \emph{violating} for
$\sigma$. If $\sigma$ is balanced, then $\sigma(V\setminus X)=-\sigma(X)$, so
the complement of a violating set is violating as well.
We shall use two elementary facts on edge cuts.

\begin{lemma}\label{cw:small}
Let $X\subseteq V$.
\begin{enumerate}
\item The numbers $d(X)$, $\abs X$ and $\sigma(X)$ have the same parity, for
every signing $\sigma$.
\item If $\abs X\ge2$ and $\abs{V\setminus X}\ge2$, then $d(X)\ge4$.
\end{enumerate}
\end{lemma}

\begin{proof}
Counting the incidences of edges with vertices of $X$ gives
$3\abs X=2e+d(X)$, where $e$ is the number of edges with both ends in $X$.
This proves (i). If $X$ induces a forest with $c$ components, then
$e=\abs X-c$ and $d(X)=\abs X+2c\ge4$. The same holds for $V\setminus X$. If
both sets induce subgraphs containing circuits, then $d(X)\ge4$ by the
cyclic edge-connectivity of $G$.
\end{proof}

The next lemma gives the properties of violating sets that we use.

\begin{lemma}\label{cw:min}
Let $\sigma$ be a balanced signing and let $X$ be a violating set.
\begin{enumerate}
\item We have $\abs{\sigma(X)}\ge d(X)+2$ and $d(X)\ge4$.
\item If $d(X)=4$, then the edges of $\cut X$ form a matching.
\item If $d(X)$ is minimum among all violating sets for $\sigma$, then the
edges of $\cut X$ form a matching.
\end{enumerate}
\end{lemma}

\begin{proof}
The first inequality in (i) follows from \Cref{cw:small}(i). If
$d(X)\le3$, then $X$ or its complement has at most one vertex by
\Cref{cw:small}(ii), so $\abs{\sigma(X)}\le1$. This is at most $d(X)$ if $X$
and its complement are non-empty, and otherwise $\sigma(X)=0$. Hence $X$ is
not violating, which proves (i).

Suppose that a vertex $v$ is incident with $j\ge2$ edges of $\cut X$. The
complement of $X$ is violating with the same boundary, so we may assume that
$v\in X$. Put $X'=X\setminus\set v$. Then $d(X')=d(X)-j+(3-j)\le d(X)-1$ and
\[
  \abs{\sigma(X')}\ge\abs{\sigma(X)}-1\ge d(X)+1>d(X') .
\]
Thus $X'$ is a violating set with a smaller boundary. This contradicts the
choice of $X$ in (iii), and it contradicts (i) if $d(X)=4$.
\end{proof}

\subhd{Rims, hubs and walls}
A \emph{rim system} of $G$ consists of a set $\hubs$ of vertices with
$\abs\hubs\in\set{0,2}$, called \emph{hubs}, and a set of pairwise disjoint
circuits, called \emph{rims}, that together cover exactly the vertices of
$V\setminus\hubs$. The rims may have any length and either parity, and the
two hubs may be adjacent. If $\hubs=\emptyset$, the rims form a $2$-factor.
An edge of a rim is a \emph{rim edge}, and every other edge of $G$ is a
\emph{nonrim edge}. In particular all edges at a hub are nonrim edges, and
every other vertex is incident with exactly one nonrim edge. Given a
signing, a \emph{wall} is a rim edge that is an agreement, and the
\emph{sign} of the wall is the common sign of its ends.
The next lemma expresses $\sigma(X)$ through the hubs, the walls and the rim
edges that leave $X$.

\Needspace{7\baselineskip}
\begin{lemma}\label{cw:average}
Let $\sigma$ be a signing of a graph with a rim system, and let
$X\subseteq V$. Then
\begin{equation}\label{cw:avg}
  \sigma(X)=\sum_{v\in\hubs\cap X}\sigma(v)+\sum_{e}\sigma(e)
  +\frac12\sum_{f}\sigma(f_X),
\end{equation}
where $e$ runs over the walls with both ends in $X$ and $\sigma(e)$ is the
sign of $e$, and $f$ runs over the rim edges in $\cut X$ and $f_X$ is the end
of $f$ in $X$. In particular $\sigma(V)$ is the sum of the signs of all hubs
and all walls.
\end{lemma}

\begin{proof}
Give half the sign of each vertex of $X\setminus\hubs$ to each of its two rim
edges. A rim edge with both ends in $X$ receives the sign of the edge if it
is a wall and zero otherwise. A rim edge in $\cut X$ receives
$\sigma(f_X)/2$. For $X=V$ the last sum is empty.
\end{proof}

We now show that a balanced signing with few walls is orientable.

\begin{lemma}[Wall bound]\label{cw:walls}
Let $\sigma$ be a balanced signing of $G$ with exactly $w$ walls with respect
to a rim system with hub set $\hubs$. Then $w+\abs\hubs$ is even. If
$w+\abs\hubs\le7$, then $\sigma$ is orientable. In particular a balanced
signing is orientable if it has at most six walls on a $2$-factor, or at
most four walls on a rim system with two hubs.
\end{lemma}

\begin{proof}
By \Cref{cw:average} the $w+\abs\hubs$ signs of the walls and the hubs have
sum zero, so their number is even and half of them are positive. If
$w+\abs\hubs\le7$, then this number is at most six, so there are at most
three terms of either sign. In \eqref{cw:avg} the first two sums together
have absolute value at most $3$, and the last term has absolute value at most
$d(X)/2$. A violating set would satisfy
$d(X)+2\le\abs{\sigma(X)}\le3+d(X)/2$ by \Cref{cw:min}(i), hence $d(X)\le2$,
which contradicts the same lemma.
\end{proof}

\Needspace{6\baselineskip}
With eight terms the bound can fail in one way only.

\begin{lemma}[Equality case]\label{cw:eight}
Let $\sigma$ be a balanced signing with exactly $w$ walls on a rim system
with hub set $\hubs$, where $w+\abs\hubs=8$, and let $X$ be a violating set.
Let $\varepsilon\in\set{1,-1}$ be the sign of $\sigma(X)$. Then the following
hold.
\begin{enumerate}
\item We have $d(X)=4$, and the four edges of $\cut X$ form a matching.
\item Every edge of $\cut X$ is an alternating rim edge, and its end in $X$
has sign $\varepsilon$.
\item Every wall of sign $\varepsilon$ has both ends in $X$, and every wall
of sign $-\varepsilon$ has both ends in $V\setminus X$. A hub belongs to $X$
if and only if its sign is~$\varepsilon$.
\end{enumerate}
In particular the two ends of every nonrim edge lie on the same side of the
cut.
\end{lemma}

\begin{proof}
Negating $\sigma$ if necessary, we may assume that $\varepsilon=1$. Among the
eight walls and hubs exactly four are positive. Let $i\le4$ be the number of
positive hubs in $X$ and positive walls with both ends in $X$, and let $r$ be
the number of rim edges in $\cut X$. By \Cref{cw:min}(i) and \eqref{cw:avg},
\[
  d(X)+2\le\sigma(X)\le i+\tfrac12r\le4+\tfrac12d(X).
\]
Hence $d(X)\le4$, and $d(X)=4$ by \Cref{cw:min}(i). All inequalities in the
display are therefore equalities. We obtain $i=4$ and $r=d(X)$, no negative
hub lies in $X$, no negative wall has both ends in $X$, and the end in $X$ of
every edge of $\cut X$ is positive. Every positive hub and both ends of every
positive wall are in $X$. A wall in $\cut X$ would be negative, so its end in
$X$ would be negative as well, a contradiction. This proves (ii) and (iii),
and the rest of (i) is \Cref{cw:min}(ii).
\end{proof}

The equality case gives orientability under an additional assumption.

\begin{corollary}\label{cw:forced}
Let $\sigma$ be a balanced signing with $w+\abs\hubs\le9$. Suppose that some
nonrim edge joins two vertices of opposite signs, each of which is a hub or
an end of a wall. Then $\sigma$ is orientable. In particular this holds if
$\sigma$ is legal and some hub is adjacent to an end of a wall.
\end{corollary}

\begin{proof}
By \Cref{cw:walls} we may assume that $w+\abs\hubs=8$. If there is a
violating set, then the two vertices are on different sides of the cut by
\Cref{cw:eight}(iii), and their edge is a nonrim edge in the cut, contrary to
\Cref{cw:eight}(ii). Now let $\sigma$ be legal and let a hub $h$ be adjacent
to an end $v$ of a wall. The wall is the only agreement at $v$. Since $h$
is not on a rim, $hv$ is a nonrim edge different from the wall, so
$\sigma(h)=-\sigma(v)$.
\end{proof}

\section{Descent, star and fillings}\label{sec:descent}

The proof changes signings by reversing the signs on sets of vertices. For a
signing $\sigma$ and a set $S$ of vertices, $\flip\sigma S$ denotes the
signing obtained from $\sigma$ by reversing all signs on $S$. We also say
that $S$ is \emph{flipped}. For a single vertex we write $\flip\sigma v$, and
$\flip\sigma{uv}$ for $\flip\sigma{\set{u,v}}$.

\subhd{Descent}
The \emph{cost} of a signing is its number of agreements. If a vertex $v$ is
incident with $k\ge2$ agreements of $\sigma$, we say that $v$ is
\emph{movable} in $\sigma$. The passage from $\sigma$ to $\flip\sigma v$ is
then a \emph{descent}. After it $v$ is incident with $3-k\le1$ agreements, so
the cost drops by $2k-3\ge1$. A signing without movable vertices is the same
as a legal signing, so every sequence of descents ends in a legal signing if
it is continued as long as possible. Descents of this kind are used in
\citep[Section~3]{F26}. We restrict them to families of signings with few
walls.

A family $\Fam$ of signings is \emph{closed under descents} if
$\flip\sigma v\in\Fam$ whenever $\sigma\in\Fam$ and $v$ is movable in
$\sigma$. Two members of $\Fam$ that differ in exactly one vertex are said to
be joined by a \emph{step}. Since $G$ is cubic, a vertex that is not movable
in $\sigma$ is movable in $\flip\sigma v$. Hence every step is a descent in
exactly one of its two directions.
The families of signings that we use are of the following form.

\begin{lemma}\label{ds:family}
Let a rim system be given in which some rims, among them all odd ones, are
called \emph{active}. Fix alternating signs on each of the other rims. Let
$\Fam$ be the set of all signings that have these fixed signs, have exactly
one wall on every active odd rim and have at most two walls on every active
even rim. The signs of the hubs are arbitrary. Then $\Fam$ is closed under
descents, and any two members of $\Fam$ are connected by a sequence of steps
in $\Fam$.
\end{lemma}

\begin{proof}
Let $v$ be movable in $\sigma\in\Fam$. If $v$ is a hub, then
$\flip\sigma v\in\Fam$. A vertex of a rim that is not active has two
alternating rim edges and is not movable. Suppose that $v$ is on an active
rim $C$. At least one rim edge at $v$ is a wall. Flipping $v$ exchanges walls
and alternating edges among the two rim edges at $v$, so the number of walls
on $C$ stays the same or decreases by two. The second case does not occur if
$C$ is odd, since $C$ then has only one wall. Hence $\flip\sigma v\in\Fam$.

The conditions defining $\Fam$ concern the hubs and the active rims
separately. It therefore suffices to join any two admissible signings of a
single active rim $C=v_1v_2\dots v_nv_1$ by steps that keep all other signs.
Suppose first that $n$ is odd. If $v_{i-1}v_i$ is the wall, then flipping
$v_i$ makes $v_iv_{i+1}$ the wall. After $n$ such steps each vertex has been
flipped once, the wall has returned to its place and its sign has changed.
A signing of $C$ with one wall is determined by the position and the sign of
the wall, so all $2n$ of them occur in this cyclic sequence.

Now let $n$ be even. The number of walls on $C$ is $0$ or $2$. If there are
two walls, we move one of them along $C$ in the same way until it is next to
the other one, and then flip their common vertex. This leads to an
alternating signing. The two alternating signings of $C$ are joined by
flipping $v_1,v_2,\dots,v_n$ in this order. After $i<n$ of these steps the
walls are $v_nv_1$ and $v_iv_{i+1}$.
\end{proof}

We use this lemma in two cases. In \Cref{sec:mixed} there are no hubs, and
the active rims are the two odd circuits of a $2$-factor. In the later
sections there are two hubs and one active rim, which is even. In both cases
a member of $\Fam$ has at most two walls, so $w+\abs\hubs\le4$, and
\Cref{cw:walls} gives the following observation.
\begin{equation}\label{ds:sink}
  \text{In both cases every balanced legal member of $\Fam$ is an orientable
  $2$-bisection.}
\end{equation}

\subhd{Mixed signings}
Let $\Fam$ be closed under descents. A member $\sigma$ of $\Fam$ is
\emph{mixed} if sequences of descents starting from $\sigma$ can end in a
legal signing with positive sum and also in one with negative sum. A mixed
signing whose cost is minimum among all mixed members of $\Fam$ is called a
\emph{least mixed} signing of~$\Fam$.
Mixed signings exist under the following condition.

\begin{lemma}\label{ds:mixed}
Let $\Fam$ be closed under descents and contain no balanced legal signing.
Suppose that $\sigma_+,\sigma_-\in\Fam$ are connected by a sequence of steps
in $\Fam$, that a sequence of descents from $\sigma_+$ ends in a legal
signing of positive sum, and that one from $\sigma_-$ ends in a legal signing
of negative sum. Then $\Fam$ contains a mixed signing.
\end{lemma}

\begin{proof}
Suppose that no member of $\Fam$ is mixed. Then all legal signings reached
from a given $\sigma\in\Fam$ by descents have sums of the same sign, which we
call $\operatorname{sg}(\sigma)$. For a step between $\sigma$ and
$\flip\sigma v$, one of the two signings is obtained from the other by a
descent, so $\operatorname{sg}(\sigma)=\operatorname{sg}(\flip\sigma v)$.
Hence $\operatorname{sg}$ is constant along the sequence from $\sigma_+$ to
$\sigma_-$, a contradiction.
\end{proof}

A least mixed signing has the following structure.

\begin{lemma}[Least mixed signings]\label{ds:least}
Let $\Fam$ be a set of signings of $G$ that is closed under descents and
contains no balanced legal signing, and let $\sigma$ be a least mixed signing
of $\Fam$. After negation of all signings of $\Fam$, if necessary, there are
distinct vertices as follows.
\begin{enumerate}
\item The movable vertices of $\sigma$ are three vertices $a,b,c$. They are
positive, and each of them is incident with exactly two agreements. The
agreements at them form a path $x\,a\,b\,c\,y$ of positive vertices. Every
other vertex is incident with at most one agreement.
\item All legal signings reached by descents from $\flip\sigma b$ have sums
of one sign, and all those reached from $\flip\sigma a$ or $\flip\sigma c$
have sums of the other sign.
\item We have $\sigma(V)=2$.
\item Let $A,z,C$ be the third neighbours of $a,b,c$. They are negative. The
vertex $z$ is incident with an agreement $zZ$, and its third neighbour $d$ is
positive.
\item The six vertices $A,x,Z,d,C,y$ are distinct and different from
$a,b,c,z$.
\end{enumerate}
\end{lemma}

\begin{proof}
The signing $\sigma$ is not legal, so it has movable vertices. For a movable
vertex $v$ the signing $\flip\sigma v$ is in $\Fam$ and has smaller cost, so
it is not mixed. All legal signings reached from it have non-zero sums of the
same sign, which we call $\operatorname{sg}(v)$. Since $\sigma$ is mixed,
both values of $\operatorname{sg}$ occur.

\subhd{Movable vertices of different type}
Let $u,v$ be movable with $\operatorname{sg}(u)\ne\operatorname{sg}(v)$. We
claim that $uv$ is an agreement and that each of $u,v$ is incident with
exactly two agreements. If $v$ is movable in $\flip\sigma u$ and $u$ is
movable in $\flip\sigma v$, then $\flip\sigma{uv}$ is reached by descents
from both $\flip\sigma u$ and $\flip\sigma v$, which contradicts
$\operatorname{sg}(u)\ne\operatorname{sg}(v)$. This situation occurs if $u,v$
are not adjacent, since then flipping one of them does not affect the
agreements at the other. It also occurs if $uv$ is an alternating edge, since
flipping one of the two vertices then creates an agreement at the other, and
it occurs if $uv$ is an agreement and both vertices are incident with three
agreements. Suppose finally that $uv$ is an agreement, $u$ is incident with
two agreements and $v$ with three. In $\flip\sigma u$ the vertex $v$ is still
incident with two agreements, so we can flip $v$. In $\flip\sigma{uv}$ the
vertex $u$ is incident with the agreement $uv$ and with the agreement at its
third edge, which was alternating in $\sigma$. So we can flip $u$ again and
reach $\flip\sigma v$ from $\flip\sigma u$ by descents. This is again a
contradiction, and the claim follows.

\subhd{The path}
By the claim every movable vertex is incident with exactly two agreements,
and any two movable vertices of different type are adjacent and have equal
signs. As both types occur, all movable vertices have the same sign, and we
may assume that it is positive. The movable vertices are exactly the vertices
of degree two in the graph $M$ of agreements, and $M$ has maximum degree two.
Every movable vertex is joined in $M$ to all movable vertices of the other
type, so there are at most two of each type. There cannot be two of each
type, since $G$ has no $4$-circuit. Hence there are two or three movable
vertices, and they induce in $M$ a path $ab$ or $a\,b\,c$, where in the second
case $b$ is of one type and $a,c$ are of the other. No further edge of $M$
joins them, since $G$ has no triangle. The remaining agreement at each end
of this path leads to a vertex that is not movable, and these two vertices
are distinct since $G$ has no circuit of length three or four. Thus the
component of $M$ containing the movable vertices is a path on four or five
vertices. All other components of $M$ have at most one edge.

\subhd{Counting}
For a signing $\rho$ let $P(\rho)$ be the number of positive vertices, and
let $r(\rho)$ be the number of agreements between positive vertices minus the
size of a largest matching formed by such agreements. We show that $P-r$ does
not decrease under a descent. If a positive movable vertex is flipped, then
$P$ decreases by one. At least two positive agreements disappear, and the
largest size of a matching decreases by at most one, so $r$ decreases by at
least one. If a negative movable vertex is flipped, then $P$ increases by
one. At most one positive agreement is created, and the size of a largest
matching does not decrease, so $r$ increases by at most one. This proves the
assertion. By symmetry the corresponding statement holds for the number
$N(\rho)$ of negative vertices and the analogous number $r'(\rho)$. For a
legal signing $r=r'=0$.

The order $n$ of $G$ is even, so a legal signing in $\Fam$ with positive sum
has at most $n/2-1$ negative vertices, and one with negative sum has at most
$n/2-1$ positive vertices. Both kinds are reached from $\sigma$. Since
$r'(\sigma)=0$, we get $N(\sigma)\le n/2-1$, and therefore
$P(\sigma)\ge n/2+1$. Moreover $P(\sigma)-r(\sigma)\le n/2-1$. Hence
$r(\sigma)\ge2$. The path on four vertices gives $r(\sigma)=3-2=1$, so the
component is a path $x\,a\,b\,c\,y$ on five vertices and
$r(\sigma)=4-2=2$. Then $P(\sigma)=n/2+1$ and $\sigma(V)=2$. This
proves (i)--(iii).

\subhd{The neighbours}
Each of $a,b,c$ is incident with exactly two agreements, so $A,z,C$ are
negative. In $\flip\sigma b$ the sum is zero. The vertices $a$ and $c$ are
now incident with one agreement each, and $b$ is incident with the single
agreement $bz$. No other vertex except $z$ has a new agreement. Since
$\flip\sigma b\in\Fam$ is balanced, it is not legal. Hence $z$ is incident
with an agreement $zZ$ in $\sigma$. As $z$ is not movable in $\sigma$, its
third neighbour $d$ is positive.

The two neighbours other than $b$ of one of the vertices $a,z,c$ are distinct
since $G$ is simple. A common neighbour of two of $a,z,c$ other than $b$
would give a $4$-circuit through $b$, and an edge between two of them would
give a triangle. This proves~(v).
\end{proof}

The next lemma restricts the agreements at $A$, $C$ and $d$.

\begin{lemma}[Reversal]\label{ds:reversal}
In the situation of \Cref{ds:least} the following hold.
\begin{enumerate}
\item If $\flip\sigma{ab}\in\Fam$, then $A$ is incident with no agreement of
$\sigma$. If $\flip\sigma{bc}\in\Fam$, then $C$ is incident with no agreement
of $\sigma$.
\item Suppose that $\flip\sigma{ab}$ and $\flip\sigma{az}$ are in $\Fam$, or
that $\flip\sigma{bc}$ and $\flip\sigma{cz}$ are in $\Fam$. Then $d$ is
incident with no agreement of~$\sigma$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\rho$ be any least mixed signing of $\Fam$. By \Cref{ds:least} it has a
middle movable vertex $v$ and two outer ones. Let $w$ be an outer one, and
suppose that $\flip\rho{vw}\in\Fam$. Exactly one agreement and one
alternating edge at $v$ lead to vertices other than $w$, and the same holds
for $w$. Hence $\flip\rho{vw}$ has the same cost as $\rho$. In
$\flip\rho{vw}$ each of $v,w$ is again incident with two agreements, one of
which is $vw$. Flipping one of them by a descent gives $\flip\rho v$ or
$\flip\rho w$. By \Cref{ds:least}(ii) these signings lead to legal signings
with sums of opposite signs. Therefore $\flip\rho{vw}$ is mixed, and it is a
least mixed signing.

Suppose that $\rho=\flip\sigma{ab}\in\Fam$. By the preceding paragraph,
applied to $\sigma$ with $v=b$ and $w=a$, the signing $\rho$ is least mixed. In
$\rho$ the vertices $a,b$ are negative, and the agreements at them are $Aa$,
$ab$ and $bz$. The vertex $z$ is incident with the agreements $bz$ and $zZ$.
Hence $a,b,z$ are movable in $\rho$. By \Cref{ds:least}, applied after
negation, they are the only
movable vertices, and the agreements at them form the path
$A\,a\,b\,z\,Z$. In particular $Aa$ is the only agreement of $\rho$ at $A$.
The vertex $A$ is not adjacent to $b$, so apart from $Aa$ it is incident with
the same agreements in $\sigma$ as in $\rho$. This proves the first statement
of (i), and the second follows by exchanging the two ends of the path.

If moreover $\flip\sigma{az}\in\Fam$, we apply the first paragraph to $\rho$
with middle vertex $b$ and outer vertex $z$. Since
$\flip\rho{bz}=\flip\sigma{az}$, this signing is least mixed. In it $b,c,z$
are positive, and the agreements at them include $dz$, $zb$, $bc$ and $cy$.
Hence $b,c,z$ are its movable vertices and $dz$ is its only agreement at $d$.
As $d$ is not adjacent to $a$, it is incident with no agreement of $\sigma$.
The other case is symmetric.
\end{proof}

\subhd{The star}
Let $T$ be the set consisting of a vertex $b$ of $G$, called the
\emph{centre}, and its three neighbours, called the \emph{arms}. The
\emph{exterior} is the graph $G-T$. The neighbours of the arms in the
exterior are called \emph{pins}. As $G$ has no circuit of length three or
four, there are six distinct pins, two at each arm. The arm adjacent to a pin
$p$ is \emph{the arm of} $p$. The two pins of an arm form a \emph{row} and
are \emph{siblings}, and the sibling of $p$ is denoted by $\sib p$. Siblings
are not adjacent, while pins of different rows may be adjacent. In the
exterior a pin has degree two and every other vertex has degree three.
These notions enter the following definition.

\begin{definition}\label{ds:star}
A \emph{star configuration} $(T,\tau)$ consists of a set $T$ as above and a
signing $\tau$ of the exterior $G-T$ that is balanced and legal in $G-T$ and
in which the two pins of every row have opposite signs.
\end{definition}

By \Cref{ds:least} a least mixed signing $\sigma$ gives a star configuration
with centre $b$, arms $a,z,c$, rows $\set{A,x}$, $\set{Z,d}$, $\set{C,y}$ and
$\tau=\sigma|_{V\setminus T}$ (\hyperlink{gp:fig:ds:fig}{Figure~1}). The sum of $\sigma$ on $T$ is
$2$, so $\tau$ is balanced. It is legal, because all vertices outside $T$ are
incident with at most one agreement.

\begin{figure}[htbp]
\figtarget{ds:fig}%
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 vpos/.style={circle,draw=black,fill=black,minimum size=2.2mm,inner sep=0pt},
 vneg/.style={circle,draw=black,fill=white,minimum size=2.2mm,inner sep=0pt},
 agr/.style={line width=1.5pt},
 alt/.style={line width=.5pt},
 stub/.style={line width=.5pt,black!55}]
\node[vpos] (b) at (0,0) {};
\node[vpos] (a) at (-1.7,.75) {};
\node[vpos] (c) at (1.7,.75) {};
\node[vneg] (z) at (0,-1.45) {};
\node[vpos] (x) at (-3.3,1.45) {};
\node[vneg] (A) at (-2.6,-.55) {};
\node[vpos] (y) at (3.3,1.45) {};
\node[vneg] (C) at (2.6,-.55) {};
\node[vneg] (Z) at (-1.15,-2.6) {};
\node[vpos] (d) at (1.15,-2.6) {};
\draw[agr] (x)--(a)--(b)--(c)--(y) (z)--(Z);
\draw[alt] (a)--(A) (b)--(z) (c)--(C) (z)--(d);
\foreach \v/\p/\q in {x/150/85,A/200/265,y/30/95,C/-20/-85,Z/190/265,d/-10/-85}
 \draw[stub] (\v)--+(\p:.5) (\v)--+(\q:.5);
\node[above=2pt] at (b) {$b$};
\node[above=2pt] at (a) {$a$};
\node[above=2pt] at (c) {$c$};
\node[right=2pt] at (z) {$z$};
\node[above right=1pt] at (x) {$x$};
\node[right=3pt] at (A) {$A$};
\node[above left=1pt] at (y) {$y$};
\node[left=3pt] at (C) {$C$};
\node[right=3pt] at (Z) {$Z$};
\node[left=3pt] at (d) {$d$};
\end{tikzpicture}
\caption{The star of a least mixed signing. Full circles are positive
vertices and open circles are negative ones. Thick edges are agreements. The
centre is $b$, the arms are $a,z,c$, and each arm has two pins.}\label{ds:fig}
\end{figure}
\ifnum\value{figure}=1\relax\else
  \PackageError{graph-puzzles}{Check references to ds:fig}{}\fi

From now on, agreements and alternating edges are taken in the exterior with
respect to $\tau$, unless another signing is named. A vertex of the exterior
is \emph{matched} if it is incident with an agreement, and the other end of
this agreement is its \emph{mate}. All other vertices of the exterior are
\emph{free}. A free vertex that is not a pin is \emph{ordinary}. In the
configuration obtained from \Cref{ds:least} the pins $x,y,Z$ are free, since
their only agreements lead to $a,c,z$, and \Cref{ds:reversal} gives
conditions under which $A$, $C$ and $d$ are free.

\subhd{Fillings}
Let $S$ be a set of vertices of the exterior. A \emph{filling} of $\flip\tau
S$ is an extension of $\flip\tau S$ to a signing of $G$. It is balanced if
and only if the sum of the signs on $T$ is $2\tau(S)$, because
$\flip\tau S$ has sum $-2\tau(S)$.
There are three ways to obtain a balanced legal extension, described in the
next lemma.

\begin{lemma}[Three fillings]\label{ds:fill}
Let $(T,\tau)$ be a star configuration and let $S$ be a set of exterior
vertices such that $\flip\tau S$ is legal in $G-T$. Let $s\in\set{1,-1}$. In
each of the following cases the stated filling of $\flip\tau S$ is balanced
and legal. Here \emph{unloaded} means that the pin is incident with no
exterior agreement of $\flip\tau S$, and signs of pins are taken in
$\flip\tau S$.
\begin{enumerate}
\item \emph{First filling.} We have $\tau(S)=s$, and every row contains at
most one pin of sign $s$, which is unloaded if it exists. All arms receive
the sign $s$ and the centre receives $-s$.
\item \emph{One-pin filling.} We have $\tau(S)=0$. Both pins of one row have
sign $-s$, and each of the other two rows contains at most one pin of sign
$-s$, which is unloaded if it exists. The arm of the first row and the centre
receive $s$, and the other two arms receive $-s$.
\item \emph{Two-pin filling.} We have $\tau(S)=0$. Both pins of one row have
sign $-s$ and both pins of another row have sign $s$. For some
$t\in\set{1,-1}$ the third row contains at most one pin of sign $t$, which is
unloaded if it exists. The arms of the first two rows receive $s$ and $-s$,
respectively, the third arm receives $t$, and the centre receives $-t$.
\end{enumerate}
\end{lemma}

\begin{proof}
The sums of the signs on $T$ are $3s-s=2s$, $2s-2s=0$ and $s-s+t-t=0$, so the
fillings are balanced. An agreement between an arm and a pin exists exactly
if both have the same sign. In (i) the centre agrees with no arm, and each
arm agrees with at most one pin. In (ii) the arm of the first row agrees with
the centre and with neither of its pins. The other arms do not agree with the
centre, and each agrees with at most one pin. In (iii) the arms of the first
two rows agree with none of their pins, exactly one of them agrees with the
centre, and the third arm agrees with at most one pin and not with the
centre. Hence every vertex of $T$ is incident with at most one agreement. A
pin that agrees with its arm is unloaded, so it is also incident with only
one agreement.
\end{proof}

In most applications few pins are flipped and the following special cases
suffice. An unflipped vertex $v$ of the exterior is a \emph{recipient} of $S$
if it is joined to $S$ by an alternating edge of $\tau$. This edge is an
agreement of $\flip\tau S$.
The next corollary states \Cref{ds:fill} in the form in which it is used.

\begin{corollary}\label{ds:use}
Let $(T,\tau)$ be a star configuration and let $S$ be a set of exterior
vertices such that $\flip\tau S$ is legal in $G-T$. Then $\flip\tau S$ has a
balanced legal filling in each of the following cases, where all signs of
pins are taken in $\tau$.
\begin{enumerate}
\item We have $\tau(S)=s\in\set{1,-1}$, all pins in $S$ have sign $s$, and
every pin of sign $s$ outside $S$ is free and is not a recipient. The first
filling applies.
\item We have $\tau(S)=0$, and $S$ contains exactly one pin $p$. Put
$s=\tau(p)$. Every pin of sign $-s$ in the other two rows is free and is not
a recipient. The one-pin filling applies. The arm of $p$ and the centre
receive $s$, and the other arms receive $-s$.
\item We have $\tau(S)=0$, and $S$ contains exactly two pins $p,q$, which
have opposite signs and are in different rows. In the third row at least one
pin is free and is not a recipient. The two-pin filling applies. The arms of
$p$ and $q$ receive the signs $\tau(p)$ and $\tau(q)$.
\item All pins are free, $S$ contains exactly one pin $p$, and
$\tau(S)=(s+t)/2$ where $s=\tau(p)$ and $t\in\set{1,-1}$. Every recipient
that is a pin in a row other than the row of $p$ has sign $-t$. The pin
$\sib p$ may be a recipient. The first filling applies if $t=s$, and the
one-pin filling applies if $t=-s$. In both cases the arm of $p$ receives $s$
and the two other arms receive~$t$.
\end{enumerate}
\end{corollary}

\begin{proof}
A pin outside $S$ that is free and not a recipient is unloaded in
$\flip\tau S$. In (i) every flipped pin has sign $-s$ after the change. The
pin of sign $s$ in a row is therefore the pin that has this sign in $\tau$,
if it is not in $S$, and it is unloaded. In (ii) both pins of the row of $p$
have sign $-s$ after the change, and the other rows are unchanged. In (iii)
the same holds for the row of $p$, both pins in the row of $q$ have sign
$-\tau(q)=s$, and we choose $t$ as the sign of an unloaded pin in the third
row. Now consider (iv). If $t=s$, then no recipient that is a pin has sign
$s$, because $\tau(\sib p)=-s$, and (i) applies. If $t=-s$, then no recipient
that is a pin of another row has sign $-s$, and (ii) applies.
\end{proof}

\subhd{Counting walls after a filling}
Suppose that a rim system of $G$ with hub set $\hubs$ is given. An
\emph{exterior wall} is a wall with both ends in the exterior. The
\emph{base} is the set of alternating exterior rim edges of $\tau$.
The next lemma bounds the number of walls of a legal signing by its exterior
walls.

\begin{lemma}\label{ds:wallcount}
Let $\rho$ be a legal signing of $G$ with exactly $e$ exterior walls, and let
$q$ be the number of arms that are not hubs. Then $\rho$ has at most $e+q$
walls. If $\rho$ is balanced and $e+q+\abs\hubs\le7$, then $\rho$ is an
orientable $2$-bisection.
\end{lemma}

\begin{proof}
Every edge with an end in $T$ is incident with an arm, and each arm is
incident with at most one agreement. A wall is not incident with a hub. Hence
at most $q$ walls have an end in $T$. The second statement follows from
\Cref{cw:walls}.
\end{proof}

We call a star configuration \emph{standard}, with respect to the given rim
system, if
\begin{equation}\label{ds:standard}
  e_0+q+\abs\hubs\le5,
\end{equation}
where $e_0$ is the number of exterior walls of $\tau$ and $q$ is the number
of arms that are not hubs. This holds if there are no hubs and no exterior
walls. If there are two hubs, it holds when $e_0=0$, and also when $e_0=1$
and some arm is a hub. A set $S$ of exterior vertices is a \emph{short
change} if at most two rim edges of the exterior are alternating in $\tau$
and are in the boundary of $S$. These are the edges that become exterior
walls when $S$ is flipped.
For short changes the wall count gives orientability at once.

\begin{corollary}\label{ds:short}
Let $(T,\tau)$ be a standard star configuration, and let $S$ be a short
change. Then every balanced legal filling of $\flip\tau S$ is an orientable
$2$-bisection.
\end{corollary}

\begin{proof}
The filling has at most $e_0+2$ exterior walls. Hence \Cref{ds:wallcount}
applies.
\end{proof}

\subhd{Legal changes and strings}
For a condition $\Pi$ let $\tv{\Pi}$ be $1$ if $\Pi$ holds and $0$ otherwise.
The next lemma characterises the sets $S$ for which $\flip\tau S$ is legal.

\begin{lemma}\label{ds:legal}
Let $S$ be a set of exterior vertices. The signing $\flip\tau S$ is legal in
$G-T$ if and only if the following two conditions hold.
\begin{enumerate}
\item For every $v\in S$, the number of alternating exterior edges from $v$
to vertices outside $S$ is at most $1-\tv{v\text{ has its mate in }S}$.
\item For every exterior vertex $v\notin S$, the number of alternating
exterior edges from $v$ to $S$ is at most
$1-\tv{v\text{ has a mate, and it is outside }S}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Flipping $S$ exchanges agreements and alternating edges in the boundary of
$S$ and keeps all other edges. The two numbers in (i), and similarly in
(ii), add up to the number of agreements of $\flip\tau S$ at $v$.
\end{proof}

A matched vertex whose mate is flipped, while the vertex itself is not, is
\emph{released}. By (ii) an unflipped vertex can be a recipient only if it is
free or released, and then along one edge only.

Every matched vertex is incident with exactly two alternating exterior edges
if it is not a pin, and with exactly one if it is a pin. Consider the graph
$\Gamma$ whose vertices are the matched vertices and whose edges are the
alternating exterior edges between them. Its maximum degree is at most two. A
component of $\Gamma$ that is a path is called a \emph{string}, and the
number of its vertices is its \emph{length}. A string of length one is a
\emph{singleton}. A matched pin has degree at most one in $\Gamma$, so it is
an end of a string. At each end of a string that is not a matched pin, one
alternating edge leads to a free vertex. This vertex is a \emph{tip} of the
string. A singleton that is not a pin has two such edges and two distinct
tips. If both ends of a string of length at least two lead to the same free
vertex $u$, then $u$ and the string form an alternating circuit. The other
components of $\Gamma$ are alternating circuits all of whose vertices are
matched, and they are joined to other vertices of the exterior by agreements
only.

A string can be traversed from either end. We say that it is traversed
\emph{from} the free vertex $u$ if its first vertex is entered from its tip
$u$, and \emph{from} a matched pin $p$ if $p$ is its first vertex. If the
tips coincide, the traversal is determined by the edge at $u$. Two different
strings are disjoint.
The following definition fixes the initial segments of strings that we use.

\Needspace{4\baselineskip}
\begin{definition}\label{ds:prefix}
Let $w_1,\dots,w_m$ be a string in the order of a traversal, and let $Q$ be a
set of exterior vertices. The \emph{prefix} of the string \emph{compatible
with} $Q$ is the longest initial segment $w_1,\dots,w_j$ such that no $w_i$
with $i\le j$ has its mate in $Q\cup\set{w_1,\dots,w_j}$. If $Q=\emptyset$,
it is the \emph{full prefix}. The \emph{far recipient} of the segment is
$w_{j+1}$ if $j<m$. If $j=m$, it is the tip to which the traversal leads from
$w_m$, along the alternating edge at $w_m$ by which $w_m$ was not entered. If
there is no such edge, then $w_m$ is a pin and the far recipient does not
exist.
\end{definition}

A prefix may be empty, and then $w_1$ has its mate in $Q$. We collect the
properties that are used all the time.

\begin{lemma}\label{ds:prefixes}
Let $P=\set{w_1,\dots,w_j}$ be the prefix of a string compatible with $Q$,
where the string is traversed from the free vertex $u$ or from a matched pin.
\begin{enumerate}
\item The signs $\tau(w_1),\dots,\tau(w_j)$ alternate. Hence $\tau(P)=0$ if
$j$ is even, and $\tau(P)=\tau(w_1)$ if $j$ is odd.
\item If $j\ge1$, then at most two alternating exterior edges join $P$ to
vertices outside $P$. They are the edge from $w_1$ to $u$, if the traversal
starts from $u$, and the edge from $w_j$ to the far recipient, if this
exists.
\item The far recipient is free, or it is matched and has its mate in
$P\cup Q$.
\item If $Q=\emptyset$, then $j\ge1$. If moreover $j=1$, then the far
recipient, if it exists, is free.
\end{enumerate}
\end{lemma}

\begin{proof}
Consecutive vertices of a string are joined by alternating edges, and a
matched vertex has no other alternating exterior edges than those to its
neighbours in the string and to tips. This gives (i) and (ii). If $j=m$, the
far recipient is a tip and is free. If $j<m$, then by the maximality of $j$
some $w_i$ with $i\le j+1$ has its mate in $Q\cup P\cup\set{w_{j+1}}$. No
vertex of $P$ has its mate in $P\cup Q$. So either $i=j+1$, or $i\le j$ and
$w_{j+1}$ is the mate of $w_i$. In both cases the mate of $w_{j+1}$ is in
$P\cup Q$. This proves (iii). If $Q=\emptyset$, then $w_1$ alone satisfies
the condition, so $j\ge1$. The vertices $w_1,w_2$ are joined by an
alternating edge and are not mates. Hence $j=1$ implies $m=1$, and (iv)
follows.
\end{proof}

We turn to full prefixes of odd length.

\begin{lemma}[Odd prefixes]\label{ds:odd}
Suppose that all pins of a standard star configuration are free. Let $u$ be a
free vertex, and let $P$ be the full prefix of a string traversed from $u$.
If the length of $P$ is odd and at least three and the far recipient of $P$
is different from $u$, then $G$ has an orientable $2$-bisection.
\end{lemma}

\begin{proof}
Let $w_1,\dots,w_j$ be the vertices of $P$, let $f$ be the far recipient, and
put $s=\tau(w_1)=\tau(w_j)$. We flip $P$. No vertex of $P$ has its mate in
$P$. By \Cref{ds:prefixes} only the edges $w_1u$ and $w_jf$ are alternating
edges leaving $P$, they have no common end since $j\ge3$ and $f\ne u$, and
$f$ is free or released. Thus $\flip\tau P$ is legal by \Cref{ds:legal}. We
have $\tau(P)=s$, there is no pin in $P$, and both recipients have sign $-s$.
By \Cref{ds:use}(i) the first filling applies, and $P$ is a short change.
\end{proof}

\subhd{Two opposing prefixes}
The next lemma is the parity argument for a pair of prefixes.

\begin{lemma}[Corner parity]\label{ds:corner}
Let $p_1,\dots,p_m$ and $q_1,\dots,q_n$ be initial segments of two different
strings, each with alternating signs, such that $\tau(p_1)=-\tau(q_1)$.
Suppose that neither segment contains two mates and that $m\equiv
n\pmod 2$. Call $(i,j)$ with $0\le i\le m$ and $0\le j\le n$
\emph{feasible} if no vertex of $\set{p_1,\dots,p_i}$ has its mate in
$\set{q_1,\dots,q_j}$. Then there is a feasible pair $(i,j)$ with
$i\equiv j\equiv m\pmod2$ such that neither $(i+1,j)$ nor $(i,j+1)$ is a
feasible pair.
\end{lemma}

\begin{proof}
If $(i,j)$ is feasible, then so is every $(i',j')$ with $0\le i'\le i$ and
$0\le j'\le j$. Let $(i_1,j_1),\dots,(i_k,j_k)$ be the feasible pairs that
are maximal in this order, listed so that $i_1>\dots>i_k$ and
$j_1<\dots<j_k$. The pairs $(m,0)$ and $(0,n)$ are feasible, so $i_1=m$ and
$j_k=n$.

Consider two consecutive maximal pairs $(i,j)$ and $(i',j')$ in this list.
The pair $(i'+1,j+1)$ is not feasible. Otherwise it lies below some maximal
pair $(i'',j'')$ with $i''>i'$ and $j''>j$, and there is no such pair in the
list. The pairs $(i'+1,j)$ and
$(i',j+1)$ are feasible, as they are below $(i,j)$ and $(i',j')$. Hence
$p_{i'+1}$ and $q_{j+1}$ are mates, and their signs are equal. Since
$\tau(p_1)=-\tau(q_1)$ and the signs alternate, $i'+1$ and $j+1$ have
different parities. So $i'\not\equiv j\pmod2$.

Let $k'$ be the least index $l$ with $i_l\equiv j_l\pmod2$, or $k'=k$ if there
is no such index. For $l<k'$ we have $i_{l+1}\not\equiv j_l\not\equiv i_l$, so
$i_{l+1}\equiv i_l$. Hence $i_{k'}\equiv i_1=m$. If there were no index as
above, then $j_k\not\equiv i_k\equiv m$, which contradicts $j_k=n\equiv m$. So
$i_{k'}\equiv j_{k'}\equiv m\pmod2$, and $(i_{k'},j_{k'})$ has the required
properties.
\end{proof}

The segments may be prefixes compatible with a common reserved set $Q$. The
lemma then gives two initial segments whose union with each other contains no
two mates and that are both compatible with $Q$. We apply it first to
configurations with matched pins.

\begin{lemma}[Matched pins]\label{ds:matched}
Let $(T,\tau)$ be a standard star configuration in which either exactly one
pin is matched, or exactly two pins $p,q$ are matched and they have opposite
signs and are in different rows. Then $G$ has an orientable $2$-bisection,
except possibly in the following situation. There are two matched pins $p,q$,
and the following hold.
\begin{enumerate}
\item The strings $P_p$ and $P_q$ that start at $p$ and $q$ are different and
have even lengths, and $P_p\cup P_q$ contains no two mates.
\item The tips of $P_p$ and $P_q$ are the two pins $r_p,r_q$ of the third
row, with $\tau(r_p)=\tau(p)$ and $\tau(r_q)=\tau(q)$.
\item The exterior neighbour of $r_p$ outside $P_p$ is matched and its mate
is not in $P_p$. The exterior neighbour of $r_q$ outside $P_q$ is matched and
its mate is not in $P_q$.
\end{enumerate}
\end{lemma}

\begin{proof}
All changes below create at most two exterior agreements, so they are short
changes. By \Cref{ds:short} it suffices to find a balanced legal filling.

\subhd{One matched pin}
Let $p$ be the matched pin, put $s=\tau(p)$, and let $P$ be the full prefix
of the string traversed from $p$. It has length $j\ge1$ and contains no other
pin. No other pin is matched, so every matched vertex other than $p$ has two
alternating exterior edges, and the far recipient $f$ of $P$ exists. It is
free or released. By \Cref{ds:prefixes}(ii) the edge from the last vertex of
$P$ to $f$ is the only alternating edge leaving $P$, so $\flip\tau P$ is
legal. We have $\tau(f)=s$ if $j$ is even and $\tau(f)=-s$ if $j$ is odd. If
$j$ is odd, then $\tau(P)=s$ and \Cref{ds:use}(i) applies. If $j$ is even,
then $\tau(P)=0$ and \Cref{ds:use}(ii) applies.

\subhd{Two matched pins on one string}
Let $p,q$ be matched with $\tau(p)=s$ and $\tau(q)=-s$. Suppose that they lie
on the same string $P$. They are its two ends, no alternating edge leaves
$P$, and the length of $P$ is even. Thus $\flip\tau P$ is legal, $\tau(P)=0$,
and there are no recipients. The pins of the third row are free, and
\Cref{ds:use}(iii) applies.

\subhd{Two different strings}
Now let $p_1=p,p_2,\dots$ and $q_1=q,q_2,\dots$ be the two strings, and let
$m,n$ be the lengths of their full prefixes. Neither string contains another
matched pin, so all far recipients exist. If $m$ is odd, we flip
$p_1,\dots,p_m$. As before the result is legal, the sum on this set is $s$,
and the recipient has sign $-s$. The only other matched pin $q$ has sign
$-s$. Hence \Cref{ds:use}(i) applies. The case that $n$ is odd is symmetric.

Suppose that $m,n$ are even. Both are at least $2$. Let $(i,j)$ be the pair
given by \Cref{ds:corner}. Both $i$ and $j$ are even, and they are not both
zero, since $(1,0)$ is feasible. Flip
$S=\set{p_1,\dots,p_i,q_1,\dots,q_j}$. This set contains no two mates and
$\tau(S)=0$. If $i>0$, let $f$ be the far recipient of $p_1,\dots,p_i$. It is
free or released. This follows from \Cref{ds:prefixes} if $i=m$. If $i<m$,
then $(i+1,j)$ is not feasible, so $f=p_{i+1}$ has its mate among
$q_1,\dots,q_j$. The sign of $f$ is $s$. Similarly, if $j>0$, the far
recipient $g$ of $q_1,\dots,q_j$ is free or released, and it has sign $-s$.
In particular $f\ne g$. Neither $f$ nor $g$ is in $S$, because the strings
are disjoint. Hence $\flip\tau S$ is legal.

Suppose that $i=0$. Then $j>0$, and $p$ is released because $(1,j)$ is not
feasible. The only recipient is $g$, whose sign is $-s$. The only pin in $S$
is $q$, of sign $-s$. The pins of sign $s$ in the other rows are free or
equal to $p$. In $\flip\tau S$ the pin $p$ is unloaded, since it has lost its
mate and is not a recipient. Therefore \Cref{ds:fill}(ii) applies to the row
of $q$. The case $j=0$ is symmetric.

Suppose that $i,j>0$. Then $p,q$ are the only pins in $S$. By
\Cref{ds:use}(iii) there is a balanced legal filling unless both pins of the
third row are recipients. In that case $\set{f,g}$ is the third row. These
two pins are free, so they are the tips of the two strings, and $i,j$ are
the lengths of the whole strings. Thus (i) and (ii) hold with $r_p=f$ and
$r_q=g$.

It remains to prove (iii). The free pin $r_p$ has two alternating exterior
edges. One leads to $P_p$, and the other leads to a vertex $g'$. Only one
alternating edge leaves $P_p$, so $g'\notin P_p$. Suppose that $g'$ is free
or has its mate in $P_p$. We flip $S'=P_p\cup\set{r_p}$. The edge $r_pg'$ is
the only alternating edge leaving $S'$, the vertex $g'$ is free or released,
and $\tau(S')=\tau(r_p)=s$. The pins in $S'$ have sign $s$. The remaining pin
of sign $s$ is the sibling of $q$. It is free and it is not a recipient,
because $\tau(g')=-s$. Hence \Cref{ds:use}(i) applies. The argument for $r_q$
is the same.
\end{proof}

\subhd{Continuation}
We assume from here to the end of the section that all pins of the star
configuration $(T,\tau)$ are free. The following procedure extends a set of
flipped vertices along one alternating edge until the result is legal.

Let $S$ be a set of exterior vertices and let $xy$ be an alternating exterior
edge with $x\in S$ and $y\notin S$. We say that $y$ is a \emph{stopping
vertex} for $(S,xy)$ if $y$ is matched and its mate is in $S$, or if $y$ is
free and $x$ is its only neighbour in $S$. The pair $(S,xy)$ is \emph{open}
if the following conditions hold.
\begin{enumerate}
\item[(O1)] The alternating exterior edges other than $xy$ that leave $S$
have pairwise distinct ends outside $S$, and all these ends are free.
\item[(O2)] The mate of $x$, if it exists, is not in $S$, and at most one
alternating edge other than $xy$ leaves $S$ at $x$. For every other vertex
$v\in S$ the condition of \Cref{ds:legal}(i) holds.
\item[(O3)] If $y$ is a stopping vertex, then $xy$ is the only alternating
exterior edge that leaves $S$ at $x$.
\end{enumerate}

Given an open pair, we carry out the following \emph{continuation}. If $y$ is
a stopping vertex, stop. Otherwise add $y$ to $S$. If exactly one exterior
edge $yz$ at $y$ is alternating and leads to a vertex outside the new set,
replace $xy$ by $yz$ and repeat. If there is no such edge, stop.
The next lemma describes the outcome of this procedure.

\begin{lemma}[Continuation]\label{ds:cont}
Let $(S,xy)$ be open. The continuation is well defined and terminates. Let
$y_1,\dots,y_t$, where $t\ge0$, be the vertices added, in this order, and put
$S^*=S\cup\set{y_1,\dots,y_t}$.
\begin{enumerate}
\item The sequence $x,y_1,\dots,y_t$ is an alternating path that meets $S$
only in $x$, and $\flip\tau{S^*}$ is legal in the exterior.
\item No added vertex has its mate in $S^*$.
\item Suppose that the continuation ends at a stopping vertex $f$. Then $f$
is a recipient of $S^*$ joined to the last vertex of the path, and no added
vertex is a pin. Every other recipient of $S^*$ is the end of an alternating
edge other than $xy$ that leaves $S$.
\item Otherwise $t\ge1$, and the last added vertex $y_t$ is a pin whose two
exterior neighbours are both in $S^*$. It is an end of an alternating edge
other than $xy$ that leaves $S$. No other added vertex is a pin, and every
recipient of $S^*$ is the end of an alternating edge other than $xy$ that
leaves~$S$.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose that $(S,xy)$ is open and $y$ is not a stopping vertex. Put
$S'=S\cup\set y$.

First let $y$ be matched. Its mate is not in $S$, and $y$ is not a pin. Hence
exactly one further alternating edge $yz$ is incident with $y$. We have
$z\notin S$, since otherwise $zy$ would be an edge as in (O1) with a matched
end outside $S$. So the continuation proceeds with $(S',yz)$. This pair is
open. Condition (O1) holds because the edges considered in it are the edges
considered for $(S,xy)$, and $y$ is not among their ends. The edge $xy$ is
alternating, so $y$ is not the mate of $x$ or of any other vertex of $S$.
After the addition of $y$ at most one alternating edge leaves $S'$ at $x$,
and $x$ satisfies \Cref{ds:legal}(i). The other vertices of $S$ are not
affected. At $y$ no alternating edge other than $yz$ leaves $S'$, and the
mate of $y$ is outside $S'$. This gives (O2) and (O3).

Now let $y$ be free. All its exterior edges are alternating. As $y$ is not a
stopping vertex, it has a neighbour in $S$ other than $x$, and by (O1) it has
exactly one such neighbour $x'$. If $y$ is a pin, then it has no further
exterior neighbour, and the continuation stops. If $y$ is ordinary, then its
third neighbour $z$ is outside $S$, and the continuation proceeds with
$(S',yz)$. In both cases the number of alternating edges leaving the set
decreases by one at $x$ and at $x'$, and it does not change at other vertices
of $S$. Hence (O1) and \Cref{ds:legal}(i) for the vertices of $S$ remain
true, and $yz$ is the only edge that leaves $S'$ at $y$. So $(S',yz)$ is open
if $y$ is ordinary.

Each addition enlarges the set, so the procedure terminates. The current pair
is open as long as the procedure continues. By construction $x,y_1,\dots,y_t$
is an alternating path that leaves $S$ at $x$ and never returns. We have
shown that an added matched vertex does not have its mate in the current set,
and it does not get its mate later, since a vertex with its mate in the set
is a stopping vertex. This proves (ii).

At each stage the edges in (O1) are among the edges other than $xy$ that
leave the original set $S$. If the procedure ends with an open pair
$(S^*,x^*f)$ and a stopping vertex $f$, then the recipients of $S^*$ are $f$
and ends of such edges. By (O1) and the definition of a stopping vertex each
recipient is free or released and is joined to $S^*$ by exactly one
alternating edge. This is \Cref{ds:legal}(ii), and \Cref{ds:legal}(i) follows
from (O2) and (O3). If the procedure ends with the addition of a pin $y_t$,
no edge is pending, and legality follows in the same way. This pin was joined
to the preceding set by an edge as in (O1). A pin is free, so it can be added
only in this second way, and then the procedure stops. This proves the
remaining statements.
\end{proof}

The following corollary describes the filling after a continuation.

\begin{corollary}\label{ds:contfill}
Let $(S,xy)$ be open. Suppose that $S$ contains exactly one pin $p$, that
\begin{equation}\label{ds:contsum}
  \tau(S)=\tfrac12\bigl(\tau(p)+\tau(x)\bigr),
\end{equation}
and that no pin other than $\sib p$ is joined to $S$ by an alternating edge
other than $xy$. Let $S^*$ and $y_1,\dots,y_t$ be as in \Cref{ds:cont}, and
let $\ell=y_t$ if $t\ge1$ and $\ell=x$ if $t=0$. Then one of the following
holds.
\begin{enumerate}
\item We have $\tau(S^*)=(\tau(p)+\tau(\ell))/2$, and $\flip\tau{S^*}$ has a
balanced legal filling. It is the first filling, with all arms of sign
$\tau(p)$, if $\tau(\ell)=\tau(p)$, and the one-pin filling at $p$ if
$\tau(\ell)=-\tau(p)$.
\item The continuation ends with the addition of $\sib p$, and $\sib p$ is
joined to $S$ by an alternating edge other than~$xy$.
\end{enumerate}
Condition \eqref{ds:contsum} holds if $S$ is the vertex set of an alternating
path from $p$ to $x$, and also if $S$ is the union of such a path from $p$ to
a vertex $v$ with $\tau(v)=\tau(x)$ and the vertex set of an alternating
circuit through $x$ disjoint from the path.
\end{corollary}

\begin{proof}
By \Cref{ds:cont}(iv) a pin can be added only if it is joined to $S$ by an
alternating edge other than $xy$, so it is $\sib p$. Assume that no pin is
added. The signs of $y_1,\dots,y_t$ alternate, starting with $-\tau(x)$, so
adding a vertex to the set replaces $(\tau(p)+\tau(x))/2$ by
$(\tau(p)-\tau(x))/2$. By induction
$\tau(S^*)=(\tau(p)+\tau(\ell))/2$. The recipients of $S^*$ that are pins are
among $\sib p$ and the stopping vertex $f$, and $\tau(f)=-\tau(\ell)$. Hence
\Cref{ds:use}(iv) applies with $t=\tau(\ell)$. The last statement holds
because the sum of the signs of an alternating path is half the sum of the
signs of its two ends, counted twice if they coincide, and the sum of the
signs of an alternating circuit is zero.
\end{proof}

\subhd{Local rules at the pins}
A pin is \emph{active} if it has a matched exterior neighbour and
\emph{passive} otherwise. It is \emph{clear} if both its exterior neighbours
are ordinary. A \emph{path change from} $p$ is a set $S$ that is the vertex
set of an alternating path starting at the pin $p$, together with the first
filling if the last vertex has sign $\tau(p)$, and with the one-pin filling
at $p$ or the two-pin filling if it has sign $-\tau(p)$. Path changes can be
long. Their orientability is the subject of \Cref{sec:flow}.
The next lemma provides path changes in three local situations at the pins.

\begin{lemma}\label{ds:pins}
Suppose that all pins of the star configuration are free.
\begin{enumerate}
\item If a pin $p$ has one matched and one ordinary exterior neighbour, then
there is a path change from $p$ with a balanced legal filling. The path
starts with the edge from $p$ to its matched neighbour and contains no other
pin. The ordinary neighbour of $p$ is a recipient or belongs to the path.
\item Let $p,q$ be two adjacent passive pins. If the two other exterior
neighbours of $p$ and $q$ are not both pins of the third row, then flipping
$\set{p,q}$ and the two-pin filling give a balanced legal signing. It is an
orientable $2$-bisection if the configuration is standard. The other
exterior neighbours of $p$ and $q$ are distinct, and if one of them is a pin,
then it belongs to the third row.
\item Let $p,q$ be two passive pins with $\tau(p)=\tau(q)$ that have a common
ordinary neighbour $f$, and suppose that the third neighbour of $f$ is
ordinary. Then flipping $\set{p,f,q}$ and the first filling give a balanced
legal signing. This is a path change from~$p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $y$ be the matched and $g$ the ordinary neighbour. The edges $py$ and
$pg$ are alternating. The pair $(\set p,py)$ is open, since $y$ is not a
stopping vertex. The only alternating edge other than $py$ that leaves
$\set p$ ends at $g$, which is not a pin. Hence \Cref{ds:contfill}(i)
applies.

(ii) The pins are free, so $pq$ is alternating and $\tau(p)=-\tau(q)$.
Siblings are not adjacent, so $p,q$ are in different rows. Let $g_p,g_q$ be
the other exterior neighbours. They are free, $\tau(g_p)=-\tau(p)$ and
$\tau(g_q)=-\tau(q)$, so they are distinct and $\flip\tau{pq}$ is legal.
Suppose that $g_p$ is a pin. It is not the sibling of $p$, which is not
adjacent to $p$. It is not the sibling of $q$, since the sibling has sign
$-\tau(q)=\tau(p)$. So it is in the third row, and the same holds for $g_q$.
If $g_p,g_q$ are not both pins, then \Cref{ds:use}(iii) applies. At most two
exterior agreements are created.

(iii) The pins $p,q$ are in different rows, since siblings have opposite
signs. Put $s=\tau(p)$. The recipients are the other exterior neighbours
$g_p,g_q$ of $p,q$ and the third neighbour $g$ of $f$. All are free. We have
$g_p\ne g_q$, as $G$ has no $4$-circuit, and
$\tau(g_p)=\tau(g_q)=-s=-\tau(g)$. So the three recipients are distinct and
the change is legal. The sum on the flipped set is $s$, and $g$ is not a pin.
Hence \Cref{ds:use}(i) applies.
\end{proof}

Full prefixes of even length at a pin are treated next.

\begin{lemma}[Even prefixes at a pin]\label{ds:even}
Suppose that all pins of a standard star configuration are free. Let $p$ be a
pin with exterior neighbours $w$ and $w'$, where $w$ is matched, and suppose
that the string containing $w$, traversed from $p$, does not have $p$ as its
second tip. Let the full prefix $P$ of this string have positive even length,
and let $f$ be its far recipient. If $w'$ is matched, let $P'$ be the prefix
compatible with $P$ of the string that is traversed from $p$ and starts with
$w'$, and let $f'$ be its far recipient. If $w'$ is free, put $P'=\emptyset$
and $f'=w'$. Then $G$ has an orientable $2$-bisection, or one of the following
holds.
\begin{enumerate}
\item The length of $P'$ is odd, and $f$ is a pin of sign $-\tau(p)$ in a row
other than the row of $p$. In particular $P$ is the whole string.
\item The vertex $f=f'$ is free, $P$ and $P'$ are whole strings, and
$\set{p,f}\cup P\cup P'$ is the vertex set of an alternating circuit, in
which $P'$ is empty or has positive even length.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $s=\tau(p)$, $S=P\cup\set p\cup P'$, and let $j,j'$ be the lengths of $P$
and $P'$. The strings of $w$ and $w'$, if both exist, are different, because
$p$ is a tip of the first string at one end only. Hence $P\cap
P'=\emptyset$, and $S$ contains no two mates. The vertex $f$ has sign
$(-1)^{j+1}s=-s$, and $f'$ has sign $(-1)^{j'+1}s$. Each of $f,f'$ is free or
has its mate in $P\cup P'$. A matched far recipient belongs to the same
string as the corresponding prefix. A free far recipient is different from
$p$. For $f$ this is the hypothesis on the string of $w$, and the string of
$w'$ does not have $p$ as its second tip, because $w$ and $w'$ are the only
exterior neighbours of $p$. So $f,f'\notin S$, and if $f=f'$, then
this vertex is free. If $f=f'$, then both prefixes are whole strings, which
gives the circuit in (ii), and $j'$ is even since $f,f'$ have the same sign.

Suppose that $f\ne f'$. The only alternating edges leaving $S$ are the two
edges to $f$ and $f'$. If $j'\ge1$, they start at different vertices, and if
$j'=0$, they start at the last vertex of $P$ and at $p$. Hence $\flip\tau S$
is legal, and $S$ is a short change. If $j'$ is even, then $\tau(S)=s$, both
recipients have sign $-s$, and \Cref{ds:use}(i) applies. If $j'$ is odd, then
$\tau(S)=0$ and $\tau(f')=s$. By \Cref{ds:use}(ii) the one-pin filling
applies unless $f$ is a pin of another row. Then $f$ is free, so $P$ is the
whole string. In all other cases \Cref{ds:short} gives the result.
\end{proof}

In particular, suppose that a string of positive even length without two mates
has a pin $p$ and an ordinary vertex $h$ as its tips. Then $G$ has an
orientable $2$-bisection, or $h$ is also the far recipient on the other side
of $p$ and (ii) holds.

\subhd{Circuits and forks}
We now consider an ordinary vertex $h$ or a pin at which two matched
neighbours are available. An \emph{approach} to an ordinary vertex $h$ is an
alternating path $p=v_0,v_1,\dots,v_k=v$, where $k\ge0$, of free vertices
that starts at a pin $p$, contains no other pin and does not contain $h$,
such that $v$ is adjacent to $h$ and the following holds.
\begin{equation}\label{ds:approach}
\begin{minipage}{.8\linewidth}
The exterior edges other than $vh$ that join the approach to vertices outside
it have pairwise distinct ends. These ends are free and different from $h$,
and $\sib p$ is the only pin that may occur among them.
\end{minipage}
\end{equation}
In particular no vertex of an approach has a matched neighbour. The number
$k$ may be zero, and then $h$ is adjacent to the pin $p$. Consecutive vertices
of an approach are joined by edges of the approach, and an edge joining two
other vertices of it is allowed.
The first of the two changes that start from an approach uses an alternating
circuit.

\begin{lemma}[Circuit change]\label{ds:circuit}
Suppose that all pins are free. Let $W$ be an alternating circuit of the
exterior and let $h$ be a free vertex of $W$. Suppose that all other vertices
of $W$ are matched, or that all but one of them are matched and the remaining
vertex $r$ is ordinary and has sign $-\tau(h)$. Let one of the following
hold.
\begin{enumerate}
\item[(a)] The vertex $h$ is a pin, and we put $p=h$ and $S=V(W)$.
\item[(b)] The vertex $h$ is ordinary, $v_0,\dots,v_k$ is an approach to $h$
disjoint from $W$, and $S=V(W)\cup\set{v_0,\dots,v_k}$.
\end{enumerate}
If $r$ exists and its neighbour $r'$ outside $W$ along its third edge is not
in $S$, then the pair $(S,rr')$ is open and satisfies the hypotheses of
\Cref{ds:contfill}. In all other cases $\flip\tau S$ is legal and has a
balanced legal filling. This is the first filling if \textup{(b)} holds and
$\tau(v_k)=\tau(p)$, and the one-pin filling at $p$ otherwise.
\end{lemma}

\begin{proof}
Both alternating edges at a matched vertex of $W$ are edges of $W$. In (a)
both exterior edges at $h$ are edges of $W$. In (b) the third edge at $h$
leads to $v_k\in S$. Hence the alternating edges leaving $S$ are the edge
$rr'$, if $r$ exists and $r'\notin S$, and in (b) the edges described in
\eqref{ds:approach} that end outside $W$. An edge from the approach to $W$
other than $v_kh$ can only end at $r$, and it is then the third edge of $r$. No
approach vertex has a mate, and a matched vertex of $W$ is incident with no
alternating edge that leaves $S$. If $rr'$ does not leave $S$, then
\Cref{ds:legal} shows that $\flip\tau S$ is legal, and every recipient that
is a pin is $\sib p$. We have $\tau(S)=0$ in (a) and
$\tau(S)=(\tau(p)+\tau(v_k))/2$ in (b). In (a) there are no recipients and
\Cref{ds:use}(ii) applies. In (b) we apply \Cref{ds:use}(iv) with
$t=\tau(v_k)$.

Suppose that $r'\notin S$. Conditions (O1) and (O2) for $(S,rr')$ follow from
the description of the leaving edges, and (O3) holds since $rr'$ is the only
one at $r$. In (a) we have $\tau(r)=-\tau(p)$ and $\tau(S)=0$. In (b) we have
$\tau(v_k)=-\tau(h)=\tau(r)$. So \eqref{ds:contsum} holds with $x=r$ in both
cases, and $\sib p$ is the only pin that may be joined to $S$ by an
alternating edge other than~$rr'$.
\end{proof}

If $rr'$ is a chord of $W$, then $r'\in S$ and no continuation is needed.
When a continuation is needed in (b), its alternating signs continue those of
the approach, because $\tau(v_k)=\tau(r)$.
The second change uses two strings at an ordinary vertex.

\Needspace{7\baselineskip}
\begin{lemma}[Fork change]\label{ds:fork}
Suppose that all pins are free. Let $h$ be an ordinary vertex of sign $u$
with neighbours $v,m_1,m_2$, where $v$ is free and $m_1,m_2$ are matched and
belong to different strings. For $i=1,2$ traverse the string of $m_i$ from
$h$. Let $P_1$ be the full prefix of the first string, and let $P_2$ be the
prefix of the second string compatible with $P_1$. Let $j_1,j_2$ be their
lengths and $f_1,f_2$ their far recipients. Suppose that $f_1\ne f_2$, that
$v\notin\set{f_1,f_2}$, and that either $j_1\ge2$ is even or $j_1=j_2=1$.
\begin{enumerate}
\item If $j_1$ and $j_2$ are even and $j_2\ge2$, then flipping $\set
h\cup P_1\cup P_2$ and the first filling with arms of sign $u$ give a
balanced legal signing. The recipients are $v,f_1,f_2$, all of sign $-u$.
\item If $j_1=j_2=1$ and $v$ is ordinary, then flipping $\set{h,m_1,m_2}$ and
the first filling with arms of sign $-u$ give a balanced legal signing. The
recipients are $v$, of sign $-u$, and $f_1,f_2$, of sign~$u$.
\end{enumerate}
In the remaining statements let $p=v_0,\dots,v_k=v$ be an approach to $h$
such that neither $f_1$ nor $f_2$ is on the approach or joined to it by an
edge, and put $s=\tau(p)$ and $S=\set{v_0,\dots,v_k,h}\cup P_1\cup P_2$.
\begin{enumerate}[resume]
\item If $j_2=0$, then $\tau(S)=(s+u)/2$, and $S$ has a balanced legal
filling. It is the first filling if $s=u$ and the one-pin filling at $p$ if
$s=-u$. This is a path change from $p$.
\item If $j_2$ is odd, $j_1$ is even, and $f_1$ is not a pin in a row other
than the row of $p$, then $\tau(S)=(s-u)/2$, and $S$ has a balanced legal
filling. It is the first filling, with all arms of sign $s$, if $s=-u$, and
the one-pin filling at $p$ if $s=u$. We have $\tau(f_1)=-u$ and
$\tau(f_2)=u$.
\end{enumerate}
\end{lemma}

\begin{proof}
The strings are disjoint, so $P_1\cap P_2=\emptyset$, and by the choice of
$P_2$ there are no two mates in $P_1\cup P_2$. By \Cref{ds:prefixes} each
$f_i$ is free or has its mate in $P_1\cup P_2$, and $f_i\notin P_1\cup P_2$,
since a matched far recipient belongs to the string of its prefix. Moreover
$f_1\ne h$. Otherwise the second end of the first string is adjacent to $h$,
so it is $m_1$ or $m_2$. It is not $m_2$, which is on another string, and it
is not $m_1$, since a singleton has distinct tips. The same holds for $f_2$.
We have
$\tau(f_i)=(-1)^{j_i+1}u$ for $j_i\ge0$, where $f_2=m_2$ if $j_2=0$, and
$\tau(v)=-u$.

In (i) and (ii) the alternating edges leaving the flipped set are $hv$ and
the edges from the last vertices of $P_1,P_2$ to $f_1,f_2$. They have
distinct ends on both sides, so the change is legal. The sum is $u$ in (i)
and $u-2u=-u$ in (ii). No pin is flipped. In (i) no recipient has sign $u$.
In (ii) the only recipient of sign $-u$ is $v$, which is not a pin. Hence
\Cref{ds:use}(i) applies in both cases.

In (iii) and (iv) the alternating edges leaving $S$ are those described in
\eqref{ds:approach}, the edge to $f_1$, and the edge to $f_2$, which starts
at $h$ if $j_2=0$ and at the last vertex of $P_2$ otherwise. The
hypotheses on $f_1,f_2$ show that they have distinct ends outside $S$. Each
vertex of $P_1\cup P_2\cup\set h$ is incident with at most one of them, and so
is each vertex $v_i$, because it has at most three exterior neighbours and at
least two of them are in $S$ if $v_i\neq p$, while $p$ has exterior degree
two and at least one neighbour in $S$. Hence $\flip\tau S$ is legal. The sum
of the signs on the approach is $(s-u)/2$. In (iii) the prefix $P_1$ is even
and we get $\tau(S)=(s-u)/2+u=(s+u)/2$. The vertex $f_2=m_2$ is not a pin, and
$\tau(f_1)=-u$. So \Cref{ds:use}(iv) applies with $t=u$. The flipped set is
the vertex set of the path formed by the approach, $h$ and $P_1$.

In (iv) we have $\tau(S)=(s-u)/2+u-u=(s-u)/2$. The recipients that are pins
are among $\sib p$, $f_1$ and $f_2$. By assumption $f_1$ is not a pin of
another row, and $\tau(f_2)=u$. So \Cref{ds:use}(iv) applies with $t=-u$.
\end{proof}

In \Cref{ds:fork}(iv) the flipped set is the vertex set of a tree with one
branch vertex $h$. It has three leaves, namely $p$, the last vertex of $P_1$
and the last vertex of $P_2$, whose signs are $s$, $u$ and $-u$. We call this
a \emph{branch change}. The last vertex of $P_1$ is the \emph{even leaf} and
the last vertex of $P_2$ is the \emph{odd leaf}.

\subhd{Components of ordinary vertices}
The last lemma of this section provides approaches.

\begin{lemma}\label{ds:component}
Let $K$ be a component with at least two vertices of the subgraph of the
exterior induced by the ordinary vertices. Then $K$ is adjacent to a matched
vertex or to pins of at least two different rows.
\end{lemma}

\begin{proof}
Suppose that all edges leaving $K$ end at the two pins $p,\sib p$ of one row.
Ordinary vertices are not adjacent to vertices of $T$, so $d(V(K))\le4$, with
equality only if both exterior edges at each of $p,\sib p$ lead to $K$. The
complement of $V(K)$ contains $T$. By \Cref{cw:small}(ii) we have
$d(V(K))=4$. Then exactly two edges leave $V(K)\cup\set{p,\sib p}$, namely
the edges from $p,\sib p$ to their arm, and this contradicts
\Cref{cw:small}(ii).
\end{proof}

\section{Half-unit flows}\label{sec:flow}

A long change can create arbitrarily many walls, and the wall bound does not
apply to it. In this section we describe the calculation that replaces it.
Let $(T,\tau)$ be a star configuration, let a rim system of $G$ with hub set
$\hubs$ be given, let $S$ be a set of exterior vertices, and let $\sigma'$ be
a balanced filling of $\flip\tau S$. We have to show that
$\varepsilon\sigma'(X)-d(X)<2$ for every $X\subseteq V$ and every
$\varepsilon\in\set{1,-1}$. By \Cref{cw:min}(i) this implies that $\sigma'$ is
orientable. Since $\sigma'$ is balanced, replacing $X$ by its complement
replaces $\varepsilon$ by $-\varepsilon$. It therefore suffices to consider
sets $X$ that do not contain the centre $b$. We fix such an $X$ and
$\varepsilon$, and we write $Y=X\setminus T$ for the exterior part of $X$. An
exterior vertex $v$ is called \emph{positive} or \emph{negative in
direction} $\varepsilon$ if $\varepsilon\tau(v)$ is $1$ or $-1$.

\subhd{The flow}
Let $\beta(e)=\frac12$ for every edge $e$ of the base, that is, for every
alternating exterior rim edge, and let $\beta(e)=0$ for all other exterior
edges. For an exterior vertex $v\notin\hubs$ let $\miss(v)$ be the number of
rim edges at $v$ that are not in the base. These are the rim edges that join
$v$ to its arm and the exterior walls at $v$. We call $\miss(v)$ the number of
\emph{missing incidences} at $v$. For all $v$ with $\miss(v)=0$ the two rim
edges at $v$ are base edges.

A \emph{selection} is a function $\varphi\ge0$ on the exterior edges that
vanishes on all agreements of $\tau$. We write $\varphi(v)$ for the sum of
$\varphi$ over the exterior edges at $v$. The \emph{flow} of $\varphi$ in
direction $\varepsilon$ assigns to each alternating exterior edge $e$ the
amount $\beta(e)-\varphi(e)$, directed from the positive to the negative end
of $e$ in direction $\varepsilon$, and it assigns zero to each agreement. A
negative amount is a flow in the opposite direction. For an edge
$e\in\cut Y$ of the exterior let the \emph{saving} $\sav(e)$ be one minus the
amount of flow along $e$ that leaves $Y$, where flow that enters $Y$ is
counted negatively. Thus
\begin{equation}\label{fl:sav}
  \sav(e)=
  \begin{cases}
   1-\beta(e)+\varphi(e)&\text{if $e$ is alternating with positive end
   in $Y$},\\
   1+\beta(e)-\varphi(e)&\text{if $e$ is alternating with negative end
   in $Y$},\\
   1&\text{if $e$ is an agreement,}
  \end{cases}
\end{equation}
where positive and negative refer to direction $\varepsilon$. The
\emph{base correction} and the \emph{selection correction} of $Y$ are
\begin{align}
  \corb(Y)&=\varepsilon\sum_{v\in Y\cap\hubs}\tau(v)
    +\frac\varepsilon2\sum_{v\in Y\setminus\hubs}\miss(v)\tau(v),
    \label{fl:corb}\\
  \cors(Y)&=\varepsilon\sum_{v\in Y}
    \bigl(\varphi(v)-2\,\tv{v\in S}\bigr)\tau(v).\label{fl:cors}
\end{align}
For an arm $\alpha$ let $i_\alpha\in\set{0,1,2}$ be the number of its pins
in $X$. The \emph{row cost} of $\alpha$ is
\begin{equation}\label{fl:rowdef}
  \row_\alpha=
  \begin{cases}
   i_\alpha&\text{if }\alpha\notin X,\\
   3-i_\alpha-\varepsilon\sigma'(\alpha)&\text{if }\alpha\in X.
  \end{cases}
\end{equation}
These quantities enter the following identity, on which the section is based.

\begin{lemma}[Flow identity]\label{fl:identity}
For every selection $\varphi$,
\begin{equation}\label{fl:id}
  \varepsilon\sigma'(X)-d(X)=\corb(Y)+\cors(Y)
  -\sum_{e}\sav(e)-\sum_\alpha\row_\alpha ,
\end{equation}
where $e$ runs over the exterior edges in $\cut Y$ and $\alpha$ over the three
arms.
\end{lemma}

\begin{proof}
For an exterior vertex $v$ let $\divg(v)$ be the amount of flow that leaves
$v$ minus the amount that enters $v$. All alternating edges at $v$ carry flow
away from $v$ if $\varepsilon\tau(v)=1$ and towards $v$ otherwise, with
amounts $\beta-\varphi$. If $v$ is not a hub, it is incident with
$2-\miss(v)$ base edges, and hence
\[
  \divg(v)=\varepsilon\tau(v)\bigl(1-\tfrac12\miss(v)-\varphi(v)\bigr).
\]
For a hub $v$ we get $\divg(v)=-\varepsilon\tau(v)\varphi(v)$. The new sign
of $v$ is $\sigma'(v)=\tau(v)(1-2\tv{v\in S})$. In both cases
$\varepsilon\sigma'(v)-\divg(v)$ is the contribution of $v$ to
$\corb(Y)+\cors(Y)$. Summing over $Y$ we obtain
\[
  \varepsilon\sigma'(Y)=\sum_{v\in Y}\divg(v)+\corb(Y)+\cors(Y)
   =\sum_e\bigl(1-\sav(e)\bigr)+\corb(Y)+\cors(Y),
\]
because the sum of the divergences over $Y$ is the total amount of flow that
leaves $Y$.

Every edge of $\cut X$ that is not an exterior edge is incident with exactly
one arm $\alpha$. If $\alpha\notin X$, then the edges from $\alpha$ to its
$i_\alpha$ pins in $X$ are in $\cut X$. If $\alpha\in X$, then the edges to
the other $2-i_\alpha$ pins and the edge $\alpha b$ are in $\cut X$, and
$\alpha$ contributes $\varepsilon\sigma'(\alpha)$ to
$\varepsilon\sigma'(X)$. So in both cases the contribution of $\alpha$ and
these edges to $\varepsilon\sigma'(X)-d(X)$ is $-\row_\alpha$. Together with
the exterior part this gives \eqref{fl:id}.
\end{proof}

We call
\begin{equation}\label{fl:acc}
  \acc(X)=\corb(Y)-\sum_e\sav(e)-\sum_\alpha\row_\alpha
\end{equation}
the \emph{account} of $X$ in direction $\varepsilon$. It depends on the
selection, through the savings, and on the signs of the arms. The change is
orientable if $\acc(X)+\cors(Y)<2$ for all $X\not\ni b$ and both directions.

\subhd{Savings and row costs}
In most cases $\varphi$ takes only the values $0$ and $1$. The edges with
$\varphi(e)=1$ are then called \emph{selected}. The values of \eqref{fl:sav}
are the following.
\begin{center}
\begin{tabular}{lcc}
\toprule
 & \multicolumn{2}{c}{end of $e$ in $Y$, in direction $\varepsilon$}\\
Edge $e$ in $\cut Y$ & positive & negative\\
\midrule
base edge, not selected & $\frac12$ & $\frac32$\\
base edge, selected & $\frac32$ & $\frac12$\\
other alternating edge, not selected & $1$ & $1$\\
other alternating edge, selected & $2$ & $0$\\
agreement & $1$ & $1$\\
\bottomrule
\end{tabular}
\end{center}

We record what the table gives for the edges of $\cut Y$.

\begin{lemma}\label{fl:savings}
Let $\varphi$ take only the values $0$ and $1$. Then all savings are
non-negative, every base edge in $\cut Y$ saves at least $\frac12$, and an
exterior edge in $\cut Y$ saves less than $\frac12$ only if it is a selected
edge outside the base whose end in $Y$ is negative in
direction~$\varepsilon$. Such an edge saves~$0$.
\end{lemma}

\begin{proof}
This can be read off from the table.
\end{proof}

The row costs are bounded as follows.

\begin{lemma}\label{fl:row}
Let $\alpha$ be an arm with $i=i_\alpha$ pins in $X$. Then
$\row_\alpha\ge0$. If $\varepsilon\sigma'(\alpha)=-1$, then
$\row_\alpha\ge i$. If $\varepsilon\sigma'(\alpha)=1$, then
$\row_\alpha\ge\min(i,2-i)$. In particular $\row_\alpha\ge i$ unless $i=2$,
$\alpha\in X$ and $\varepsilon\sigma'(\alpha)=1$.
\end{lemma}

\begin{proof}
If $\alpha\notin X$, the cost is $i$. If $\alpha\in X$, it is $4-i\ge i$ for
$\varepsilon\sigma'(\alpha)=-1$ and $2-i$ for
$\varepsilon\sigma'(\alpha)=1$.
\end{proof}

\subhd{Base components}
The base is a union of disjoint paths and circuits, if we regard every
exterior vertex $v\notin\hubs$ with $\miss(v)=2$ as a path of length zero. We
call these the \emph{base components}. They are alternating. The components
that are circuits are exactly the rims that lie in the exterior and have no
wall. At a base path of positive length each end has one missing incidence,
and a path of length zero counts as a path both of whose ends are the same
vertex. For a base component $B$ let $c_B$ be the number of its edges in
$\cut Y$.
The next lemma bounds the contribution of a base component.

\begin{lemma}\label{fl:base}
Let $B$ be a base component, and let $\corb(B\cap Y)$ be the contribution of
its vertices to $\corb(Y)$. Put $\eta_B=\corb(B\cap Y)-\frac12c_B$.
\begin{enumerate}
\item If $B$ is a circuit, then $\eta_B=-\frac12c_B\le0$, and $c_B$ is even.
\item If $B$ is a path whose ends have opposite signs, then $\eta_B\le0$.
\item If $B$ is a path both of whose ends are positive in direction
$\varepsilon$, then $\eta_B\le0$, except that $\eta_B=1$ if all vertices of
$B$ are in $Y$.
\item If $B$ is a path both of whose ends are negative in direction
$\varepsilon$, then $\eta_B=0$ if $B$ has no vertex in $Y$, and
$\eta_B\le-1$ otherwise.
\end{enumerate}
Moreover the number of base edges in $\cut Y$ has the same parity as
$\sum_{v\in Y\setminus\hubs}\miss(v)$.
\end{lemma}

\begin{proof}
Statement (i) holds because a circuit meets every cut in an even number of
edges and has no missing incidences. Let $B$ be a path. Each end in $Y$
contributes $\frac12$ to $\corb(B\cap Y)$ if it is positive in direction
$\varepsilon$ and $-\frac12$ if it is negative. The number $c_B$ is odd if
exactly one end is in $Y$, and even otherwise. In (ii) the correction is at
most $\frac12$, and it is positive only if exactly one end is in $Y$, in which
case $c_B\ge1$. In (iii) the correction is $\frac12$ and $c_B\ge1$ if one end
is in $Y$. If both ends are in $Y$, the correction is $1$ and either $c_B=0$
and $B$ is contained in $Y$, or $c_B\ge2$. If no end is in $Y$, then the
correction is $0$. In (iv) suppose that $B$ has a vertex in $Y$. If no end is
in $Y$, then $c_B\ge2$. If one end is in $Y$, then $c_B\ge1$ and the
correction is $-\frac12$. If both ends are in $Y$, the correction is $-1$.
The arguments apply to paths of length zero, for which $c_B=0$ and either
both or none of the ends are in $Y$.

A vertex $v\in Y\setminus\hubs$ is incident with $2-\miss(v)$ base edges, and
a hub with none. Summing over $Y$ counts the base edges with both ends in $Y$
twice and those in $\cut Y$ once. This proves the last statement.
\end{proof}

\subhd{Paths}
Let $S$ be the vertex set of an alternating exterior path from $p$ to $\ell$.
We select the edges of this path. If $p=\ell$, no edge is selected. Edges of
$G$ that join two vertices of the path without belonging to it are not
selected.
The next lemma computes $\cors(Y)$ for this selection.

\begin{lemma}\label{fl:path}
For the selection given by an alternating path from $p$ to $\ell$,
\begin{equation}\label{fl:pathcor}
  \cors(Y)=-\varepsilon\tau(p)\tv{p\in Y}-\varepsilon\tau(\ell)
  \tv{\ell\in Y}.
\end{equation}
If $p,\ell\in Y$ and both $p$ and $\ell$ are negative in direction
$\varepsilon$, then $\cors(Y)=2$. In all other cases $\cors(Y)\le1$.
\end{lemma}

\begin{proof}
A vertex $v$ of the path is incident with $\varphi(v)$ selected edges, and
$\varphi(v)$ is $2$ if $v$ is an inner vertex and $1$ if it is one of two
different ends. If $p=\ell$, then $\varphi(p)=0$. So \eqref{fl:cors} gives
\eqref{fl:pathcor}, and the rest follows.
\end{proof}

\subhd{Branches}
Let $S$ be the vertex set of a tree $F$ in the exterior all of whose edges
are alternating, with one vertex $h$ of degree three, three leaves $p,e,o$
and all other vertices of degree two. Let $\tau(h)=\tau(e)=u$,
$\tau(o)=-u$ and $\tau(p)=s$. This is the situation of
\Cref{ds:fork}(iv), where $e$ is the even and $o$ the odd leaf. We select the
edges of $F$.
For this selection we obtain the following value of $\cors(Y)$.

\begin{lemma}\label{fl:branch}
For the selection given by the tree $F$,
\begin{equation}\label{fl:branchcor}
  \cors(Y)=\varepsilon u\bigl(\tv{h\in Y}+\tv{o\in Y}-\tv{e\in Y}\bigr)
  -\varepsilon s\,\tv{p\in Y}.
\end{equation}
Let $D=\tv{\varepsilon u=1}-\varepsilon s\tv{p\in Y}$. Then $\cors(Y)\le D+1$.
Equality holds if and only if either $\varepsilon u=1$, $h,o\in Y$ and
$e\notin Y$, or $\varepsilon u=-1$, $h,o\notin Y$ and $e\in Y$.
\end{lemma}

\begin{proof}
By \eqref{fl:cors} the vertex $h$ contributes $(3-2)\varepsilon u$ if it is
in $Y$, a leaf $v\in Y$ contributes $-\varepsilon\tau(v)$, and the other
vertices contribute nothing. This gives \eqref{fl:branchcor}. The integer
$k=\tv{h\in Y}+\tv{o\in Y}-\tv{e\in Y}$ satisfies $-1\le k\le2$. We have
$k=2$ exactly if $h,o\in Y$ and $e\notin Y$, and $k=-1$ exactly if
$h,o\notin Y$ and $e\in Y$. Since
$\cors(Y)-D=\varepsilon uk-\tv{\varepsilon u=1}$, the lemma follows.
\end{proof}

The number $D$ is an upper bound for the correction \eqref{fl:pathcor} of a
path that starts at $p$ and ends at a vertex of sign $-u$.

\subhd{Circuits}
We finally treat the changes of \Cref{ds:circuit}. Let $W$, $h$, $p$ and
possibly $r$ be as in that lemma. If no continuation is made, we select all
edges of $W$ and, in case (b), the edges of the approach $v_0,\dots,v_k$. The
edge $v_kh$ is not selected. If the continuation adds the vertices
$y_1,\dots,y_t$ with $t\ge1$, we define $\varphi$ as follows. The circuit $W$
consists of two paths from $h$ to $r$. Each has odd length, since
$\tau(r)=-\tau(h)$. On the consecutive edges of each of these two paths
$\varphi$ takes the values
\begin{equation}\label{fl:weights}
  \tfrac12,\ \tfrac32,\ \tfrac12,\ \dots,\ \tfrac32,\ \tfrac12 .
\end{equation}
Moreover $\varphi=1$ on the edges of the path $r,y_1,\dots,y_t$ and, in case
(b), on the edges of the path $v_0,\dots,v_k,h$. All other edges have
$\varphi=0$.
With this selection the circuit changes are covered by the following lemma.

\begin{lemma}\label{fl:circuit}
Let $S^*$ be the set flipped in \Cref{ds:circuit}, including the added
vertices if there is a continuation.
\begin{enumerate}
\item If no vertex is added, then $\cors(Y)=0$ in case \textup{(a)}, and in
case \textup{(b)} $\cors(Y)$ is given by \eqref{fl:pathcor} with $\ell=v_k$.
All savings are as in \Cref{fl:savings}.
\item If $y_1,\dots,y_t$ are added, $t\ge1$, then $\cors(Y)$ is given by
\eqref{fl:pathcor} with $\ell=y_t$. The savings of the edges of $W$ in
$\cut Y$ are the following, and all other savings are as in
\Cref{fl:savings}.
\begin{center}
\begin{tabular}{lcc}
\toprule
 & \multicolumn{2}{c}{end of $e$ in $Y$, in direction $\varepsilon$}\\
Edge $e$ of $W$ & positive & negative\\
\midrule
base edge, $\varphi(e)=\frac12$ & $1$ & $1$\\
base edge, $\varphi(e)=\frac32$ & $2$ & $0$\\
nonrim edge, $\varphi(e)=\frac12$ & $\frac32$ & $\frac12$\\
nonrim edge, $\varphi(e)=\frac32$ & $\frac52$ & $-\frac12$\\
\bottomrule
\end{tabular}
\end{center}
\end{enumerate}
In particular all savings are non-negative if every edge of $W$ with
$\varphi(e)=\frac32$ is a base edge.
\end{lemma}

\begin{proof}
In (i) the selected subgraph consists of $W$ and a disjoint path, or of $W$
alone. The vertices of $W$ have $\varphi(v)=2$ and contribute nothing to
$\cors(Y)$, and the path is treated as in \Cref{fl:path}. In (ii) every vertex
of $W$ other than $h$ and $r$ is incident with one edge of value $\frac12$
and one of value $\frac32$. At $r$ the sum is $\frac12+\frac12+1=2$, and the
same holds at $h$ in case (b). In case (a) we have $h=p$ and
$\varphi(p)=1$. In case (b) $\varphi(p)=1$, since $p=v_0$ is an end of the
path $v_0,\dots,v_k,h$. The inner vertices of the two selected paths have
$\varphi(v)=2$, and $\varphi(y_t)=1$. All these vertices are in $S^*$. So only
$p$ and $y_t$ contribute to $\cors(Y)$, and their contributions are
$-\varepsilon\tau(p)$ and $-\varepsilon\tau(y_t)$. The table follows from
\eqref{fl:sav}.
\end{proof}

\subhd{A criterion}
In several sections the account of every set is non-positive. The following
lemma lists the consequences. A path change from $p$ was defined before
\Cref{ds:pins}, and we use the same fillings for the circuit changes of
\Cref{ds:circuit}.

\begin{lemma}\label{fl:criterion}
Let $\sigma'$ be a balanced legal filling obtained by a path change from $p$,
by a circuit change as in \Cref{ds:circuit}, with or without a continuation,
or by a \emph{tree change}. By this we mean that the flipped set is the
vertex set of a tree $F$ as before \Cref{fl:branch} whose leaf $p$ is a pin,
and that the arm of $p$ receives the sign $\tau(p)$. The branch changes of
\Cref{ds:fork}(iv) are tree changes. Let $\varphi$ be the
selection defined above for this change. Suppose that for every
$X\subseteq V\setminus\set b$ and both directions $\varepsilon$ the account
satisfies
\begin{enumerate}
\item[(A1)] $\acc(X)\le0$, and
\item[(A2)] $\acc(X)\le-1$ if $p\in X$, $\varepsilon\tau(p)=-1$ and the arm
of $p$ has $\varepsilon\sigma'(\alpha)=-1$.
\end{enumerate}
Then the following hold.
\begin{enumerate}
\item If the change is a path change or a circuit change, then $\sigma'$ is
an orientable $2$-bisection.
\item If the change is a tree change and $X\not\ni b$ satisfies
$\varepsilon\sigma'(X)\ge d(X)+2$, then $\varepsilon u=1$, $h,o\in X$ and
$e\notin X$. Moreover either $p\notin X$ and $\acc(X)=0$, or $p\in X$,
$\varepsilon s=-1$ and $\acc(X)=-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
In all these changes the arm of $p$ receives the sign $\tau(p)$. Hence (A2)
gives $\acc(X)\le-1$ whenever $p\in X$ and $\varepsilon\tau(p)=-1$.

(i) By \Cref{fl:path,fl:circuit} the correction $\cors(Y)$ is $0$ or is given
by \eqref{fl:pathcor}. If $\cors(Y)\le1$, then
$\varepsilon\sigma'(X)-d(X)\le1$ by (A1) and \eqref{fl:id}. Otherwise
$\cors(Y)=2$, $p\in Y$ and $\varepsilon\tau(p)=-1$, and the same bound
follows from (A2). By \Cref{cw:min}(i) and the remarks at the beginning of
this section there is no violating set.

(ii) By (A1) and \eqref{fl:id} we have $\cors(Y)\ge2$. Suppose first that
$p\in Y$ and $\varepsilon s=-1$. Then $\cors(Y)\ge3$ by (A2), and
\eqref{fl:branchcor} shows that $\varepsilon u=1$, $h,o\in Y$, $e\notin Y$ and
$\cors(Y)=3$. Therefore $\acc(X)\ge-1$, and equality holds by (A2). In all
other cases the last term of \eqref{fl:branchcor} is at most zero. Then
$\cors(Y)\ge2$ implies that this term is zero, that $\varepsilon u=1$,
$h,o\in Y$ and $e\notin Y$, and that $\cors(Y)=2$. So $p\notin Y$, and
$\acc(X)=0$ by (A1).
\end{proof}

\section{Two odd rims}\label{sec:mixed}

In this section the rim system has no hubs, so the rims form a $2$-factor
of~$G$, and exactly two rims are odd. We call the odd rims active. The even
rims are not active, and we fix alternating signs on them. Let $\Fam$ be the
corresponding family of \Cref{ds:family}. Its members have exactly one wall
on each odd rim and agree with the fixed signs on the even rims. There may be
any number of even rims, including none.
In this section we prove the following theorem.

\begin{theorem}[Mixed signings]\label{thm:mixed}
Let $G$ be a snark other than the Petersen graph, with a $2$-factor that has
exactly two odd circuits and any number of even circuits, and let $\Fam$ be
the family above for some choice of the alternating signs on the even
circuits. If $\Fam$ contains a mixed signing, then $G$ has an orientable
$2$-bisection.
\end{theorem}

The proof occupies most of the section. We first describe the situation in
which the theorem is applied.

\begin{lemma}[Protected wall]\label{mx:protected}
Suppose that for each $s\in\set{1,-1}$ there is a signing $\sigma_s\in\Fam$
with a wall $uv$ of sign $s$ on one of the two odd rims such that the
nonrim edges $uu'$ and $vv'$ at its ends are alternating. The edge $uv$
may depend on $s$. Then $\Fam$ contains a balanced legal signing or a mixed
signing. In
particular $G$ has an orientable $2$-bisection if it is not the Petersen
graph.
\end{lemma}

\begin{proof}
Fix $s$ and the corresponding edge $uv$. Let $\rho\in\Fam$ be a signing
in which $uv$ is a wall of sign $s$ and
$uu',vv'$ are alternating. We claim that none of $u,v,u',v'$ is movable in
$\rho$. The wall $uv$ is the only wall on its rim, so the other rim edge at
$u$ is alternating, and $uv$ is the only agreement at $u$. The same holds for
$v$. If $u'$ were movable, then both rim edges at $u'$ would be walls, since
$uu'$ is alternating. This is impossible, because every rim has at most one
wall. The same holds for $v'$. Hence after a descent from $\rho$ the edge
$uv$ is still a wall of sign $s$, and $uu',vv'$ are still alternating.

By induction every legal signing reached from $\sigma_s$ by descents has a
wall of sign $s$ at $uv$. It has exactly one other wall, and its sum is the
sum of the signs of the two walls by \Cref{cw:average}. So the sum is $0$ or
$2s$. If it is $0$ for one of the two signs $s$, then $\Fam$ contains a
balanced legal signing. Otherwise descents from $\sigma_1$ and $\sigma_{-1}$
reach legal signings with a positive and a negative sum. Since $\sigma_1$ and
$\sigma_{-1}$ are connected by steps in $\Fam$ by \Cref{ds:family}, there is
a mixed signing or a balanced legal signing in $\Fam$ by \Cref{ds:mixed}. The
last statement follows from \eqref{ds:sink} and \Cref{thm:mixed}.
\end{proof}

A signing of an odd circuit with exactly one wall can be chosen so that two
prescribed vertices have the same prescribed sign. One of the two arcs
between the vertices has even length. The signs alternate on this arc, and
the wall is placed on the other one. For example, if $u'$ and $v'$ both lie
on the odd rim that does not contain $uv$, then the signings $\sigma_1$ and
$\sigma_{-1}$ of \Cref{mx:protected} exist for every choice of signs on the
even rims.

\subhd{The star}
We begin the proof of \Cref{thm:mixed}. Let $\Fam$ contain a mixed signing.
If $\Fam$ contains a balanced legal signing, then the theorem holds by
\eqref{ds:sink}. We assume that it does not, and we take a least mixed
signing $\sigma$ of $\Fam$. By \Cref{ds:least} we have, after a negation, the
positive path $x\,a\,b\,c\,y$, the negative vertices $A,z,C$, the mate $Z$ of
$z$ and the positive vertex $d$.

Each of $a,b,c$ is incident with two agreements. A vertex of an even rim has
two alternating rim edges, and a vertex of an odd rim is incident with at most
one wall. Hence each of $a,b,c$ is on an odd rim and is incident with one
wall and one nonrim edge that is an agreement. So the edges $xa,ab,bc,cy$ are
alternately walls and nonrim edges. Reversing the path if necessary, we may
assume that $ab$ and $cy$ are walls. They are the only walls of $\sigma$, so
they lie on different rims. The rim $R_1$ of $ab$ contains $A,a,b,z$ in this
order, since $aA$ and $bz$ are the other rim edges at $a$ and $b$. The edge
$zZ$ is an agreement different from $ab$, so it is a nonrim edge, and $zd$ is
the other rim edge at $z$. The other odd rim $R_2$ contains $C,c,y$ in this
order.

In $\flip\sigma{bc}$ the wall $ab$ is replaced by $bz$ and the wall $cy$ by
$Cc$. Hence $\flip\sigma{bc}\in\Fam$, and $C$ is free by \Cref{ds:reversal}.
The pins $x,y,Z$ are free as well. We obtain a star configuration $(T,\tau)$
with $T=\set{a,b,c,z}$. We number the pins as follows, where row $0$ belongs
to the arm $a$, row $1$ to $z$ and row $2$ to $c$.
\begin{center}
\begin{tabular}{lcccccc}
\toprule
Pin & $0$ & $1$ & $2$ & $3$ & $4$ & $5$\\
\midrule
Vertex & $A$ & $x$ & $Z$ & $d$ & $C$ & $y$\\
Sign in $\tau$ & $-$ & $+$ & $-$ & $+$ & $-$ & $+$\\
\bottomrule
\end{tabular}
\end{center}
From now on we use only that the pins $1,2,4,5$ are free and that the
configuration has the following properties.
\begin{enumerate}[label=(P\arabic*)]
\item There are no exterior walls. The base consists of an alternating path
$\Bone$ from pin $0$ to pin $3$, an alternating path $\Btwo$ from pin $4$ to
pin $5$, and the even rims.
\item Both exterior edges at each of the pins $1$ and $2$ are base edges.
These two pins are inner vertices of $\Bone$ or $\Btwo$, or they lie on even
rims. Each of the pins $0,3,4,5$ is incident with one base edge and with one
nonrim edge of the exterior.
\item Among the edges with an end in $T$ exactly $ab$, $bz$ and the edges
from the arms to the pins $0,3,4,5$ are rim edges.
\end{enumerate}
All agreements of $\tau$ are nonrim edges by (P1). Hence every alternating
edge at a matched vertex is a base edge, every string is contained in a base
component, and an exterior vertex that is joined to another one by an
alternating nonrim edge is free. The configuration is standard, because there
are no hubs, no exterior walls and three arms.

All these properties, and the hypothesis that $G$ has no orientable
$2$-bisection, are preserved if $\tau$ is negated, the arms $a$ and $z$ are
exchanged, and the pins are renumbered by $0\leftrightarrow3$,
$1\leftrightarrow2$, $4\leftrightarrow5$. We call this the \emph{symmetry} of
the configuration.
We first dispose of matched pins.

\begin{lemma}\label{mx:free}
If one of the pins is matched, then $G$ has an orientable $2$-bisection.
\end{lemma}

\begin{proof}
Only the pins $0$ and $3$ can be matched. They have opposite signs and are in
different rows, so \Cref{ds:matched} applies. In the exceptional situation of
that lemma both pins are matched, and the tips of the strings that start at
$0$ and $3$ are the pins of the third row, which are $4$ and $5$. But the
strings and their tips are on $\Bone$, while $4$ and $5$ are on $\Btwo$. So
the exception does not occur.
\end{proof}

We assume from now on that all pins are free and that $G$ has no orientable
$2$-bisection. We derive a contradiction or find that $G$ is the Petersen
graph.

\subhd{Orientation of long changes}
The base has no walls, and all ends of base paths are pins. This makes the
account of \Cref{sec:flow} non-positive.
The next lemma lists the changes whose balanced legal fillings are orientable.

\begin{lemma}\label{mx:orient}
Let $S$ be a set of exterior vertices, and let $\sigma'$ be a balanced legal
filling of $\flip\tau S$. Then $\sigma'$ is orientable in each of the
following cases.
\begin{enumerate}
\item The set $S$ is the vertex set of an alternating exterior path from a
vertex $v$ to a vertex $\ell$, where $v$ is a pin or lies on $\Bone$ or
$\Btwo$. Moreover $\tau(v)\ne\tau(\ell)$, or all arms have the sign
$\tau(v)=\tau(\ell)$ in $\sigma'$.
\item The signing $\sigma'$ is obtained by a circuit change as in
\Cref{ds:circuit}. If the continuation adds at least one vertex, then the
circuit $W$ is an even rim.
\item The set $S$ is the vertex set of a tree $F$ as in \Cref{fl:branch}, with
branch vertex $h$ and leaves $p,e,o$. The leaf $p$ is a pin, and the path in
$F$ from $h$ to $e$ consists of base edges. If $\tau(p)=-\tau(h)$, then all
arms have the sign $\tau(p)$ in $\sigma'$. If $\tau(p)=\tau(h)$, then the arm
of $p$ has the sign $\tau(p)$ and the other two arms have the opposite sign.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the notation of \Cref{sec:flow} and the selections defined there for
paths, circuits and trees. As explained there, it suffices to consider sets
that do not contain the centre. Let $X\subseteq V\setminus\set b$, let
$\varepsilon\in\set{1,-1}$ and $Y=X\setminus T$. First suppose that $\varphi$
takes only the values $0$ and $1$. By \Cref{fl:savings} the savings are
non-negative and each base edge in $\cut Y$ saves at least $\frac12$. There
are no hubs, and all missing incidences are at the ends of $\Bone$ and
$\Btwo$. Hence, with $\eta_B$ as in \Cref{fl:base},
\begin{equation}\label{mx:acc}
  \acc(X)\le\sum_B\eta_B-\sum_\alpha\row_\alpha ,
\end{equation}
where $B$ runs over the base components. The two ends of $\Bone$ have
opposite signs, and so have the ends of $\Btwo$. So all $\eta_B$ are at most
$0$ by \Cref{fl:base}, and all row costs are non-negative. In particular
$\acc(X)\le0$. Moreover $\eta_B=0$ holds only in the following two cases.
Either $B\subseteq Y$ or $B\cap Y=\emptyset$, or $B$ is a path, exactly one
edge of $B$ is in $\cut Y$, and $Y$ contains the end of $B$ that is positive
in direction $\varepsilon$ and does not contain the other end.

Suppose that $X$ violates the cut test in direction $\varepsilon$, so
$\acc(X)+\cors(Y)\ge2$ by \eqref{fl:id} and \Cref{cw:min}(i). Then
$\cors(Y)\ge2$.

(i) By \Cref{fl:path} we have $\cors(Y)=2$, and $v,\ell\in Y$ are negative in
direction $\varepsilon$. So $\tau(v)=\tau(\ell)$, and all arms are negative in
direction $\varepsilon$. It remains to exclude that $\acc(X)=0$. If
$\acc(X)=0$, then all row costs are zero, and by \Cref{fl:row} no pin is in
$Y$. In particular $v$ is not a pin, and it lies on a base path $B$. The ends
of $B$ are pins, so they are not in $Y$, while $v\in Y$. By the description
above $\eta_B<0$, a contradiction.

(ii) If no vertex is added in a continuation, then \eqref{mx:acc} holds. If a
vertex is added, then all edges of $W$ are base edges, and by
\Cref{fl:circuit} all savings are non-negative. The even rim $W$ has no
missing incidences, and \eqref{mx:acc} holds if $B$ runs over the other base
components only. So $\acc(X)\le-\sum_\alpha\row_\alpha$ in both cases. This
gives condition (A1) of \Cref{fl:criterion}. If $p\in X$ and the arm of $p$
is negative in direction $\varepsilon$, then its row cost is at least~$1$ by
\Cref{fl:row}, and (A2) follows. Now \Cref{fl:criterion}(i) applies.

(iii) Put $u=\tau(h)$ and $s=\tau(p)$. The arm of $p$ has sign $s$. Hence, if
$p\in Y$ and $\varepsilon s=-1$, then the row of $p$ costs at least $1$, and
$\acc(X)\le-1$.

Let $k=\tv{h\in Y}+\tv{o\in Y}-\tv{e\in Y}$, so that
$\cors(Y)=\varepsilon uk-\varepsilon s\tv{p\in Y}$ by \Cref{fl:branch} and
$-1\le k\le2$. If $\varepsilon uk\le1$, then $\cors(Y)\ge2$ is possible only
if $\cors(Y)=2$, $p\in Y$ and $\varepsilon s=-1$. Then
$\acc(X)+\cors(Y)\le1$, a contradiction. So $\varepsilon uk=2$, which
means that $\varepsilon u=1$, $h,o\in Y$ and $e\notin Y$. The path in $F$ from
$h$ to $e$ is contained in a base component $B$, and at least one edge of $B$
is in $\cut Y$.

Suppose first that $\eta_B=0$. Then $B$ is a path, and $Y$ contains its end
$q$ that is positive in direction $\varepsilon$. The vertex $q$ is a pin. If
$s=-u$, then all arms are negative in direction $\varepsilon$, and the row
costs add up to at least the number of pins in $Y$. This number is at least
$1$, and it is at least $2$ if $p\in Y$, because $p$ is then negative in
direction $\varepsilon$ and different from~$q$. If $s=u$, then only the arm of
$p$ is positive in direction $\varepsilon$. By \Cref{fl:row} the row of $q$
costs at least $1$, unless $q$ belongs to the row of $p$ and both pins of this
row are in $Y$. So $p\in Y$ in the exceptional case. Now suppose that
$\eta_B<0$. If $s=-u$ and $p\in Y$, then the row of $p$ costs at least~$1$.

We conclude as follows. If $s=-u$ and $p\in Y$, then $\cors(Y)=3$ and
$\acc(X)<-1$. If $p\notin Y$, then $\cors(Y)=2$ and $\acc(X)<0$. If $s=u$ and
$p\in Y$, then $\cors(Y)=1$. In all cases $\acc(X)+\cors(Y)<2$, a
contradiction.
\end{proof}

In all applications of \Cref{mx:orient} below the arms receive the signs that
are given by \Cref{ds:use}. A path change from a pin $p$ satisfies the
hypothesis of (i), since its first filling has arms of sign $\tau(p)$ and is
used only if the last vertex has this sign.

\subhd{Rules for the pins}
Since $G$ has no orientable $2$-bisection, the lemmas of \Cref{sec:descent}
give the following rules.

\begin{lemma}\label{mx:rules}
\begin{enumerate}
\item If the full prefix of a string traversed from a free vertex $u$ has odd
length, then the string is a singleton or the far recipient of the prefix
is~$u$.
\item A pin with a matched exterior neighbour has no ordinary neighbour.
\item If two adjacent pins are passive, then their other exterior neighbours
are the two pins of the third row.
\item If two passive pins of equal sign have a common ordinary neighbour,
then the third neighbour of this vertex is not ordinary.
\end{enumerate}
\end{lemma}

\begin{proof}
If a full prefix has length one and its far recipient is free, then the string
is a singleton. So (i) follows from \Cref{ds:odd} and
\Cref{ds:prefixes}(iv). Statement (iii) is
\Cref{ds:pins}(ii). In the situations excluded by (ii) and (iv) there is a
path change with a balanced legal filling by \Cref{ds:pins}(i) and (iii),
which is orientable by \Cref{mx:orient}(i).
\end{proof}

Next we consider a pin $1$ or $2$ that lies on an even rim.

\begin{lemma}\label{mx:evenrim}
Let $i\in\set{1,2}$, and suppose that pin $i$ lies on an even rim $W$. Then
pin $i+3$ is joined by a nonrim edge to an ordinary vertex of $W$ of
sign~$\tau(i)$.
\end{lemma}

\begin{proof}
We flip all vertices of $W$. The alternating edges leaving $W$ are nonrim
edges. Each exterior vertex is incident with at most one nonrim edge, and the
ends of alternating nonrim edges are free. So $\flip\tau{V(W)}$ is legal by
\Cref{ds:legal}. The sum of $\tau$ on $W$ is zero, and no exterior wall
arises, so $V(W)$ is a short change. By (P1) and (P2) the pins on $W$ are
among $1$ and $2$, and these pins are not recipients.

Suppose that $i$ is the only pin on $W$. By \Cref{ds:use}(ii) and
\Cref{ds:short} some pin of sign $-\tau(i)$ in the other two rows is a
recipient. This pin is $4$ if $i=1$, since pin $2$ is not a recipient, and it
is $5$ if $i=2$, since pin $1$ is not a recipient. Suppose now that both $1$
and $2$ are on $W$. Then \Cref{ds:use}(iii) shows that both $4$ and $5$ are
recipients. In both cases pin $i+3$ is joined to a vertex of $W$ by a nonrim
edge. This vertex is not a pin by (P2), and it is free. Its sign is
$-\tau(i+3)=\tau(i)$.
\end{proof}

The next lemma restricts the strings at the pins.

\Needspace{7\baselineskip}
\begin{lemma}\label{mx:pinstring}
\begin{enumerate}
\item Let $w$ be a matched exterior neighbour of a pin $p$. Then $w$ is a
singleton, or $p\in\set{1,2}$ and the string of $w$ has positive even length,
contains no two mates, and has the pins $1$ and $2$ as its tips. In the second
case the other exterior neighbours of $1$ and $2$ are matched as well.
\item Suppose that the full prefix of a string traversed from an ordinary
vertex has positive even length. Then its far recipient is not a pin.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Traverse the string of $w$ from $p$. If it had $p$ as its second tip,
then $p$ and the string would form a rim, on which $p$ is the only free
vertex. This rim is even, $p\in\set{1,2}$, and \Cref{mx:evenrim} gives an
ordinary vertex on it, a contradiction. Let $P$ be the full prefix. If its
length is odd, then $w$ is a singleton by \Cref{mx:rules}(i). Suppose that its
length is even. We apply \Cref{ds:even} with $w'$ the other exterior neighbour
of $p$.

Suppose first that (ii) of that lemma holds. There is a free vertex $f$ of
sign $-\tau(p)$ that is the far recipient on both sides, and $p$, $f$ and the
two prefixes form an alternating circuit. If both exterior edges at $p$ are
base edges, then all edges of this circuit are base edges, so it is an even
rim $W$ through $p$, and $p,f$ are its only free vertices. By
\Cref{mx:evenrim} there is an ordinary vertex of sign $\tau(p)$ on $W$, a
contradiction. Otherwise the nonrim edge at $p$ leads to $w'$, since $pw$ is a
base edge. As $p$ is free, this edge is alternating, so $w'$ is free and
$w'=f$. By \Cref{mx:rules}(ii) $f$ is a pin. It is not the sibling of $p$,
because it is adjacent to $p$. We flip $P\cup\set{p,f}$. Both exterior
neighbours of $p$ and of $f$ are in this set, so no alternating edge leaves
it. The sum is zero, and \Cref{ds:use}(iii) gives a balanced legal filling.
This is a short change, a contradiction to \Cref{ds:short}.

So (i) of \Cref{ds:even} holds. Then $w'$ is matched, $P$ is the whole string
of $w$, and its second tip is a pin $q$ in a row other than the row of~$p$.
Since the nonrim edge at a free vertex does not lead to a matched vertex, both
exterior edges at $p$ are base edges, so $p\in\set{1,2}$. The string has even
length and no two mates. Hence, traversed from $q$, it is a full prefix of
even length as well. The same argument for $q$ gives $q\in\set{1,2}$, and the
other neighbour of $q$ is matched.

(ii) Suppose that the far recipient is a pin $q$. It is free, so the prefix is
the whole string, and it contains no two mates. Its last vertex is a matched
neighbour of $q$ that is not a singleton. By (i) both tips of the string are
pins, but one of them is the given ordinary vertex.
\end{proof}

By (P2) and \Cref{mx:pinstring} each of the pins $0,3,4,5$ has at most one
matched neighbour, and this neighbour is a singleton.

\subhd{Two matched neighbours}
A pin is clear if both its exterior neighbours are ordinary. We now study
approaches from clear pins that end at a vertex with two matched neighbours.
As noted after \eqref{ds:approach}, no vertex of an approach has a matched
neighbour.
The next lemma treats these approaches.

\begin{lemma}\label{mx:two}
Let $p$ be a clear pin, and let $p=v_0,\dots,v_k=v$ be an approach to an
ordinary vertex $h$ whose two other neighbours $m_1,m_2$ are matched. Suppose
that the following conditions hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\sib p$ is adjacent to a vertex of the approach, then the other
exterior neighbour of $\sib p$ is a pin.
\item If an ordinary vertex different from $h$ is adjacent to a matched
vertex and to $v_i$, then $i\in\set{0,k}$.
\end{enumerate}
Then $k=0$, and $m_1$ and $m_2$ are singletons.
\end{lemma}

If $k=0$, both conditions hold: (b) is empty, and $\sib p$ is not adjacent
to~$p$. We prove the lemma first for $k=0$, then derive
\Cref{mx:near} from this case, and use \Cref{mx:near} in the case $k\ge1$.

\begin{proof}[Proof of \Cref{mx:two}, first part]
Let $k\ge0$ and put $u=\tau(h)$. The edges $hm_1,hm_2$ are base edges, so $hv$
is a nonrim edge, and $\tau(v)=-u$. We call the vertices outside the approach
and different from $h$ that are adjacent to the approach its \emph{outer
neighbours}. By \eqref{ds:approach} they are free, each is adjacent to exactly
one vertex of the approach, and only $\sib p$ may be a pin among them.
Condition (a) implies that $\sib p$ is passive if it is an outer neighbour.

\subhd{One string}
Suppose that $m_1$ and $m_2$ belong to the same string. Then its two tips are
$h$, and $h$ and the string form an even rim $W$. The approach is disjoint
from $W$, because its vertices are free. By \Cref{ds:circuit}(b), where
$r$ does not exist, there is a balanced legal filling. It is orientable by
\Cref{mx:orient}(ii), a contradiction.

\subhd{Two strings}
Now the strings are different. Traverse both from $h$. By
\Cref{mx:rules}(i) the full prefix of each string has positive even length, or
the string is a singleton. We choose the notation such that the length $j_1$
of the full prefix $P_1$ of the string of $m_1$ is even, if this is possible
for one of the two. Let $P_2$ be the prefix of the string of $m_2$ compatible
with $P_1$, let $j_2$ be its length, and let $f_1,f_2$ be the far recipients.
As shown in the proof of \Cref{ds:fork}, $f_1$ and $f_2$ are different from
$h$, they are not in $P_1\cup P_2$, and $\tau(f_i)=(-1)^{j_i+1}u$. If
$m_1,m_2$ are both singletons, then they are not mates, as $G$ has no
triangle, and $j_1=j_2=1$. No $f_i$ is on the approach, because $f_i$ is
matched, or it is adjacent to the last vertex of $P_i$, which is matched.

\subhd{A common far recipient}
Suppose that $f_1=f_2=r$. A matched far recipient belongs to the string of
its prefix, so $r$ is free, $P_1$ and $P_2$ are whole strings, and $P_1\cup
P_2\cup\set{h,r}$ is the vertex set of an even rim $W$. If $m_1$ and $m_2$
were both singletons, then $W$ would have length $4$. Hence $j_1$ is even, and
$\tau(r)=-u$. By \Cref{mx:pinstring}(ii) $r$ is ordinary. We apply
\Cref{ds:circuit}(b) to $W$ and the approach. If there is a balanced legal
filling without a continuation, then it is orientable by
\Cref{mx:orient}(ii). Otherwise the pair $(S,rr')$ of \Cref{ds:circuit}
satisfies the hypotheses of \Cref{ds:contfill}. In the first case of that
corollary there is again a balanced legal filling that is orientable by
\Cref{mx:orient}(ii). In the second case the continuation ends with the
addition of $\sib p$, and $\sib p$ is an outer neighbour of the approach. The
continuation reaches $\sib p$ from $r$ or from an added vertex that is not a
pin, by \Cref{ds:cont}(iv). This vertex is the other exterior neighbour of
$\sib p$, which is a pin by (a), a contradiction.

\subhd{Different far recipients}
Let $f_1\ne f_2$. Both are different from $v$. If $j_1$ and $j_2$ are even and
$j_2\ge2$, then \Cref{ds:fork}(i) gives a balanced legal filling after
flipping $\set h\cup P_1\cup P_2$. If $j_1=j_2=1$ and $k\ge1$, then $v$ is
ordinary, and \Cref{ds:fork}(ii) gives a balanced legal filling after
flipping $\set{h,m_1,m_2}$. In both cases $hv$ is a nonrim edge, and the two
other alternating edges leaving the flipped set are base edges. So these are
short changes, a contradiction. If $j_1=j_2=1$ and $k=0$, then the conclusion
of the lemma holds.

There remain the cases that $j_1$ is even and $j_2$ is zero or odd. Suppose
that neither $f_1$ nor $f_2$ is an outer neighbour of the approach. If
$j_2=0$, then \Cref{ds:fork}(iii) gives a path change from $p$ with a
balanced legal filling, which is orientable by \Cref{mx:orient}(i). If $j_2$
is odd, then we apply \Cref{ds:fork}(iv). Its hypothesis on $f_1$ holds by
\Cref{mx:pinstring}(ii). The filling is orientable by \Cref{mx:orient}(iii),
since the even leaf is the last vertex of $P_1$ and the path from $h$ to it
consists of base edges. Both cases are impossible. Hence $f_1$ or $f_2$ is an
outer neighbour of the approach.

\subhd{The case $k=0$}
Let $k=0$, so $v=p$ and $\tau(p)=-u$. The only outer neighbour is the ordinary
neighbour $g\ne h$ of $p$, and $\tau(g)=u$. Since $\tau(f_1)=-u$, we have
$f_2=g$ and $j_2$ is odd. As $g$ is free, $P_2$ is the whole string and
contains no two mates, so it is also the full prefix. By \Cref{mx:rules}(i)
it is a singleton, and $p,h,m_2,g$ form a $4$-circuit. This contradiction
proves the lemma for $k=0$.
\end{proof}

We next consider an ordinary neighbour of a clear pin that has a matched
neighbour.

\begin{lemma}\label{mx:near}
Let $h$ be an ordinary neighbour of a clear pin $p$, and suppose that $h$ has
a matched neighbour. Then every matched neighbour of $h$ is a singleton, and
$h$ has no ordinary neighbour.
\end{lemma}

\begin{proof}
If $h$ has two matched neighbours, then the statement is the case $k=0$ of
\Cref{mx:two}. So let $m$ be the only matched neighbour of $h$, and let $n$ be
the third neighbour, which is free. Put $s=\tau(p)$, so $\tau(h)=-s$ and
$\tau(n)=s$. Let $g$ be the other exterior neighbour of $p$. It is ordinary
and has sign $-s$.

Suppose that $n$ is ordinary. The pair $(\set{p,h},hm)$ is open, because the
other alternating edges leaving $\set{p,h}$ end at the ordinary vertices $g$
and $n$, and $m$ is not a stopping vertex. By \Cref{ds:contfill} the
continuation gives a path change from $p$ with a balanced legal filling,
since $\sib p$ is not adjacent to $\set{p,h}$. This contradicts
\Cref{mx:orient}(i).

So $n$ is a pin. It has sign $s$ and is in a row other than the row of~$p$.
Let $P$ be the full prefix of the string of $m$ traversed from $h$. This
string does not return to $h$, since $n$ and $p$ are free. If the length of
$P$ is odd, then $m$ is a singleton by \Cref{mx:rules}(i). Suppose that it is
even, and let $f$ be the far recipient. Then $\tau(f)=s$, and $f$ is not a pin
by \Cref{mx:pinstring}(ii). Moreover $f\ne h$, and $f\ne p$ since $p$ is
clear. We flip $S=\set{p,h}\cup P$. The recipients are $g$, $n$ and $f$. They
are distinct and free or released, so $\flip\tau S$ is legal. We have
$\tau(S)=0$, and $n$ is the only pin among the recipients. By
\Cref{ds:use}(ii) the one-pin filling applies. This is a path change from $p$,
a contradiction to \Cref{mx:orient}(i).
\end{proof}

\begin{proof}[Proof of \Cref{mx:two}, second part]
Let $k\ge1$. The first part of the proof shows that $j_1$ is even, that $j_2$
is zero or odd, and that some $f\in\set{f_1,f_2}$ is an outer neighbour of the
approach. Then $f$ is free. It is the tip of the string of $m_1$ or $m_2$ to
which the traversal from $h$ leads, and it has a matched neighbour. So $f$ is
not $\sib p$, which is passive if it is an outer neighbour, and $f$ is
ordinary. By (b) $f$ is adjacent to $v_0$ or to $v_k$.

Suppose first that $f$ is adjacent to $v_k=v$. Then $\tau(f)=u$, so $f=f_2$
and $j_2$ is odd. As above, $P_2$ is the whole string and a singleton, and
$v,h,m_2,f$ form a $4$-circuit, a contradiction.

So $f$ is adjacent to $p$. By \Cref{mx:near} the matched neighbour of $f$ in
the string is a singleton. The string of $m_1$ has length at least two, so
$f=f_2$ and $P_2=\set{m_2}$. In particular $\tau(f)=u$, and
$s=\tau(p)=-u=\tau(v)$. Hence $k$ is even and at least $2$, and $v$ is
ordinary. By \Cref{mx:near} the third neighbour $n$ of $f$ is a pin or a
singleton. We have $\tau(n)=s$. The other exterior neighbour of $p$ is
$g=v_1$, and its sign is $-s$. The vertex $f_1$ has sign $s$, it is not a pin,
and it is ordinary or released by $P_1$. There are no two mates in
$P_1\cup\set{m_2}$.

\subhd{A path change}
Suppose that $n$ is a pin or has its mate in $P_1$. We flip
$S=\set{p,f,m_2,h}\cup P_1$, which is the vertex set of an alternating path in
this order. The alternating edges leaving $S$ are $pg$, $fn$, $hv$ and the
edge from the last vertex of $P_1$ to $f_1$. Here $v$ is ordinary. The vertex
$n$ is a pin or a singleton different from $m_2$, and $f_1$ is neither a pin
nor in a string other than that of $m_1$. Since $f_1\ne v$, the four ends are
distinct, and each is free or released. So $\flip\tau S$ is legal. We have
$\tau(S)=0$, and among the recipients only $n$ can be a pin. Its sign is $s$.
By \Cref{ds:use}(ii) the one-pin filling applies, and it is orientable by
\Cref{mx:orient}(i), a contradiction.

\subhd{A branch change}
Suppose finally that $n$ is a singleton whose mate is not in $P_1$. Let
$t_n\ne f$ be its second tip. We flip $S=\set{p,f,n,m_2,h}\cup P_1$. The
vertices $n$ and $m_2$ are not mates, since both are adjacent to $f$. So $S$
contains no two mates. The alternating edges leaving $S$ end at $g$, $t_n$,
$v$ and $f_1$, whose signs are $-s,-s,s,s$. We have $t_n\ne g$, since
otherwise $p,f,n,t_n$ form a $4$-circuit, and $v\ne f_1$. Moreover $t_n$ is
not in $S$. Otherwise it would be $h$, whose only matched neighbours are $m_1$
and $m_2$. But $n$ is a singleton and $m_1$ is not, and $n\ne m_2$. So
$\flip\tau S$ is legal. We have $\tau(S)=s$, the only pin in $S$ is $p$, and
the recipients of sign $s$ are not pins. By \Cref{ds:use}(i) the first filling
applies, with arms of sign $s$. The set $S$ is the vertex set of a tree with
branch vertex $f$, whose leaves are $p$, $n$ and the last vertex $e$ of $P_1$.
Their signs are $s$, $s$ and $-s$, and $\tau(f)=-s$. The path from $f$ through
$m_2$, $h$ and $P_1$ to $e$ consists of edges with a matched end, which are
base edges. So \Cref{mx:orient}(iii) applies with branch vertex $f$, even leaf
$e$ and odd leaf $n$. This is a contradiction.
\end{proof}

\subhd{Routes}
We show next that the ordinary neighbours of a clear pin are isolated, where
an ordinary vertex is \emph{isolated} if it has no ordinary neighbour. The
proof considers a shortest path from a clear pin through non-isolated ordinary
vertices to a matched vertex or to a pin of another row. One configuration of
three pins needs separate attention.

Let $s\in\set{1,-1}$. The three pins $p_1,p_2,p_3$ of sign $s$ are
\emph{blocked} if there are distinct ordinary vertices $f,f',c_1,c_2,c_3$ such
that $p_i$ is adjacent to $f$ and $c_i$, and $c_i$ is adjacent to $f'$, for
$i=1,2,3$. Then $p_1,p_2,p_3$ are clear, and all neighbours of $f$ and $f'$
are named. In particular $f$ is isolated, and $f$, $c_i$ and $f'$ are
determined by $s$. We call $f'$ the \emph{hidden vertex} of sign~$s$. The
vertex $c_i$ has exactly one neighbour other than $p_i$ and~$f'$.

A \emph{route} of length $d\ge2$ is a path $v_0,v_1,\dots,v_d$ in the exterior
with the following properties. The vertex $v_0$ is a clear pin. The vertices
$v_1,\dots,v_{d-1}$ are ordinary, not isolated and not hidden. The vertex
$v_d$ is matched, or it is a pin in a row other than the row of $v_0$. If
$v_d$ is a pin of the same sign as $v_0$, then the pins of this sign are not
blocked.

All edges of a route except possibly the last one join free vertices, and the
last one is incident with the free vertex $v_{d-1}$. So a route is an
alternating path.
The next lemma gives a condition under which a route exists.

\begin{lemma}\label{mx:exists}
If some clear pin has an ordinary neighbour that is not isolated, then there
is a route.
\end{lemma}

\begin{proof}
Let $K$ be a component with at least two vertices of the subgraph induced by
the ordinary vertices, and let $p$ be a clear pin with a neighbour in $K$. By
\Cref{ds:component} $K$ is adjacent to a matched vertex or to pins of two
rows. So if no three pins are blocked, a path from $p$ through $K$ to a
matched vertex or to a pin of another row is a route.

Now let the pins $p_1,p_2,p_3$ of sign $s$ be blocked, with $f,f',c_1,c_2,c_3$
as above, and suppose that there is no route. We have $\tau(f)=\tau(c_i)=-s$
and $\tau(f')=s$. Let $g_i$ be the third neighbour of $c_i$, whose sign is
$s$. It is not a pin, because the pins of sign $s$ have no neighbours other
than $f,c_1,c_2,c_3$ in the exterior, and $p_j$ is not adjacent to $c_i$ for
$j\ne i$. It is not matched, since otherwise $p_i,c_i,g_i$ is a route. So
$g_i$ is ordinary, and $g_1,g_2,g_3$ are distinct, because $G$ has no
$4$-circuit through $f'$.

If the pins $p_1'=\sib p_1$, $p_2'=\sib p_2$, $p_3'=\sib p_3$ of sign $-s$ are
blocked as well, let $f_2$ be their common neighbour, let $f_2'$ be the hidden
vertex of sign $-s$, and let $c_i'$ be the common neighbour of $p_i'$ and
$f_2'$. The sign of $f_2'$ is $-s$, so $g_i\ne f_2'$. Consider the subgraph
induced by the ordinary vertices other than $c_1,c_2,c_3$ and the hidden
vertices, and let $Z$ be the vertex set of its component containing $g_1$. Let
$J$ be the set of all $j$ with $g_j\in Z$. For each $j\in J$ and each $z\in Z$
there is a path from $p_j$ through $c_j$, $g_j$ and $Z$ to $z$. Its vertices
other than $p_j$ are ordinary, not isolated and not hidden. As there is no
route, no vertex of $Z$ is adjacent to a matched vertex, and every pin
adjacent to $Z$ is $\sib p_j$ for all $j\in J$. Here we used that the pins of
sign $s$ are not adjacent to~$Z$.

The edges leaving $Z$ are therefore the edges $c_jg_j$ with $j\in J$, edges to
pins of sign $-s$, and edges to $f_2'$, which start at vertices $c_i'\in Z$.
If $\abs J\ge2$, then no pin is adjacent to $Z$. In particular $Z$ contains no
$c_i'$, and $d(Z)=\abs J\le3$, while $\abs Z\ge\abs J\ge2$. This contradicts
\Cref{cw:small}(ii).

So $J=\set1$, and $p_1'$ is the only pin that may be adjacent to $Z$. If $Z$
contains no vertex $c_i'$, then $d(Z)\le1+2$. Hence $\abs Z=1$ by
\Cref{cw:small}(ii), and both edges at $g_1$ other than $c_1g_1$ lead to
$p_1'$, which is impossible in a simple graph. If $Z$ contains some $c_i'$,
then $i=1$. The exterior neighbours of $p_1'$ are $c_1'$ and the isolated
vertex $f_2\notin Z$, so $d(Z)=3$ and $Z=\set{g_1}$. Hence $g_1=c_1'$.

The same argument applies to $g_2$ and $g_3$. Thus $g_i=c_i'$ for $i=1,2,3$.
Let $\alpha_i$ be the arm of $p_i$ and $p_i'$. All neighbours of the $20$
vertices
\[
  b,\ f,\ f',\ f_2',\ f_2\quad\text{and}\quad
  \alpha_i,\ p_i,\ c_i,\ c_i',\ p_i'\qquad(i=1,2,3)
\]
are among these vertices, so they are all vertices of $G$. For each $i$ the
vertices $\alpha_i,p_i,c_i,c_i',p_i'$ form a $5$-circuit $C_i$ in this order,
and each of $b,f,f',f_2',f_2$ is adjacent to the vertices of $C_1,C_2,C_3$ at
one position. We colour the edges
$\alpha_ip_i,\ p_ic_i,\ c_ic_i',\ c_i'p_i',\ p_i'\alpha_i$ with
$i,i+1,i+2,i,i+1$, taken modulo $3$. The third edges at
$\alpha_i,p_i,c_i,c_i',p_i'$ can then receive the colours $i+2,i+2,i,i+1,i+2$.
At each of the vertices $b,f,f',f_2',f_2$ the three colours are different for
$i=1,2,3$. So $G$ has a $3$-edge-colouring, a contradiction.
\end{proof}

We now study a route of minimum length.

\begin{lemma}\label{mx:route}
Let $v_0,\dots,v_d$ be a route of minimum length among all routes. Put
$p=v_0$ and $h=v_{d-1}$.
\begin{enumerate}
\item No edge of $G$ joins two vertices of $v_0,\dots,v_{d-1}$ that are not
consecutive. Every exterior neighbour of $v_0,\dots,v_{d-2}$ outside the route
is ordinary or equal to $\sib p$.
\item If $\sib p$ is adjacent to $v_i$ for some $i\le d-1$, then $i\ge2$, and
the other exterior neighbour of $\sib p$ is a pin.
\item No ordinary vertex outside the route is adjacent to two of the vertices
$v_0,\dots,v_{d-1}$.
\item The path $v_0,\dots,v_{d-2}$ is an approach to $h$ that satisfies
condition \textup{(a)} of \Cref{mx:two}.
\item Let $g\ne h$ be an ordinary vertex that is adjacent to a matched vertex
and to $v_i$, where $i\le d-2$. Then $i=d-2$, or $i=0$ and $g$ is isolated.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the following remark. If a route contains a vertex $c_i$ of a blocked
triple, then it starts or ends with the pin $p_i$ adjacent to $c_i$. In fact,
the two neighbours of $c_i$ on the route are not hidden, so one of them
is~$p_i$. The pin $p_i$ is $v_0$ or $v_d$, since the other vertices of a route
are not pins.

(i) If $v_iv_j$ with $i+2\le j\le d-1$ is an edge, then
$v_0,\dots,v_i,v_j,\dots,v_d$ is a shorter route. The neighbours of $p$ are
ordinary. Let $1\le i\le d-2$. If $v_i$ is adjacent to a matched vertex $w$,
then $v_0,\dots,v_i,w$ is a shorter route. Suppose that $v_i$ is adjacent to a
pin $q$ in a row other than the row of $p$. Then $v_0,\dots,v_i,q$ is a
shorter route, unless $p$ and $q$ belong to a blocked triple. In this case
$v_i$ is the non-isolated ordinary neighbour of $q$, which is one of the
vertices $c_j$. Its neighbours $v_{i-1}$ and $v_{i+1}$ on the route are
different from $q$, because $v_{i-1}$ is $p$ or ordinary and $v_{i+1}$ is
ordinary. This is impossible, as we have just seen.

(ii) The vertices $p$ and $\sib p$ have opposite signs and are not adjacent.
So $\sib p$ is adjacent only to vertices $v_i$ with $\tau(v_i)=\tau(p)$, and
$i$ is even and at least~$2$. Since $\sib p$ has the ordinary neighbour $v_i$,
its other exterior neighbour is not matched by \Cref{mx:rules}(ii). Suppose
that it is ordinary. Then $\sib p$ is clear. The path $\sib p,v_i,\dots,v_d$
is shorter than the given route, and $v_d$ is matched or in a row other than
the row of $\sib p$. So it is not a route only if $\sib p$ and $v_d$ belong to
a blocked triple. In this case $v_i$ is a vertex $c_j$ whose pin is $\sib p$.
By the remark $\sib p$ is $v_0$ or $v_d$, a contradiction.

(iii) Let $g$ be an ordinary vertex outside the route that is adjacent to
$v_i$ and $v_j$, where $i<j\le d-1$. Then $\tau(v_i)=\tau(v_j)$, so $j-i$ is
even. If $j=i+2$, there is a $4$-circuit. If $j\ge i+4$, then
$v_0,\dots,v_i,g,v_j,\dots,v_d$ is shorter than the route. Since $g$ is
adjacent to the ordinary vertex $v_j$, it is not isolated, so $g$ is hidden.
Then $g$ is adjacent only to vertices $c_l$ of a blocked triple, and $v_i,v_j$
are two of them. By the remark their pins are $v_0$ and $v_d$, in some order.
But a route does not join two pins of a blocked triple.

(iv) The path $v_0,\dots,v_{d-2}$ is alternating, it consists of free
vertices, and $v_0$ is its only pin. By (i) it does not contain other
neighbours of $h$ than $v_{d-2}$. By (i)--(iii) the exterior edges other than
$v_{d-2}h$ that join it to vertices outside have distinct ends, which are
ordinary or equal to $\sib p$. By (ii) $\sib p$ is adjacent to at most one
vertex of the route. Condition (a) is contained in (ii).

(v) The vertex $g$ is not on the route, since $g\ne h$ and the vertices
$v_1,\dots,v_{d-2}$ have no matched neighbours by (i). Let $w$ be a matched
neighbour of $g$. If $i\ge1$, or if $i=0$ and $g$ is not isolated, then
$v_0,\dots,v_i,g,w$ is a route of length $i+2$. Here $g$ is not hidden,
because hidden vertices have no matched neighbours. Hence $i\ge d-2$.
\end{proof}

The properties of a shortest route lead to the following statement on clear
pins.

\begin{lemma}\label{mx:isolated}
Every ordinary neighbour of a clear pin is isolated.
\end{lemma}

\begin{proof}
Suppose that this is false. By \Cref{mx:exists} there are routes. We take a
route $v_0,\dots,v_d$ of minimum length, and among all routes of this length
we prefer one that ends at a matched vertex. Let $p=v_0$, $s=\tau(p)$,
$h=v_{d-1}$, $v=v_{d-2}$ and $u=\tau(h)$. We call the neighbours of
$v_0,\dots,v_{d-2}$ that are not on the route its \emph{outer neighbours}. By
\Cref{mx:route} they are distinct for different edges, and each of them is
ordinary or is $\sib p$.

\subhd{Two matched neighbours of $h$}
If $h$ has two matched neighbours, then the approach $v_0,\dots,v_{d-2}$
satisfies the hypotheses of \Cref{mx:two} with $k=d-2$, by
\Cref{mx:route}(iv) and (v). It follows that $d=2$. Then $h$ is a neighbour of
$p$ with no ordinary neighbour, so $h$ is isolated, contrary to the definition
of a route.

\subhd{One matched neighbour of $h$}
Let $m$ be the only matched neighbour of $h$, and let $g$ be the neighbour
other than $m$ and $v$. It is free. First suppose that $g$ is ordinary. Put
$S=\set{v_0,\dots,v_{d-1}}$. By \Cref{mx:route}(iii) the alternating edges
other than $hm$ that leave $S$ have distinct ends, and these are ordinary or
equal to $\sib p$. The vertex $m$ is matched and has its mate outside $S$. So
$(S,hm)$ is open and satisfies the hypotheses of \Cref{ds:contfill}. In case
(ii) of that corollary $\sib p$ is adjacent to a vertex of $S$, and the
continuation reaches $\sib p$ from a vertex that is not a pin, by
\Cref{ds:cont}(iv) and since $h$ is not a pin. This vertex is the other
exterior neighbour of $\sib p$, contrary to \Cref{mx:route}(ii). In case (i)
there is a path change from $p$, which is orientable by
\Cref{mx:orient}(i), a contradiction.

So $g$ is a pin. Since $h$ is not isolated, $v$ is ordinary and $d\ge3$. The
signs of $v$ and $g$ are $-u$. By \Cref{mx:rules}(ii) $g$ is passive. Traverse
the string of $m$ from $h$ and let $P$ be its full prefix. The string does not
return to $h$. By \Cref{mx:rules}(i) $m$ is a singleton, or the length of $P$
is even.

Suppose that $m$ is a singleton, and let $t\ne h$ be its second tip. We flip
$\set{g,h,m}$. The recipients are $v$, the other exterior neighbour $g'$ of
$g$, and $t$, with signs $-u$, $u$ and $u$. We have $g'\ne t$, since $G$ has
no $4$-circuit. So the change is legal. The sum on the flipped set is $-u$,
which is the sign of the only flipped pin $g$, and the only recipient of this
sign is the ordinary vertex $v$. By \Cref{ds:use}(i) the first filling
applies. This is a path change from $g$, a contradiction.

Suppose that $P$ has even length, and let $f$ be its far recipient. We have
$\tau(f)=-u$, and $f$ is not a pin by \Cref{mx:pinstring}(ii). We flip
$S=\set{v_0,\dots,v_{d-1}}\cup P$. The last vertex of $P$ has sign $u$, so
$\tau(S)=(s+u)/2$. The recipients are the outer neighbours, $g$ and $f$. We
show that they are distinct and outside $S$. If $g$ is also adjacent to one of
$v_0,\dots,v_{d-2}$, then $g=\sib p$ by \Cref{mx:route}(i), and $g$ has two
ordinary neighbours, contrary to \Cref{mx:route}(ii). The vertex $f$ has a
matched neighbour, so it is not one of $v_0,\dots,v_{d-2}$, and $f\ne h$.
Suppose that $f$ is an outer neighbour, adjacent to $v_i$. Then $f$ is
ordinary, and $\tau(v_i)=u=-\tau(v)$, so $i\ne d-2$. By \Cref{mx:route}(v)
$i=0$. But then $f$ is an ordinary neighbour of the clear pin $p$, and its
matched neighbour in $P$ is not a singleton. This contradicts
\Cref{mx:near}. So $\flip\tau S$ is legal. The only pin in $S$ is $p$. The
recipients that are pins are among $\sib p$ and $g$, and $\tau(g)=-u$. By
\Cref{ds:use}(iv) with $t=u$ there is a balanced legal filling. This is a path
change from $p$, a contradiction.

\subhd{No matched neighbour of $h$}
In this case $v_d$ is a pin $q$, and by our choice no route of length $d$ ends
at a matched vertex. Let $g$ be the third neighbour of $h$. If $g$ is a pin,
then $v$ is ordinary, because $h$ is not isolated. The pins $q$ and $g$ have
the ordinary neighbour $h$, so they are passive by \Cref{mx:rules}(ii), and
$\tau(q)=\tau(g)$. This contradicts \Cref{mx:rules}(iv). Hence $g$ is
ordinary. The argument applies to every route of length $d$, because the last
but one vertex of such a route has no matched neighbour by the choice above.
We have shown the following.
\begin{equation}\label{mx:third}
\begin{minipage}{.8\linewidth}
On every route of length $d$ the last vertex is a pin, and the neighbour of
the last but one vertex that is not on the route is ordinary.
\end{minipage}
\end{equation}

Let $q'$ be the other exterior neighbour of $q$, which is free. We flip
$S=\set{v_0,\dots,v_d}$. The recipients are the outer neighbours, $g$ and
$q'$. We have $q'\notin S$, by \Cref{mx:route}(i) and because $q'\ne h$. The
vertex $g$ is not an outer neighbour by \Cref{mx:route}(iii), and $g\ne q'$,
since $G$ has no triangle. Suppose that $q'$ is not an outer neighbour. Then
$\flip\tau S$ is legal. If $\tau(q)=s$, then $\tau(S)=s$, and the only pins
among the recipients are $\sib p$ and possibly $q'$, both of sign $-s$. By
\Cref{ds:use}(i) the first filling applies. If $\tau(q)=-s$, then
$\tau(S)=0$, and among the pins of the third row only $q'$ can be a recipient.
By \Cref{ds:use}(iii) the two-pin filling applies. Both changes are orientable
by \Cref{mx:orient}(i), a contradiction.

So $q'$ is an outer neighbour, adjacent to $v_i$ with $i\le d-2$. If $q'$ is a
pin, then $q'=\sib p$. The adjacent pins $q$ and $\sib p$ have the ordinary
neighbours $h$ and $v_i$, so they are passive, and this contradicts
\Cref{mx:rules}(iii). Hence $q'$ is ordinary. We have
$\tau(v_i)=\tau(q)$, so $d-i$ is even, and $i\ne d-2$, because $G$ has no
$4$-circuit. So $i\le d-4$. The path $v_0,\dots,v_i,q',q$ is shorter than the
route. The vertex $q'$ is not hidden, since hidden vertices are not adjacent
to pins. So $q'$ is isolated, which implies $i=0$.

We put $f=q'$. The pins $p$ and $q$ have the same sign $s$, the number $d$ is
even and at least $4$, and $u=-s$. The pin $q$ has the ordinary neighbours $h$
and $f$. The third neighbour $r$ of the isolated vertex $f$ is a pin or
matched, and $\tau(r)=s$. As $f$ is adjacent to $p$ and to $q$, the edges
$v_0v_1$ and $qh$ are the other exterior edges at $p$ and~$q$.

\subhd{The vertex $r$ is matched}
By \Cref{mx:near} $r$ is a singleton. Let $t\ne f$ be its second tip, so
$\tau(t)=-s$. We flip $S=\set{v_0,\dots,v_d,f,r}$. This is the vertex set of
the alternating path $v_d,v_{d-1},\dots,v_0,f,r$ from $q$ to $r$, and
$\tau(S)=s$. The recipients are the outer neighbours other than $f$, the
vertex $g$ and $t$. The vertex $t$ has the matched neighbour $r$. So it is
none of $v_1,\dots,v_{d-2}$ by \Cref{mx:route}(i), and it is not $h$, which
has no matched neighbour. By its sign it is not $p$ or $q$. Also $t\ne g$,
since $\tau(g)=s$. Suppose that $t$ is adjacent to $v_i$ with $i\le d-2$.
Then $i\ge1$, since the exterior neighbours of $p$ are $v_1$ and $f$. If $t$
is a pin, then $t=\sib p$ has a matched neighbour, contrary to
\Cref{mx:route}(ii). If $t$ is ordinary, then it is not isolated and not
hidden, and $v_0,\dots,v_i,t,r$ is a route of length $i+2\le d$ that ends at a
matched vertex. This contradicts the choice of the route. So $\flip\tau S$ is
legal. The pins in $S$ are $p$ and $q$, of sign $s$, and the pins among the
recipients are among $\sib p$ and $t$, of sign $-s$. By \Cref{ds:use}(i) the
first filling applies, and \Cref{mx:orient}(i) gives a contradiction.

\subhd{The vertex $r$ is a pin}
Then $p,q,r$ are the three pins of sign $s$, with the common neighbour $f$.
The pin $r$ is passive. Let $r'$ be its other exterior neighbour, which is
free and has sign $-s$. We flip $S=\set{v_0,\dots,v_d,f,r}$. This is the
vertex set of an alternating path from $q$ to $r$, and $\tau(S)=s$. The
recipients are the outer neighbours other than $f$, the vertex $g$ and $r'$.
The pins $p$ and $r$ are not blocked, because $p$ and $q$ are the ends of a
route. So $r'$ is not one of $v_1,\dots,v_{d-2}$ by \Cref{mx:route}(i). It is
different from $h$, whose neighbours are $v$, $q$ and the ordinary vertex $g$.
By its sign $r'\ne g$ and $r'\notin\set{p,q}$. If $r'$ is not an outer
neighbour, then $\flip\tau S$ is legal. All pins of sign $s$ are in $S$ and no
others, so \Cref{ds:use}(i) gives the first filling, and \Cref{mx:orient}(i)
gives a contradiction.

Hence $r'$ is adjacent to some $v_i$ with $i\le d-2$, and $i\ge1$ as above. If
$r'$ is a pin, then $r'=\sib p$. The adjacent passive pins $r$ and $\sib p$
have the ordinary neighbours $f$ and $v_i$, which contradicts
\Cref{mx:rules}(iii). So $r'$ is ordinary. It is not isolated, and it is not
hidden, since it is adjacent to a pin. So $v_0,\dots,v_i,r',r$ is a route, and
$i=d-2$. Put $h'=r'$. The vertex $v=v_{d-2}$ is ordinary and has the
neighbours $v_{d-3},h,h'$. By \eqref{mx:third}, applied to the route
$v_0,\dots,v_{d-2},h',r$, the third neighbour $g'$ of $h'$ is ordinary. We
have $g'\ne g$, since $G$ has no $4$-circuit.

Suppose that $d=4$. Then $p,q,r$ are adjacent to $v_1,h,h'$, respectively, and
these three vertices are adjacent to $v=v_2$. So $p,q,r$ are blocked, with
hidden vertex $v$. But $p$ and $q$ are the ends of a route, a contradiction.

So $d\ge6$. We flip $S=\set{p,f,q,h,v,h',r}$, which is the vertex set of an
alternating path from $p$ to $r$ in this order. We have $\tau(S)=s$, and the
alternating edges leaving $S$ are $pv_1$, $vv_{d-3}$, $hg$ and $h'g'$. Their
ends outside $S$ are ordinary, and they are distinct, since $v_1\ne v_{d-3}$
have sign $-s$ and $g\ne g'$ have sign $s$. So $\flip\tau S$ is legal. All
pins of sign $s$ are flipped, and no other pin is flipped. By
\Cref{ds:use}(i) the first filling applies, and \Cref{mx:orient}(i) gives a
contradiction.
\end{proof}

For a clear pin, \Cref{mx:isolated} has the following consequence.

\begin{corollary}\label{mx:clear}
Let $p$ be a clear pin of sign $s$, and let $e,e'$ be the two pins of sign $s$
among $0,3,4,5$. Then the nonrim edges at $e$ and $e'$ lead to the two
exterior neighbours of $p$. In particular both these edges lead to ordinary
vertices. There is at most one clear pin of each sign.
\end{corollary}

\begin{proof}
Let $g$ be an exterior neighbour of $p$. It is ordinary and isolated by
\Cref{mx:isolated}. The nonrim edge at $g$ is alternating, so its other end is
free, and hence it is a pin. By (P2) this is one of the pins $0,3,4,5$, and
its sign is $-\tau(g)=s$. Each vertex is incident with only one nonrim edge.
So the two neighbours of $p$ are joined in this way to $e$ and $e'$. If there
were two clear pins of sign $s$, they would have the same two exterior
neighbours and form a $4$-circuit with them.
\end{proof}

We now locate the pins $1$ and $2$.

\begin{lemma}\label{mx:onpaths}
The pins $1$ and $2$ lie on $\Bone$ or $\Btwo$.
\end{lemma}

\begin{proof}
Suppose that pin $1$ lies on an even rim $W$. By \Cref{mx:evenrim} the nonrim
edge at $4$ leads to an ordinary vertex $z$ on $W$. By \Cref{mx:rules}(ii) the
neighbour $z'$ of $4$ on $\Btwo$ is not matched. Suppose that it is a pin. Its
sign is positive, so it is $1$, $3$ or $5$. But $1$ is on $W$, $3$ is on
$\Bone$, and $5$ is the sibling of~$4$. Hence $z'$ is ordinary, and $4$ is
clear. By \Cref{mx:clear} the nonrim edges at $0$ and $4$ lead to the vertices
$z$ and $z'$, and $0$ is not clear.

Let $z''$ be the neighbour of $0$ on $\Bone$. As $0$ has an ordinary
neighbour, $z''$ is not matched, and it is not ordinary, since $0$ is not
clear. So $z''$ is a positive pin on $\Bone$, which can only be $3$. The
nonrim edge at $3$ leads to a free vertex of negative sign. If this is a pin,
then it is $0$ or $4$ by (P2), but the nonrim edges at $0$ and $4$ lead to
ordinary vertices. So it is ordinary. The adjacent pins $0$ and $3$ are
therefore passive and have other neighbours that are ordinary. This
contradicts \Cref{mx:rules}(iii). By the symmetry of the configuration pin $2$
is not on an even rim either.
\end{proof}

\subhd{The patterns}
All six pins now lie on $\Bone$ and $\Btwo$. The pins $1$ and $2$ divide
$\Bone$ and $\Btwo$ into four subpaths, each of which joins two consecutive
pins. We call these subpaths \emph{gaps}. There are six arrangements: the pins
$1,2$ occur in one of two orders, and the first $0$, $1$ or $2$ of them in
this order are on $\Bone$ and the others on $\Btwo$. The gaps and
the nonrim edges at the pins $0,3,4,5$ are called \emph{links}. By (P2) each
pin is incident with exactly two links. By \Cref{mx:pinstring} the links have
the following types.
\begin{itemize}
\item Type $\lnk A$: the two pins are adjacent. They have opposite signs and
are in different rows. The link can be a gap or a nonrim edge.
\item Type $\lnk B$: a gap whose only inner vertex is a singleton. The two
pins have equal signs.
\item Type $\lnk E$: a gap whose inner vertices form a string of positive even
length without two mates. The two pins have opposite signs and are in
different rows.
\item In every other gap we record the two ends separately. The letter
$\lnk O$ at a pin means that its neighbour in the gap is ordinary. The letter
$\lnk X$ means that this neighbour is a singleton whose second tip is
ordinary. This gives the types $\lnk{OO}$, $\lnk{OX}$, $\lnk{XO}$ and
$\lnk{XX}$.
\item If the nonrim edge at one of the pins $0,3,4,5$ does not lead to a pin,
then it leads to an ordinary vertex, and we record the letter $\lnk O$.
\end{itemize}
By the signs and the rows, and since the two exterior edges at a pin lead to
different vertices, the nonrim edges that join two pins form one of the sets
$\emptyset$, $\set{03}$, $\set{05}$, $\set{43}$ and $\set{05,43}$. A
\emph{pattern} consists of one of the six arrangements, one of these five
sets, and an admissible type for each gap. We allow the types $\lnk{OO}$,
$\lnk{OX}$, $\lnk{XO}$, $\lnk{XX}$ in all gaps, type $\lnk B$ if the signs of
the two pins are equal, and types $\lnk A$ and $\lnk E$ if the signs are
opposite and the rows are different. Each pin is incident with exactly two
letters. In this count a gap of type $\lnk E$ may join any two pins of
opposite signs in different rows. There are $21900$ patterns.
The next lemma restricts the pattern of the configuration $(T,\tau)$.

\begin{lemma}\label{mx:exclude}
The pattern of $(T,\tau)$ has the following properties.
\begin{enumerate}
\item No two links of type $\lnk A$ join the same two pins. Two pins of equal
sign do not have two common neighbours that are pins.
\item If one letter at a pin is $\lnk O$, then the other one is $\lnk O$
or~$\lnk A$. If one letter at a pin is $\lnk E$, then the other one is
$\lnk B$ or~$\lnk X$.
\item Suppose that a link of type $\lnk A$ joins $p$ and $q$, and that the
other letters at $p$ and $q$ are in $\set{\lnk A,\lnk O}$. Then both are
$\lnk A$, and these two links lead to the two pins of the third row, one to
each.
\item Suppose that a link of type $\lnk A$ or $\lnk E$ joins $p$ and $q$, and
that the other letters at $p$ and $q$ are in $\set{\lnk B,\lnk X}$. Then both
are $\lnk B$, and these two links lead to the two pins of the third row, one
to each.
\item Suppose that $p$ and $q$ have opposite signs and are in different rows,
and that all letters at $p$ and $q$ are in $\set{\lnk B,\lnk X}$. Then each of
$p$ and $q$ is joined by a link of type $\lnk B$ to a pin of the third row.
\item For each sign $s$ at most one pin of sign $s$ has two letters $\lnk O$.
If there is one, then the nonrim edges at both pins of sign $s$ among
$0,3,4,5$ have the letter~$\lnk O$.
\end{enumerate}
\end{lemma}

\begin{proof}
Property (i) holds because $G$ is simple and has no $4$-circuit. The first
part of (ii) is \Cref{mx:rules}(ii). If $\lnk E$ is a letter at a pin, then
this pin is $1$ or $2$, and its other exterior neighbour is matched by
\Cref{mx:pinstring}(i). A second letter $\lnk E$ would give a second gap that
joins $1$ and $2$, and there is only one such gap. So the other letter is
$\lnk B$ or $\lnk X$. Property (iii) is \Cref{mx:rules}(iii), and (vi) is
\Cref{mx:clear}.

(iv) Put $s=\tau(p)$, so $\tau(q)=-s$, and let $Q$ be the set of inner
vertices of the link, which is empty for type $\lnk A$. Let $m$ and $n$ be the
other exterior neighbours of $p$ and $q$. They are singletons of signs $-s$
and $s$. Suppose that $m$ has its mate in $Q$. We flip $Q\cup\set p$. The
alternating edges leaving this set lead to $m$, which is released, and to $q$.
So the change is legal and short, and its sum is $s$. The only pin in the set
has sign $s$, and $q$ is the only recipient that is a pin. By \Cref{ds:use}(i)
the first filling applies, a contradiction to \Cref{ds:short}. In the same way
$n$ does not have its mate in $Q$, since we may exchange $p$ and~$q$.

We flip $S=\set{m,p}\cup Q\cup\set{q,n}$. The vertices $m,n$ have opposite
signs and are not mates, so $S$ contains no two mates. Let $t_m\ne p$ and
$t_n\ne q$ be the second tips of $m$ and $n$. Their signs are $s$ and $-s$.
They are free, and they are not in $S$: by the signs $t_m\ne q$ and
$t_n\ne p$. The only alternating edges leaving $S$ are $mt_m$ and $nt_n$, so
$S$ is a legal short change with $\tau(S)=0$. By \Cref{ds:use}(iii) and
\Cref{ds:short} both pins of the third row are recipients. So
$\set{t_m,t_n}$ is the third row, and the links at $p$ and $q$ through $m$ and
$n$ are of type $\lnk B$.

(v) Put $s=\tau(p)$. Let $m_1,m_2$ be the exterior neighbours of $p$ and
$n_1,n_2$ those of $q$. They are singletons, of signs $-s$ and $s$. We flip
$S=\set{p,m_1,m_2,q,n_1,n_2}$. No two vertices of $S$ are mates, since
$m_1,m_2$ are not adjacent and neither are $n_1,n_2$, and $m_i$ and $n_j$ have
opposite signs. The recipients are the second tips of the four singletons.
Those of $m_1,m_2$ have sign $s$ and are distinct, since $G$ has no
$4$-circuit. Those of $n_1,n_2$ have sign $-s$ and are distinct. None of them
is in $S$. So $\flip\tau S$ is legal, and $\tau(S)=-s+s=0$. Suppose that in
the third row at least one pin is not a recipient. Then the two-pin filling
applies by \Cref{ds:use}(iii). It has at most four exterior walls, one for
each recipient, so it is orientable by \Cref{ds:wallcount}. This is a
contradiction. Therefore both pins of the third row are recipients. The pin
of sign $s$ is the second tip of $m_1$ or $m_2$, and the pin of sign $-s$ is
that of $n_1$ or $n_2$. This proves (v).
\end{proof}

Exactly $79$ patterns have the six properties of \Cref{mx:exclude}. This was
determined by computer, and so were the results of the following test. For a
pattern and a non-empty set $C$ of pins none of which is incident with a link
of type $\lnk E$, let $S$ consist of $C$ and all singletons adjacent to $C$ in
the gaps. The pattern determines $\tau(S)$, and it determines the exterior
agreements that arise when $S$ is flipped, up to coincidences.
\begin{itemize}
\item A link of type $\lnk A$ with exactly one end in $C$ gives an agreement
at both pins, and with both ends in $C$ it gives none. A link of type $\lnk B$ with exactly one end in $C$ gives an
agreement at the other pin and at the singleton. A link of type $\lnk B$ with
both ends in $C$ gives no agreement.
\item A letter $\lnk O$ at a pin $p\in C$ gives an agreement at $p$ and at an
ordinary vertex of sign $-\tau(p)$. A letter $\lnk X$ at $p\in C$ gives an
agreement at the singleton and at an ordinary vertex of sign $\tau(p)$.
\end{itemize}
We require the following.
\begin{enumerate}[label=(T\arabic*)]
\item Every pin is incident with at most one of these agreements, and
$\abs{\tau(S)}\le1$.
\item No ordinary vertex can receive two agreements. Two ordinary recipients
are regarded as possibly equal if they have equal signs, belong to different
pins of $C$, and either belong to the same gap or at least one of them belongs
to a nonrim edge.
\item No two singletons in $S$ of which at least one receives an agreement
are possible mates. Two singletons are regarded as possible mates if they have
equal signs and are not adjacent to a common pin, which may be in $C$ or
outside~$C$.
\item For some signs of the three arms the sign of the centre that makes the
filling balanced, which is $2\tau(S)$ minus the sum of the signs of the arms,
is $1$ or $-1$, and every pin, every arm and the centre is incident with at
most one agreement.
\item For the same signs of the arms, the number of base edges that become
agreements, plus the number of agreements among the edges from the arms to
$0,3,4,5$ and the edges $ab$ and $bz$, is at most six.
\end{enumerate}

If the test succeeds, then $G$ has an orientable $2$-bisection. To see this,
we verify that $\flip\tau S$ is legal. Ordinary neighbours of the same pin are
distinct. An ordinary neighbour of $p$ and the second tip of a singleton at
$p$ are distinct, since $G$ has no triangle, and the second tips of two
singletons at $p$ are distinct, since $G$ has no $4$-circuit. Ordinary
vertices in different gaps are distinct. So (T2) covers all possible
coincidences of recipients. Two singletons adjacent to the same pin are not
mates. If two mates are both in $S$ and neither receives an agreement, then
each of them is incident with exactly one agreement after the change. All
other singletons in $S$ lose their agreement. So $\flip\tau S$ is legal by
(T1)--(T3). By (T4) there is a balanced legal filling. By (T5) and (P3) it has
at most six walls, and \Cref{cw:walls} applies.

The test succeeds for some set $C$ in $67$ of the $79$ patterns. The remaining
$12$ patterns are the following.
\begin{enumerate}[label=(R\arabic*)]
\item One pattern in which all links have type $\lnk A$. The gaps are $03$,
$41$, $12$, $25$, and the nonrim edges are $05$ and $43$.
\item One pattern with two clear pins. The gaps $03$, $41$, $12$, $25$ have
the types $\lnk{OO}$, $\lnk A$, $\lnk{XX}$, $\lnk A$, and all four nonrim
edges have the letter~$\lnk O$.
\item Ten patterns with exactly three links of type $\lnk A$. These links are
pairwise disjoint and cover the six pins. Each of them joins a pin whose other
letter is $\lnk O$ to a pin whose other letter is $\lnk X$. In two of the ten
patterns the three pins with a letter $\lnk O$ do not all have the same sign.
In the other eight they have the same sign, and the nonrim edges are $05$ and
$43$.
\end{enumerate}

\subhd{Pattern (R1)}
The six pins form the circuit $0\,3\,4\,1\,2\,5$. Their exterior neighbours
are pins, so no vertex outside $T$ and this circuit is adjacent to a pin or to
$T$. As $G$ is connected, it has exactly ten vertices. Opposite vertices of
the $6$-circuit are the pairs $0,1$ and $3,2$ and $4,5$, which are the rows.
Hence $G$ consists of a $6$-circuit, three arms, each adjacent to two opposite
vertices of the $6$-circuit, and the centre adjacent to the three arms. This
is the Petersen graph, which is excluded in \Cref{thm:mixed}. This is the only
place in the proof where that hypothesis is used.

\subhd{Pattern (R2)}
The pins $0$ and $3$ are clear. Let $p\in\set{0,3}$, put $s=\tau(p)$, and let
$e'$ be the other pin of sign $s$ among $0,3,4,5$. So $e'=4$ for $p=0$
and $e'=5$ for $p=3$. Let $g_p$ be the neighbour of $p$ on $\Bone$ and
$h_p$ its neighbour along the nonrim edge. By \Cref{mx:clear} the nonrim edges
at $p$ and $e'$ lead to $g_p$ and $h_p$. Hence the nonrim edge at $e'$
leads to $g_p$.

By \Cref{mx:isolated} the two base neighbours of $h_p$ are matched or pins of
sign $s$. Such a pin is not $p$, whose base neighbour is $g_p$. It is not
$e'$, whose base neighbour is a pin, since the gaps $41$ and $25$ have type
$\lnk A$. It is not the third pin of sign $s$, which is $1$ or $2$ and is
incident with letters $\lnk A$ and $\lnk X$. So both base neighbours
$m_p,m_p'$ of $h_p$ are matched, and they are singletons by \Cref{mx:near}.
Their second tips $t_p,t_p'$ are different from $h_p$.

We flip
\[
  S=\set{0,h_0,m_0,m_0',\,3,h_3,m_3,m_3'} .
\]
For $p\in\set{0,3}$ and $s=\tau(p)$ the signs of $p,h_p,m_p,m_p'$ are
$s,-s,s,s$. So these four vertices have sum $2s$, and $\tau(S)=0$. No two
vertices of $S$ are mates, since $m_p$ and $m_p'$ have the common neighbour
$h_p$, and $m_0,m_0'$ have signs opposite to those of $m_3,m_3'$. The
alternating edges leaving $\set{p,h_p,m_p,m_p'}$ end at $g_p,t_p,t_p'$, which
have sign $-s$. These three vertices are distinct, since $G$ has no
$4$-circuit, and the recipients for $p=0$ and $p=3$ have opposite signs. None
of them is in $S$. In fact, they are free, and the only free vertices of $S$
of sign $-s$ are $h_p$ and the pin $p'$ with $\set{p,p'}=\set{0,3}$. The
vertices $g_p,t_p,t_p'$ are different from $h_p$. The vertex $g_p$ is
ordinary, and $t_p,t_p'$ have matched neighbours, while the clear pin $p'$ has
none. So $\flip\tau S$ is legal.

The pins $4$ and $5$ have no matched neighbours, and their nonrim edges lead
to $g_0$ and $g_3$, which are not in $S$. So they are not recipients. We use
the two-pin filling of \Cref{ds:use}(iii), in which the arms $a$ and $z$ of
the pins $0$ and $3$ receive the signs $-1$ and $1$. The third arm $c$ may
receive either sign, because both pins of its row are free and are not
recipients. We give $-1$ to $c$ and $1$ to the centre $b$. The resulting
signing $\sigma'$ is balanced and legal.

The recipients give at most six exterior walls. Each arm is incident with at
most one agreement, so there are at most nine walls in total. The edge $c4$ is
a rim edge between vertices of sign $-1$, so it is a wall. The edge $0g_0$ is
a wall of sign $1$, since $0$ has been flipped. The vertices $4$ and $g_0$ are
joined by a nonrim edge, they are ends of walls, and they have opposite signs
in $\sigma'$. By \Cref{cw:forced} $\sigma'$ is orientable, a contradiction.

\subhd{Patterns (R3) with both signs}
In the ten patterns (R3) let the links of type $\lnk A$ be $p_iq_i$ for
$i=1,2,3$, where $p_i$ has the second letter $\lnk O$ and $q_i$ the second
letter $\lnk X$. Let $x_i$ be the singleton at $q_i$. Its second tip $y_i$ is
ordinary, and $\tau(x_i)=\tau(p_i)=-\tau(q_i)$. Let $o_i$ be the ordinary
neighbour of $p_i$.

Suppose that $p_1,p_2,p_3$ do not all have the same sign. Then two of them
have opposite signs and are in different rows. This holds because two pins in
the same row have opposite signs, and the third pin $p_k$ is then in another
row and has a sign opposite to one of them. Let $\tau(p_i)=s$ and
$\tau(p_j)=-s$, where $p_i$ and $p_j$ are in different rows. The pin $q_i$ has
sign $-s$. It is not in the row of $p_i$, since adjacent pins are in different
rows, and it is not in the row of $p_j$, in which $p_j$ is the only pin of
sign $-s$. So $q_i$ is in the third row, and in the same way $q_j$ is. We flip
\[
  S=\set{p_i,q_i,x_i,q_j,x_j}.
\]
The signs are $s,-s,s,s,-s$, so $\tau(S)=s$, and $x_i,x_j$ are not mates. The
alternating edges leaving $S$ end at $o_i$ and $y_i$, of sign $-s$, at the pin
$p_j$, of sign $-s$, and at $y_j$, of sign $s$. We have $o_i\ne y_i$, since
$G$ has no $4$-circuit. So the recipients are distinct and free, and
$\flip\tau S$ is legal. We apply \Cref{ds:fill}(i). In $\flip\tau S$ the only
pin of sign $s$ in the third row is $q_i$, whose two exterior neighbours are
flipped, so it is unloaded. The row of $p_i$ contains no pin of sign $s$. In
the row of $p_j$ the sibling of $p_j$ is the only pin of sign $s$. It is free
and is not a recipient. Thus the first filling is balanced and legal. It has
at most four exterior walls and is orientable by \Cref{ds:wallcount}, a
contradiction.

\subhd{Patterns (R3) with one sign}
There remain eight patterns, in which $p_1,p_2,p_3$ have the same sign $s$,
the pins $q_1,q_2,q_3$ have sign $-s$, and the nonrim edges at $0,3,4,5$ are
$05$ and $43$. These two edges and the paths $\Bone,\Btwo$ form an alternating
circuit $\Om$. It contains all six pins and both exterior edges at each pin.
Every other vertex of $\Om$ is incident with one nonrim edge, and every edge
of $\Om$ at such a vertex is a base edge. For each $i$ the vertices
$p_i,q_i,x_i$ are consecutive on $\Om$, and the three \emph{blocks}
$\set{p_i,q_i,x_i}$ are disjoint. The nonrim edge at an ordinary vertex leads
to an ordinary vertex, since it is alternating and the nonrim edges at the
pins are used in~$\Om$.

We fix one block and write $p,q,x$ for its vertices. Let $y$ be the mate of
$x$. Its sign is $s$. Traverse $\Om$ from $x$ in the direction away from $q$.
Let $I$ be the set of the ordinary vertices that follow $x$ before the first
vertex that is not ordinary, and let $n_I$ be that vertex. In the same way let
$J$ and $n_J$ be defined for the traversal from $p$ away from $q$. The sets
$I$ and $J$ are non-empty, because the second tip of $x$ and the neighbour
$o$ of $p$ on this side are ordinary. Let $D_I$ be the set of vertices that
follow $x$ up to and including the first pin, and let $D_J$ be the analogous
set for $p$. The two pins reached belong to the other two blocks, so $D_I$ and
$D_J$ are disjoint and contain no vertex of $\set{p,q,x}$. If $n_I$ is a
pin, then it has an ordinary neighbour, so it is one of the $p_j$. The same
holds for $n_J$. Otherwise $n_I$ or $n_J$ is matched.

\Needspace{4\baselineskip}
The next lemma is a version of the continuation in which the path moves along
$\Om$ only.

\begin{lemma}\label{mx:straight}
Let $D$ be $D_I$ or $D_J$, and suppose that the first vertex $w_1$ of $D$ that
is not ordinary is matched. Let $\ell_0$ be the vertex before $w_1$, and let
$w_1,w_2,\dots,w_n$ be the vertices from $w_1$ to the last vertex of $D$, in
this order. Let $S_0$ be a subset of $\set{p,q,x}\cup I\cup J$ with
$\ell_0\in S_0$, such that the mate of $w_1$ is not in $S_0$.
Suppose that $\flip\tau{S_0}$ satisfies the conditions of \Cref{ds:legal} if
the edge $\ell_0w_1$ is disregarded. Then there is an index $t$ with
$1\le t<n$ such that the following hold for $S^*=S_0\cup\set{w_1,\dots,w_t}$.
\begin{enumerate}
\item The signing $\flip\tau{S^*}$ is legal in the exterior.
\item The recipients of $S^*$ are $w_{t+1}$, with sign $-\tau(w_t)$, and ends
of alternating edges other than $\ell_0w_1$ that leave~$S_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
The vertices $w_1,\dots,w_n$ are not in $\set{p,q,x}\cup I\cup J$, because
$D_I$ and $D_J$ are disjoint. Let $t$ be the largest index such that every
$w_i$ with $i\le t$ is matched with its mate outside
$S_0\cup\set{w_1,\dots,w_{i-1}}$, or is ordinary and joined by its nonrim edge
to a vertex of $S_0\cup\set{w_1,\dots,w_{i-1}}$. Then $t\ge1$ by assumption,
and $t<n$, since $w_n$ is a pin. All edges $\ell_0w_1,w_1w_2,\dots$ are
alternating.

If $w_i$ is matched and $i\le t$, then its mate is not in $S^*$. This holds
for mates $w_{i'}$ with $i'>i$ by the condition for $w_{i'}$. The only
alternating exterior edges at $w_i$ are its two edges on $\Om$. If $w_i$ is
ordinary, then its nonrim edge leads to a vertex of $S^*$. So the only
alternating edge that leaves $S^*$ at a vertex $w_i$ with $i\le t$ is
$w_tw_{t+1}$. The vertices of $S_0$ satisfy \Cref{ds:legal}(i) with respect to
$S^*$, since no edge other than $\ell_0w_1$ is added to those considered for
$S_0$, and $\ell_0w_1$ does not leave $S^*$. No vertex of $S_0$ has its mate
among the added vertices.

Vertices outside $S^*$ other than $w_{t+1}$ satisfy \Cref{ds:legal}(ii),
because they do so for $S_0$. Let $f=w_{t+1}$. If $f$ is matched, then its
mate is in $S^*$ by the choice of $t$. If $f$ is ordinary, then its nonrim
edge leads to a vertex outside $S^*$. Finally $f$ may be a pin. It remains to
see that the neighbour of $f$ on $\Om$ other than $w_t$ is not in $S^*$. This
neighbour is $w_{t+2}$, or $f=w_n$ is a pin and the neighbour belongs to the
block of $f$, which is not the block $\set{p,q,x}$. In both cases it is not in
$S^*$.
\end{proof}

We call $\ell=w_t$ the last vertex and $f=w_{t+1}$ the \emph{end recipient} of
the extension. The vertex $f$ belongs to $D$. If it is a pin, then it belongs
to one of the other two blocks. In particular $f\notin\set{p,q}$.
In all changes below the flipped set is the vertex set of an alternating path,
and all vertices of these paths are on $\Bone$ or $\Btwo$. So a balanced legal
filling is orientable by \Cref{mx:orient}(i) if the ends of the path have
opposite signs, or if they have equal signs and all arms have the same sign as
the ends. We call this the \emph{end condition}.

\subhd{The vertex $n_I$}
Put $S_0=\set x\cup I$, which is the vertex set of a path that starts at $x$.
The mate $y$ of $x$ is not in $S_0$. The alternating edges leaving $S_0$,
other than the edge from the last vertex $\ell_0$ of $I$ to $n_I$, are $xq$
and nonrim edges at vertices of $I$. The ends of these nonrim edges are
distinct ordinary vertices.

Suppose first that $n_I$ is a pin $p_j$. We flip $S_0\cup\set{p_j}$. The
alternating edges leaving this set are the edges just mentioned and $p_jq_j$.
Their ends are distinct and free, since $q_j\ne q$. So the change is legal.
The signs of $x$ and $p_j$ are $s$, so the sum is $s$. The only flipped pin
$p_j$ has sign $s$, and the recipients that are pins are $q$ and $q_j$, of
sign $-s$. By \Cref{ds:use}(i) the first filling applies with arms of sign
$s$, and the end condition holds. This is a contradiction.

So $n_I$ is matched. Suppose that $n_I\ne y$. Then the mate of $n_I$ is not
$x$. The other vertices of $S_0$ have no mates. \Cref{mx:straight} applies to $S_0$ and $D_I$. Let $\ell$ be the
last vertex and $f$ the end recipient. The set $S^*$ contains no pin.

If $\tau(\ell)=s$, then $\tau(S^*)=s$, and the only pins among the recipients
are $q$ and possibly $f$, both of sign $-s$. By \Cref{ds:use}(i) the first
filling applies with arms of sign $s$, and the end condition holds.

If $\tau(\ell)=-s$, then $\tau(S^*)=0$. We flip $S^*\cup\set q$, which is the
vertex set of a path from $q$ to $\ell$. The vertex $q$ was a recipient, and
its other exterior neighbour is $p$. The vertex $p$ is free, and its other
exterior neighbour is the first vertex of $J$, which is not in $S^*$. So the
change is legal. Its sum is $-s$, and $q$ is the only pin in the set and has
sign $-s$. The recipients that are pins are $p$ and possibly $f$, both of sign
$s$. By \Cref{ds:use}(i) the first filling applies with arms of sign $-s$, and
the end condition holds. Both cases are contradictions. We conclude that
\begin{equation}\label{mx:y}
  n_I=y .
\end{equation}

\subhd{The interval $J$}
The vertex $n_J$ is different from $y$, since $D_I$ and $D_J$ are disjoint.
Put $S_0=\set p\cup J$. If $n_J$ is a pin $p_j$, then we flip
$S_0\cup\set{p_j}$. The alternating edges leaving this set are $pq$, $p_jq_j$
and nonrim edges at vertices of $J$. As before, their ends are distinct and
free, the sum is $s$, both flipped pins have sign $s$, and the recipients that
are pins have sign $-s$. The first filling applies with arms of sign $s$, and
the end condition holds, a contradiction.

So $n_J$ is a matched vertex, which we call $w$. Its mate is not $x$, since
$w\ne y$. Let $i_1$ be the first vertex of $I$, that is, the neighbour of $x$
in $I$. Its sign is $-s$. Let $i_1'$ be the other end of the nonrim edge at
$i_1$.

\subhd{The case $i_1'\notin J$}
The set $S_0=\set p\cup J$ contains no matched vertex, and the alternating
edges leaving it, other than the edge from the last vertex of $J$ to $w$, are
$pq$ and nonrim edges at vertices of $J$. So \Cref{mx:straight} applies to
$S_0$ and $D_J$. Let $\ell$ be the last vertex and $f$ the end recipient.

If $\tau(\ell)=s$, then $\tau(S^*)=s$, the only pin in $S^*$ is $p$, and the
recipients that are pins are $q$ and possibly $f$, of sign $-s$. By
\Cref{ds:use}(i) the first filling applies with arms of sign $s$, and the end
condition holds.

If $\tau(\ell)=-s$, then $\tau(S^*)=0$. We flip $S=S^*\cup\set{q,x}$, the
vertex set of a path $x,q,p,\dots,\ell$. We have $\tau(S)=0$. The mate $y$ of
$x$ is in $D_I$, so it is not in $S$. The only new alternating edge that
leaves $S$ is $xi_1$. The vertex $i_1$ is free, and it is not adjacent to
another vertex of $S$. In fact, its neighbours other than $x$ are $i_1'$ and a
vertex of $I\cup\set y$. By assumption $i_1'$ is not in $\set p\cup J$. If
$i_1'$ were one of the vertices added in \Cref{mx:straight}, then its nonrim
edge would lead to a vertex of $S^*$, and so $i_1\in S^*$, which is false. So
the change is legal. The set $S$ contains exactly the pins $p$ and $q$, which
have opposite signs and are in different rows, and at most one pin of the
third row, namely $f$, is a recipient. By \Cref{ds:use}(iii) the two-pin
filling applies. The ends $x$ and $\ell$ of the path have opposite signs, and
the end condition holds. Both cases are contradictions.

\subhd{The case $i_1'\in J$}
We have $\tau(i_1')=s$, while the first vertex of $J$ has sign $-s$. Hence $J$
has at least two vertices, and the first vertex $j_1$ and the last vertex
$j_2$ of $J$ are different. Consider the subgraph $\Lambda$ formed by the
vertices $\set{x,p,w}\cup I\cup J$ and all alternating exterior edges between
them. In $\Lambda$ the vertex $x$ has the only neighbour $i_1$, the vertex $p$
has the only neighbour $j_1$, and $w$ has the only neighbour $j_2$. Since $J$
is an interval of $\Om$ and $i_1i_1'$ is an edge, $\Lambda$ contains paths
from $x$ to $p$ and to $w$. Let $x=z_0,z_1,\dots,z_k,z_{k+1}$ be a shortest
path from $x$ to a vertex of $\set{p,w}$. Then $k\ge2$, $z_1=i_1$, and
$z_1,\dots,z_k\in I\cup J$. If $z_{k+1}=p$, then $z_k=j_1$, and $j_2$ is not
on the path, since otherwise there is a shorter path to $w$. If $z_{k+1}=w$,
then $z_k=j_2$, and for the same reason $j_1$ is not on the path.

Put $S_0=\set{z_0,\dots,z_k}$. No edge joins two vertices of $S_0$ that are
not consecutive on the path. We claim that no ordinary vertex $g$ outside
$S_0$ has two neighbours in $S_0$. Suppose that $g$ is adjacent to $z_i$ and
$z_j$ with $i<j$. Then $j-i$ is even, and $j-i\ne2$, since $G$ has no
$4$-circuit. If $g\in I\cup J$, then $z_0,\dots,z_i,g,z_j,\dots,z_{k+1}$ is a
shorter path in $\Lambda$, a contradiction. If $g\notin I\cup J$, then $g$ is
not adjacent to $x$, whose alternating edges lead to $q$ and $i_1$, and $g$ is
not adjacent by an edge of $\Om$ to a vertex of $I\cup J$, since the
neighbours of these intervals on $\Om$ are $x,y,p,w$. So $g$ is joined to
$z_i$ and to $z_j$ by nonrim edges, which is impossible.

The alternating edges leaving $S_0$ therefore end at distinct ordinary
vertices, at $q$, at $y$ if the last vertex of $I$ is in $S_0$, and at exactly
one of $p$ and $w$, namely $z_{k+1}$. The vertex $y$ is released, because its
mate $x$ is in $S_0$. Its two neighbours on $\Om$ are the last vertex of $I$
and the vertex that follows $y$ in $D_I$, which is not in $S_0$. So at most
one alternating edge joins $y$ to $S_0$. Every vertex $z_i$ with $1\le i\le k$
has two neighbours on the path and is incident with at most one edge that
leaves $S_0\cup\set{z_{k+1}}$. At $x$ only $xq$ leaves this set.

\subhd{The path ends at $p$}
Let $z_{k+1}=p$. We flip $S=S_0\cup\set{p,q}$. The vertices
$z_0,\dots,z_k,p,q$ form an alternating path in this order, and $qx$ is a
further edge between its ends. Its number of vertices is even, so $\tau(S)=0$.
Both exterior neighbours of $p$ and of $q$ are in $S$. The recipients are
distinct ordinary vertices and possibly the released vertex $y$. So the change
is legal, and no pin is a recipient. The pins in $S$ are $p$ and $q$. By
\Cref{ds:use}(iii) the two-pin filling applies. The ends $x$ and $q$ of the
path have opposite signs, and the end condition holds, a contradiction.

\subhd{The path ends at $w$}
Let $z_{k+1}=w$. The mate of $w$ is not $x$, so it is not in $S_0$. We apply
\Cref{mx:straight} to $S_0$ and $D_J$, where $\ell_0=j_2$ and $w_1=w$. The
hypotheses have been verified above. Let $\ell$ be the last vertex and $f$ the
end recipient. The set $S^*$ is the vertex set of an alternating path from $x$
to $\ell$, and it contains no pin. The recipients that are pins are $q$ and
possibly $f$.

If $\tau(\ell)=s$, then $\tau(S^*)=s$ and $\tau(f)=\tau(q)=-s$. By
\Cref{ds:use}(i) the first filling applies with arms of sign $s$, and the end
condition holds.

If $\tau(\ell)=-s$, we flip $S^*\cup\set q$, which is the vertex set of a path
from $q$ to $\ell$ and has sum $-s$. The vertex $p$ becomes a recipient. It is
free, and its other exterior neighbour $j_1$ is not in $S^*$. So the change is
legal. The only pin in the set is $q$, of sign $-s$, and the recipients that
are pins are $p$ and possibly $f$, of sign $s$. By \Cref{ds:use}(i) the first
filling applies with arms of sign $-s$, and the end condition holds. Both
cases are contradictions.

So none of the patterns (R2) and (R3) occurs under the assumption that $G$ has
no orientable $2$-bisection, and pattern (R1) gives the Petersen graph. This
completes the proof of \Cref{thm:mixed}.

\section{A critical edge: reductions and short circuits}\label{sec:adj1}

An edge $uv$ of $G$ is \emph{critical} if $G-\set{u,v}$ is
$3$-edge-colourable. In this section and the next one we treat snarks with a
critical edge. The ends of the critical edge serve as the two hubs, and the
rims come from a $3$-edge-colouring of the remaining graph. Alternating
signs on the rims give the bisection at once unless the four neighbours of
the hubs lie on one rim in a special way. We then show that we may restrict
attention to snarks in which every edge is critical and short circuits are
absent.

\subhd{Uniform colourings}
Let $H_1H_2$ be a critical edge. Let $a_1,b_1$ be the neighbours of $H_1$
other than $H_2$, and let $a_2,b_2$ be the neighbours of $H_2$ other than
$H_1$. We call these four vertices the \emph{contacts}. They are distinct,
since $G$ has no triangle. In $G-\set{H_1,H_2}$ the contacts have degree two
and all other vertices have degree three.

Let $c$ be a $3$-edge-colouring of $G-\set{H_1,H_2}$. The edge joining a
contact $p$ to its hub leaves a free half-edge at $p$, which we call the
\emph{flag} at $p$. It receives the colour that is missing at $p$. We say
that $c$ is \emph{uniform} if the four flags have the same colour. Since
$H_1H_2$ is critical, uniform colourings exist by
\citep[\GPten{critical}]{U26b}.

Let $c$ be uniform with flags of colour $k$. Every vertex of
$G-\set{H_1,H_2}$ is incident with exactly one edge of each of the two
colours different from $k$. The edges of these two colours therefore form
pairwise disjoint circuits that cover exactly the vertices of
$V\setminus\set{H_1,H_2}$. These circuits are the rims of a rim system with
hub set $\hubs=\set{H_1,H_2}$, which we call the \emph{rim system of} $c$.
The two colours alternate along every rim, so all rims are even.
The next lemma gives an orientable $2$-bisection from two contacts in suitable
position.

\begin{lemma}\label{a1:alternate}
Let $c$ be a uniform colouring of $G-\set{H_1,H_2}$. Suppose that a contact
$p$ of $H_1$ and a contact $q$ of $H_2$ lie on different rims of $c$, or on
one rim in different classes of its bipartition. Then $G$ has an orientable
$2$-bisection.
\end{lemma}

\begin{proof}
By the assumption we can choose alternating signs on all rims such that $p$
is positive and $q$ is negative. Let $H_1$ be negative and $H_2$ positive.
Every rim has sum zero and the two hubs have opposite signs, so the signing
is balanced. A vertex on a rim is incident with two alternating rim edges,
hence with at most one agreement. The edges $H_1p$, $H_2q$ and $H_1H_2$ are
alternating, so each hub is incident with at most one agreement as well.
Thus the signing is legal. There are no walls, and the signing is orientable
by \Cref{cw:walls}.
\end{proof}

The main result of this section reduces the case of a critical edge to snarks
with the following three properties.

\begin{proposition}\label{a1:reduce}
Let $G$ be a snark other than the Petersen graph, and suppose that $G$ has a
critical edge. Then $G$ has an orientable $2$-bisection, or the following
three statements hold.
\begin{enumerate}
\item Every edge of $G$ is critical.
\item The graph $G$ has girth at least $7$ and contains no circuit of length
$8$ or $9$.
\item For every edge $H_1H_2$ of $G$ and every uniform colouring of
$G-\set{H_1,H_2}$, the four contacts lie on one rim $D$, which is even, and
they belong to the same class of the bipartition of $D$.
\end{enumerate}
\end{proposition}

For a circuit $C_0$ of $G$, the graph $G-E(C_0)$ is obtained by deleting the
edges of $C_0$ and keeping all vertices. The proof uses the following result
on short circuits.

\begin{proposition}\label{a1:short}
Let $G$ be a snark other than the Petersen graph. If $G$ contains a circuit
$C_0$ of length $5$, $6$, $8$ or $9$ such that $G-E(C_0)$ is
$3$-edge-colourable, then $G$ has an orientable $2$-bisection.
\end{proposition}

The proof of \Cref{a1:short} occupies the rest of the section and is
independent of \Cref{a1:reduce}.

\begin{proof}[Proof of \Cref{a1:reduce}]
Suppose that $G$ has no orientable $2$-bisection.

Assume first that some edge of $G$ is not critical. Since $G$ is connected
and has a critical edge, there are a critical edge $uv$ and a non-critical
edge $up$ with a common end $u$. Let $r$ be a neighbour of $v$ other than
$u$. By \citep[\GPten{count}]{U26b} there is a uniform colouring of
$G-\set{u,v}$ for which $p$ and $r$ lie on different rims or at odd distance
on one rim. As $p$ and $r$ are contacts of different hubs,
\Cref{a1:alternate} gives an orientable $2$-bisection of $G$, a
contradiction. This proves~(i).

Let $C_0$ be any circuit of $G$ and let $uv$ be an edge of $C_0$. By (i)
there is a $3$-edge-colouring of $G-\set{u,v}$. Let $uu'$ and $vv'$ be the
edges at $u$ and $v$ that are not in $C_0$. The vertices $u',v'$ are distinct
and different from $u,v$, and both have degree two in $G-\set{u,v}$, since
$G$ has no triangle. We give $uu'$ the colour missing at $u'$ and $vv'$ the
colour missing at $v'$. All edges of $G-E(C_0)$ are now coloured. The
vertices $u$ and $v$ have degree one in this graph, so the colouring is
proper at them, and it is proper at all other vertices by construction.
Hence $G-E(C_0)$ is $3$-edge-colourable. By \Cref{a1:short} the length of
$C_0$ is different from $5,6,8,9$. As $G$ has girth at least five, this
proves~(ii).

For (iii), \Cref{a1:alternate} shows that each of $a_1,b_1$ lies on the same
rim as each of $a_2,b_2$, and in the same class of its bipartition. Hence all
four contacts lie on one rim and in one class.
\end{proof}

\subhd{Words of flags}
We turn to \Cref{a1:short}. Let $n\in\set{5,6,8,9}$ and let
$C_0=v_0v_1\dots v_{n-1}v_0$ be a circuit of $G$ such that $G-E(C_0)$ has a
$3$-edge-colouring. Indices are taken modulo $n$, and an index
$i\in\mathbb Z_n$ is also called a \emph{position}. Let $f_i$ be the edge at
$v_i$ that is not in $C_0$. If $v_iv_j$ is a chord of $C_0$, then $f_i=f_j$.

A \emph{word} is an element $w=(w_0,\dots,w_{n-1})$ of $\set{1,2,3}^n$. It is
\emph{extendible} if there is a map
$g\colon E(C_0)\to\set{1,2,3}$ such that $g(v_{i-1}v_i)$, $g(v_iv_{i+1})$ and
$w_i$ are pairwise distinct for every $i$. A word is \emph{admissible} if it
is not extendible and the number of times that each of the three colours
occurs in it is congruent to $n$ modulo~$2$.
The words that arise from colourings have this property.

\begin{lemma}\label{a1:word}
Let $c$ be a $3$-edge-colouring of $G-E(C_0)$. Then the word
$w(c)=(c(f_0),\dots,c(f_{n-1}))$ is admissible.
\end{lemma}

\begin{proof}
If $w(c)$ were extendible, then $c$ and $g$ together would form a
$3$-edge-colouring of $G$. Let $k$ be a colour. Every one of the
$\abs V-n$ vertices outside $C_0$ is incident with exactly one edge of colour
$k$. Let $e$, $e'$ and $e''$ be the numbers of edges of colour $k$ with two,
one and no ends outside $C_0$. Then $\abs V-n=2e+e'$, and $k$ occurs
$e'+2e''$ times in $w(c)$. Since $\abs V$ is even, this number is congruent
to $n$ modulo~$2$.
\end{proof}

\subhd{Scores}
Two words are \emph{equivalent} if one is obtained from the other by
rotations and reflections of the positions, possibly followed by the exchange
of the colours $1$ and $2$. \hyperlink{gp:tab:a1:tab}{Table~1} lists pairwise inequivalent words
with integers. For a word $z$ let $\omega(z)$ be the integer listed for the word
equivalent to $z$, and $\omega(z)=0$ if no such word is listed. For a word $w$
and a colour $k$ let $\omega(w,k)=\omega(z)$, where $z$ is obtained from $w$
by replacing the colour $k$ by $3$ and the two other colours by $1$ and $2$.
The order of these two colours is irrelevant by the definition of equivalence.

\subhd{Patterns}
A \emph{pattern} consists of a set $Q\subseteq\mathbb Z_n$ of \emph{marked}
positions, a partition $P$ of the remaining positions into pairs, and a
label \emph{odd} or \emph{even} for every pair. The positions outside $Q$ are
called \emph{active}. A word $w$ \emph{belongs} to the pattern if $w_i=3$ for
every marked position $i$, all other entries of $w$ are in $\set{1,2}$, and
$w_i=w_j$ holds for a pair $\set{i,j}\in P$ if and only if the pair is odd.
Thus exactly $2^{\abs P}$ words belong to a pattern. A pattern is
\emph{positive} if all words $w$ belonging to it are admissible and the sum
of the numbers $\omega(w)$ over these words is positive.

Let $c$ be a $3$-edge-colouring of $G-E(C_0)$. The edges of colours $1$ and
$2$ form a subgraph in which every vertex outside $C_0$ has degree two. A
vertex $v_i$ has degree zero in it if $c(f_i)=3$, and degree one otherwise.
Hence the components with at least one edge are circuits disjoint from $C_0$,
which are even, and paths. We call them the \emph{outer circuits} and the
\emph{outer paths} of $c$. The outer paths have their ends on $C_0$ and their
inner vertices outside $C_0$, and they join the positions $i$ with
$c(f_i)\ne3$ in pairs. A chord of colour $1$ or $2$ is an outer path of length
one. The \emph{pattern of} $c$ consists of the set of positions $i$ with
$c(f_i)=3$, the pairs of positions joined by the outer paths, and the
parities of the lengths of these paths. The colours alternate along an outer
path, so its first and last edge have the same colour if and only if its
length is odd. Hence $w(c)$ belongs to the pattern of~$c$.
The next lemma produces a colouring with a positive pattern from a condition
on admissible words.

\begin{lemma}\label{a1:orbit}
Suppose that $\sum_{k=1}^3\omega(w,k)>0$ for every admissible word $w$ of
length~$n$. Then $G-E(C_0)$ has a $3$-edge-colouring whose pattern is
positive.
\end{lemma}

\begin{proof}
Let $\Omega$ be the set of all $3$-edge-colourings of $G-E(C_0)$. It is finite
and non-empty. By \Cref{a1:word} and the assumption on the scores, the sum
of $\omega(w(c),k)$ over all $c\in\Omega$ and all colours $k$ is positive.
Hence there is a colour $k$ with $\sum_{c\in\Omega}\omega(w(c),k)>0$. A
permutation of the colours maps $\Omega$ to itself, so we may assume that
$k=3$. Then $\omega(w(c),3)=\omega(w(c))$.

Call two members of $\Omega$ related if one is obtained from the other by
exchanging the colours $1$ and $2$ on some of its outer paths. This exchange
leaves the edges of colour $3$, the outer circuits and the outer paths
unchanged, so we have an equivalence relation, and related colourings have
the same pattern. A class whose pattern has the set $P$ of pairs contains
exactly $2^{\abs P}$ colourings. Their words are distinct and belong to the
common pattern, so they are all the words belonging to it, each occurring
once. By \Cref{a1:word} all these words are admissible. The sum of
$\omega(w(c))$ over $\Omega$ is the sum of the contributions of the classes,
so some class has a positive contribution. Its pattern is positive.
\end{proof}

We next describe two properties of patterns, each of which leads to an
orientable $2$-bisection.

\subhd{Protected patterns}
Let a pattern with marked set $Q$ and set of pairs $P$ be given, and let $N$
be a set of pairwise disjoint edges of $C_0$ whose ends are exactly the
vertices $v_i$ with $i$ active. The \emph{reduced factor} $R(N)$ is the
following multigraph. It contains $v_0,\dots,v_{n-1}$ and all edges of
$C_0$ outside $N$. For every odd pair $\set{i,j}$ we add an edge joining $v_i$
and $v_j$, which may be parallel to an edge of $C_0$. For every even pair
$\set{i,j}$ we add a new vertex and join it to $v_i$ and $v_j$. In $R(N)$ all
vertices have degree two, so its components are circuits, where a pair of
parallel edges is a circuit of length two.

The pattern is \emph{protected} if for some $N$ the graph $R(N)$ has exactly
two odd circuits and there are alternating signs on all its even circuits
such that, for each $s\in\set{1,-1}$, these signs extend to a signing
$\rho_s$ of $R(N)$ with the following properties.
\begin{enumerate}
\item[(P1)] Each of the two odd circuits of $R(N)$ contains exactly one
agreement of $\rho_s$.
\item[(P2)] One of these two agreements is an edge $v_iv_{i+1}$ of $C_0$ such
that $i$ and $i+1$ are active, $v_i,v_{i+1}$ have sign $s$ and
$v_{i-1},v_{i+2}$ have sign $-s$.
\end{enumerate}
The signs on the even circuits are the same for both values of $s$, while the
edge in (P2) may depend on $s$. This edge is not in $N$, so the edges of $N$
at its ends are $v_{i-1}v_i$ and $v_{i+1}v_{i+2}$.
The next lemma shows what a protected pattern gives.

\begin{lemma}\label{a1:protected}
Let $G$ be different from the Petersen graph. If $G-E(C_0)$ has a
$3$-edge-colouring $c$ whose pattern is protected, then $G$ has an orientable
$2$-bisection.
\end{lemma}

\begin{proof}
Let $N$ be as in the definition, and let $M$ consist of the edges of colour
$3$ and the edges of $N$. A vertex outside $C_0$ is incident with one edge of
colour $3$ and no edge of $N$. If $i$ is marked, then $v_i$ is incident with
the edge $f_i$ of colour $3$ and with no edge of $N$. If $i$ is active, then
$v_i$ is incident with one edge of $N$ and no edge of colour $3$. Hence $M$ is
a perfect matching of $G$. The edges outside $M$ form a $2$-factor $F$, whose
circuits we take as the rims, with $\hubs=\emptyset$. Every outer circuit of
$c$ is a rim. The other rims arise from the circuits of $R(N)$ if the edge
added for every odd pair and the path of length two added for every even pair
are replaced by the outer path joining the same two vertices. The replaced
path and the outer path have lengths of the same parity. Therefore exactly
two rims $O_1$ and $O_2$ are odd.

We fix alternating signs on the outer circuits. The even circuits of $R(N)$
have the alternating signs from the definition, and these determine
alternating signs on the corresponding rims. For $s\in\set{1,-1}$ we extend
these fixed signs to $O_1$ and $O_2$ by means of $\rho_s$. The vertices of
$C_0$ keep their signs. Consider an outer path $L$ and the added path $L'$
that it replaces. If $L'$ contains no agreement of $\rho_s$, then the signs of
its ends agree with an alternating signing of $L$. If $L'$ contains an
agreement, then it contains exactly one by (P1), and the signs of its ends
agree with a signing of $L$ that has exactly one agreement. We sign $L$
accordingly. The resulting signing $\sigma_s$ of $G$ has exactly one wall on
$O_1$ and one wall on $O_2$. By (P2) one of these walls is an edge
$v_iv_{i+1}$ of sign $s$, and the nonrim edges $v_{i-1}v_i$ and
$v_{i+1}v_{i+2}$ at its ends are alternating.

Let $\Fam$ be the family of all signings that have the fixed signs on the
even rims and exactly one wall on each of $O_1$ and $O_2$. For each of the two
signs $s$ it contains the signing $\sigma_s$, in which some wall of sign $s$
has alternating nonrim edges at both ends. By \Cref{mx:protected} the family
$\Fam$ contains a balanced legal signing or a mixed signing. In the first case
this signing is an orientable $2$-bisection by \eqref{ds:sink}. In the second
case $G$ has an orientable $2$-bisection by \Cref{thm:mixed}.
\end{proof}

\subhd{Direct patterns}
For positions $i,j$ let $\operatorname{dist}(i,j)$ be their distance on
$C_0$. A \emph{chord set} for a pattern with marked set $Q$ is a set $J$ of
pairwise disjoint pairs of marked positions with the following properties.
\begin{enumerate}
\item[(J1)] We have $\operatorname{dist}(i,j)\ge4$ for every
$\set{i,j}\in J$.
\item[(J2)] If $\set{i,j}$ and $\set{k,l}$ are different members of $J$, then
$\operatorname{dist}(i,k)+\operatorname{dist}(j,l)\ge3$ and
$\operatorname{dist}(i,l)+\operatorname{dist}(j,k)\ge3$.
\end{enumerate}
We choose a first position in every pair $\pi\in P$ and introduce a variable
$\xi_\pi$ with values in $\set{1,-1}$. An \emph{outer sign function} is one of
the $2\abs P+2$ functions $1$, $-1$, $\xi_\pi$, $-\xi_\pi$ of these variables,
where $\pi\in P$.

The pattern is \emph{direct} if the following holds for every chord set $J$
and every assignment of an outer sign function $t_i$ to each marked position
$i$ that is in no pair of $J$. There are values of the variables $\xi_\pi$ and
signs $\eta_0,\dots,\eta_{n-1}$ that satisfy (D1)--(D3).
\begin{enumerate}
\item[(D1)] If $\pi=\set{i,j}\in P$ has first position $i$, then
$\eta_i=\xi_\pi$, and $\eta_j=-\xi_\pi$ if $\pi$ is odd and $\eta_j=\xi_\pi$
if $\pi$ is even.
\item[(D2)] For an active position $i$, at most one of $\eta_{i-1},\eta_{i+1}$
is equal to $\eta_i$. For a marked position $i$, at most one of the three
signs $\eta_{i-1}$, $\eta_{i+1}$, $\eta_i'$ is equal to $\eta_i$, where
$\eta_i'=\eta_j$ if $\set{i,j}\in J$, and $\eta_i'=t_i$ if $i$ is in no pair
of $J$.
\item[(D3)] The sum of $\eta_i$ over all active positions $i$ is equal to
$2\sum_{i\in\mathbb Z_n}\eta_i$.
\end{enumerate}
The next lemma is the analogue of \Cref{a1:protected} for direct patterns.

\Needspace{4\baselineskip}
\begin{lemma}\label{a1:direct}
If $G-E(C_0)$ has a $3$-edge-colouring $c$ whose pattern is direct, then $G$
has an orientable $2$-bisection.
\end{lemma}

\begin{proof}
Let $J$ be the set of pairs $\set{i,j}$ such that $v_iv_j$ is a chord of $C_0$
of colour $3$. A chord $v_iv_j$ and a shortest path of $C_0$ between its ends
form a circuit of length $\operatorname{dist}(i,j)+1$, which gives (J1). Two
chords $v_iv_j$ and $v_kv_l$ with
$\operatorname{dist}(i,k)+\operatorname{dist}(j,l)=2$ would form a circuit of
length four with the edges $v_iv_k$ and $v_jv_l$. Hence (J2) holds, and $J$ is
a chord set.

We fix alternating signs on the outer circuits. For every pair $\pi\in P$ we
give the outer path $L_\pi$ joining the two positions of $\pi$ the
alternating signs in which the first position has the sign $\xi_\pi$. Its
other end then has the sign required in (D1), and every inner vertex has the
sign $\xi_\pi$ or $-\xi_\pi$. Let $i$ be a marked position in no pair of $J$.
The end $u_i\ne v_i$ of $f_i$ is outside $C_0$, so it lies on an outer circuit
or is an inner vertex of an outer path. Its sign is therefore an outer sign
function $t_i$. For these functions we take values $\xi_\pi$ and $\eta_i$ as
in the definition, and let $\sigma$ be the signing of $G$ in which $v_i$ has
the sign $\eta_i$ and the outer circuits and outer paths are signed as
described.

\subhd{The signing is legal and balanced}
A vertex outside $C_0$ is incident with two alternating edges of colours $1$
and $2$, hence with at most one agreement. If $i$ is active, then $f_i$ is an
edge of an outer path and is alternating. If $i$ is marked, then the other
end of $f_i$ has the sign $\eta_i'$. So every $v_i$ is incident with at most
one agreement by (D2), and $\sigma$ is legal. Every outer circuit has sum
zero. The sum of the signs of $L_\pi$ is zero if $\pi$ is odd, and it is the
common sign of the two ends if $\pi$ is even. In both cases it is half the sum
of the signs of the ends. The sum over the inner vertices of $L_\pi$ is
therefore minus one half of the sum over its ends. Adding all contributions we
obtain
\[
  \sigma(V)=\sum_{i\in\mathbb Z_n}\eta_i-\frac12\sum_{i\text{ active}}\eta_i=0
\]
by (D3).

\subhd{The signing is orientable}
On every edge of an outer circuit or outer path we send half a unit of flow
from the positive to the negative end. All other edges carry no flow. For a
vertex $v$ let $\divg(v)$ be the outflow minus the inflow at $v$, and put
$r(v)=\sigma(v)-\divg(v)$. We have $r(v)=0$ outside $C_0$. Moreover
$r(v_i)=\eta_i/2$ if $i$ is active, and $r(v_i)=\eta_i$ if $i$ is marked. For
$X\subseteq V$ we write $r(X)$ for the sum of $r$ on $X$. Since $\sigma$ is
balanced, $r(V)=0$. We have
\[
  \sum_{v\in V}\abs{r(v)}=\frac{n-\abs Q}2+\abs Q=\frac{n+\abs Q}2\le n\le9,
  \qquad\text{hence}\qquad \abs{r(X)}\le\frac92
\]
for every $X\subseteq V$.

Suppose that $X$ is a violating set. By \Cref{cw:min}(i) we have $d(X)\ge4$
and $\abs{\sigma(X)}\ge d(X)+2$. If all vertices of $C_0$ are on the same side
of the cut, then $r(X)=0$ and $\abs{\sigma(X)}\le d(X)/2$, a contradiction.
Otherwise at least two edges of $C_0$ are in $\cut X$. They carry no flow, so
the flow through the cut is at most $(d(X)-2)/2$ in absolute value, and
\[
  d(X)+2\le\abs{\sigma(X)}\le\frac{d(X)-2}2+\frac92=\frac{d(X)+7}2 .
\]
This gives $d(X)\le3$, a contradiction. By \Cref{cw:test} the signing $\sigma$
is orientable.
\end{proof}

\subhd{The finite check}
The remaining step is a computation with words and patterns of the four
lengths. Rotations and reflections of the positions act on patterns, and
$\omega$ is invariant under them. Hence they preserve the properties of being
positive, protected and direct.
For the lengths $5$, $6$, $8$ and $9$ the required properties of words and
patterns are verified in the next lemma.

\begin{lemma}\label{a1:check}
Let $n\in\set{5,6,8,9}$.
\begin{enumerate}
\item We have $\sum_{k=1}^3\omega(w,k)>0$ for every admissible word $w$ of
length~$n$.
\item Every positive pattern of length $n$ is protected or direct.
\end{enumerate}
\end{lemma}

\begin{proof}
The lemma is proved by a computer check in integer arithmetic. For (i) we
list all $3^n$ words, select the admissible ones and add the three scores of
each. Extendibility is tested by trying the three values of $g(v_{n-1}v_0)$.
Each value determines $g$ successively on the other edges, unless a conflict
occurs, and the last value has to coincide with the first one. For (ii) we
list all sets $Q$ up to rotation and reflection, all partitions $P$ of the
remaining positions into pairs and all labels of the pairs. We select the
positive patterns and keep one representative of each class under rotations
and reflections. For each representative we run through all sets $N$, all
alternating signs on the even circuits of $R(N)$ and all signings with one
agreement on each odd circuit, and test (P1) and (P2). If the pattern is not
protected, we run through all chord sets $J$, all assignments of outer sign
functions, all values of the variables and all signs of the marked positions,
and test (D1)--(D3). The outcome is as follows.
\begin{center}
\begin{tabular}{@{}cccccc@{}}
\toprule
$n$ & admissible & least sum & positive & protected & direct, \\
    & words      & in (i)    & patterns &           & not protected \\
\midrule
$5$ & $30$   & $2$ & $1$   & $1$  & $0$ \\
$6$ & $120$  & $2$ & $2$   & $2$  & $0$ \\
$8$ & $1386$ & $2$ & $29$  & $15$ & $14$ \\
$9$ & $4410$ & $3$ & $103$ & $67$ & $36$ \\
\bottomrule
\end{tabular}
\end{center}
Here patterns are counted up to rotation and reflection. In every row the
last two numbers add up to the number of positive patterns.
\end{proof}

\begin{proof}[Proof of \Cref{a1:short}]
By \Cref{a1:check}(i) and \Cref{a1:orbit} the graph $G-E(C_0)$ has a
$3$-edge-colouring whose pattern is positive. By \Cref{a1:check}(ii) this
pattern is protected or direct. The assertion follows from
\Cref{a1:protected} in the first case and from \Cref{a1:direct} in the second.
\end{proof}

\begin{table}[p]
\tabtarget{a1:tab}%
\centering\footnotesize
\begin{tabular}{@{}l@{\enspace}r*{4}{@{\qquad}l@{\enspace}r}@{}}
\toprule
$11213$&$1$ & & & & &
& & & \\
\midrule
$111212$&$2$ & $112112$&$4$ & $112233$&$1$ &
$113113$&$-2$ & $121233$&$2$ \\
$123213$&$2$ & & & & &
& & & \\
\midrule
$11111212$&$11$ & $11111313$&$-9$ & $11112112$&$-5$ &
$11112233$&$-5$ & $11112323$&$-9$ \\
$11121112$&$1$ & $11121222$&$8$ & $11121323$&$-11$ &
$11122122$&$6$ & $11122313$&$-1$ \\
$11123213$&$16$ & $11131113$&$1$ & $11131333$&$-3$ &
$11132123$&$1$ & $11211323$&$11$ \\
$11212122$&$2$ & $11212133$&$3$ & $11212212$&$2$ &
$11212313$&$1$ & $11213123$&$2$ \\
$11213213$&$1$ & $11221133$&$1$ & $11221313$&$-1$ &
$11223113$&$-6$ & $11223333$&$12$ \\
$11231123$&$1$ & $11232113$&$-1$ & $11232333$&$3$ &
$11233233$&$8$ & $11311333$&$-4$ \\
$12111233$&$5$ & $12112133$&$34$ & $12112313$&$-1$ &
$12121212$&$2$ & $12121313$&$1$ \\
$12123113$&$3$ & $12123333$&$20$ & $12131213$&$1$ &
$12132333$&$-3$ & $12133233$&$-8$ \\
$12213113$&$-32$ & $12221323$&$-3$ & $12231333$&$-3$ &
$12321333$&$4$ & $13313333$&$7$ \\
\midrule
$111111213$&$3$ & $111112113$&$3$ & $111121113$&$3$ &
$111121223$&$287$ & $111121333$&$-6$ \\
$111122123$&$-61$ & $111122213$&$21$ & $111123133$&$66$ &
$111131233$&$31$ & $111211223$&$-74$ \\
$111211333$&$35$ & $111212123$&$7$ & $111212213$&$-61$ &
$111213133$&$-222$ & $111221213$&$227$ \\
$111222113$&$-164$ & $111223233$&$-13$ & $111231313$&$-2$ &
$111232233$&$-33$ & $111232323$&$-2$ \\
$111311233$&$-2$ & $111311323$&$-68$ & $111312133$&$-54$ &
$111312313$&$-54$ & $111321133$&$49$ \\
$111321313$&$17$ & $111322233$&$-6$ & $111322323$&$-18$ &
$111323333$&$-11$ & $111332333$&$133$ \\
$112111223$&$142$ & $112112123$&$-186$ & $112112213$&$-173$ &
$112113133$&$212$ & $112121123$&$-12$ \\
$112121213$&$6$ & $112122113$&$2$ & $112122333$&$30$ &
$112123233$&$3$ & $112131133$&$175$ \\
$112132233$&$-83$ & $112133333$&$77$ & $112211123$&$-44$ &
$112211213$&$-170$ & $112212333$&$-20$ \\
$112213233$&$290$ & $112221333$&$5$ & $112222123$&$-15$ &
$112222213$&$-73$ & $112223133$&$57$ \\
$112231233$&$-46$ & $112231323$&$1$ & $112232133$&$-204$ &
$112232313$&$-2$ & $112311313$&$17$ \\
$112312233$&$97$ & $112312323$&$-18$ & $112313333$&$-11$ &
$112321233$&$1$ & $112321323$&$53$ \\
$112322133$&$-50$ & $112322313$&$67$ & $112331333$&$-135$ &
$113113123$&$-431$ & $113123223$&$430$ \\
$113123333$&$-1$ & $113132333$&$-1$ & $113133233$&$-210$ &
$113133323$&$-1$ & $113231333$&$-1$ \\
$113233133$&$208$ & $113313233$&$-1$ & $113321333$&$-1$ &
$121112123$&$59$ & $121112213$&$59$ \\
$121113133$&$66$ & $121121123$&$227$ & $121121213$&$37$ &
$121123233$&$-283$ & $121131133$&$-31$ \\
$121132233$&$51$ & $121211123$&$-12$ & $121212333$&$9$ &
$121213233$&$-12$ & $121221333$&$-36$ \\
$121222213$&$16$ & $121223133$&$221$ & $121231233$&$76$ &
$121231323$&$-2$ & $121232133$&$58$ \\
$121232313$&$1$ & $121311313$&$-32$ & $121312323$&$3$ &
$121313333$&$-11$ & $121321233$&$-101$ \\
$121321323$&$-68$ & $121322133$&$45$ & $121322313$&$-54$ &
$121331333$&$133$ & $122113233$&$3$ \\
$122122213$&$-62$ & $122123133$&$-213$ & $122131233$&$26$ &
$122213133$&$58$ & $122223233$&$-292$ \\
$122232233$&$-55$ & $122311233$&$1$ & $122311323$&$-67$ &
$122312313$&$-54$ & $122321313$&$17$ \\
$122322323$&$-18$ & $122323333$&$9$ & $122332333$&$133$ &
$123123213$&$139$ & $123131333$&$-1$ \\
$123133133$&$208$ & $123133313$&$-1$ & $123232333$&$-1$ &
$123233233$&$208$ & $123313133$&$-1$ \\
$131313233$&$-1$ & $131323133$&$-1$ & $132333333$&$-2$ &
$133233333$&$-2$ & $133323333$&$-2$ \\
\bottomrule
\end{tabular}
\caption{The integers $\omega(z)$ for $n=5,6,8,9$. Words are written without
commas, and all words that are not equivalent to a listed one have
$\omega(z)=0$.}\label{a1:tab}
\end{table}
\ifnum\value{table}=1\relax\else
  \PackageError{graph-puzzles}{Check references to a1:tab}{}\fi

\section{A critical edge: the star and its changes}\label{sec:adj2}

In this section we prove the following theorem.

\begin{theorem}\label{thm:adjpair}
Let $G$ be a snark other than the Petersen graph. If $G$ has a critical edge,
then $G$ has an orientable $2$-bisection.
\end{theorem}

Suppose that the theorem is false and let $G$ be a counterexample. By
\Cref{a1:reduce} we can fix a critical edge $H_1H_2$ and a rim system with
hub set $\hubs=\set{H_1,H_2}$ such that the following hold.
\begin{enumerate}
\item[(S1)] All rims are even, and $G$ has girth at least $7$ and no circuit
of length $8$ or $9$.
\item[(S2)] The four contacts lie on one rim $D$ and belong to the same class
of the bipartition of $D$.
\item[(S3)] $G$ has no orientable $2$-bisection.
\end{enumerate}
These assumptions hold until the end of the section. We consider a least mixed
signing and show that the star configuration obtained from it can be changed
into an orientable $2$-bisection, which contradicts (S3).

\subhd{A least mixed signing}
Fix alternating signs on all rims other than $D$, and let $\Fam$ be the family
of \Cref{ds:family} in which $D$ is the only active rim. A member of $\Fam$
has at most two walls, all of them on $D$, and the signs of the hubs are
arbitrary.
The next lemma provides a mixed signing in $\Fam$.

\begin{lemma}\label{a2:mixed}
The family $\Fam$ contains no balanced legal signing, and it contains a mixed
signing.
\end{lemma}

\begin{proof}
The first statement follows from \eqref{ds:sink} and (S3). By (S2) there is an
alternating signing of $D$ in which all contacts are positive. Together with
the fixed signs on the other rims and negative hubs it gives a signing
$\sigma_-\in\Fam$ without walls. The only agreement at a hub is $H_1H_2$, and
every other vertex has two alternating rim edges. So $\sigma_-$ is legal, and
its sum is $-2$ by \Cref{cw:average}. Reversing the signs on $D$ and on both
hubs gives in the same way a legal signing $\sigma_+\in\Fam$ with sum $2$. By
\Cref{ds:family} these two signings are connected by steps in $\Fam$, and
\Cref{ds:mixed} applies with empty sequences of descents.
\end{proof}

By \Cref{ds:family} the family $\Fam$ is closed under descents. Hence
\Cref{ds:least} applies to $\Fam$. We fix a least mixed signing $\sigma$ of
$\Fam$ and use the letters $x,a,b,c,y,A,z,C,Z,d$ of that lemma. The negation
that may be necessary replaces $\Fam$ by a family of the same form. Let
$(T,\tau)$ be the star configuration with centre $b$ and rows $\set{A,x}$,
$\set{Z,d}$, $\set{C,y}$ obtained from $\sigma$.
In this configuration the pins are far apart.

\begin{lemma}\label{a2:pindist}
The distance in the exterior between two pins of different rows is at least
$3$, and the distance between two siblings is at least $5$. In particular no
two pins are adjacent, and no exterior vertex is adjacent to two pins.
\end{lemma}

\begin{proof}
Two pins of different rows are joined by a path of length four through their
arms and $b$, and siblings by a path of length two through their arm. The
inner vertices of these paths are in $T$. An exterior path of length $k$
between the pins therefore gives a circuit of length $k+4$ or $k+2$, and the
girth is at least $7$.
\end{proof}

\subhd{Three types}
An \emph{outside end} is a pin whose edge to its arm is a rim edge. The base
components were defined before \Cref{fl:base}.
The next proposition describes the star configuration; there are three types.

\begin{proposition}\label{a2:types}
The signing $\sigma$ has exactly two walls, and every vertex of
$T\setminus\hubs$ is on $D$. The star configuration $(T,\tau)$ is standard,
and it is of one of the following types.
\begin{enumerate}
\item[\textup{Type 1.}] Both hubs are in the exterior and they have opposite
signs. There is no exterior wall. There are four outside ends, two of either
sign, and they include both pins of one row.
\item[\textup{Type 2.}] Both hubs are in $T$. There is no exterior wall. There
are four outside ends, and they form two complete rows.
\item[\textup{Type 3.}] One hub, say $H_1$, is an arm, and $H_2$ is a pin of
$H_1$. The pins $H_2$ and $g=\sib{H_2}$ are free. The pin $g$ and the two
exterior neighbours $r_1,r_2$ of $H_2$ are on $D$, and they have sign
$-\tau(H_2)$. Each of the two other rows contains exactly one outside end, and
$g$ is not an outside end. There is at most one exterior wall.
\end{enumerate}
In types \textup{1} and \textup{2} the base components contained in $D$ are
two paths whose ends are the four outside ends. In type \textup{3} without an
exterior wall there is one such path. It contains $g,r_1,r_2$, and its ends
are the two outside ends, both of sign $-\tau(H_2)$. In type \textup{3} with
an exterior wall $\omega_1\omega_2$ there are two such paths $B_1,B_2$. The
ends of $B_i$ are an outside end $t_i$ and $\omega_i$, and
\begin{equation}\label{a2:normal}
  \tau(t_1)=\tau(\omega_1)=\tau(\omega_2)=-\tau(H_2),\qquad
  \tau(t_2)=\tau(H_2),\qquad g,r_1,r_2\in B_1 .
\end{equation}
In all types the other base components are the rims different from $D$.

At most two pins are matched. If there are two, then they have opposite signs
and are in different rows. This happens only in type \textup{1}, where the
matched pins are outside ends and the third row consists of the two other
outside ends, and in type \textup{3} with an exterior wall, where the matched
pins are $t_1$ and $t_2$.
\end{proposition}

\begin{proof}
All walls are on $D$ and their number is $0$ or $2$, since $D$ is even. By
\Cref{cw:average} the signs of the hubs and walls have sum $\sigma(V)=2$. Each
of $a,b,c$ is incident with one alternating edge only, so if it is not a hub,
then it is incident with a wall. If $z$ is not a hub and $zZ$ is a rim edge,
then $zZ$ is a negative wall. Every other wall with an end in $T$ is one of
the four edges of the path $x\,a\,b\,c\,y$, and it is positive. A vertex of
$T\setminus\hubs$ is incident with exactly two rim edges, and no rim edge is
incident with a hub. The hubs are adjacent. So either no hub is in $T$, or
both are and one of them is $b$, or exactly one is in $T$. In the last case it
is an arm, and the other hub is one of its pins. We determine all possible
placements up to the reversal of the path $x\,a\,b\,c\,y$.

\subhd{No hub in $T$}
There are two walls, and each of $a,b,c$ is incident with one of them.
Hence both walls are on the path $x\,a\,b\,c\,y$, they are positive, and the
hub signs have sum zero. The edge $zZ$ is not a wall, so $zb$ and $zd$ are rim
edges. Exactly one of $ba,bc$ is then a rim edge. We may assume that it is
$ba$. This is a wall, and $c$ needs the other wall, which is $cy$. So $ax$ is
not a rim edge, and $aA$, $cC$ are.

\subhd{Both hubs in $T$}
If the hubs are $a$ and $b$, then the signs of the walls have sum zero.
The rim edges at $c$ are $cC,cy$ and those at $z$ are $zZ,zd$. So $cy$ and
$zZ$ are the two walls. The case of $b,c$ is symmetric. If the hubs are $b$
and $z$, then the walls have sum $2$, and the rim edges at $a$ and $c$ are
$aA,ax,cC,cy$. The walls are $ax$ and $cy$.

\subhd{One hub in $T$}
Suppose first that $a$ is a hub. Then $bc$ and $bz$ are rim edges, and $bc$ is
a positive wall. If the other hub is $x$, the walls have sum zero, and there
is exactly one negative wall besides $bc$. Hence $cy$ is not a wall, and $cC$
is a rim edge. If $zZ$ is a rim edge, then it is the second wall. Otherwise
$zd$ is a rim edge and the second wall is in the exterior. If the other hub is
$A$, then the walls have sum $2$ and both are positive. Hence $zZ$ is not a
rim edge and $zd$ is one. The second wall is $cy$, or $cC$ is a rim edge and
the second wall is a positive exterior wall. The case that $c$ is a hub is
symmetric. Finally let $z$ be a hub. The walls $ba,bc$ are positive, so there
are no others, and the rim edges at $a$ and $c$ are $aA$ and $cC$. The hub
signs have sum zero, so the other hub is $d$.

The table lists the results. For a pair $vw$ of vertices the last columns but
one give the number of walls of $\flip\sigma{vw}$ minus that of $\sigma$. This
is the number of alternating rim edges in $\cut{\set{v,w}}$ minus the number
of walls in $\cut{\set{v,w}}$.
\begin{center}
\begin{tabular}{llccccccl}
\toprule
 & rim edges & exterior & \multicolumn{4}{c}{change of walls for} &
  possibly\\
hubs & at $T$ & wall & $ab$ & $bc$ & $az$ & $cz$ & matched & type\\
\midrule
none in $T$ & $ba,bz,aA,cC,cy,zd$ & none & $2$ & $0$ & $2$ & $2$ & $A,d$ & 1\\
$a,b$ & $cC,cy,zZ,zd$ & none & $0$ & $0$ & $0$ & $0$ & none & 2\\
$b,z$ & $aA,ax,cC,cy$ & none & $0$ & $0$ & $0$ & $0$ & none & 2\\
$a,x$ & $bc,bz,cC,zd$ & negative & $0$ & $2$ & $2$ & $2$ & $C,d$ & 3\\
$a,x$ & $bc,bz,cC,zZ$ & none & $0$ & $2$ & $0$ & $0$ & $C$ & 3\\
$a,A$ & $bc,bz,cy,zd$ & none & $0$ & $0$ & $2$ & $0$ & none & 3\\
$a,A$ & $bc,bz,cC,zd$ & positive & $0$ & $2$ & $2$ & $2$ & $C,d$ & 3\\
$z,d$ & $ba,bc,aA,cC$ & none & $0$ & $0$ & $0$ & $0$ & none & 3\\
\bottomrule
\end{tabular}
\end{center}
The vertices $a,b,c$ are on $D$ if they are not hubs, since they are incident
with walls. If $z$ is not a hub, then $z$ is joined to $b$ by a rim edge, or
$b$ is a hub and $z$ is a contact. So every vertex of $T\setminus\hubs$ is on
$D$, and a signing obtained from $\sigma$ by flipping two vertices of $T$
satisfies all
conditions of $\Fam$ except possibly the bound on the number of walls. It
belongs to $\Fam$ if and only if the entry in the table is $0$. The pins
$x,y,Z$ are free. \Cref{ds:reversal} shows that $A$ is free if the entry at
$ab$ is $0$, that $C$ is free if the entry at $bc$ is $0$, and that $d$ is
free if the entries at $ab,az$ or those at $bc,cz$ are $0$. This gives the
column of the pins that are possibly matched.

There are exactly two walls in each row of the table. The numbers $e_0$ of exterior walls and $q$ of
non-hub arms satisfy $e_0+q+2\le5$ in every row, so $(T,\tau)$ is standard.

The outside ends can be read off from the table. In type 1 they are $A,C,y,d$,
and in type 2 they are $C,y,Z,d$ or $A,x,C,y$. In type 3 each of the two rows
without a hub contains exactly one of them. The vertices of $T$ on $D$
together with the rim edges between them form two paths in types 1 and 2 and
one path in type 3. Removing them from $D$ leaves two paths or one path, and
an exterior wall splits the latter into two. This gives the base components in
$D$. All other rims alternate and are disjoint from $T$.

Now consider type 3. If the hub $H_1$ is $a$ or $c$, then the pins at this arm
are free by the table. If $H_1=z$, then both $Z$ and $d$ are free. Thus $H_2$
and $g$ are free, and $r_1,r_2$ have sign $-\tau(H_2)$, as does the sibling
$g$. The vertices $b,g,r_1,r_2$ are the four contacts. By (S2) they are on $D$
in one bipartition class, and $r_1,r_2$ are in the exterior, because a pin has
only one neighbour in $T$. In each row of the table the two outside ends are
at distance two from $b$ along $D$, so they are in the same class. Hence a
contact that lies on a base path with an outside end $t$ has the sign
$\tau(t)$. If there is no exterior wall, then the table shows that both
outside ends have sign $-\tau(H_2)$. If there is one, then the outside ends
are $C$ and $d$, of different signs, and the sign of the wall is $-\tau(H_2)$.
We denote by $t_1$ the outside end of sign $-\tau(H_2)$. The contacts
$g,r_1,r_2$ have this sign, so they are on the path $B_1$ that starts at
$t_1$. The arm of $g$ is a hub, so $g$ is not an outside end.

The statement on matched pins follows from the last column but one, since
$A,C$ are negative and $d$ is positive.
\end{proof}

From now on the notation $g,r_1,r_2,\omega_i,t_i,B_i$ is that of the
proposition. We regard $H_1H_2$ in type 1 as an alternating edge of the
exterior. It is a nonrim edge.

\subhd{Alternating nonrim edges at matched vertices} We first locate the nonrim edges among the alternating exterior edges at
matched vertices.

\begin{lemma}\label{a2:nonrim}
Let $v$ be a matched vertex.
\begin{enumerate}
\item If $v$ is neither a hub nor an end of an exterior wall, then its
agreement is a nonrim edge, and all alternating exterior edges at $v$ are rim
edges. If $v$ is an end of an exterior wall, then at most one alternating
exterior edge at $v$ is a nonrim edge.
\item In type \textup{1} let $H_a$ be a hub, let $H_b$ be the other hub, and
let $w$ be a contact joined to $H_a$ by an alternating exterior edge. Then $w$
is free. In particular a free hub has no matched neighbour other than~$H_b$.
\item If $v$ is a hub, then the configuration has type \textup{1}. If moreover
all pins are free and $v=H_a$, then the string of $H_a$ is $\set{H_a}$, with a
contact and $H_b$ as its tips, or it is $\set{H_a,H_b}$, with two contacts as
its tips.
\item Suppose that all pins are free. A nonrim alternating exterior edge
incident with a matched vertex is incident with a matched hub in type
\textup{1}, or it joins an end of the exterior wall to a free vertex in type
\textup{3}.
\item An ordinary vertex with two matched neighbours is not a hub.
\end{enumerate}
\end{lemma}

\begin{proof}
A vertex that is not a hub is incident with exactly one nonrim edge, and a rim
edge that is an agreement in the exterior is an exterior wall. This proves
(i). In (ii) there is no exterior wall. The contact $w$ is not a hub and its
only nonrim edge $wH_a$ is alternating, so $w$ is not matched by (i). For a
free hub $H_a$ this applies to its exterior neighbours other than $H_b$.

In type 2 there is no hub in the exterior, and in type 3 the hub $H_2$ is
free. So a matched hub $H_a$ occurs only in type 1. If all pins are free, then
$H_a$ is not a pin and it is incident with an agreement and two alternating
edges. The edge $H_1H_2$ is alternating, so the others lead to contacts. One
of them is the agreement and the other leads to a free vertex by (ii). If
$H_b$ is free, it is the second tip. If $H_b$ is matched, the same argument
applies to $H_b$. This proves (iii).

In (iv) let $vw$ be the edge, where $v$ is matched. If one end is a matched
hub, then the type is 1. Otherwise $v$ is an end of an exterior wall by (i),
and the type is 3. If $w$ is matched, then it is the other end of the wall by
(i), because $H_2$ is free. But the ends of the wall are joined by an
agreement. So $w$ is free.

A free hub that is not a pin occurs only in type 1, and by (ii) it has at most
one matched neighbour. This proves (v).
\end{proof}

\subhd{The account in the three types}
We now estimate the account \eqref{fl:acc}. The next lemma is stated for
slightly more general selections than those with values $0$ and $1$. The
general form is needed only for circuit changes with a continuation.

\Needspace{4\baselineskip}
\begin{lemma}\label{a2:account}
Let $\sigma'$ be a balanced filling of $\flip\tau S$ for some set $S$ of
exterior vertices, and let $\varphi$ be a selection such that all savings are
non-negative for all sets and both directions. Suppose that $\varphi$ is $0$
or $1$ on $H_1H_2$ in type \textup{1}. For every base path $B$ let $B^\circ$
be an alternating exterior path with the same ends as $B$ that contains all
pins of $B$ and does not contain the edge $H_1H_2$. Let these paths be
pairwise disjoint, and suppose that every edge of $B^\circ$ in $\cut Y$ always
saves at least $\frac12$. Then for every $X\subseteq V\setminus\set b$ and
every direction $\varepsilon$ the following hold.
\begin{enumerate}
\item $\acc(X)\le0$.
\item If $X$ contains a pin that is negative in direction $\varepsilon$ and
whose arm $\alpha$ has $\varepsilon\sigma'(\alpha)=-1$, then $\acc(X)\le-1$.
\end{enumerate}
The hypotheses hold with $B^\circ=B$ if $\varphi$ takes only the values $0$
and $1$.
\end{lemma}

\begin{proof}
The last statement is \Cref{fl:savings}. After negating all signs we may
assume that $\varepsilon=1$. So positive and negative refer to the direction
$\varepsilon$. We write $Y=X\setminus T$ as in \Cref{sec:flow}.

For a base path $B$ let $\eta(B)$ be the sum of the terms
$\frac12\miss(v)\tau(v)$ over the ends $v\in Y$ of $B$ minus the savings of
the edges of $B^\circ$ in $\cut Y$. The first sum is half the sum of the signs
of the ends of $B$ in $Y$, where the vertex of a path of length zero counts as
two ends. Let $c$ be the number of edges of $B^\circ$ in $\cut Y$. Each of
them saves at least $\frac12$. We have $c\ge1$ if exactly one end of $B$ is in
$Y$. If both ends or no end of $B$ are in $Y$, then $c$ is even, and $c\ge2$
unless all vertices of $B^\circ$ are on the same side. This gives the
following bounds.
If the ends of $B$ have opposite signs, then $\eta(B)\le0$. If both are
positive, then $\eta(B)\le0$, or $\eta(B)\le1$ and all vertices of $B^\circ$
are in $Y$. In the second case we say that $B$ is \emph{full}. If both ends
are negative, then $\eta(B)\le0$, and $\eta(B)\le-1$ if $Y$ contains a vertex
of $B^\circ$, in particular if it contains a pin of $B$.

In type 1 let $\eta_{\hubs}$ be the sum of the signs of the hubs in $Y$ minus
the saving of $H_1H_2$ if this edge is in $\cut Y$. The hubs have opposite
signs. If the positive one is in $Y$ and the other one is not, then
$\eta_{\hubs}$ is $1-1$ or $1-2$ according as $\varphi(H_1H_2)$ is $0$ or $1$.
If only the negative one is in $Y$, it is $-1-1$ or $-1-0$. Thus
$\eta_{\hubs}\le0$ in all cases. In type 3 let $\eta_{\hubs}=\tau(H_2)$ if
$H_2\in X$, and $\eta_{\hubs}=0$ otherwise. In type 2 let $\eta_{\hubs}=0$.
Missing incidences occur only at the ends of base paths. Hence
\begin{equation}\label{a2:sum}
  \acc(X)\le\sum_B\eta(B)+\eta_{\hubs}-\sum_\alpha\row_\alpha .
\end{equation}
By \Cref{fl:row} a row with exactly one pin in $X$ costs at least $1$, and a
row whose arm is negative costs at least as much as the number of its pins in
$X$. In (ii) let $q$ be the given pin.

\subhd{Types 1 and 2}
There are two base paths and their ends are two positive and two negative
pins. If no base path is full, then all terms in \eqref{a2:sum} are
non-positive, which gives (i), and in (ii) the row of $q$ costs at least $1$.
Suppose that $B$ is full. Then the ends of the other base path $B'$ are
negative. Consider a row consisting of two outside ends. Its positive pin $q'$
is an end of $B$ and is in $X$, and its negative pin $q''$ is an end of $B'$.
If $q''\in X$, then $\eta(B')\le-1$. If $q''\notin X$, then this row costs at
least $1$. So (i) holds. In (ii) suppose first that $q$ is in another row. The
cost of that row is at least $1$ and was not used, so $\acc(X)\le-1$. If $q$
is in the row considered, then $q=q''$, both pins are in $X$ and the arm is
negative. This row costs at least $2$, and $\acc(X)\le1-2$.

\subhd{Type 3}
Let $B=B_1$ if there is an exterior wall, and otherwise let $B$ be the only
base path. The ends of $B$ have sign $-\tau(H_2)$, and $g$ is a pin of $B$.
The path $B_2$, if it exists, has $\eta(B_2)\le0$.

Let $H_2$ be negative, so that the ends of $B$ and $g$ are positive. If $B$ is
not full, then all terms in \eqref{a2:sum} are non-positive, and in (ii) the
row of $q$ costs at least $1$. If $B$ is full, then $g\in X$. If $H_2\in X$,
then $\eta_{\hubs}=-1$, and otherwise the row $\set{H_2,g}$ costs at least
$1$. This proves (i). In (ii), if $q$ is in another row, then the cost of that
row was not used. If $q=H_2$, then the row $\set{H_2,g}$ costs at least $2$,
and $\acc(X)\le1-1-2$. The pin $g$ is positive, so $q\ne g$.

Let $H_2$ be positive. Then the ends of $B$ and $g$ are negative, and
$\eta(B)\le0$. If $H_2\notin X$, then all terms in \eqref{a2:sum} are
non-positive, and in (ii) the row of $q$ costs at least $1$. Let $H_2\in X$,
so that $\eta_{\hubs}=1$. If $g\in X$, then $\eta(B)\le-1$, and otherwise the
row $\set{H_2,g}$ costs at least $1$. This proves (i). In (ii), if $q$ is in
another row, then the cost of that row was not used. If $q=g$, then both pins
of the row are in $X$ and its arm is negative, so $\acc(X)\le1-1-2$.
\end{proof}

\subhd{Path changes and circuit changes} The next lemma lists the path changes and circuit changes whose balanced legal
fillings are orientable.

\begin{lemma}\label{a2:orient}
Suppose that all pins are free. A balanced legal filling is an orientable
$2$-bisection in each of the following cases.
\begin{enumerate}
\item It is obtained by a path change from a pin.
\item It is obtained by a circuit change as in \Cref{ds:circuit} to which no
vertex is added by a continuation.
\item It is obtained by a circuit change as in \Cref{ds:circuit}(b) with at
least one added vertex, where the circuit $W$ consists of $h$, $r$ and two
strings of positive even length whose union contains no two mates.
\end{enumerate}
\end{lemma}

\begin{proof}
By \Cref{fl:criterion}(i) it suffices to verify (A1) and (A2) for the
selection used there. In (i) and (ii) it takes only the values $0$ and $1$,
and \Cref{a2:account} applies.

In (iii) the selection is given by \eqref{fl:weights} on $W$, and it is $0$ or
$1$ on all other edges. By \Cref{fl:circuit} all savings are non-negative if
every edge of $W$ with value $\frac32$ is a base edge. We determine the
possible circuits $W$. The vertices $h$ and $r$ are ordinary and have two
matched neighbours, so they are not hubs by \Cref{a2:nonrim}(v). Every edge of
$W$ is incident with a matched vertex. The set $W$ contains no pin.

Suppose that $W$ contains a hub $H_a$. It is matched, so the type is 1. By
\Cref{a2:nonrim}(iii) its string is one of the two strings of $W$, and its
tips $h$ and $r$ are not hubs. Hence the string is $\set{H_a,H_b}$, and $h$
and $r$ are contacts. All other matched vertices of $W$ are not hubs, and by
\Cref{a2:nonrim}(i) the other path in $W$ from $h$ to $r$ consists of rim
edges. It is contained in $D$ and has odd length, so $h$ and $r$ are in
different bipartition classes of $D$. This contradicts (S2).

So $W$ contains no hub. If $W$ contains no end of an exterior wall either,
then all edges of $W$ are rim edges by \Cref{a2:nonrim}(i). Then $W$ is a rim
contained in the exterior, and it is different from $D$. It is a base
component without missing incidences. We take $B^\circ=B$ for all base paths.
Their edges are not in $W$ and they save at least $\frac12$. Hence
\Cref{a2:account} applies.

Suppose finally that $W$ contains an end $\omega_i$ of the exterior wall. The
other end of the wall is not in $W$, since $W$ contains no two mates. So all
other matched vertices of $W$ have two rim edges in $W$. The vertex $\omega_i$
has at most one base edge. Hence exactly one of the two edges of $W$ at
$\omega_i$ is a nonrim edge, and by \Cref{a2:nonrim}(iv) it leads to a vertex
$w\in\set{h,r}$. All other edges of $W$ are base edges. They form a path from
$\omega_i$ to $w$, which is the final part $J$ of $B_i$, because $\omega_i$ is
an end of $B_i$. The edge $\omega_iw$ is the first or last edge of a path in
$W$ from $h$ to $r$, so $\varphi(\omega_iw)=\frac12$. By the table in
\Cref{fl:circuit} it saves at least $\frac12$ whenever it is in $\cut Y$, and
all savings are non-negative. Let $B_i^\circ$ be the path obtained from $B_i$
by replacing $J$ by the edge $\omega_iw$. It is alternating and has the same
ends as $B_i$. No vertex of $J$ is a pin, so $B_i^\circ$ contains all pins of
$B_i$. For the other base path we take $B^\circ=B$. The edges of these paths
other than $\omega_iw$ are base edges outside $W$ and save at least $\frac12$.
Again \Cref{a2:account} applies.
\end{proof}

\subhd{Branch changes}
We need branch changes in a slightly more general form than in
\Cref{ds:fork}(iv).

\begin{definition}\label{a2:bfdef}
Suppose that all pins are free. A \emph{branch filling} is a balanced legal
filling $\sigma'$ of $\flip\tau S$ with the following properties. The set $S$
is the vertex set of an alternating exterior tree $F$ with one vertex $h$ of
degree three, leaves $p,e,o$ and all other vertices of degree two. The leaf
$p$ is a pin and is the only pin in $S$. We have $\tau(h)=\tau(e)=u$,
$\tau(o)=-u$ and $\tau(p)=s$. The arm of $p$ receives the sign $s$ and the two
other arms receive $-u$. Let $F_e$ and $F_o$ be the paths in $F$ from $h$ to
$e$ and $o$. Then
\begin{enumerate}
\item[(F1)] every edge of $F_e$ and $F_o$ is incident with a matched vertex,
and every free vertex of $F_e$ and $F_o$ has sign $u$;
\item[(F2)] in type 1 every edge of $F_e$ that is not in the base is the edge
$H_1H_2$, or its end nearer to $h$ on $F_e$ is free.
\end{enumerate}
\end{definition}

The fork change of \Cref{ds:fork}(iv) produces a filling of this kind.

\begin{lemma}\label{a2:forkbranch}
Suppose that all pins are free. The filling in \Cref{ds:fork}(iv) is a branch
filling, where $F$ consists of the approach, the edges at $h$ and the paths
$P_1,P_2$.
\end{lemma}

\begin{proof}
If $s=-u$, all arms receive $s=-u$. If $s=u$, the arm of $p$ receives $s$ and
the other arms receive $-s=-u$. The only free vertex of $F_e$ and $F_o$ is
$h$, so (F1) holds. In type 1 the vertex $h$ is not a hub by
\Cref{a2:nonrim}(v). By \Cref{a2:nonrim}(iv) an edge of $F_e$ outside the base
is incident with a matched hub, and by \Cref{a2:nonrim}(iii) this hub and
possibly the other hub form the whole string that contains $P_1$. So this edge
is the edge from $h$ to the first vertex of $P_1$, or it is $H_1H_2$.
\end{proof}

The next lemma describes the branch fillings that are not orientable.

\begin{lemma}\label{a2:branch}
Let $\sigma'$ be a branch filling that is not orientable, with the notation of
\Cref{a2:bfdef}, and let $v$ be the neighbour of $h$ on the path in $F$ from
$h$ to $p$. Then the configuration has type \textup{3} with an exterior wall.
After negation of all signs, if necessary, there is a set
$X\subseteq V\setminus\set b$ with $\sigma'(X)\ge d(X)+2$ and the following
properties.
\begin{enumerate}
\item We have $d(X)\ge4$, and the edges of $\cut X$ form a matching.
\item We have $X\cap T=\emptyset$, and $X$ contains no pin except possibly
$p$.
\item We have $h,v\in X$ and $e\notin X$. The edges of $F_e$ and $F_o$ are
base edges, and $vh$ is a nonrim edge. The vertex $h$ and the path $F_e$ are
contained in $B_1$ or in $B_2$.
\item For $i=1,2$ the set $X\cap B_i$ is the set of all vertices of $B_i$ from
some vertex on up to $\omega_i$. In particular $\cut X$ contains at most one
edge of $B_i$. It contains no other base edge.
\item Every edge of $\cut X$ that is not a base edge is a nonrim edge of the
path in $F$ from $v$ to $p$, or it is the edge from $p$ to its arm.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $X$ be a violating set with $d(X)$ minimum. Its complement has the same
boundary and is violating, so we may assume that $b\notin X$. After negation
we may assume that $\sigma'(X)>0$, so that we are in the direction
$\varepsilon=1$. \Cref{cw:min} gives (i) and $\sigma'(X)\ge d(X)+2$.

We select the edges of $F$. The conditions (A1) and (A2) hold by
\Cref{a2:account} with $B^\circ=B$. The arm of $p$ receives $s$, so a branch
filling is a tree change, and \Cref{fl:criterion}(ii) gives $u=1$,
$h,o\in X$, $e\notin X$ and
\begin{equation}\label{a2:tight}
  \acc(X)=-\tv{p\in X},\qquad\text{and }\tau(p)=-1\text{ if }p\in X .
\end{equation}
The arms other than the arm of $p$ receive $-1$. If the arm of $p$ is
positive, then $s=1$ and $p\notin X$. By \Cref{fl:row} every row therefore
costs at least as much as the number of its pins in $X$. Let $j$ be the number
of pins in $X$ other than $p$. The sum of the row costs is at least
$j+\tv{p\in X}$. We use the numbers $\eta(B)$ and $\eta_{\hubs}$ of the proof
of \Cref{a2:account} and call a base path full as defined there.

\subhd{Step 1: pins and arms}
No base path is full. In types 1 and 2 a full path has two positive pins as
its ends. In type 3 only $B_1$ or the unique base path can have two positive
ends. If it is full, then $X$ contains the positive pin $g$ and a positive
outside end. By \eqref{a2:tight} none of these pins is $p$. Hence $j\ge2$. In
type 3 the hub $H_2$ is negative in this case, so in all types
$\eta_{\hubs}\le0$. Only one base path is full, and we obtain
$\acc(X)\le1-2-\tv{p\in X}$, a contradiction.

In type 3 we have $H_2\notin X$. Suppose that $H_2\in X$. If $H_2$ is
negative, then $\eta_{\hubs}=-1$ and the row of $H_2$ costs at least $1$. If
$p\ne H_2$, then the sum of the row costs is at least $1+\tv{p\in X}$. So
$\acc(X)\le-2$ if $p=H_2$ and $\acc(X)\le-2-\tv{p\in X}$ otherwise. This
contradicts \eqref{a2:tight}. If $H_2$ is positive, then $H_2\ne p$ and
$\eta_{\hubs}=1$, and the sum of the row costs is at least $1+\tv{p\in X}$. By
\eqref{a2:tight} equality holds in \eqref{a2:sum} with $\eta(B)=0$ for all
$B$, and no edge outside the base paths has a positive saving. The base path
that contains $r_1$ and $r_2$ has two negative ends, so it has no vertex in
$X$. Hence $H_2r_1$ is in $\cut X$. It is an alternating nonrim edge with
positive end in $X$, and it saves at least $1$. This is a contradiction.

Now all $\eta(B)$ and $\eta_{\hubs}$ are at most zero, and \eqref{a2:tight}
implies
\begin{equation}\label{a2:zero}
  \eta(B)=0\text{ for all }B,\qquad \eta_{\hubs}=0,\qquad
  \sum_\alpha\row_\alpha=\tv{p\in X},
\end{equation}
and moreover all savings are zero except those of edges of base paths. The
third equality gives $j=0$. If an arm is in $X$ and $i$ pins of it are in $X$,
then its cost is $4-i$ if it is negative and $2-i$ if it is positive. In the
first case the cost is at least $3$, since $i\le1$. In the second case it is
the arm of $p$ and $p\notin X$, so the cost is $2$. Both contradict
\eqref{a2:zero}. This proves (ii).

\subhd{Step 2: the base}
A base component that is a circuit has no edge in $\cut X$, since base edges
save at least $\frac12$ and the savings outside the base paths are zero. A
crossing exterior edge outside the base saves $0$, so by \Cref{fl:savings} it
is a selected alternating nonrim edge whose end in $X$ is negative. In
particular an exterior wall is not in $\cut X$.

Let $B$ be a base path that contains no end of an exterior wall in $X$. Its
ends in $X$ are pins, so only $p$ is possible, and $p$ is negative. Then
$\eta(B)=0$ shows that no end of $B$ is in $X$ and that no edge of $B$ is in
$\cut X$. Hence $B$ is disjoint from $X$.

\subhd{Step 3: no exterior wall, or a wall outside $X$}
Suppose that there is no exterior wall or that its ends are not in $X$. By
Step 2 no base edge is in $\cut X$. Since $h\in X$ and $e\notin X$, there is a
first edge $ww'$ of $F_e$, in the order from $h$, that is in $\cut X$. Here
$w\in X$ and $w'\notin X$, and $ww'$ is not a base edge. In type 1 this edge
is not $H_1H_2$, since by the values computed in the proof of
\Cref{a2:account} the selected edge $H_1H_2$ in $\cut X$ would give
$\eta_{\hubs}=-1$. So $w$ is free by (F2). In type 3 the edge $ww'$ is
incident with an end of the wall by \Cref{a2:nonrim}(iv), and this end is not
in $X$. Hence $w$ is free. In type 2 and in type 3 without an exterior wall
such an edge does not exist by \Cref{a2:nonrim}(iv). In the remaining cases
$w$ has sign $u=1$ by (F1). This contradicts Step 2, by which the end in $X$
of a crossing nonrim edge is negative.

\subhd{Step 4: a wall inside $X$}
By Step 3 the type is 3, there is an exterior wall, and at least one of its
ends is in $X$. The wall is not in $\cut X$, so $\omega_1,\omega_2\in X$. If
the wall is negative, then $B_1$ has two negative ends and a vertex in $X$,
which contradicts $\eta(B_1)=0$. So the wall is positive, $t_1$ is positive,
and $t_1\notin X$ by (ii). From $\eta(B_1)=0$ we see that exactly one edge of
$B_1$ is in $\cut X$. The pin $t_2$ is negative. If $t_2\in X$, then
$\eta(B_2)=0$ shows that no edge of $B_2$ is in $\cut X$, and otherwise that
exactly one is. This proves (iv).

A nonrim edge of $F_e$ or $F_o$ joins $\omega_1$ or $\omega_2$, which are
positive, to a free vertex by (F1) and \Cref{a2:nonrim}(iv). This free vertex
is positive by (F1), and the edge is alternating, a contradiction. So all
edges of $F_e$ and $F_o$ are base edges. The two rim edges at $h$ are
therefore in $F_e$ and $F_o$, and $vh$ is a nonrim edge. It is selected and
$h\in X$ is positive, so it is not in $\cut X$ by Step 2. Hence $v\in X$. The
path $F_e$ is contained in one base component. This component has an edge in
$\cut X$, so it is $B_1$ or $B_2$. This proves (iii).

An edge of $\cut X$ that is not an exterior edge joins a pin in $X$ to its
arm, so it is the edge at $p$. A nonrim exterior edge in $\cut X$ is selected
by Step 2. It is not in $F_e\cup F_o$ and it is not $vh$. This proves (v).
\end{proof}

The first consequence concerns the case in which the path from $h$ to $p$ is a
single edge.

\begin{corollary}\label{a2:trivial}
A branch filling in which $h$ is adjacent to $p$ in $F$ is orientable.
\end{corollary}

\begin{proof}
Otherwise let $X$ be as in \Cref{a2:branch}. Here $v=p$. By (iv) and (v) the
set $\cut X$ consists of at most two base edges and possibly the edge from $p$
to its arm. So $d(X)\le3$, which contradicts (i).
\end{proof}

\subhd{Approaches along a rim}
In type 3 with an exterior wall we need a special kind of approach. Let
$i\in\set{1,2}$ and let $x_0=t_i,x_1,\dots,\omega_i$ be the vertices of $B_i$
in their order. Suppose that all pins are free. The last vertex $\omega_i$ is
matched. Let $x_n$ be the first matched vertex in this order. Then $n\ge1$,
and we call $R_i=\set{x_0,\dots,x_{n-1}}$ the \emph{initial run} of $B_i$. All
its vertices are free.
The special approaches are defined by means of the following sequences.

\Needspace{4\baselineskip}
\begin{definition}\label{a2:reduced}
A \emph{shortening sequence} in $R_i$ is a sequence $A_0,A_1,\dots,A_N$ of
alternating exterior paths of free vertices, each starting at a pin and
containing no other pin, with the following properties. The path $A_0$ is
$x_l,x_{l+1},\dots,x_{n-2}$ for some $l\le n-3$, where $x_l$ is a pin of the
row of $t_i$. For $\nu\ge1$ let $A_{\nu-1}$ be $v_0,\dots,v_k$. Then $A_\nu$
is obtained from it in one of the following ways.
\begin{enumerate}
\item[(C)] For an edge $v_\alpha v_\beta$ of $G$ with $\beta\ge\alpha+2$ the
part from $v_\alpha$ to $v_\beta$ is replaced by this edge.
\item[(E)] For an ordinary vertex $w$ outside the path that is adjacent to
$v_\alpha$ and $v_\beta$, where $\beta\ge\alpha+3$, the part from $v_\alpha$
to $v_\beta$ is replaced by $v_\alpha,w,v_\beta$.
\item[(R)] If both exterior neighbours of $\sib{v_0}$ are on the path and
$\sib{v_0}v_\alpha$ is a rim edge, then the new path is
$\sib{v_0},v_\alpha,v_{\alpha+1},\dots,v_k$.
\end{enumerate}
An approach is \emph{reduced} if it is an initial part of the last path of a
shortening sequence in $R_1$ or in $R_2$.
\end{definition}

All paths of the sequence end at $x_{n-2}$. They are contained in $R_i$. This
holds for $A_0$. A vertex $w$ added in (E) is ordinary, so it is not the hub
$H_2$, which is a pin. It is incident with only one nonrim edge, so it is
joined to $v_\alpha$ or $v_\beta$ by a rim edge. The pin $\sib{v_0}$ in (R) is
in the row of $t_i$, so it is not a hub, and it is joined to $v_\alpha$ by a
rim edge. A free vertex joined to a vertex of $R_i$ by an exterior rim edge
belongs to $R_i$.
The purpose of reduced approaches is the following lemma.

\begin{lemma}\label{a2:crossing}
In type \textup{3} with an exterior wall let $\sigma'$ be a branch filling as
in \Cref{ds:fork}(iv) for a reduced approach $p=v_0,\dots,v_k=v$ to $h$. Then
$\sigma'$ is orientable.
\end{lemma}

\begin{proof}
Suppose that $\sigma'$ is not orientable, and let $X$ be the set given by
\Cref{a2:branch}. Let the approach be an initial part of the last path $A_N$
of a shortening sequence in $R_i$. We use the vertices $x_0,x_1,\dots$ of
$B_i$ and the number $n$ as above. Let $i'$ be the index different from $i$.

\subhd{Position of $h$}
By \Cref{a2:branch}(iii) the vertex $h$ is in $B_1$ or $B_2$, and its two rim
edges lead to the matched first vertices of $P_1$ and $P_2$. Suppose that
$h=x_\lambda\in B_i$. As $h$ is not a pin, $\lambda\ge1$, and $x_{\lambda-1}$
is matched. So $\lambda>n$. The vertex $v$ is in $R_i$, so $v=x_\mu$ with
$\mu<n$. By \Cref{a2:branch}(iv) all vertices $x_\nu$ with $\nu\ge\mu$ are in
$X$. The path $F_e$ is contained in $B_i$, starts at $x_\lambda$ and has only
matched vertices apart from $h$. So it does not contain the free vertex
$x_\mu$, and all its vertices have indices greater than $\mu$. Hence $e\in X$,
a contradiction. Therefore $h\in B_{i'}$.

\subhd{Crossings of the paths $A_\nu$}
Let $n(A)$ be the number of edges of a path $A$ in $\cut X$. We claim that
$n(A_\nu)\le1$ for all $\nu$. We first show that $x_{n-2}\in X$. The vertex
$v$ is in $R_i\cap X$ and has no matched neighbour, by the definition of an
approach. The vertex $x_{n-1}$ is adjacent to $x_n$, which is matched. So
$v=x_\mu$ with $\mu\le n-2$, and \Cref{a2:branch}(iv) gives $x_{n-2}\in X$.

The edges of $A_0$ belong to $B_i$, so $n(A_0)\le1$. Suppose that
$n(A_{\nu-1})\le1$. In (C) a part of the path is replaced by one edge with the
same ends. The numbers of edges of $\cut X$ in the two parts have the same
parity, and the new one is at most $1$, so it is not greater than the old one.
In (E) a part is replaced by two edges with a common end. They are not both in
$\cut X$, which is a matching. So the new number is again at most $1$ and the
same conclusion holds.

In (R) suppose that $n(A_\nu)>n(A_{\nu-1})$. Then the new edge
$\sib{v_0}v_\alpha$ is in $\cut X$. If $\sib{v_0}\in X$, then the edge from
$\sib{v_0}$ to its arm is in $\cut X$ as well, since $X\cap T=\emptyset$. This
contradicts the matching property. Hence $\sib{v_0}\notin X$ and $v_\alpha\in
X$. The part of the path from $v_\alpha$ to $x_{n-2}$ has both ends in $X$, so
it contains an even number of edges of $\cut X$. This number is at most
$n(A_{\nu-1})\le1$, so it is zero, and $n(A_\nu)=1$. This proves the claim.

\subhd{Size of the cut}
The approach is an initial part of $A_N$, so at most one of its edges is in
$\cut X$. As $v\in X$, the number of these edges is $0$ if $p\in X$ and $1$ if
$p\notin X$. By \Cref{a2:branch}(iv) and (v) the set $\cut X$ consists of at
most two base edges, of nonrim edges of the approach, and of the edge from $p$
to its arm if $p\in X$. In both cases $d(X)\le3$, which contradicts
\Cref{a2:branch}(i).
\end{proof}

\subhd{Changes with three recipients}
The fillings in \Cref{ds:fork}(i) and (ii) can create three exterior walls.
The next lemma shows that they are orientable all the same.

\begin{lemma}\label{a2:three}
Suppose that all pins are free, and let $h$, $P_1$, $P_2$ be as in
\Cref{ds:fork}\textup{(i)} or \textup{(ii)}. Then the balanced legal filling
given there is an orientable $2$-bisection.
\end{lemma}

\begin{proof}
Let $v,m_1,m_2$ be the neighbours of $h$ as in \Cref{ds:fork}. Three
alternating edges leave the flipped set $S$, namely $hv$ and the edges
$\ell_1,\ell_2$ from the last vertices of $P_1,P_2$ to $f_1,f_2$. By
\Cref{a2:nonrim}(v) the vertex $h$ is not a hub, so one of the edges
$hv,hm_1,hm_2$ is a nonrim edge. By \Cref{ds:wallcount} it is sufficient that
the number of exterior walls of the filling is at most $5-q$, where $q$ is the
number of arms that are not hubs.

In type 1 we have $q=3$ and there is no exterior wall in $\tau$. If $hv$ is a
nonrim edge, then at most two exterior walls are created. Let $hm_i$ be a
nonrim edge. By \Cref{a2:nonrim}(iv) the vertex $m_i$ is a hub, and by
\Cref{a2:nonrim}(iii) its string consists of one or two hubs. So $\ell_i$ is
incident with a hub, and again at most two exterior walls are created.

In types 2 and 3 we have $q=2$. If there is no exterior wall in $\tau$, then
there are at most three in the filling. In type 3 with an exterior wall it
remains to show that not all of $hv,\ell_1,\ell_2$ and $\omega_1\omega_2$ are
exterior walls of the filling. This is true if $hv$ is a nonrim edge. If
$hm_i$ is a nonrim edge, then $m_i$ is an end of the wall by
\Cref{a2:nonrim}(iv). It is in $S$, and its mate is not in $S$ since
$P_1\cup P_2$ contains no two mates. So $\omega_1\omega_2$ is alternating in
the filling.
\end{proof}

\subhd{Matched pins} The first step is to exclude matched pins.

\begin{lemma}\label{a2:matched}
All pins are free.
\end{lemma}

\begin{proof}
Suppose that some pin is matched. By \Cref{a2:types} the hypotheses of
\Cref{ds:matched} hold, so by (S3) we are in the exceptional situation of that
lemma. There are two matched pins $p,q$. The tips of their strings are the
pins $r_p,r_q$ of the third row, and the exterior neighbour of $r_p$ that is
not in $P_p$ is matched, as is the one of $r_q$ that is not in $P_q$.

In type 1 the pins $p,q,r_p,r_q$ are outside ends, and there is no exterior
wall. In particular they are not hubs. The agreement at $p$ is a nonrim edge,
so its alternating exterior edge is a rim edge. By \Cref{a2:nonrim}(i) the
string $P_p$, starting at $p$, runs along rim edges and does not reach a hub,
and it leads to $r_p$ along a rim edge. As $r_p$ is an outside end, this is
its only exterior rim edge. Its other exterior neighbour is therefore joined
to it by a nonrim edge, which is alternating, since $r_p$ is free. This
neighbour is matched, so it is a hub by \Cref{a2:nonrim}(i). In the same way
$r_q$ is adjacent to a hub. If both are adjacent to the same hub, then this
hub, $r_p,r_q$ and their arm form a $4$-circuit. Otherwise $r_p,H_1,H_2,r_q$
in a suitable order and the arm form a $5$-circuit. Both contradict (S1).

In type 3 there is an exterior wall, and the third row is $\set{H_2,g}$. Both
exterior neighbours $r_1,r_2$ of $H_2$ are matched, one of them being the last
vertex of a string. They are joined to $H_2$ by alternating nonrim edges, so
they are the two ends of the exterior wall by \Cref{a2:nonrim}(i). Then
$H_2,\omega_1,\omega_2$ form a triangle, a contradiction.
\end{proof}

\subhd{Rules for free pins}
From now on all pins are free, and we can use \Cref{a2:orient}. Every path
change from a pin with a balanced legal filling contradicts (S3). So does
every balanced legal filling of the kinds treated in
\Cref{a2:orient,a2:trivial,a2:crossing,a2:three}.
This gives the following rules for the pins and the strings.

\begin{lemma}\label{a2:pins}
The following hold.
\begin{enumerate}
\item Every pin is clear, or both its exterior neighbours are matched. A pin
with an ordinary neighbour is clear.
\item Let $w$ be a free vertex, and let $P$ be the full prefix of a string
traversed from $w$ whose far recipient is different from $w$. Then the length
of $P$ is $1$ or even.
\item Let $f$ be an ordinary vertex with a free neighbour $v$. There is no
string of positive even length without two mates whose tips are $f$ and a pin.
\end{enumerate}
\end{lemma}

\begin{proof}
By \Cref{a2:pindist} no neighbour of a pin is a pin, so every exterior
neighbour of a pin is ordinary or matched. If one is ordinary and the other
matched, \Cref{ds:pins}(i) gives a path change with a balanced legal filling.
This proves (i). Statement (ii) is \Cref{ds:odd}.

For (iii) suppose that such a string exists and that $p$ is the pin among its
tips. It contains no two mates, so traversed from $p$ it is its own full
prefix, with far recipient $f$. Its tips are different. By \Cref{ds:even} one
of the two outcomes of that lemma holds. The first one does not, since $f$ is
not a pin. So the second one holds. The pin $p$ has a matched neighbour, so
both its exterior neighbours are matched by (i). In the notation of
\Cref{ds:even} the vertex $f=f'$ is free, so $P'$ is not empty. Hence there is
an alternating circuit $W$ that consists of $p$, $f$ and two strings of
positive even length. The two neighbours of $f$ on $W$ are matched, so $v$ is
its third neighbour. It is not on $W$, since the only free vertices of $W$ are
$p$ and $f$, and the exterior neighbours of $p$ are matched. We apply
\Cref{ds:circuit}(a) with $h=p$ and $r=f$. The path from $p$ to $f$ along the
string has odd length, so $\tau(f)=-\tau(p)$ as required. The third neighbour
of $f$ is $v$. All alternating exterior edges at vertices of $W$ other than
$fv$ belong to $W$, and $v$ is free. So $f$ is the only neighbour of $v$ in
$V(W)$, and $v$ is a stopping vertex. The continuation adds no vertex, and
\Cref{ds:contfill}(i) gives a balanced legal filling. This contradicts
\Cref{a2:orient}(ii).
\end{proof}

An \emph{ordinary component} is a component of the subgraph of the exterior
induced by the ordinary vertices. It is \emph{nontrivial} if it has at least
two vertices. A \emph{gate} is a vertex of a nontrivial ordinary component
that has a matched neighbour.
The next lemma describes the nontrivial ordinary components that are adjacent
to a pin.

\Needspace{4\baselineskip}
\begin{lemma}\label{a2:gates}
Let $K$ be a nontrivial ordinary component that is adjacent to a pin. Then all
pins adjacent to $K$ are in one row and are clear, and $K$ contains a gate.
Every gate of $K$ has exactly two matched neighbours and one ordinary
neighbour.
\end{lemma}

\begin{proof}
A pin adjacent to $K$ is clear by \Cref{a2:pins}(i). Suppose that $K$ is
adjacent to pins of two rows or that some vertex of $K$ has exactly one
matched neighbour. We consider all nontrivial ordinary components $K'$ and all
paths $p=v_0,v_1,\dots,v_k,t$ such that $p$ is a pin, $v_1,\dots,v_k\in K'$,
$k\ge1$, and
\begin{itemize}
\item $t$ is a pin in a row other than the row of $p$, or
\item $t$ is matched and is the only matched neighbour of $v_k$.
\end{itemize}
By assumption such paths exist. Let $k$ be as small as possible, and put
$h=v_k$. All pins adjacent to $K'$ are clear.

\subhd{Neighbours of the path}
If $t$ is a pin, then $k\ge2$ by \Cref{a2:pindist}. Let $1\le i<k$. The vertex
$v_i$ has two free neighbours on the path. If its third neighbour were matched
or a pin of a row other than that of $p$, then there would be a shorter path
of the kind considered. Suppose that $v_i$ is adjacent to $\sib p$, where
$1\le i\le k$. By \Cref{a2:pindist} we have $i\ge4$. If $t$ is matched, or if
$t$ is a pin and $i<k$, then $\sib p,v_i,\dots,v_k,t$ is a shorter path of the
kind considered. If $t$ is a pin and $i=k$, then $h$ is adjacent to two pins,
contrary to \Cref{a2:pindist}. So this does not occur. Suppose that $h$ is
adjacent to a pin $t'$ in another row than $p$ and to a matched vertex $t''$,
one of them being $t$. Then $t''$ is the only matched neighbour of $h$,
because the third neighbour is $v_{k-1}$. We have $k\ge2$ by
\Cref{a2:pindist}, and the path $t',h,t''$ is shorter, a contradiction. Hence
for $1\le i\le k$ every neighbour of $v_i$ outside the path is ordinary. The
same holds for $p$ and, if $t$ is a pin, for $t$, since these pins are clear.

If $v_\alpha v_\beta$ is an edge with $0\le\alpha$ and
$\alpha+2\le\beta\le k$, then the path can be shortened. If $t$ is a pin, then
it is not adjacent to $v_\alpha$ with $\alpha<k$. Let $Z$ be the set of the
vertices $v_0,\dots,v_k$, together with $t$ if $t$ is a pin. If an ordinary
vertex $w$ outside the path is adjacent to two vertices of $Z$, then their
distance on the path is at least $5$, by (S1), and they are not both pins, by
\Cref{a2:pindist}. So $w\in K'$, and replacing the part between them by $w$
gives a shorter path of the kind considered. So the neighbours outside the path of
the vertices in $Z$ are ordinary and pairwise distinct, apart from $t$ if $t$
is matched.

\subhd{The change}
Let $t$ be a pin and flip $S=\set{v_0,\dots,v_k,t}$. All these vertices are
free and each of them has exactly one exterior neighbour outside $S$. The
recipients are pairwise distinct ordinary vertices, so $\flip\tau S$ is legal.
If $\tau(t)=\tau(p)$, then $\tau(S)=\tau(p)$ and \Cref{ds:use}(i) gives the
first filling. If $\tau(t)=-\tau(p)$, then $\tau(S)=0$ and \Cref{ds:use}(iii)
gives the two-pin filling. This is a path change from $p$, which contradicts
\Cref{a2:orient}(i).

Let $t$ be matched. The pair $(\set{v_0,\dots,v_k},ht)$ is open. The other
edges leaving the set have distinct ordinary ends, at most one of them starts
at $h$, and $t$ is not a stopping vertex, since its mate is not in the set. So
\Cref{ds:contfill} applies. No pin is joined to the set, so its outcome (i)
holds. This is a path change from $p$, and it contradicts
\Cref{a2:orient}(i).

\subhd{Gates}
We have shown that all pins adjacent to $K$ are in one row and that no vertex
of $K$ has exactly one matched neighbour. Every vertex of $K$ has an ordinary
neighbour. So a gate has exactly two matched neighbours. By
\Cref{ds:component} there is a gate in $K$.
\end{proof}

In particular a gate of $K$ is not adjacent to a pin, and it has only one free
neighbour.

\subhd{The choice of an approach} Approaches are obtained from shortest paths.

\begin{lemma}\label{a2:shortest}
Let $h$ be a gate of a nontrivial ordinary component $K$ that is adjacent to a
pin. Let $p=v_0,v_1,\dots,v_k$ be a shortest path with $v_1,\dots,v_k\in K$
and $v_k$ adjacent to $h$, for all pins $p$ adjacent to $K$. Then $k\ge1$, and
this path is an approach to $h$. No $v_i$ is a gate, and no $v_i$ is adjacent
to $\sib p$.
\end{lemma}

\begin{proof}
A gate is not adjacent to a pin, so $k\ge1$. Each $v_i$ with $i\ge1$ has two
free neighbours among $v_{i-1},v_{i+1},h$, so it is not a gate, and its third
neighbour is free. The path is induced and $h$ is adjacent only to $v_k$,
since the path is shortest and $h$ has only one free neighbour. All pins
adjacent to $K$ are in the row of $p$. If $v_i$ is adjacent to $\sib p$, then
$i\ge4$ by \Cref{a2:pindist}, and $\sib p,v_i,\dots,v_k$ is a shorter path. So
the neighbours of $v_1,\dots,v_k$ outside the path are ordinary, and so is
that of the clear pin $p$. If an ordinary vertex $w\ne h$ outside the path is
adjacent to $v_\alpha$ and $v_\beta$ with $\alpha<\beta$, then
$\beta-\alpha\ge5$ by (S1), and replacing the part between them by $w$ gives a
shorter path. Here $w\in K$, because $v_\beta\in K$. So \eqref{ds:approach}
holds.
\end{proof}

We can now fix the component, the gate and the approach that are used below.

\begin{lemma}\label{a2:choice}
There are a nontrivial ordinary component $K$ adjacent to a pin, a gate $h$ of
$K$ and an approach $p=v_0,\dots,v_k=v$ to $h$ with $k\ge1$ and
$v_1,\dots,v_k\in K$ such that no $v_i$ is a gate and no $v_i$ with $i<k$ is
adjacent to a gate. If there is an exterior wall, the approach can be chosen
to be reduced.
\end{lemma}

\begin{proof}
First suppose that there is no exterior wall. We show that some pin is
adjacent to a nontrivial ordinary component. Let $p$ be an outside end for
which this is false. Then $p$ is not a hub, one of its exterior edges is a rim
edge $pw$, and the other one is a nonrim edge. If $p$ is not clear, then its
neighbour along the nonrim edge is matched. By \Cref{a2:nonrim}(iv) the type
is 1 and this neighbour is a matched hub. If $p$ is clear, then $w$ is
ordinary and has no ordinary neighbour. By \Cref{a2:pindist} its two other
neighbours are not pins, so they are matched. The vertex $w$ is on a rim, so
it is incident with a nonrim edge, which does not lead to $p$. As before the
type is 1, and $w$ is joined to a matched hub by a nonrim edge. In types 2 and
3 this is a contradiction, and every outside end is adjacent to a nontrivial
ordinary component.

In type 1 we have assigned to $p$ a matched hub that is adjacent to $p$ or to
the ordinary neighbour $w$ of $p$, along an alternating edge. By
\Cref{a2:nonrim}(iii) a matched hub is joined by an alternating edge to only
one contact. So if the same hub is assigned to two outside ends $p,p'$, then
the contact is $p$ or $w$, and it is also $p'$ or the ordinary neighbour $w'$
of $p'$. As $p\ne p'$, and since $w,w'$ are not pins, the contact is $w=w'$
and is adjacent to two pins. This contradicts \Cref{a2:pindist}. Hence at most
two of the four outside ends have a hub assigned to them, and another one is
adjacent to a nontrivial ordinary component.

Among all nontrivial ordinary components adjacent to pins and all their gates
we now choose $K$ and $h$ such that the path in \Cref{a2:shortest} is as short
as possible. If some $v_i$ with $i<k$ were adjacent to a gate, then $i\ge1$
and $v_0,\dots,v_i$ would be a shorter path to that gate. So all assertions
follow from \Cref{a2:shortest}.

\subhd{Existence with an exterior wall}
Now let there be an exterior wall. The type is 3. Let $i\in\set{1,2}$, and let
$x_0=t_i,x_1,\dots,x_n$ and $R_i=\set{x_0,\dots,x_{n-1}}$ be as before
\Cref{a2:reduced}. Let $x_l$ be the last pin in $R_i$. If $l>0$, let
$x_\lambda$ be the first pin after $x_0$. Then $x_1$ is ordinary, and
$x_1,\dots, x_{\lambda-1}$ are at least two vertices of one ordinary
component, since the distance between $x_0$ and $x_\lambda$ is at least $3$.
By \Cref{a2:gates} the pin $x_\lambda$ is in the row of $t_i$, so
$x_\lambda=\sib{t_i}$. Repeating the argument from $x_\lambda$, we see that
there is no pin after $x_\lambda$ in $R_i$. So $x_l$ is $t_i$ or $\sib{t_i}$.
It is in the row of $t_i$, and it is not a hub. We distinguish three cases.
\begin{enumerate}
\item[(a)] $l=n-1$. Then $x_l$ has the matched neighbour $x_n$, so both its
exterior neighbours are matched by \Cref{a2:pins}(i). If $l>0$, then the free
vertex $x_{l-1}$ is one of them. So $l=0$ and $x_l=t_i$. The other exterior
neighbour of $t_i$ is matched and is joined to it by a nonrim edge. By
\Cref{a2:nonrim}(iv) it is $\omega_1$ or $\omega_2$.
\item[(b)] $l=n-2$. Then $x_{n-1}$ is ordinary, and it is adjacent to the pin
$x_l$ and to the matched vertex $x_n$. Its third neighbour is joined to it by
a nonrim edge. It is not a pin by \Cref{a2:pindist}. If it is ordinary, then
$x_{n-1}$ is in a nontrivial ordinary component, and it has exactly one
matched neighbour, contrary to \Cref{a2:gates}. So the third neighbour is
matched, and it is $\omega_1$ or $\omega_2$ by \Cref{a2:nonrim}(iv).
\item[(c)] $l\le n-3$. Then $x_{l+1},\dots,x_{n-1}$ are at least two ordinary
vertices of one component $K$ adjacent to the pin $x_l$, and $x_{n-1}$ is a
gate of $K$.
\end{enumerate}

We claim that (c) holds for $i=1$ or for $i=2$. Suppose not. For $i=1,2$ let
$p_i$ be the pin $x_l$ and let $\delta_i\in\set{1,2}$ be the distance from
$p_i$ to the end of the wall found in (a) or (b). Let $w_i=p_i$ in case (a)
and let $w_i$ be the ordinary vertex $x_{n-1}$ in case (b). The vertex $w_i$
is adjacent to an end $\pi_i$ of the wall along a nonrim edge. The pins
$p_1,p_2$ are in different rows. By \Cref{a2:pindist} we have $w_1\ne w_2$, so
$\pi_1\ne\pi_2$, because an end of the wall is incident with only one nonrim
edge. Hence the path from $p_1$ through its arm, $b$ and the arm of $p_2$ to
$p_2$, together with the wall and the paths from $p_1$ to $\pi_1$ and from
$p_2$ to $\pi_2$, forms a circuit of length $5+\delta_1+\delta_2\le9$. By (S1)
the length is $7$ and $\delta_1=\delta_2=1$. So case (a) holds for $i=1$, and
$t_1$ is joined to an end of the wall by an alternating edge. But the ends of
the wall have the sign $\tau(t_1)$ by \eqref{a2:normal}, a contradiction.

\subhd{Shortening}
Let (c) hold for $i$. We start with the path $A_0=x_l,\dots,x_{n-2}$ and apply
the operations (C), (E), (R) of \Cref{a2:reduced} as long as possible. All
vertices except the first are in $K$. This is true for $A_0$. A vertex $w$
added in (E) is adjacent to a vertex of $K$, so $w\in K$. In (R) the pin
$\sib{v_0}$ is clear, because it is adjacent to a vertex of $K$. All paths end
at $x_{n-2}$, which is adjacent to the gate $x_{n-1}$. So each vertex of such
a path other than the first has two free neighbours, it is not a gate, and it
has no matched neighbour. In particular $x_{n-1}$ is never on the path. The
operation (E) with $\beta-\alpha\le2$ does not occur, by (S1). Hence (C) and
(E) shorten the path. If (R) is applied with $v_\alpha$, then $\alpha\ge4$ by
\Cref{a2:pindist}, so it shortens the path as well. The procedure ends with a
path $v_0,\dots,v_{k'}$ to which none of the operations applies. If both
exterior neighbours of $\sib{v_0}$ were on this path, then one of the two
edges would be a rim edge, since $\sib{v_0}$ is not a hub, and (R) would
apply.

Let $k$ be the least index such that $v_k$ is adjacent to a gate, and let $h$
be such a gate. It exists since $x_{n-2}$ is adjacent to $x_{n-1}$. A pin is
not adjacent to a gate, so $k\ge1$. We show that $v_0,\dots,v_k$ is an
approach to $h$. The vertex $h$ has only one free neighbour, which is $v_k$.
As (C) does not apply, the path is induced. The neighbours of $v_0,\dots,v_k$
outside the path $v_0,\dots,v_k$ other than $h$ are free. If $k<k'$, then
$v_{k+1}$ is such a neighbour of $v_k$ and of no other vertex. By
\Cref{a2:gates} the only pin that may occur is $\sib{v_0}$, and it occurs at
most once. The others are ordinary, and each of them occurs once since (E)
does not apply. So \eqref{ds:approach} holds, the approach is reduced, and the
choice of $k$ gives the remaining assertion.
\end{proof}

\subhd{Two strings at a gate}
We fix $K$, $h$ and $p=v_0,\dots,v_k=v$ as in \Cref{a2:choice}, with a
reduced approach if there is an exterior wall. Put
$u=\tau(h)$ and $s=\tau(p)$. Let $m_1,m_2$ be the two matched neighbours of
$h$.
We first verify the hypotheses of \Cref{ds:fork} for $h$.

\begin{lemma}\label{a2:samestring}
The vertices $m_1$ and $m_2$ are in different strings.
\end{lemma}

\begin{proof}
Otherwise they are the two ends of one string, and $h$ and this string form an
alternating circuit $W$ all of whose vertices other than $h$ are matched. We
apply \Cref{ds:circuit}(b) to $W$ and an approach to $h$ given by
\Cref{a2:shortest}. It is disjoint from $W$, since its vertices are free and
different from $h$. There is no vertex $r$, so we obtain a balanced legal
filling without a continuation. This contradicts \Cref{a2:orient}(ii).
\end{proof}

We traverse the strings of $m_1$ and $m_2$ from $h$. For both the far
recipient of the full prefix is different from $h$, since $h$ is a tip of each
of them at one end only. By \Cref{a2:pins}(ii) the lengths of the full
prefixes are $1$ or even. We choose the notation such that the first one is
even if one of them is even. Let $P_1$ be the full prefix of the string of
$m_1$, and let $P_2$ be the prefix of the string of $m_2$ compatible with
$P_1$. Let $j_1,j_2$ be their lengths and $f_1,f_2$ their far recipients. If
$j_1=1$, then the full prefix of the second string has length $1$ too, and
$j_2=1$, since $m_1$ and $m_2$ are not mates in a graph without triangles.
A further hypothesis of \Cref{ds:fork} holds as well.

\begin{lemma}\label{a2:distinct}
We have $f_1\ne f_2$.
\end{lemma}

\begin{proof}
Suppose that $r=f_1=f_2$. A matched far recipient belongs to the string of its
prefix, and the strings are disjoint. So $r$ is free, $P_1$ and $P_2$ are
whole strings, and $j_2\ge1$, since otherwise $f_2=m_2$ is matched. If
$j_1=1$, then $j_2=1$ and $h,m_1,r,m_2$ form a $4$-circuit. So $j_1$ is even
and $\tau(r)=-u$. Then $j_2$ is even as well. By \Cref{a2:pins}(iii), applied
with $f=h$ and its ordinary neighbour $v$, the vertex $r$ is not a pin. So it
is ordinary. The circuit $W$ formed by $h,r,P_1,P_2$ satisfies the hypotheses
of \Cref{ds:circuit}(b) together with an approach $p'=v_0',\dots,v_{k'}'$ to
$h$ given by \Cref{a2:shortest}. This approach is disjoint from $W$, because
its vertices have no matched neighbours.

Let $S$ be the set of \Cref{ds:circuit}(b) and let $r'$ be the third neighbour
of $r$. If $r'\in S$, then \Cref{ds:circuit} gives a balanced legal filling
without a continuation, which contradicts \Cref{a2:orient}(ii). Let
$r'\notin S$. Then \Cref{ds:contfill} applies to $(S,rr')$. By
\Cref{a2:shortest} the pin $\sib{p'}$ is not adjacent to the approach, and the
only alternating edge that joins $V(W)$ to a vertex outside $S$ is $rr'$. So
\Cref{ds:contfill}(ii) does not occur, and \Cref{ds:contfill}(i) gives a
balanced legal filling. If no vertex is added by the continuation, this
contradicts \Cref{a2:orient}(ii). Otherwise it contradicts
\Cref{a2:orient}(iii), because $P_1\cup P_2$ contains no two mates.
\end{proof}

The vertex $v$ has no matched neighbour, so $v\notin\set{f_1,f_2}$. If
$j_1=j_2=1$, then \Cref{ds:fork}(ii) applies, because $v$ is ordinary, and
\Cref{a2:three} gives a contradiction. If $j_1$ and $j_2$ are even and
$j_2\ge2$, then \Cref{ds:fork}(i) and \Cref{a2:three} give a contradiction.
Hence
\begin{equation}\label{a2:remaining}
  j_1\ge2\text{ is even, and }j_2\text{ is odd or zero.}
\end{equation}
In this case the vertices of the approach are flipped too, and we have to
consider the edges between the approach and $f_1,f_2$.
The next lemma describes these edges.

\Needspace{4\baselineskip}
\begin{lemma}\label{a2:contact}
Neither $f_1$ nor $f_2$ is on the approach. If one of them is joined by an
edge to a vertex of the approach, then it is the exterior neighbour of $p$
other than $v_1$. This neighbour, which we denote by $n_p$, is then an
ordinary vertex whose two other neighbours are matched.
\end{lemma}

\begin{proof}
Each $f_\nu$ is matched, or it is adjacent to a matched vertex of $P_\nu$. No
vertex of the approach is matched or has a matched neighbour. So $f_\nu$ is
not on the approach, and if it is joined to it by an edge, then it is free and
has a matched neighbour. In this case it is not a pin, since the pins adjacent
to $K$ are clear and no pin is adjacent to $p$. So $f_\nu$ is ordinary.

Suppose that $f_\nu$ is adjacent to $v_i$ with $i\ge1$. Then $f_\nu\in K$ is a
gate, and $i=k$ by \Cref{a2:choice}. We have $\tau(f_\nu)=-\tau(v)=u$. As
$j_1$ is even, $\tau(f_1)=-u$, so $\nu=2$ and $j_2$ is odd. The vertex $f_2$
is free, so $P_2$ is a whole string without two mates, and $j_2=1$ by
\Cref{a2:pins}(ii). Then $h,m_2,f_2,v$ form a $4$-circuit, a contradiction.

So $f_\nu$ is adjacent to $p$, and it is not $v_1$. If it had an ordinary
neighbour, then it would be a gate of a nontrivial ordinary component adjacent
to $p$, and gates are not adjacent to pins. By \Cref{a2:pindist} it has no
neighbour among the pins except $p$. Hence its other two neighbours are
matched.
\end{proof}

The next lemma locates one of the far recipients $f_1$ and $f_2$.

\begin{lemma}\label{a2:nocontact}
One of $f_1,f_2$ is the exterior neighbour $n_p$ of $p$ other than $v_1$.
\end{lemma}

\begin{proof}
Suppose that this is false. By \Cref{a2:contact} the hypotheses on $f_1,f_2$
and the approach in \Cref{ds:fork}(iii) and (iv) are satisfied. If $j_2=0$, then
\Cref{ds:fork}(iii) gives a path change with a balanced legal filling, which
contradicts \Cref{a2:orient}(i). Let $j_2$ be odd. If $f_1$ is a pin, then
$P_1$ is a whole string of even length with tips $h$ and $f_1$, contrary to
\Cref{a2:pins}(iii). So \Cref{ds:fork}(iv) applies and gives a branch filling
by \Cref{a2:forkbranch}. If there is no exterior wall, then it is orientable
by \Cref{a2:branch}. If there is one, then the approach is reduced, and the
filling is orientable by \Cref{a2:crossing}. This contradicts (S3).
\end{proof}

It remains to treat the two cases in which $n_p$ is one of $f_1,f_2$. By
\Cref{a2:distinct} it is only one of them. We put $n=n_p$. The path consisting
of $p$ alone is an approach to $n$, since the other exterior neighbour $v_1$
of $p$ is ordinary and different from $n$. We use \Cref{ds:fork} with $n$ in
place of $h$ and with this approach. As $p$ is clear and is adjacent only to
$n$ and $v_1$, where $v_1$ has no matched neighbour, a vertex other than $n$
that is matched or has a matched neighbour is neither equal nor adjacent to
$p$.
We first exclude that $f_1$ is this neighbour.

\Needspace{7\baselineskip}
\begin{lemma}\label{a2:casefone}
We have $f_1\ne n$.
\end{lemma}

\begin{proof}
Suppose that $f_1=n$. Then $P_1$ is a whole string without two mates, with
tips $h$ and $n$. Traversed from $n$ it is its own full prefix, of even length
$j_1\ge2$, and its far recipient is $h$. Only one of the two matched
neighbours of $n$ is in $P_1$, because the other tip of this string is $h$.
Let $m''$ be the second matched neighbour of $n$. Let $P_2'$ be the prefix,
compatible with $P_1$, of the string of $m''$ traversed from $n$, and let $f'$
be its far recipient.

We claim that $f'\ne h$. If $f'=h$, then $f'$ is free and $P_2'$ is a whole
string with tips $n$ and $h$. So it is the string of $m_2$, and
$P_1\cup P_2'$ contains no two mates. Hence $P_2$ is this whole string, and
$f_2=n=f_1$, contrary to \Cref{a2:distinct}.

We have $f'\ne n$, because $n$ is a tip of the string of $m''$ at one end
only. The vertex $p$ is not adjacent to a matched vertex, so
$p\notin\set{h,f'}$.
Thus the hypotheses of \Cref{ds:fork} hold for $n$, the strings $P_1$, $P_2'$
and the far recipients $h$, $f'$. Neither $h$ nor $f'$ is equal or adjacent to
$p$. If the length of $P_2'$ is even and positive, then \Cref{ds:fork}(i) and
\Cref{a2:three} give a contradiction. If $P_2'$ is empty, then
\Cref{ds:fork}(iii) gives a path change, contrary to \Cref{a2:orient}(i). If
the length is odd, then \Cref{ds:fork}(iv) applies, since $h$ is not a pin. It
gives a branch filling in which the branch vertex $n$ is adjacent to $p$. This
filling is orientable by \Cref{a2:trivial}, a contradiction.
\end{proof}

The second case does not occur either.

\begin{lemma}\label{a2:caseftwo}
We have $f_2\ne n$.
\end{lemma}

\begin{proof}
Suppose that $f_2=n$. Then $f_2$ is free, so $j_2\ne0$, and $j_2$ is odd by
\eqref{a2:remaining}. The set $P_2$ is a whole string without two mates, and
$j_2=1$ by \Cref{a2:pins}(ii). So $P_2=\set{m_2}$, and $m_2$ has the tips $h$
and $n$. We have $\tau(n)=u$ and $s=-u$. Let $m_3$ be the other matched
neighbour of $n$. Its string is different from $\set{m_2}$. Let $Q$ be the
full prefix of this string traversed from $n$, and let $f_3$ be its far
recipient. It is different from $n$, because $n$ is a tip of this string at
one end only. By \Cref{a2:pins}(ii) the length of $Q$ is $1$ or even.

\subhd{$Q$ has even length}
We apply \Cref{ds:fork} to $n$ with $Q$ as the first prefix. The second one is
the prefix of $\set{m_2}$ compatible with $Q$. It is empty with far recipient
$m_2$, or it is $\set{m_2}$ with far recipient $h$. We have $\tau(f_3)=-u$.
The vertex $f_3$ is different from $m_2$, since a matched far recipient
belongs to the string of $m_3$, and it is different from $h$, since
$\tau(h)=u$. The vertices $f_3,m_2,h$ are different from $p$ and not adjacent
to $p$. In the first case \Cref{ds:fork}(iii) gives a path change, contrary to
\Cref{a2:orient}(i). In the second case $f_3$ is not a pin by
\Cref{a2:pins}(iii), applied to $n$ with its free neighbour $p$. So
\Cref{ds:fork}(iv) gives a branch filling, and by \Cref{a2:trivial} it is
orientable, a contradiction.

\subhd{$Q$ has length one}
Now $Q=\set{m_3}$, and $f_3$ is free by \Cref{ds:prefixes}(iv), so $\set{m_3}$
is a whole string. We have $\tau(m_2)=\tau(m_3)=-u$ and $\tau(f_3)=u$. Let
$S=\set{p,n,m_2,h}\cup P_1$. It is the vertex set of an alternating path that
starts with $p,n,m_2,h$, continues with $P_1$ and ends at a vertex $e$ of sign
$u$. The set $P_1\cup\set{m_2}$ contains no two mates. The alternating
exterior edges leaving $S$ are $pv_1$, $nm_3$, $hv$ and the edge from $e$ to
$f_1$. They start at different vertices of $S$. The vertex $f_1$ is free or
has its mate in $P_1$. It is not a pin by \Cref{a2:pins}(iii). We have $v_1\ne
v$, since otherwise $p,v,h,m_2,n$ form a $5$-circuit. The vertices $v_1$ and
$v$ have no matched neighbours, so they are different from $m_3$, $f_1$ and
$f_3$. Moreover $f_1\ne m_3$, because $\set{m_3}$ is a string different from
that of $m_1$. We have $f_1\ne f_3$, since $\tau(f_1)=-u$.

Suppose first that the mate of $m_3$ is in $P_1$. The recipients
$v_1,m_3,v,f_1$ of $S$ are distinct, and each of them is free or released. So
$\flip\tau S$ is legal. The sum of the signs on $S$ is $(s+u)/2=0$, and no
recipient is a pin. Hence \Cref{ds:use}(iv) gives the one-pin filling. This is
a path change from $p$, contrary to \Cref{a2:orient}(i).

Suppose that the mate of $m_3$ is not in $P_1$. It is not $m_2$ either, since
$G$ has no triangle. We flip $S'=S\cup\set{m_3}$. This set contains no two
mates. The leaving edges are $pv_1$, $hv$, $m_3f_3$ and the edge from $e$ to
$f_1$. They start at different vertices. The vertex $f_3$ is not in $S'$. It
is free, it is not $p$, which has no matched neighbour, it is not $n$, and it
is not $h$, since $n,m_2,h,m_3$ do not form a $4$-circuit. The recipients are
distinct and each of them is free or released, so $\flip\tau{S'}$ is legal. We
have $\tau(S')=\tau(m_3)=-u=s$. The only pin in $S'$ is $p$. The recipients
$v_1$ and $f_3$ have sign $u=-s$, and $v$ and $f_1$ are not pins. So
\Cref{ds:use}(i) gives the first filling, in which all arms receive $s=-u$.

This is a branch filling. The tree $F$ has the branch vertex $n$ and the
leaves $p$, $e$ and $o=m_3$. The path $F_e$ consists of $n,m_2,h$ and $P_1$,
and $F_o$ is the edge $nm_3$. The free vertices on these paths are $n$ and
$h$. They have sign $u$, and every edge of the paths is incident with a
matched vertex. So (F1) holds. For (F2) let the type be 1. The vertices $h$
and $n$ are not hubs by \Cref{a2:nonrim}(v). The string $\set{m_2}$ has the
tips $h$ and $n$, so $m_2$ is not a hub by \Cref{a2:nonrim}(iii), and its
edges are base edges. The edges of $F_e$ from $h$ on satisfy (F2) by the
argument in the proof of \Cref{a2:forkbranch}. By \Cref{a2:trivial} the
filling is orientable, a contradiction.
\end{proof}

\begin{proof}[Proof of \Cref{thm:adjpair}]
Under the assumptions (S1)--(S3) the configuration $(T,\tau)$ exists by
\Cref{a2:mixed,ds:least}, and it is of one of the three types of
\Cref{a2:types}. All pins are free by \Cref{a2:matched}, and an approach to a
gate exists by \Cref{a2:choice}. By
\Cref{a2:samestring,a2:distinct} the prefixes $P_1,P_2$ at this gate are
defined and have different far recipients, and \eqref{a2:remaining} holds.
By \Cref{a2:nocontact} one of $f_1,f_2$ is $n_p$, and by
\Cref{a2:casefone,a2:caseftwo} neither is. This is a contradiction. Hence
there is no counterexample.
\end{proof}

\section{Two nonadjacent hubs}\label{sec:pairs}

Recall that a pair of distinct vertices $u,v$ of $G$ is non-removable if
$G-\set{u,v}$ is $3$-edge-colourable, and that a non-removable pair of adjacent
vertices is the same as the pair of ends of a critical edge.

Every snark of oddness two has a non-removable pair. It has a $2$-factor with
exactly two odd circuits. We delete one vertex from each of them, give
colour $3$ to the remaining edges of the complementary perfect matching, and
colour the two remaining paths and the even circuits alternately with $1$
and~$2$.

If $G$ is a snark other than the Petersen graph and $G$ has a critical edge,
then $G$ has an orientable $2$-bisection by \Cref{thm:adjpair}. We therefore
assume in this section that $G$ is a snark which has a non-removable pair and has
no critical edge. In particular $G$ is not the Petersen graph, in which every
edge is critical. We choose a non-removable pair $\set{H_1,H_2}$ whose distance
$\ell$ in $G$ is minimum among all non-removable pairs, and call $H_1,H_2$ the
hubs. Then $\ell\ge2$. We fix a shortest path from $H_1$ to $H_2$. Let $x_1$
and $x_2$ be the neighbours of $H_1$ and $H_2$ on this path, let $a_1,b_1$ be
the other two neighbours of $H_1$, and let $a_2,b_2$ be the other two
neighbours of $H_2$.

\subhd{Equal colours}
When the hubs are deleted, we keep at every contact the half-edge that led to
a hub and call it a \emph{flag}. There are six flags. In this section a
\emph{colouring} assigns the colours $1,2,3$ to the edges of
$G-\set{H_1,H_2}$ and to the flags such that the three edges and flags at
each vertex have different colours. Every $3$-edge-colouring of
$G-\set{H_1,H_2}$ extends to a colouring, because a vertex receives as many
flags as it has lost edges. In a colouring every vertex is incident with
exactly one edge or flag of each colour. The number of vertices is even, so
\begin{equation}\label{pr:parity}
  \text{every colour occurs on an even number of flags.}
\end{equation}
The next lemma collects the first consequences of these assumptions.

\begin{lemma}\label{pr:pairs}
Under the assumptions of this section the following hold.
\begin{enumerate}
\item We have $\ell\ge3$, and the six contacts are distinct.
\item In every colouring the two flags at $a_1,b_1$ have the same colour, the
two flags at $a_2,b_2$ have the same colour, and the two flags at $x_1,x_2$
have the same colour.
\item For any three colours $A,B,X$, equal or different, there is a colouring
with colour $A$ on the flags at $a_1,b_1$, colour $B$ on the flags at
$a_2,b_2$ and colour $X$ on the flags at $x_1,x_2$.
\item Every path of length $\ell$ from $H_1$ to $H_2$ has $H_1x_1$ as its
first edge and $x_2H_2$ as its last edge.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose that the flags at $a_1,b_1$ have different colours in some colouring.
We restore $H_1$ with the two edges $H_1a_1$ and $H_1b_1$, which receive the
colours of the flags, and we delete $x_1$. This gives a $3$-edge-colouring of
$G-\set{x_1,H_2}$. The vertices $x_1$ and $H_2$ are distinct since
$\ell\ge2$, and their distance is $\ell-1$. This contradicts the choice of the
hubs. Hence the flags at $a_1,b_1$ have equal colours, and by symmetry so do
those at $a_2,b_2$. By \eqref{pr:parity} the last two flags, which are at
$x_1$ and $x_2$, have equal colours as well. This proves (ii). If $\ell=2$,
then $x_1=x_2$ is a vertex with two flags of different colours, a
contradiction. So $\ell\ge3$. The hubs have no common neighbour, and (i)
follows.

For (iii) let a colouring be given, let $f,f'$ be the flags of one of the
three pairs, let $\alpha$ be their colour, and let $\beta\ne\alpha$. The edges
and flags of colours $\alpha$ and $\beta$ form circuits and paths, and the
paths begin and end with flags. If we exchange $\alpha$ and $\beta$ on the
path that begins with $f$, we obtain a colouring in which only $f$ and the
flag at the other end of the path have changed their colours. By (ii) the
colours of $f$ and $f'$ are equal again, so the path ends with $f'$. The new
colouring has $\beta$ on $f,f'$ and agrees with the old one on the four other
flags. We apply this to each of the three pairs.

For (iv) consider a path of length $\ell$ from $H_1$ to $H_2$, and let
$x_1',x_2'$ be the neighbours of the hubs on it. All that has been proved
holds for this path as well. If $x_1'\ne x_1$, then $x_1$ is one of the two
contacts of $H_1$ different from $x_1'$. By (ii), applied to the second path,
its flag has in every colouring the same colour as the flag of another contact
of $H_1$, which is $a_1$ or $b_1$. This contradicts (iii) with $A\ne X$. Hence
$x_1'=x_1$, and $x_2'=x_2$ by symmetry.
\end{proof}

\subhd{The split property}
Consider a colouring in which all six flags have colour $3$. The edges of
colours $1$ and $2$ form disjoint circuits that cover exactly
$V\setminus\set{H_1,H_2}$. These circuits are even. They are the rims of a rim
system with hub set $\set{H_1,H_2}$, which we call the rim system of the
colouring. We say that the colouring has the \emph{split property} if the
following hold for its rim system.
\begin{enumerate}
\item[(S1)] For $i=1,2$ the contacts $a_i,b_i$ are on the same rim, in
opposite classes of the bipartition of this rim.
\item[(S2)] The contacts $x_1,x_2$ are on the same rim, in the same class of
the bipartition of this rim.
\end{enumerate}
The rims in (S1) and (S2) may coincide. The rim containing $x_1$ and $x_2$ is
denoted by~$D$.
The main result of this section is the following theorem.

\begin{theorem}\label{pr:split}
Let $G$ be a snark that has a non-removable pair and no critical edge, and let
$H_1,H_2$ be a non-removable pair at minimum distance. Then $G$ has an orientable
$2$-bisection, or some colouring of $G-\set{H_1,H_2}$ has the split property.
In the second case the following hold.
\begin{enumerate}
\item The distance between $H_1$ and $H_2$ is at least four. If it is four,
then all paths of length four from $H_1$ to $H_2$ have the same first edge
$H_1x_1$ and the same last edge $x_2H_2$.
\item The six contacts are distinct, and no two of them are adjacent.
\item Each hub has one or three contacts on $D$. If all three contacts of a
hub are on $D$, then they are not all in the same class of the bipartition
of~$D$.
\end{enumerate}
\end{theorem}

The proof of the first statement compares two ways of counting certain
colourings with integer weights. The number of cases is finite and they are
checked by computer.

\subhd{Loose colourings and words}
Let $E'$ be the set of edges of $G$ that are not incident with a hub. A
\emph{loose colouring} is a map $\varphi\colon E'\to\set{1,2,3}$ such that the
three edges at every vertex other than the hubs and the contacts have
different colours. No condition is imposed at the contacts. Each contact $c$
is incident with exactly two edges of $E'$. Let $\wordof_c(\varphi)$ be the
unordered pair of their colours, where the two colours may be equal. The
\emph{word} of $\varphi$ is
\[
  \wordof(\varphi)=\bigl(\wordof_{a_1},\wordof_{b_1},\wordof_{x_1},
  \wordof_{a_2},\wordof_{b_2},\wordof_{x_2}\bigr).
\]
For a pair $P$ of colours let $k(P)=0$ if the two colours are equal, and let
$k(P)$ be the third colour otherwise. We write $k_c=k(\wordof_c)$. If
$k_c\ne0$, then an edge of colour $k_c$ can be added at $c$. Hence the loose
colourings with $k_c\ne0$ for all six contacts are exactly the
$3$-edge-colourings of $G-\set{H_1,H_2}$, and at least one such colouring
exists.

A word of six pairs is called \emph{admissible} if it has the following
properties.
\begin{enumerate}
\item[(W1)] Every colour occurs an even number of times among the twelve
entries of the word.
\item[(W2)] If $k_{a_1},k_{b_1},k_{x_1}$ are $1,2,3$ in some order, then at
most one of $k_{a_2},k_{b_2},k_{x_2}$ is different from zero.
\item[(W3)] If $k_{a_1},k_{b_1}$ are different and non-zero and
$k_{a_2},k_{b_2}$ are non-zero, then $k_{x_2}=0$ and $k_{a_2}=k_{b_2}$.
\item[(W4)] The conditions (W2) and (W3) hold after the indices $1$ and $2$
are exchanged.
\end{enumerate}
The next lemma shows that the words of loose colourings satisfy these
conditions.

\begin{lemma}\label{pr:admissible}
The word of every loose colouring is admissible.
\end{lemma}

\begin{proof}
Let $\varphi$ be a loose colouring. Each of the $\abs V-8$ vertices that are
neither hubs nor contacts is incident with exactly one edge of colour
$\alpha$. Counting the ends of the edges of colour $\alpha$, we see that
$\abs V-8$ plus the number of entries $\alpha$ in the word is even. This
proves (W1).

Suppose that (W2) fails. Let $c$ be a contact of $H_2$ such that the other two
contacts $c',c''$ of $H_2$ satisfy $k_{c'},k_{c''}\ne0$. We restore $H_1$ and
give its edges to $a_1,b_1,x_1$ the colours $k_{a_1},k_{b_1},k_{x_1}$. We
delete $H_2$ and $c$. The three edges at $H_1$ have different colours, and so
have the edges at each remaining contact. Thus $G-\set{c,H_2}$ is
$3$-edge-colourable and $cH_2$ is a critical edge, contrary to the assumption.

Suppose that (W3) fails. We restore $H_1$ with the edges $H_1a_1$ and
$H_1b_1$ in the colours $k_{a_1}\ne k_{b_1}$ and delete $x_1$. If
$k_{x_2}\ne0$, then the edges at each of the three contacts of $H_2$ have
different colours, and we have a $3$-edge-colouring of $G-\set{x_1,H_2}$. If
$k_{x_2}=0$, then $k_{a_2}\ne k_{b_2}$. In this case we also restore $H_2$
with the edges $H_2a_2,H_2b_2$ in these two colours and delete $x_2$. This
gives a $3$-edge-colouring of $G-\set{x_1,x_2}$. The distances of the pairs
$x_1,H_2$ and $x_1,x_2$ are $\ell-1$ and $\ell-2\ge1$. Both cases contradict
the choice of the hubs. The assumptions are symmetric in the two hubs, so (W4)
follows.
\end{proof}

\subhd{Weights}
The \emph{exchange group} is the group of order eight of permutations of the
six positions of a word generated by the exchange of $a_1$ and $b_1$, the
exchange of $a_2$ and $b_2$, and the simultaneous exchange of $a_1,b_1,x_1$
with $a_2,b_2,x_2$. Let $\Gamma$ be the group of order $16$ generated by the
exchange group and the exchange of the colours $1$ and $2$ in all entries. The
$26$ words in \hyperlink{gp:tab:pr:table}{Table~2} belong to different orbits of $\Gamma$. We
define an integer $\score(\wordof)$ for every word $\wordof$. It is the
number listed in the table if the orbit of $\wordof$ contains a listed word,
and it is zero otherwise. For a colour $r$ let $\pi_r$ be a permutation of
the colours with $\pi_r(r)=3$. There are two such permutations, and they
differ by the exchange of $1$ and $2$. Hence $\score(\pi_r\wordof)$ depends
only on $r$ and $\wordof$. We put
\[
  t(\wordof)=\sum_{r=1}^{3}\score(\pi_r\wordof).
\]

\begin{table}
\tabtarget{pr:table}%
\centering
\small
\begin{tabular}{lr@{\qquad}lr}
\toprule
word & weight & word & weight\\
\midrule
$\wrd{11}{12}{12}{11}{12}{12}$ & $54$ &
  $\wrd{11}{13}{13}{23}{33}{23}$ & $27$ \\
$\wrd{11}{12}{12}{11}{23}{23}$ & $27$ &
  $\wrd{11}{23}{23}{12}{33}{12}$ & $-27$ \\
$\wrd{11}{12}{12}{12}{12}{11}$ & $36$ &
  $\wrd{11}{23}{23}{13}{22}{13}$ & $54$ \\
$\wrd{11}{12}{12}{12}{12}{22}$ & $-36$ &
  $\wrd{11}{23}{23}{13}{33}{13}$ & $-27$ \\
$\wrd{11}{12}{12}{12}{22}{12}$ & $-54$ &
  $\wrd{11}{23}{23}{23}{23}{22}$ & $36$ \\
$\wrd{11}{12}{12}{22}{23}{23}$ & $-27$ &
  $\wrd{11}{23}{23}{23}{23}{33}$ & $-36$ \\
$\wrd{11}{13}{13}{11}{13}{13}$ & $-54$ &
  $\wrd{11}{23}{23}{23}{33}{23}$ & $-27$ \\
$\wrd{11}{13}{13}{11}{23}{23}$ & $-27$ &
  $\wrd{12}{12}{12}{12}{12}{12}$ & $36$ \\
$\wrd{11}{13}{13}{12}{33}{12}$ & $27$ &
  $\wrd{12}{12}{13}{13}{13}{13}$ & $-2$ \\
$\wrd{11}{13}{13}{13}{13}{11}$ & $-36$ &
  $\wrd{12}{12}{13}{23}{23}{13}$ & $2$ \\
$\wrd{11}{13}{13}{13}{13}{33}$ & $36$ &
  $\wrd{13}{13}{13}{13}{13}{13}$ & $-16$ \\
$\wrd{11}{13}{13}{13}{22}{13}$ & $27$ &
  $\wrd{13}{13}{13}{23}{23}{13}$ & $6$ \\
$\wrd{11}{13}{13}{13}{33}{13}$ & $27$ &
  $\wrd{13}{13}{23}{13}{13}{23}$ & $4$ \\
\bottomrule
\end{tabular}
\caption{The weights. A word is written in the order
$a_1\,b_1\,x_1\,|\,a_2\,b_2\,x_2$, and $12$ stands for the pair
$\set{1,2}$.}\label{pr:table}
\end{table}
\ifnum\value{table}=2\relax\else
  \PackageError{graph-puzzles}{Check references to pr:table}{}\fi

\subhd{Switching classes}
For a loose colouring $\varphi$ consider the edges of $E'$ of colours $1$ and
$2$. We regard the two edges of $E'$ at a contact as not joined there. Thus
the two colours form circuits and paths, all inner vertices of the paths
are neither hubs nor contacts, and the two ends of every path are contacts,
which may coincide. An edge of $E'$ that joins two contacts and has colour $1$
or $2$ is a path of length one. We may exchange the colours $1$ and $2$ on
each of these paths independently. If there are $m$ paths, we obtain $2^m$
loose colourings, which form the \emph{switching class} of $\varphi$. All its
members have the same paths and circuits, so the switching classes partition
the set of loose colourings.

The \emph{record} of the class is the multiset that contains for every path
the triple $(c,c',\rho)$, where $c,c'$ are the contacts at its ends, in
either order, and $\rho=1$ if its length is odd and $\rho=0$ if its length is
even. The end edges of a path have equal colours if and only if $\rho=1$. The
words of the members of the class are determined by the record as follows. For
every triple $(c,c',\rho)$ choose $i\in\set{1,2}$ and place an entry $i$ at
$c$ and an entry $i$ at $c'$ if $\rho=1$, and an entry $3-i$ at $c'$ if
$\rho=0$. Then fill all positions with entries $3$ until each contact has two
entries. The $2^m$ choices give the words of the $2^m$ members, with
multiplicity.

In a record every contact occurs at most twice, where a triple with $c=c'$
counts as two occurrences. The number of triples with $\rho=0$ is even. A path
with $\rho=0$ contributes one entry $1$ to the word and a path with $\rho=1$
contributes none or two, so this follows from (W1). A multiset of triples with
these two properties is called a \emph{family}. A family is
\emph{admissible} if all words obtained from it by the $2^m$ choices are
admissible, and its \emph{total} is the sum of the values $\score$ of these
$2^m$ words. A \emph{phase} of a family is a map $g$ from the set of contacts
to $\set{1,-1}$ such that $g(c)\ne g(c')$ if $\rho=1$ and $g(c)=g(c')$ if
$\rho=0$, for each of its triples.
The properties of admissible words and families that we need are the
following; they are verified by computer.

\begin{lemma}\label{pr:count}
The following statements hold.
\begin{enumerate}
\item We have $t(\wordof)\ge0$ for every admissible word, and
$t(\wordof)>0$ for every admissible word with $k_c\ne0$ for all six contacts.
\item Every admissible family with positive total consists of six triples,
and one of its words has the pair $\set{1,2}$ at every contact.
\item Every admissible family with positive total has a phase. Either it has
a phase $g$ such that $g(a_1)+g(b_1)+g(x_1)$ and $g(a_2)+g(b_2)+g(x_2)$ have
opposite signs, or every phase $g$ satisfies $g(a_1)=-g(b_1)$,
$g(a_2)=-g(b_2)$ and $g(x_1)=g(x_2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The proof is a computer check. For (i) all $6^6$ words are listed and tested.
There are $10872$ admissible words, and $27$ of them satisfy $k_c\ne0$ for
all contacts. For (ii) and (iii) all families are listed up to the exchange
group. Admissibility, the total and the two alternatives in (iii) are
invariant under this group. There are $9233$ families, and $5597$ of
them are admissible. For every admissible family the $2^m$ values of $\score$
are added. The total is positive for $547$ families, and for each of them
the statement in (ii) and the $2^6$ maps $g$ are tested. The first alternative
of (iii) holds for $502$ families and the second for the remaining~$45$.
\end{proof}

\begin{proof}[Proof of \Cref{pr:split}]
Let $\Omega$ be the finite set of loose colourings. If $\varphi\in\Omega$ and
$\pi$ is a permutation of the colours, then $\pi\varphi\in\Omega$ and
$\wordof(\pi\varphi)=\pi\wordof(\varphi)$. For each $r$ the map
$\varphi\mapsto\pi_r\varphi$ is a bijection of $\Omega$. Therefore
\[
  \sum_{\varphi\in\Omega}t(\wordof(\varphi))
  =\sum_{r=1}^{3}\sum_{\varphi\in\Omega}\score(\wordof(\pi_r\varphi))
  =3\sum_{\varphi\in\Omega}\score(\wordof(\varphi)).
\]
All words $\wordof(\varphi)$ are admissible by \Cref{pr:admissible}, so no
term on the left is negative by \Cref{pr:count}(i). The set $\Omega$ contains
a $3$-edge-colouring of $G-\set{H_1,H_2}$, and its term is positive. Hence
$\sum_{\varphi\in\Omega}\score(\wordof(\varphi))>0$. The switching classes
partition $\Omega$, so the sum of $\score(\wordof(\varphi))$ over some
switching class is positive. The record of this class is a family, it is
admissible by \Cref{pr:admissible}, and its total is this sum.

By \Cref{pr:count}(ii) some member $\varphi$ of the class has the pair
$\set{1,2}$ at every contact. It is a $3$-edge-colouring of
$G-\set{H_1,H_2}$, and all six flags have colour $3$. Consider its rim system.
The six paths of the class are the segments into which the contacts divide
the rims that contain contacts. Hence the restriction to the contacts of a
signing that alternates on every rim is a phase of the record. Conversely,
let $g$ be a phase. Choose alternating signs on every rim such that they
agree with $g$ at one contact of the rim, if there is one. By the definition
of a phase they agree with $g$ at all contacts. Thus the phases are exactly
the restrictions of the signings that alternate on all rims.

Suppose that the first alternative of \Cref{pr:count}(iii) holds, with the
phase $g$. We take alternating signs on all rims that extend $g$, and give each
hub $H_i$ the sign opposite to the sign of
$g(a_i)+g(b_i)+g(x_i)$. The hubs then have opposite signs, and the signs on
each rim have sum zero, so the signing is balanced. A vertex of a rim is
incident with two alternating rim edges and hence with at most one agreement.
The sign of $H_i$ differs from the signs of at least two of its contacts, so
$H_i$ is incident with at most one agreement. The signing is legal and has no
walls. By \Cref{cw:walls} it is orientable, and $G$ has an orientable
$2$-bisection.

Suppose that the second alternative holds. If $a_1,b_1$ were on different
rims, we could reverse the signs on one of these rims and obtain a phase with
$g(a_1)=g(b_1)$. So they are on one rim, and they are in opposite classes since
their signs are opposite. The same argument applies to $a_2,b_2$ and to
$x_1,x_2$. Thus $\varphi$ has the split property.

It remains to prove (i)--(iii) for a colouring with the split property. We have
$\ell\ge3$ by \Cref{pr:pairs}. Suppose that $\ell=3$. Then $x_1x_2$ is an
edge. The nonrim edge at $x_1$ is $H_1x_1$, so $x_1x_2$ is a rim edge. It is
therefore an edge of $D$, and its ends are in opposite classes of the
bipartition of $D$, which contradicts (S2). Hence $\ell\ge4$, and the rest of
(i) is \Cref{pr:pairs}(iv). The contacts are distinct by \Cref{pr:pairs}(i).
Two adjacent contacts of one hub would give a triangle, and two adjacent
contacts of different hubs would give a path of length three between the hubs.
This proves (ii). Finally $x_i$ is on $D$, and by (S1) the contacts $a_i,b_i$
are both on $D$, in opposite classes, or both on another rim. This
proves~(iii).
\end{proof}

\section{The first star}\label{sec:first}

In this section and in \Crefrange{sec:orient1}{sec:hom} we make the following
assumptions. The snark $G$ has a non-removable pair and no critical edge, and
$H_1,H_2$ is a non-removable pair at minimum distance. A colouring with the split
property is fixed, together with its rim system, whose hub set is
$\hubs=\set{H_1,H_2}$. The rim $D$ is active, and all other rims are
auxiliary. By \Cref{pr:split} these assumptions may be made in the proof of
\Cref{thm:main}, once snarks with critical edges have been treated.

\subhd{The family of signings}
We fix alternating signs on every auxiliary rim. Let $\Fam$ be the set of all
signings of $G$ that have these fixed signs, have at most two walls on $D$ and
have arbitrary signs on the hubs. By \Cref{ds:family} the family $\Fam$ is
closed under descents, and any two of its members are connected by steps in
$\Fam$. If $\Fam$ contains a balanced legal signing, then this signing is an
orientable $2$-bisection by \eqref{ds:sink}.
In the other case the next lemma provides a least mixed signing.

\begin{lemma}\label{fs:mixed}
If $\Fam$ contains no balanced legal signing, then it contains a least mixed
signing.
\end{lemma}

\begin{proof}
Let $\sigma_+$ be the member of $\Fam$ that alternates on $D$, is negative at
$x_1$ and $x_2$, and is positive at both hubs. It exists by (S2). For
$i=1,2$ the contacts $a_i,b_i$ have opposite signs, since they are in opposite
classes of one rim and all rims alternate. So $H_i$ is incident with exactly
one agreement. Every other vertex is incident with two alternating rim
edges. Hence $\sigma_+$ is legal. The signs on each rim have sum zero, so
$\sigma_+(V)=2$. Let $\sigma_-$ be obtained from $\sigma_+$ by reversing the
signs on $D$ and at both hubs. It is in $\Fam$. The contacts $x_1,x_2$ are now
positive and the hubs negative, and $a_i,b_i$ have opposite signs as before.
So $\sigma_-$ is legal, and $\sigma_-(V)=-2$. The two signings are connected
by steps in $\Fam$. By \Cref{ds:mixed} the family contains a mixed signing,
and so it contains one of minimum cost.
\end{proof}

\subhd{Three types}
Recall that an outside end is a pin whose edge to its arm is a rim edge. We
describe the star configurations that arise.

\begin{definition}\label{fs:typedef}
Let $(T,\tau)$ be a star configuration in $G$ such that the centre is not a
hub, all vertices of $T$ other than hubs are on $D$, and $\tau$ alternates on
every auxiliary rim. It is of \emph{type} I, J or K if the corresponding
conditions hold.
\begin{itemize}
\item \emph{Type I.} No hub is in $T$, the two hubs have opposite signs in
$\tau$, and there is no exterior wall. Two arms are joined to the centre by
rim edges and the third arm by a nonrim edge. There are four outside ends. They
are both pins of the third arm and one pin of each of the other two arms, and
the latter two pins have opposite signs. The graph $D-T$ consists of two
alternating paths, and each of them joins an outside end of one of the
first two arms to a pin of the third arm.
\item \emph{Type J.} Exactly one hub is in $T$, and it is an arm. The other hub
is in the exterior and is not a pin. The two other arms are joined to the
centre by rim edges. There is no exterior wall. There are two outside ends, one
in the row of each of these two arms. Both have the sign opposite to the
sign of the hub in the exterior. The graph $D-T$ is an alternating path that
joins the outside ends.
\item \emph{Type K.} The hubs, the arms and the rows of the outside ends are as
in type J. There is exactly one exterior wall, and its sign is opposite to the
sign of the hub in the exterior. The two outside ends have opposite signs. The
graph $D-T$ is a path that joins them and contains the wall. Without the wall
it consists of two alternating paths, each from an outside end to an end of the
wall. Such a path may consist of a single vertex.
\end{itemize}
\end{definition}

The three types are preserved if all signs of $\tau$ are negated. For
configurations of these types we number the rows by $0,1,2$ and the pins by
$0,\dots,5$ such that row $i$ consists of the negative pin $2i$ and the
positive pin $2i+1$. Rows $0,1$ belong to the arms that are joined to the
centre by rim edges. Row $2$ belongs to the third arm, which is the hub in $T$
for types J and K. If we exchange rows $0$ and $1$ and negate $\tau$ where
necessary, the outside ends are
\begin{equation}\label{fs:normal}
  0,3,4,5\ \text{ in type I},\qquad 0,2\ \text{ in type J},\qquad
  0,3\ \text{ in type K}.
\end{equation}
Negation is needed only in type J.
The star configuration obtained from a least mixed signing is described by the
following theorem.

\begin{theorem}[Types of the first star]\label{fs:types}
Suppose that $\Fam$ contains no balanced legal signing. Let $\sigma$ be a
least mixed signing of $\Fam$, and let $(T,\tau)$ be the star configuration
obtained from it as described after \Cref{ds:star}. Then $(T,\tau)$ is
standard and is of type I, J or K. If a pin is matched, then it is an outside
end in the row of an arm that is joined to the centre by a rim edge. In
type J at most one pin is matched. If two pins are matched, then they have
opposite signs and are in
different rows.
\end{theorem}

\begin{table}
\tabtarget{fs:table}%
\centering
\small
\begin{tabular}{clccccc}
\toprule
 & rim edges with an end in $T$ & \shortstack{hub\\in $T$} &
 \shortstack{other\\hubs} & \shortstack{exterior\\wall} &
 \shortstack{may be\\matched} & type\\
\midrule
1 & $ba,\ bz,\ aA,\ zd,\ cC,\ cy$ & none & $+,-$ & none & $A,d$ & I\\
2 & $bc,\ bz,\ cy,\ zd$ & $a$, $+$ & $-$ & none & none & J\\
3 & $bc,\ bz,\ cC,\ zZ$ & $a$, $+$ & $+$ & none & $C$ & J\\
4 & $ba,\ bc,\ aA,\ cC$ & $z$, $-$ & $+$ & none & none & J\\
5 & $bc,\ bz,\ cC,\ zd$ & $a$, $+$ & $-$ & $+$ & $C,d$ & K\\
6 & $bc,\ bz,\ cC,\ zd$ & $a$, $+$ & $+$ & $-$ & $C,d$ & K\\
\bottomrule
\end{tabular}
\caption{The first star, up to the reflection that exchanges $x,a,A$ with
$y,c,C$. Signs are those of a least mixed signing with positive movable
vertices.}\label{fs:table}
\end{table}
\ifnum\value{table}=3\relax\else
  \PackageError{graph-puzzles}{Check references to fs:table}{}\fi

\begin{proof}
We may negate all signings of $\Fam$, and use the letters
$x,a,b,c,y,A,z,C,Z,d$ of \Cref{ds:least}. The vertices $x,a,b,c,y,d$ are
positive, and $A,z,C,Z$ are negative. We show that one of the six lines of
\hyperlink{gp:tab:fs:table}{Table~3} holds up to reflection.

\subhd{Two walls}
The set $T$ contains at most one hub, since any two of its vertices have
distance at most two and the hubs have distance at least four. The agreements
at $a,b,c$ are the edges of the path $x\,a\,b\,c\,y$. If one of $a,b,c$ is not
a hub, then only one of its edges is a nonrim edge, so it is an end of a wall.
Therefore $\sigma$ has a wall. As $D$ is even, the number of walls on $D$ is
even, and all other rims alternate. Hence $\sigma$ has exactly two walls. By
\Cref{cw:average} the signs of the two hubs and the two walls have sum
$\sigma(V)=2$, so three of these four signs are positive. If the hubs have
opposite signs, then both walls are positive. If both hubs are positive,
then the walls have opposite signs. An agreement that is a rim edge is a wall,
so an edge of the path $x\,a\,b\,c\,y$ and the edge $zZ$ are walls or nonrim
edges.

\subhd{No hub in $T$}
Each of $a,b,c$ is an end of a wall, and this wall is an edge of the path
$x\,a\,b\,c\,y$. One edge has at most two of these three vertices as ends, so
both walls are positive, both are edges of the path, and together they
have all of $a,b,c$ as ends. The hubs have opposite signs. The two walls are
$ab,bc$, or $ab,cy$, or $xa,bc$. In the first case $bz$ is the nonrim edge at
$b$, so $zZ$ is a rim edge and a third wall, a contradiction. The second and
third cases are exchanged by the reflection. In the second case $bc$ and $xa$
are not walls, so they are nonrim edges. Hence $ba,bz,aA,cC,cy$ are rim edges.
The edge $zZ$ is not a wall, so it is the nonrim edge at $z$, and $zd$ is a rim
edge. This is line~1.

\subhd{The centre is no hub}
Suppose that $b$ is a hub. Then $ab,bz,bc$ are nonrim edges, so $ax,cy,zZ$ are
rim edges and agreements. These are three walls, a contradiction.

\subhd{The hub $z$}
Suppose that $z$ is a hub. Then $bz$ is the nonrim edge at $b$, and $ba,bc$ are
walls. There is no further wall, so $xa$ and $cy$ are nonrim edges, and
$aA,cC$ are rim edges. Both walls are positive. The hubs have opposite
signs, and since $z$ is negative the other hub is positive. This is line~4.

\subhd{The hub $a$ or $c$}
By reflection we may suppose that $a$ is a hub. It is positive. The edge $ab$
is the nonrim edge at $b$, so $bc$ and $bz$ are rim edges, and $bc$ is a
positive wall. Let $\varepsilon$ be the sign of the second wall. The sign of
the other hub is $-\varepsilon$, since the sum of the four signs is two. The
nonrim edge at $c$ is $cC$ or $cy$, and the nonrim edge at $z$ is $zd$ or $zZ$.

If $cy$ is a rim edge, then it is the second wall. So $\varepsilon=1$, the
edge $zZ$ is not a wall, and $zd$ is a rim edge. This is line~2. Suppose that
$cC$ is a rim edge. Then $cy$ is a nonrim edge. If $zZ$ is a rim edge, then it
is the second wall and it is negative, so the other hub is positive. This is
line~3. If $zd$ is a rim edge, then $zZ$ is a nonrim edge, and no edge with an
end in $T$ other than $bc$ is a wall. The second wall is an exterior wall. The
two possible signs give lines 5 and~6.

\subhd{The type}
In all lines each vertex of $T$ that is not a hub is on $D$, because a
vertex on a wall is on $D$, and in all lines with $z$ not a hub the rim edge
$bz$ joins $z$ to $b$. The signing $\tau$ alternates on the auxiliary rims. The
centre is not a hub, and two arms or, in line~1, exactly the arms $a,z$ are
joined to it by rim edges. The outside ends can be read off from the table.
They are $A,d,C,y$ in line~1, $y,d$ in line~2, $C,Z$ in line~3, $A,C$ in
line~4 and $C,d$ in lines 5 and~6. With the signs of $A,C,Z$ and $y,d$ we obtain
the statements about their rows and signs in \Cref{fs:typedef}.

In line~1 the part of $D$ in $T$ consists of the path $a\,b\,z$ and the vertex
$c$. Their removal leaves two paths. As we go around $D$ from $z$ away from
$b$, we meet $d$, then the first path up to one of the pins $C,y$, then $c$,
then the other one of these pins, and then the second path up to $A$ and $a$.
In the other lines the part of $D$ in $T$ is a path with three vertices, and
$D-T$ is a path joining the two outside ends. These paths alternate except for
the exterior wall in lines 5 and~6.

If a hub is in $T$, then every pin has distance at most three from this hub,
as every arm has distance at most two from it. So the other hub is not a
pin. This completes the proof that $(T,\tau)$ has type I, J or K as listed. In
line~1 we have $e_0=0$, $q=3$ and $\abs\hubs=2$ in \eqref{ds:standard}, and in
the other lines $e_0\le1$, $q=2$ and $\abs\hubs=2$. Hence the configuration is
standard.

\subhd{Matched pins}
The pins $x,y,Z$ are free. We use \Cref{ds:reversal} to show that the pins
$A,C,d$ are free unless they are listed in the table. A signing
$\flip\sigma{uv}$ with $u,v\in T$ keeps the signs on the auxiliary rims.
It is in $\Fam$ if and only if it has at most two walls.
\begin{itemize}
\item Line~1. The walls of $\sigma$ are $ab,cy$, and those of
$\flip\sigma{bc}$ are $bz,cC$. So $C$ is free.
\item Line~2. The walls of $\sigma$ are $bc,cy$. Those of $\flip\sigma{ab}$
are $bz,cy$, those of $\flip\sigma{bc}$ are $bc,bz$, and those of
$\flip\sigma{cz}$ are $bz,zd$. So $A$, $C$ and $d$ are free.
\item Line~3. The walls of $\sigma$ are $bc,zZ$. Those of $\flip\sigma{ab}$
are $bz,zZ$, and those of $\flip\sigma{az}$ are $bc,bz$. So $A$ and $d$ are
free.
\item Line~4. The walls of $\sigma$ are $ba,bc$. Those of $\flip\sigma{ab}$
are $ba,aA$, those of $\flip\sigma{bc}$ are $bc,cC$, and those of
$\flip\sigma{az}$ are $aA,bc$. So $A$, $C$ and $d$ are free.
\item Lines 5 and 6. The walls of $\sigma$ are $bc$ and the exterior wall.
Those of $\flip\sigma{ab}$ are $bz$ and the exterior wall. So $A$ is free.
\end{itemize}
This gives the sixth column of the table. The last three statements of the
theorem follow, since $A,C$ are negative and $d$ is positive.
\end{proof}

\subhd{Few walls and the centre}
Later sections use fillings with six walls. The following consequence of the
equality case in \Cref{sec:cuts} is used for them.

\begin{lemma}\label{fs:centre}
Let $(T,\tau)$ be of type I, J or K, and let $\rho$ be a balanced legal signing
of $G$ with at most seven walls. Suppose that the centre is an end of a wall of
$\rho$. In type I suppose also that the third arm is an end of a wall of
$\rho$. Then $\rho$ is an orientable $2$-bisection.
\end{lemma}

\begin{proof}
We have at most nine walls and hubs together. In types J and K the hub in $T$
is adjacent to the centre, and \Cref{cw:forced} applies. In type I the edge
between the centre and the third arm is a nonrim edge. The wall at the centre
is the only agreement of $\rho$ at the centre, so this nonrim edge is
alternating. Both its ends are ends of walls, and \Cref{cw:forced} applies
again.
\end{proof}

\subhd{Matched pins}
We now remove the possibility that a pin is matched.

\begin{theorem}\label{fs:matched}
Let $(T,\tau)$ be as in \Cref{fs:types}. If some pin is matched, then $G$ has an
orientable $2$-bisection.
\end{theorem}

\begin{proof}
By \Cref{fs:types} the configuration is standard, and either exactly one pin is
matched, or exactly two pins are matched, which have opposite signs and are in
different rows. By \Cref{ds:matched} we may assume that two pins $p,q$ are
matched and that (i)--(iii) of that lemma hold. The type is I or K. We use the
letters and signs of \hyperlink{gp:tab:fs:table}{Table~3}, and we may assume that one of the lines
1, 5, 6 holds without reflection.

A vertex $v$ of the exterior that is not a hub is incident with exactly one
nonrim edge. We use the following observation.
\begin{equation}\label{fs:rimstep}
  \parbox{0.85\linewidth}{If $v$ is matched and is neither a hub nor an end
  of an exterior wall, then its agreement is its nonrim edge, and all
  alternating exterior edges at $v$ are rim edges.}
\end{equation}

\subhd{Type K}
Here $p=C$ and $q=d$, and the third row is $\set{A,x}$. By (i) and (ii) the
strings $P_C$ and $P_d$ starting at $C$ and $d$ have even lengths, the tip of
$P_C$ is the negative pin $A$, and the tip of $P_d$ is the positive pin $x$.
Let $h$ be the hub in the exterior. The contacts of the hub $a$ are $b,A,x$. In
particular $A$ and $x$ are not hubs, their nonrim edges lead to $a$, and
their exterior edges are rim edges. Neither of them is adjacent to $h$, since
the hubs have distance at least four.

We claim that $P_C$ together with $A$ forms a path in $D$. The string starts
at the vertex $C$ of $D$. Suppose that the claim is false, and let $v$ be the
first vertex of $P_C$ such that the edge $vu$ from $v$ to the next vertex $u$
of the string, or to its tip, is not an edge of $D$. Then $v$ is on $D$ and
$vu$ is a nonrim edge. By \eqref{fs:rimstep} the vertex $v$ is an end of the
exterior wall. The vertex $u$ is not the tip $A$, whose exterior edges are rim
edges. So $u$ is matched. If $u$ is not a hub, then $u$ is an end of
the exterior wall by \eqref{fs:rimstep}, because its nonrim edge $vu$ is
alternating. Then $v$ and $u$ are the two ends of the wall and are also joined
by a second edge, which is impossible. So $u=h$. As $h$ is matched and is
not a pin, it has an alternating exterior edge $hu'$ with $u'\ne v$, and $u'$
is the next vertex of the string or its tip. It is not the tip, because $A$ is
not adjacent to $h$. So $u'$ is matched. It is not a hub, and its nonrim edge
$hu'$ is alternating, so $u'$ is an end of the exterior wall by
\eqref{fs:rimstep}. Then $v,u',h$ form a triangle, a contradiction. This
proves the claim. The same argument, with $C,A$ replaced by $d,x$, shows that
$P_d$ together with $x$ forms a path in~$D$.

Going along $D$ from $C$ to $A$ on the first path we use as many edges as
$P_C$ has vertices, which is an even number. Moreover $b\,c\,C$ is a path
of length two in $D$. Hence $A$ and $b$ are in the same class of the
bipartition of $D$. In the same way $x$ and $d$ are joined by a path of even
length in $D$, and $b\,z\,d$ is a path in $D$. Hence $x$ is in this class as
well. So the three contacts $b,A,x$ of the hub $a$ are on $D$ and in the same
class, which contradicts \Cref{pr:split}(iii). In type K the exceptional
case of \Cref{ds:matched} does not occur.

\subhd{Type I}
Here $p=A$ and $q=d$, and the third row is $\set{C,y}$. The strings $P_A$ and
$P_d$ have even lengths. The tip of $P_A$ is $C$ and the tip of $P_d$ is $y$.
There is no exterior wall. The vertices $A$ and $d$ are on $D$. By
\eqref{fs:rimstep} the alternating exterior edges at a matched vertex of $D$
are edges of $D$. Hence both strings and the edges to their tips are contained
in $D$. The string $P_A$ follows the path of $D-T$ that begins at $A$. It ends
when it reaches the free vertex $C$, which is an end of this path. Thus
$P_A\cup\set C$ is the vertex set of one of the two paths of $D-T$, and
$P_d\cup\set y$ is the vertex set of the other. Hence
\begin{equation}\label{fs:cover}
  D-T\ \text{ has vertex set }\ P_A\cup P_d\cup\set{C,y}.
\end{equation}

Let $h_1$ be the exterior neighbour of $C$ outside $P_A$. By (iii) it is
matched. The rim edges at $C$ lead to $c$ and to $P_A$, so $Ch_1$ is the
nonrim edge at $C$, and it is alternating since $C$ is free. If $h_1$ were not
a hub, then $Ch_1$ would also be its nonrim edge, and by \eqref{fs:rimstep}
this edge would be an agreement. So $h_1$ is a hub. In the same way the
exterior neighbour $h_2$ of $y$ outside $P_d$ is a matched hub. The hubs $h_1$
and $h_2$ are different, since otherwise $C\,c\,y\,h_1$ would be a
$4$-circuit. The hub $h_i$ is not a pin, since the pins $A,d,C,y$ are on $D$
and the pins $x,Z$ are free. Let $m_i$ be the mate of $h_i$, and let $g_i$ be
its third neighbour. The edge $h_ig_i$ is alternating.

We show that $g_1$ is not on $D$. The vertices of $T$ are not adjacent to
$h_1$, since $h_1$ is not a pin. Every vertex of $P_A\cup P_d$ is matched, and
its nonrim edge is an agreement by \eqref{fs:rimstep}. So if it is adjacent to
$h_1$, it is $m_1$. The nonrim edge at $y$ leads to $h_2$. By
\eqref{fs:cover} the only vertices of $D$ that can be adjacent to $h_1$ are
therefore $C$ and $m_1$, and $g_1$ is not on $D$. By \Cref{pr:split}(iii) the
number of contacts of $h_1$ on $D$ is odd. Hence $m_1$ is not on $D$ either.
The same argument with $C$ and $y$ exchanged shows that $g_2$ and $m_2$ are not
on $D$. The vertices $g_1,g_2$ are different and are not hubs, as the hubs have
distance at least four. They are in the exterior, because $T\subseteq D$ in
type I. The nonrim edge $h_ig_i$ at $g_i$ is alternating, so $g_i$ is free by
\eqref{fs:rimstep}.

We flip
\[
  S=P_A\cup P_d\cup\set{C,y,h_1,h_2}.
\]
By \eqref{fs:cover} this set contains all exterior vertices of $D$. The
alternating exterior edges at the vertices of $P_A$ and $P_d$ have both ends
in $S$, and so do both exterior edges at $C$ and at $y$. The mate $m_i$ of
$h_i$ is not in $S$, because it is neither on $D$ nor a hub. Hence
the only alternating exterior edges that leave
$S$ are $h_1g_1$ and $h_2g_2$. Their ends outside $S$ are distinct and free. By
\Cref{ds:legal} the signing $\flip\tau S$ is legal in $G-T$. Both edges are
nonrim edges, so $S$ is a short change. The strings $P_A,P_d$ have even lengths,
the pins $C,y$ have opposite signs, and the hubs have opposite signs in type I.
Hence $\tau(S)=0$.

The flipped pins are $A,d,C,y$. The pins $x$ and $Z$ are free and hence are
not in $S$. In $\flip\tau S$ both pins of the row $\set{A,x}$ are positive and
both pins of the row $\set{Z,d}$ are negative. The pins $C$ and $y$ have
opposite signs. They are free in $\tau$ and all their exterior neighbours are
flipped, so they are unloaded. By \Cref{ds:fill}(iii) the signing
$\flip\tau S$ has a balanced legal filling. The configuration is standard, so
the filling is an orientable $2$-bisection by \Cref{ds:short}.
\end{proof}

\section{Orientation of long changes at the first star}\label{sec:orient1}

In this section we prove that the long changes of \Cref{sec:descent} give
orientable signings if they are made at a star of type I, J or K. We use the
flow identity of \Cref{sec:flow}. The hypotheses of \Cref{fl:criterion} fail
for these types, because a hub in the exterior can contribute a full unit to
the base correction. We replace them by a finite check of the terms that
depend on the pins, the arms, the hubs and the exterior wall.

\subhd{Setting}
The assumptions at the beginning of \Cref{sec:first} are in force, and
$(T,\tau)$ is a star configuration of type I, J or K as in
\Cref{fs:typedef}, all of whose pins are free. We use the pin numbers
introduced before \eqref{fs:normal}, and we negate $\tau$ if necessary, so
that the outside ends are those in \eqref{fs:normal}. The configuration may
come from \Cref{fs:types}, or it may have been obtained later from another
signing. We use only the following facts.
\begin{enumerate}
\item[(F1)] The hubs are not adjacent. For $i=1,2$ the contact $x_i$ is on
$D$, and $a_i,b_i$ are on one rim, in opposite classes of its bipartition.
\item[(F2)] The vertices of $T$ other than hubs are on $D$. In types J and K
exactly one hub is in the exterior, and it is not a pin. In type I both hubs
are in the exterior. A hub that is a pin is not an outside end, so it is one
of the pins $1,2$.
\item[(F3)] Every rim other than $D$ lies in the exterior and alternates in
$\tau$. We continue to call these rims auxiliary.
\item[(F4)] The missing incidences are one at each outside end and one at
each end of the exterior wall, if there is one. The base paths, that is, the
base components that are paths, are contained in $D$ and cover all vertices of
$D-T$. In type I there are two base paths. One joins the outside end $0$ to
$4$ or $5$, and the other joins $3$ to the remaining one of $4,5$. In type J
there is one base path, with ends $0$ and $2$. In type K the wall is $w_1w_2$,
and the two base paths join $0$ to $w_1$ and $3$ to $w_2$.
\end{enumerate}
In type J, with this normalisation, the exterior hub is positive. In type K
the exterior hub and the wall have opposite signs.

The base components other than base paths are the auxiliary rims. An
outside end is free, and the ends of the wall are matched. Therefore the
two ends of every base path are different.

\subhd{Fillings with one parameter}
Let $S$ be a set of exterior vertices, let $p$ be a pin and let
$t\in\set{1,-1}$. The $(p,t)$-\emph{filling} of $\flip\tau S$ gives the sign
$\tau(p)$ to the arm of $p$, the sign $t$ to the two other arms, and $-t$ to
the centre. The sum of these signs is $\tau(p)+t$, so the filling is balanced
if and only if
\begin{equation}\label{o1:sum}
  \tau(S)=\tfrac12\bigl(\tau(p)+t\bigr).
\end{equation}
For $t=\tau(p)$ this is the first filling of \Cref{ds:fill} with
$s=\tau(p)$, and for $t=-\tau(p)$ it is the one-pin filling at $p$. Let $p,q$
be pins of opposite signs in different rows. In a two-pin filling the arms of
$p,q$ have the signs $\tau(p),\tau(q)$, the third arm has some sign $t'$
and the centre has sign $-t'$. If $t'=\tau(q)$, this is the
$(p,-\tau(p))$-filling, and if $t'=\tau(p)$, it is the $(q,-\tau(q))$-filling.
The first theorem of this section treats path changes.

\begin{theorem}[Path changes]\label{o1:path}
Let $S$ be the vertex set of an alternating exterior path from a pin $p$ to a
vertex $\ell$, where $\ell=p$ is allowed. Then the
$(p,\tau(\ell))$-filling of $\flip\tau S$ is balanced and orientable. In
particular every legal first, one-pin or two-pin filling belonging to a path
change from $p$ is an orientable $2$-bisection, where for a two-pin
filling $\ell$ is the second pin.
\end{theorem}

The path may contain further pins, and edges of $G$ that join two of its
vertices without belonging to it do not matter.
The second theorem treats circuit changes.

\begin{theorem}[Circuit changes]\label{o1:circuit}
In each of the following cases the stated filling of $\flip\tau S$ is balanced
and orientable. If it is legal, then it is an orientable $2$-bisection.
\begin{enumerate}
\item We have $S=V(W)$ for an alternating circuit $W$ of the exterior, $p$ is
any pin, and the filling is the $(p,-\tau(p))$-filling.
\item We have $S=V(W)\cup V(P)$, where $W$ is an alternating circuit of the
exterior and $P$ is an alternating exterior path from a pin $p$ to a vertex
$\ell$ that is disjoint from $W$. The filling is the $(p,\tau(\ell))$-filling.
\item The set $S$ is the set flipped in \Cref{ds:circuit} after a
continuation that adds the vertices $y_1,\dots,y_t$ with $t\ge1$. No two
vertices of $W$ are mates, and $r$ is not adjacent to $h$. The filling is
the $(p,\tau(y_t))$-filling.
\end{enumerate}
In particular every balanced legal filling provided by \Cref{ds:circuit} and
\Cref{ds:contfill}(i) is an orientable $2$-bisection if the two conditions in
\textup{(iii)} hold or no vertex is added.
\end{theorem}

In (i) the circuit may contain pins, and $p$ may be one of them. This
covers the change in which only $W$ is flipped and the common recipient on $W$
is a pin.

\subhd{Branch changes}
We use a definition of branch changes that covers the set in
\Cref{ds:fork}(iv) and two variants.

\begin{definition}\label{o1:branchdef}
A \emph{branch tree} is a tree $F$ in the exterior with alternating edges, in
which one vertex $h$ has degree three, a pin $p$ and two further vertices $e,o$
have degree one, and all other vertices have degree two, such that the
following hold.
\begin{enumerate}
\item We have $\tau(e)=\tau(h)$ and $\tau(o)=-\tau(h)$.
\item Every vertex of sign $-\tau(h)$ on the path of $F$ from $h$ to $e$ is
matched. Every vertex of sign $-\tau(h)$ on the path from $h$ to $o$ is
matched, except that $o$ may be free if it is adjacent to $h$.
\end{enumerate}
The path from $h$ to $e$ is the \emph{even side}, the path from $h$ to $o$ is
the \emph{odd side}, and the path $p=v_0,v_1,\dots,v_k,h$ is the \emph{stem}
of $F$. The \emph{branch change} of $F$ consists of the set $S=V(F)$ and the
$(p,-\tau(h))$-filling.
\end{definition}

The filling is balanced. The path from $p$ to $h$ has sum
$(\tau(p)+\tau(h))/2$, the vertices of the even side other than $h$ have sum
zero, and those of the odd side have sum $-\tau(h)$. So $\tau(S)$ is
$(\tau(p)-\tau(h))/2$, as required by \eqref{o1:sum}.

The orientation of a branch change depends on the nonrim edges of its stem.
Recall that $\sib p$ is the sibling of~$p$.
This leads to the following definition.

\begin{definition}[Admissible approaches]\label{o1:admissible}
Let $F$ be a branch tree with stem $v_0,\dots,v_k,h$, where $p=v_0$. The
approach $v_0,\dots,v_k$ is \emph{admissible} for $F$ if one of the following
holds.
\begin{enumerate}
\item[(R)] \emph{Rim approach.} Among the edges
$v_0v_1,\dots,v_{k-1}v_k$ there is no nonrim edge, or there is exactly one,
or there are exactly two and they are the two consecutive edges
$v_iv_{i+1},v_{i+1}v_{i+2}$ at a hub $v_{i+1}$. If there is a nonrim edge
among them and $p$ is neither an outside end nor a hub, then the following
holds in addition. Let $v_iv_{i+1}$ be the first nonrim edge. Then
$\tau(v_i)=\tau(p)$, and there is a path $Q$ from $p$ to $\sib p$ all of
whose edges are base edges, which contains the edges
$v_0v_1,\dots,v_{i-1}v_i$ and contains neither an edge of the path
$v_i,v_{i+1},\dots,v_k,h$ nor an edge of the even side.
\item[(C)] \emph{Column approach.} There are an integer $r$ with
$1\le r\le k+1$, vertices $z_1,\dots,z_r$ and vertices $L_{j,i}$ for
$1\le j\le r$ and $1\le i\le3$, all distinct and in the exterior, such that
the following hold. The vertices $L_{1,1},L_{1,2},L_{1,3}$ are the three pins
of sign $\tau(p)$. The vertex $z_j$ is adjacent to $L_{j,1},L_{j,2},L_{j,3}$,
and $L_{j,i}$ is adjacent to $L_{j+1,i}$ for $j<r$. All these edges are
alternating. We have $v_{j-1}=L_{j,1}$ for $1\le j\le r$, and $F$ contains
none of the vertices $z_j$, $L_{j,2}$, $L_{j,3}$. Among the edges
$v_{r-1}v_r,\dots,v_{k-1}v_k$ there is no nonrim edge, or there is exactly
one, or there are exactly two and they are the two consecutive edges at a hub.
\end{enumerate}
\end{definition}

The last edge $v_kh$ is not restricted. An approach with $k=0$ is a rim
approach.
The third theorem treats branch changes.

\begin{theorem}[Branch changes]\label{o1:branch}
Let $F$ be a branch tree whose approach is admissible. Then the
filling of the branch change of $F$ is balanced and orientable. If it is
legal, then it is an orientable $2$-bisection.
\end{theorem}

This theorem is applied to three kinds of branch trees. Their legality is
proved where they are used.
\begin{itemize}
\item \emph{Fork changes.} In \Cref{ds:fork}(iv) the vertices of the two sides
other than $h$ are matched, the lengths of the prefixes are even and odd, and
the filling is the $(p,-u)$-filling. So the set $S$ of that lemma is the
vertex set of a branch tree.
\item \emph{A free odd leaf.} Let $h$ be an ordinary vertex whose neighbours
are two pins $p,q$ with $\tau(p)=\tau(q)$ and a matched vertex, and let $P$ be
an initial segment of positive even length of the string traversed from $h$.
Then $\set{p,h,q}\cup P$ is the vertex set of a branch tree with $k=0$ and
$o=q$. The vertex $o$ is free and adjacent to $h$. Since $\tau(h)=-\tau(p)$,
the filling is the first filling with all arms of sign $\tau(p)$.
\item \emph{An ordinary vertex on the even side.} Let $f$ be an ordinary
vertex whose neighbours are a pin $p$ and two matched vertices $m,n$, let $h$
be an ordinary vertex adjacent to $m$, and let $P$ be an initial segment of
positive even length of a string traversed from $h$ that contains neither $m$
nor $n$. Then $\set{p,f,n,m,h}\cup P$ is the vertex set of a branch tree with
branch vertex $f$, $k=0$ and $o=n$. Its even side is $f,m,h$ followed by $P$.
The only free vertex on it other than $f$ is $h$, and $\tau(h)=\tau(f)$. The
filling is again the first filling with all arms of sign $\tau(p)$.
\end{itemize}

\subhd{Obligations for the approaches}
Approaches are constructed in \Cref{sec:clear,sec:three}. There the
following has to be verified for \Cref{o1:branch}.
\begin{itemize}
\item In \Cref{sec:clear}: up to $v_k$ the approach uses at most one nonrim
edge, or two consecutive ones through a hub. Suppose that $p$ is neither an
outside end nor a hub. Then both exterior edges at $p$ are rim edges. If the
approach leaves the rim, it does so at a vertex $v_i$ with $i$ even, and the
rim continued from $p$ through $v_i$ reaches $\sib p$ inside the exterior
along alternating edges. The rest of the stem does not return to an edge of
this rim interval. The even side has no edge in it either. This last condition
holds if all vertices of the interval are free, since every edge of the even
side has a matched end by \Cref{o1:branchdef}(ii).
\item In \Cref{sec:three}: the levels satisfy the conditions in (C), the
branch tree avoids the centres and the leaves in the two other columns, and
after the last level the approach uses at most one nonrim edge, or two
consecutive ones through a hub.
\end{itemize}

\subhd{Local patterns}
Let $\sigma'$ be the $(p,t)$-filling of $\flip\tau S$ for one of the changes
above, and suppose that it is balanced. As in \Cref{sec:flow} let
$X\subseteq V$ be a set that does not contain the centre, let $Y=X\setminus T$
and let $\varepsilon\in\set{1,-1}$. We call a vertex \emph{special} if it is a
hub in the exterior or an end of the exterior wall. Let $\omega$ be $1$ if
the exterior wall exists and is in $\cut X$, and $0$ otherwise. Let $\sep$ be
the number of base paths with exactly one end in $X$. We put
\begin{align}
  \cbd&=\tv{\varepsilon t=-1}-\varepsilon\tau(p)\tv{p\in X},\label{o1:cbd}\\
  \rec&=\corb(Y)-\omega-\sum_\alpha\row_\alpha+\cbd .\label{o1:rec}
\end{align}
The numbers $\sep$, $\cbd$ and $\rec$ are determined by finitely many data,
namely by
\begin{itemize}
\item the \emph{local table}, which consists of the type, in type I the
information which hubs are pins and which of the pins $4,5$ is on the same
base path as $0$,
\item the \emph{membership bits}, which tell for each of the six pins, the
three arms, the exterior hubs and the ends of the exterior wall whether it is
in $X$,
\item the \emph{start} $p\in\set{0,\dots,5}$ and the signs $t$ and
$\varepsilon$.
\end{itemize}
We call such a choice of data a \emph{row}. In type I the positive hub may be
the pin $1$ and the negative hub may be the pin $2$, independently, and this
gives eight local tables. A hub that is a pin has one membership bit. Types J
and K give one table each. In type K we take the wall positive and the
exterior hub negative. The opposite case arises by negating $\tau$ and
renumbering the pins, so it is covered by the two values of $\varepsilon$ and
the choices of the start. Explicitly,
\begin{equation}\label{o1:explicit}
  \corb(Y)=\varepsilon\sum_{H}\tau(H)+\frac\varepsilon2\sum_{v}\tau(v),
\end{equation}
where $H$ runs over the exterior hubs in $X$ and $v$ over the outside ends and
the ends of the exterior wall that are in $X$. The row cost
$\row_\alpha$ is given by \eqref{fl:rowdef}, where the arm of $p$ has new sign
$\tau(p)$ and the two other arms have new sign $t$. There are $344064$
rows. Let us say that a row is a \emph{hub row} if $X$ contains no outside end
and no end of the exterior wall, and contains an exterior hub $H$ that is not a
pin and has $\varepsilon\tau(H)=1$.
The following bounds hold for all rows; they are verified by a computer
enumeration.

\begin{lemma}[Finite check]\label{o1:check}
The following hold for all rows.
\begin{enumerate}
\item We have $\rec\le2+\frac12\sep$. If equality holds, then the row is a hub
row.
\item Suppose that the type is K, that the exterior hub $H$ and an end $w$ of
the exterior wall are on different sides of the cut, and that the one of $H,w$
that is in $X$ is negative in direction $\varepsilon$. Then
$\rec\le\frac12\sep$.
\end{enumerate}
Put $\spare=2(\rec-1)$, and consider the rows with $\spare\ge\sep$ in
which moreover $\spare\ge2$ if the row is a hub row. For each of them the
following hold.
\begin{enumerate}[resume]
\item We have $\spare\le2$ and $\omega=0$. No special vertex in $X$ is
negative in direction $\varepsilon$. If $\varepsilon t=1$, then every special
vertex that is positive in direction $\varepsilon$ is in~$X$.
\end{enumerate}
Suppose in addition that some positive integer at most $\spare$ has the parity
of $\sep$, and let $m$ be the largest one. Let $c$ be the number of edges of
$\cut X$ that are incident with a vertex of $T$, and let $i$ be the number of
pins of sign $\tau(p)$ in $X$.
\begin{enumerate}[resume]
\item We have $i\le2$. If $i\ge1$, then $\spare=1$, or $i=1$, $p\in X$ and
$\varepsilon\tau(p)=-1$.
\item If $i=0$, and the edges counted by $c$ form a matching, then $c+m\le2$.
\item If the edges counted by $c$ form a matching, then $c+m\le3$.
\item If they form a matching and $c+m=3$, then $p\in X$, $\sib p\notin X$,
$\varepsilon\tau(p)=-1$, and $p$ is neither an outside end nor a hub. If
moreover $m=2$, then $\varepsilon t=-1$, and every exterior hub that is
positive in direction $\varepsilon$ is in~$X$.
\end{enumerate}
\end{lemma}

\begin{proof}
The rows are enumerated by a computer and the assertions are tested for each
of them. There are $67$ rows with equality in (i). The numbers of
rows that satisfy the hypotheses of (iii), of (iv), of (vi) and of (vii) are
$482$, $247$, $229$ and $17$. All quantities are integers after
multiplication by two.
\end{proof}

\subhd{Savings near a hub}
The next lemma excludes equality in \Cref{o1:check}(i).

\begin{lemma}\label{o1:hubsav}
Suppose that $X$ gives a hub row, and let $H$ be a hub in $X$ that is not in
$T$, is not a pin and has $\varepsilon\tau(H)=1$. Let $\varphi$ be a selection
for which every edge of a base path in $\cut Y$ saves at least $\frac12$.
Then the edges of base paths in $\cut Y$ and the edges at $H$ in $\cut Y$
together save at least $1$.
\end{lemma}

\begin{proof}
The hub $H$ is not adjacent to an arm, since it is not a pin, and it is
not adjacent to the centre, whose neighbours are the arms. So its contact
$x$ on $D$, which exists by (F1), is in the exterior and lies on a base path
$B$. If $x\notin X$, then the edge $Hx$ is in $\cut Y$. It is an agreement, or
it is alternating with its positive end in $Y$ and has $\beta(Hx)=0$. In both
cases it saves at least $1$ by \eqref{fl:sav}. If $x\in X$, then $B$ has an
edge in $\cut Y$ on either side of $x$, because both ends of $B$ are outside
$X$ in a hub row. These two edges save at least $\frac12$ each.
\end{proof}

\Needspace{6\baselineskip}
We now combine the flow identity with \Cref{o1:check,o1:hubsav}.

\begin{lemma}\label{o1:nonbranch}
Let $\varphi$ be a selection such that $\cors(Y)\le\cbd$, all savings are
non-negative, and every edge of a base path in $\cut Y$ saves at least
$\frac12$. Then $\varepsilon\sigma'(X)-d(X)<2$.
\end{lemma}

\begin{proof}
The exterior wall saves $\omega$. Let $\Sigma$ be the total saving of all
other exterior edges in $\cut Y$. By \eqref{fl:id} and \eqref{o1:rec} we have
$\varepsilon\sigma'(X)-d(X)\le\rec-\Sigma$. A base path with exactly one end
in $X$ has an edge in $\cut Y$, so $\Sigma\ge\frac12\sep$. By
\Cref{o1:check}(i) we get $\rec-\Sigma\le2$. If equality holds, then
$\rec=2+\frac12\sep$ and $\Sigma=\frac12\sep$. The row is a hub row,
so no end of a base path is in $X$. Hence $\sep=0$ and $\Sigma=0$, which
contradicts \Cref{o1:hubsav}.
\end{proof}

\begin{proof}[Proof of \Cref{o1:path}]
The sum of the signs on the path is $(\tau(p)+\tau(\ell))/2$, so the filling
is balanced by \eqref{o1:sum} with $t=\tau(\ell)$. We select the edges of the
path. By \eqref{fl:pathcor},
\[
  \cors(Y)=-\varepsilon\tau(p)\tv{p\in X}-\varepsilon t\,\tv{\ell\in X}
  \le\cbd .
\]
By \Cref{fl:savings} the savings satisfy the hypotheses of
\Cref{o1:nonbranch}. Hence $\varepsilon\sigma'(X)-d(X)<2$ for all
$X$ not containing the centre and both values of $\varepsilon$, and $\sigma'$
is orientable by the remarks at the beginning of \Cref{sec:flow}.

The first and the one-pin filling at $p$ belong to the cases
$\tau(\ell)=\tau(p)$ and $\tau(\ell)=-\tau(p)$. In a two-pin filling
the path has the ends $p$ and $\ell$, which are pins of opposite signs in
different rows. As shown after \eqref{o1:sum}, it is the
$(p,\tau(\ell))$-filling or the $(\ell,\tau(p))$-filling. In the second case
we traverse the path from $\ell$ to $p$.
\end{proof}

\subhd{Circuits without a continuation}
\begin{proof}[Proof of \Cref{o1:circuit}, cases \textup{(i)} and
\textup{(ii)}]
The sum of the signs on $W$ is zero. So the fillings are balanced by
\eqref{o1:sum}, with $t=-\tau(p)$ in (i) and $t=\tau(\ell)$ in (ii). We
select all edges of $W$ and, in (ii), the edges of $P$. Every vertex $v$ of
$W$ has $\varphi(v)=2$ and contributes nothing to $\cors(Y)$. In (ii)
$\cors(Y)$ is therefore given by \eqref{fl:pathcor} and is at most $\cbd$. In
(i) we have $\cors(Y)=0$ and
$\cbd=\tv{\varepsilon\tau(p)=1}-\varepsilon\tau(p)\tv{p\in X}\ge0$. The
selection takes only the values $0$ and $1$, and \Cref{fl:savings} and
\Cref{o1:nonbranch} give the result as before.
\end{proof}

\subhd{Circuits with a continuation}
In case (iii) of \Cref{o1:circuit} we use the selection
of \Cref{fl:circuit}(ii). A base edge of $W$ may then save nothing, and a
nonrim edge of $W$ may have a negative saving. We therefore need to know
where the nonrim edges of $W$ are.

\begin{lemma}\label{o1:closing}
Let $W$, $h$ and $r$ be as in \Cref{o1:circuit}(iii). Then $h$ and $r$ are not
hubs, and one of the following holds.
\begin{enumerate}
\item The circuit $W$ is an auxiliary rim.
\item The type is K, and $W$ contains exactly one end $w$ of the exterior wall.
For one vertex $z\in\set{h,r}$ the circuit $W$ consists of a path $I$ from $z$
to $w$ and a \emph{closing connection}. The path $I$ is contained in a base
path of which $w$ is an end, and it contains $h$ and $r$. The closing
connection is a nonrim edge $wz$, or it is the path $w\,H\,z$, where $H$ is
the exterior hub.
\end{enumerate}
\end{lemma}

\begin{proof}
All vertices of $W$ other than $h,r$ are matched. We use the following
observation. If a matched vertex that is not a hub is incident with an
alternating nonrim edge, then its agreement is a rim edge, so the vertex is an
end of the exterior wall. The two ends of the wall are mates, so at most one of
them is on $W$.

Suppose that a hub $H$ is on $W$. Its two neighbours on $W$ are joined to it by
alternating nonrim edges and are not hubs. So each of them is $h$, $r$ or an
end of the wall. If $H\in\set{h,r}$, then neither neighbour is in $\set{h,r}$,
since $h$ and $r$ are not adjacent, and both would be ends of the wall, a
contradiction. This shows that $h$ and $r$ are not hubs. If $H$ is matched,
then its two neighbours on $W$ have the same sign, so they cannot be
$h$ and $r$ together as $\tau(h)=-\tau(r)$. Thus
one of them is an end $w$ of the wall and the other is in $\set{h,r}$. In
particular the type is K, and $H$ is the only hub in the exterior.

Consider a nonrim edge of $W$ that is not incident with a hub. By the
observation each of its ends is $h$, $r$ or an end of the wall. As $h,r$ are
not adjacent, it joins an end $w$ of the wall to $h$ or $r$.

Suppose first that no end of the wall is on $W$. Then $W$ has no nonrim edge,
and $W$ is a rim. It is contained in the exterior, while $D$ has vertices in
$T$ by (F2). Hence (i) holds.

Now let an end $w$ of the wall be on $W$. Then the type is K. The two
alternating edges at $w$ are its nonrim edge and one rim edge, and both are on
$W$. The nonrim edge leads to a vertex $z\in\set{h,r}$ or to the hub $H$. In
the first case $H$ is not on $W$, since otherwise $w$ would have a second
nonrim edge, and $wz$ is the only nonrim edge of $W$. In the second case the
other neighbour of $H$ on $W$ is a vertex $z\in\set{h,r}$, and $wH,Hz$ are the
only nonrim edges of $W$. In both cases the rest of $W$ is a path $I$ from $z$
to $w$ whose edges are alternating exterior rim edges, that is, base edges.
It is contained in a base component that contains $w$. This is a base path
with end $w$. Every vertex of $W$ except possibly $H$ is on $I$.
\end{proof}

\Needspace{7\baselineskip}
For a circuit $W$ as in \Cref{o1:closing}(ii) the savings are estimated as
follows.

\begin{lemma}\label{o1:interval}
Let $W$ be as in \Cref{o1:closing}(ii), and let $\varphi$ be the selection of
\Cref{fl:circuit}(ii). Let $\Sigma$ be the total saving of the exterior edges
in $\cut Y$ other than the wall. We call $X$ \emph{exceptional} if the
closing connection is $w\,H\,z$, the vertices $H,w$ are on different sides of
the cut, and the one of them that is in $X$ is negative in direction
$\varepsilon$.
\begin{enumerate}
\item We have $\Sigma\ge\frac12\sep$ if $X$ is not exceptional, and
$\Sigma\ge\frac12\sep-1$ if $X$ is exceptional.
\item If $X$ gives a hub row, then $X$ is not exceptional and $\Sigma>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $B$ be the base path containing $I$, and let $q$ be its end other than
$w$. By \eqref{fl:weights} the value of $\varphi$ is $\frac12$ on the edge of
the closing connection at $z$, because this edge is the first or the last edge
on one of the two paths of $W$ between $h$ and $r$. These paths have odd length
at least $3$, so $\varphi(wH)=\frac32$ if the closing connection is $w\,H\,z$.
By \Cref{fl:circuit}(ii) the edges of $I$ have savings $0$, $1$ or $2$. The
edges outside $W$ have non-negative savings, and those of them that are base
edges save at least $\frac12$.

(i) Let $\zeta=\tv{\text{exactly one of }z,w\text{ is in }X}$ and let
$\Sigma_0$ be the total saving of the edges of the closing connection in
$\cut Y$. We claim that
\begin{equation}\label{o1:closingsav}
  \Sigma_0\ge\tfrac12\zeta,\qquad\text{or $X$ is exceptional and }
  \Sigma_0\ge\tfrac12\zeta-1 .
\end{equation}
If the closing connection is the edge $wz$, it saves $\frac32$ or $\frac12$
when it is in $\cut Y$, and the claim holds. Let it be $w\,H\,z$. If $H$ and
$w$ are on the same side, then the only edge that can be in $\cut Y$ is $Hz$.
It saves at least $\frac12$, and it is in $\cut Y$ if $\zeta=1$. Suppose that
$H$ and $w$ are on different sides. If the one in $X$ is positive, then $wH$
saves $\frac52$ and the claim holds. If it is negative, then $wH$ saves
$-\frac12$. If in addition $\zeta=1$, then $\Sigma_0=-\frac12$. If $\zeta=0$,
then $Hz$ is in $\cut Y$ as well and $\Sigma_0\ge0$. This proves
\eqref{o1:closingsav}.

The base path other than $B$ has all its edges outside $W$, so it contributes
at least $\frac12$ to $\Sigma$ if exactly one of its ends is in $X$. The part
of $B$ from $q$ to $z$ has all its edges outside $W$ and contributes at least
$\frac12$ if exactly one of $q,z$ is in $X$. If exactly one of $q,w$ is in $X$,
then exactly one of $q,z$ is in $X$ or $\zeta=1$. Together with
\eqref{o1:closingsav} we obtain (i).

(ii) The only exterior hub is $H$. In a hub row $w\notin X$, $H\in X$ and
$\varepsilon\tau(H)=1$, so $X$ is not exceptional. By the estimates above all
savings of single edges are non-negative, except possibly on the closing
connection, for which $\Sigma_0\ge0$. Suppose that $\Sigma=0$. Then
$\Sigma_0=0$ and every edge of $\cut Y$ outside the closing connection saves
zero. In particular no base edge outside $I$ is in $\cut Y$, and $\zeta=0$ by
\eqref{o1:closingsav}, so $z\notin X$. If $H$ were on $W$, then $wH$ would be
in $\cut Y$ with its positive end in $Y$ and would save $\frac52$, and $Hz$
would save $\frac32$. So $H$ is not on $W$. Each edge at $H$ is a nonrim edge,
and if it is in $\cut Y$, it is an agreement or has its positive end in $Y$ and
saves at least $1$. Hence all three contacts of $H$ are in $X$. They are in the
exterior, since $H$ is not a pin.

We show that some contact $y$ of $H$ is on $D$ and has sign $-\tau(H)$. Let
$x,a,b$ be the contacts of $H$, where $x$ is on $D$ and $a,b$ are as in (F1).
As $\tau$ is legal, at most one of the edges $Hx,Ha,Hb$ is an agreement. If it
is not $Hx$, we take $y=x$. If it is $Hx$, then $a$ and $b$ have equal
signs. They are in opposite classes of one rim, so this rim does not
alternate. By (F3) it is $D$, and we take $y=a$.

The vertex $y$ is on a base path, whose ends are not in $X$, while $y\in X$.
Only edges of $I$ can be base edges in $\cut Y$. If $y$ were not on $I$, then
going along its base path in a direction in which there is no edge of
$I$ we would reach an end of this path without crossing the cut, a
contradiction. So $y$ is on $I$. Also $y\ne z,w$, since these vertices
are not in $X$. The edge $Hy$ is an alternating nonrim edge and $y$ is not an
end of the wall. By the observation in the proof of \Cref{o1:closing} the
vertex $y$ is not matched. So $y$ is the vertex of $\set{h,r}$ different from
$z$, and $\varepsilon\tau(y)=-1$.

We follow $I$ from $y$ to $w$. This is a part of one of the two paths of $W$
between $h$ and $r$, so the values of $\varphi$ on its edges are
$\frac12,\frac32,\frac12,\dots$ in this order. Since $w\notin X$, some of
these edges are in $\cut Y$. Let the first of them be the $j$-th edge. Its
end in $Y$ is at distance $j-1$ from $y$. If $j$ is odd, then its value is
$\frac12$ and it saves $1$. If $j$ is even, then its end in $Y$ is positive in
direction $\varepsilon$, its value is $\frac32$, and it saves $2$. This
contradicts $\Sigma=0$.
\end{proof}

\begin{proof}[Proof of \Cref{o1:circuit}, case \textup{(iii)}]
The sum of the signs on $W$ is zero, and
$\tau(y_1)=-\tau(r)=\tau(h)$. If $h=p$, then the sum on $S$ is the sum on the
path $y_1,\dots,y_t$, which is $(\tau(p)+\tau(y_t))/2$. If $h$ is ordinary,
then $\tau(v_k)=-\tau(h)$, and the sum is
\[
  \tfrac12\bigl(\tau(p)+\tau(v_k)\bigr)
  +\tfrac12\bigl(\tau(h)+\tau(y_t)\bigr)
  =\tfrac12\bigl(\tau(p)+\tau(y_t)\bigr).
\]
So the filling is balanced. By \Cref{fl:circuit}(ii) the correction
$\cors(Y)$ is given by \eqref{fl:pathcor} with $\ell=y_t$, and hence it is at
most $\cbd$ with $t$ in \eqref{o1:cbd} replaced by the sign $\tau(y_t)$ of
the filling.

If $W$ is an auxiliary rim, then all edges of $W$ are base edges and have
non-negative savings by \Cref{fl:circuit}(ii). The edges of the base paths
are not on $W$ and save at least $\frac12$ if they are in $\cut Y$. So
\Cref{o1:nonbranch} applies.

By \Cref{o1:closing} it remains to consider case (ii) of that lemma. With
$\Sigma$ as in \Cref{o1:interval} we have
$\varepsilon\sigma'(X)-d(X)\le\rec-\Sigma$. If $X$ is exceptional, then
$\rec\le\frac12\sep$ by \Cref{o1:check}(ii), and $\Sigma\ge\frac12\sep-1$. So
the difference is at most $1$. If $X$ is not exceptional, then
$\Sigma\ge\frac12\sep$, and the difference is at most $2$ by
\Cref{o1:check}(i). Equality would imply that the row is a hub row, that
$\sep=0$ and that $\Sigma=0$, which is excluded by \Cref{o1:interval}(ii).
In all cases $\varepsilon\sigma'(X)-d(X)<2$.

For the last statement of the theorem, let no vertex be added in
\Cref{ds:circuit} or \Cref{ds:contfill}. In case (a) of \Cref{ds:circuit} the
filling is the one-pin filling at $p$, and case (i) of the theorem applies. In
case (b) we have $\tau(r)=\tau(v_k)$ if $r$ exists. The
filling is the $(p,\tau(v_k))$-filling, and case (ii) applies with the path
$v_0,\dots,v_k$. If vertices are added, then the filling in
\Cref{ds:contfill}(i) is the $(p,\tau(y_t))$-filling.
\end{proof}

\subhd{Branch cuts}
\begin{proof}[Proof of \Cref{o1:branch}]
Let $\sigma'$ be the filling, and put $u=\tau(h)$, $s=\tau(p)$ and $t=-u$.
Suppose that $\sigma'$ is not orientable. Among all violating sets for
$\sigma'$ we choose a set $X$ for which $d(X)$ is minimum. The complement of
$X$ has the same properties, so we may assume that $X$ does not contain the
centre. Let $\varepsilon$ be the sign of $\sigma'(X)$. By \Cref{cw:min},
\begin{equation}\label{o1:minimum}
  d(X)\ge4,\quad\varepsilon\sigma'(X)-d(X)\ge2,\quad\text{and the edges of
  $\cut X$ form a matching.}
\end{equation}
We select the edges of $F$ and apply \Cref{o1:check} to the row given by $X$,
$\varepsilon$, $p$ and $t$. All savings are non-negative, and base edges in
$\cut Y$ save at least $\frac12$, by \Cref{fl:savings}. The number $\cbd$ is
the number $D$ of \Cref{fl:branch}. If $\cors(Y)\le\cbd$, then
\Cref{o1:nonbranch} contradicts \eqref{o1:minimum}. So by \Cref{fl:branch} we
have $\cors(Y)=\cbd+1$ and
\begin{equation}\label{o1:sides}
  \text{either $\varepsilon u=1$, $h,o\in X$, $e\notin X$, or
  $\varepsilon u=-1$, $h,o\notin X$, $e\in X$.}
\end{equation}
Let $\Sigma$ be the total saving of the exterior edges in $\cut Y$ other than
the wall. From \eqref{fl:id} and \eqref{o1:rec} we get
$2\le\rec+1-\Sigma$, that is,
\begin{equation}\label{o1:budget}
  \Sigma\le\tfrac12\spare .
\end{equation}
Since $\Sigma\ge\frac12\sep$, and $\Sigma\ge1$ in a hub row by
\Cref{o1:hubsav}, the hypotheses of \Cref{o1:check}(iii) are satisfied. So
$\Sigma\le1$, the wall is not in $\cut X$, and the statements on special
vertices hold.

\subhd{Nonrim edges of the tree}
Let $xy$ be an edge of $F$ in $\cut X$ that is a nonrim edge. It is a selected
edge outside the base. If its end in $X$ is positive in direction
$\varepsilon$, then it saves $2$, contrary to $\Sigma\le1$. Hence
\begin{equation}\label{o1:free}
  \text{the end in $X$ of a nonrim edge of $F$ in $\cut X$ is negative in
  direction $\varepsilon$.}
\end{equation}
We show that no such edge is on the even side, on the odd side, or equal to
$v_kh$. Let $xy$ be on one of the two sides, and let $x$ be its end of sign
$-u$. If $x$ is free, then $x=o$ and $xy=oh$, and this edge is not in
$\cut X$ by \eqref{o1:sides}. Otherwise $x$ is matched and is incident with an
alternating nonrim edge. So $x$ is a hub, or its agreement is a rim edge and
$x$ is an end of the wall. In both cases $x$ is special. If
$\varepsilon u=1$, then $x$ is negative in direction $\varepsilon$ and $y$ is
positive. By \eqref{o1:free} we have $x\in X$, which contradicts
\Cref{o1:check}(iii). If $\varepsilon u=-1$, then $x$ is positive and $y$ is
negative, so $x\notin X$ by \eqref{o1:free}. As $\varepsilon t=1$, this
contradicts \Cref{o1:check}(iii) again. Finally consider $v_kh$. If
$\varepsilon u=1$, then $h$ is positive and in $X$. If $\varepsilon u=-1$, then
$h\notin X$ and $v_k$ is positive. In both cases $v_kh$ is not an edge in
$\cut X$ whose end in $X$ is negative.

\subhd{The crossing on the even side}
By \eqref{o1:sides} the vertices $h$ and $e$ are on different sides of the cut.
So the even side has an edge in $\cut X$. It is not a nonrim edge, hence it is
a base edge. Let $n\ge1$ be the number of base edges in $\cut X$. A base path
has an odd number of edges in $\cut X$ if and only if exactly one of its ends
is in $X$, and an auxiliary rim has an even number of them. Thus
$n\equiv\sep\pmod2$. Each of these edges saves at least $\frac12$, so
$n\le\spare$ by \eqref{o1:budget}. Therefore the number $m$ in
\Cref{o1:check} exists, and
\[
  1\le n\le m\le\spare\le2 .
\]
An exterior edge in $\cut X$ that is an agreement, or is neither in $F$ nor in
the base, saves $1$. Together with the edge on the even side this would give
$\Sigma\ge\frac32$. So every edge of $\cut X$ is incident with $T$, is a
base edge, or is a nonrim edge of $F$. By the preceding paragraph the edges of
the third kind are among $v_0v_1,\dots,v_{k-1}v_k$. Let $f$ be their number.
With $c$ as in \Cref{o1:check} we have
\begin{equation}\label{o1:count}
  4\le d(X)=c+n+f\le c+m+f .
\end{equation}

\subhd{Rim approaches}
Let the approach satisfy (R). Two consecutive edges at a hub are not both in
$\cut X$ by \eqref{o1:minimum}, so $f\le1$. By \Cref{o1:check}(vi) we have
$c+m\le3$. Hence \eqref{o1:count} gives $f=1$ and $c+m=3$, and also
$n=m$. By \Cref{o1:check}(vii) we have $p\in X$, $\sib p\notin X$ and
$\varepsilon s=-1$, and $p$ is neither an outside end nor a hub. As $f=1$, the
approach contains a nonrim edge, and there is a path $Q$ as in (R). It joins
$p$ to $\sib p$, so it contains a base edge in $\cut X$. The even side contains
another one, because it has no edge in common with $Q$. Hence $n=m=2$, and
these two are the only base edges in $\cut X$. By \Cref{o1:check}(vii) we have
$\varepsilon u=1$, so $h\in X$.

Let $v_iv_{i+1}$ be the first nonrim edge of the approach, and let $j$ be
$i+1$ if it is the only one and $i+2$ otherwise. The edges
$v_jv_{j+1},\dots,v_{k-1}v_k$ are rim edges, and they are neither on $Q$ nor on
the even side. The same holds for $v_kh$ if it is a rim edge. So none of these
edges is in $\cut X$, and $v_kh$ is not in $\cut X$ if it is a nonrim edge,
as shown above. Therefore $v_j\in X$. We have
$\varepsilon\tau(v_i)=\varepsilon s=-1$, so $v_{i+1}$ is positive in direction
$\varepsilon$. If $j=i+1$, then the only nonrim edge $v_iv_{i+1}$ is in
$\cut X$, and its end $v_{i+1}$ in $X$ is positive, contrary to
\eqref{o1:free}. If $j=i+2$, then $v_{i+1}$ is an exterior hub that is
positive in direction $\varepsilon$, so it is in $X$ by
\Cref{o1:check}(vii). Then $v_{i+1}v_{i+2}$ is not in $\cut X$, and
$v_iv_{i+1}$ is in $\cut X$ with its positive end in $X$, contrary to
\eqref{o1:free}. This completes the proof for rim approaches.

\subhd{Column approaches}
Let the approach satisfy (C). The edges at the centres $z_1,\dots,z_r$ and the
edges $L_{j,i}L_{j+1,i}$ with $i\in\set{2,3}$ are not selected, since $F$ does
not contain $z_j$, $L_{j,2}$ and $L_{j,3}$. We call them level edges. A level
edge in $\cut X$ is an unselected alternating edge, so it saves at least
$\frac12$, and it saves at least $1$ if its end in $X$ is negative in direction
$\varepsilon$ or if it is a nonrim edge. It is different from the edge in
$\cut X$ on the even side, which saves at least $\frac12$. By
\eqref{o1:budget} and $\spare\le2$ at most one level edge is in $\cut X$, and
if there is one, then $\spare=2$ and its end in $X$ is positive in direction
$\varepsilon$.

Suppose that some of the pins $L_{1,1},L_{1,2},L_{1,3}$ are in $X$. By
\Cref{o1:check}(iv) not all of them are in $X$. Hence one of the three level
edges at $z_1$ is in $\cut X$, and $\spare=2$. By \Cref{o1:check}(iv) the pin
$p=L_{1,1}$ is the only one of the three pins in $X$, and
$\varepsilon s=-1$. If $z_1\in X$, then two level edges at $z_1$ are in
$\cut X$. If $z_1\notin X$, then $pz_1$ is a level edge in $\cut X$ whose end
$p$ in $X$ is negative. Both cases are impossible. So none of the three pins
is in $X$, and $c+m\le2$ by \Cref{o1:check}(v).

Every centre $z_j$ is joined to the pins $L_{1,2}$ and $L_{1,3}$ by the paths
\[
  z_j,L_{j,i},L_{j-1,i},\dots,L_{1,i}\qquad(i=2,3).
\]
They consist of level edges and have no edge in common. If $z_j\in X$, then
each of them contains an edge in $\cut X$, which is impossible. So no centre is
in $X$. Suppose that some vertex $L_{j,1}$ is in $X$, and let $j$ be minimum.
Then $j\ge2$ and $L_{j-1,1},z_j\notin X$. The two edges from $L_{j,1}$ to
these vertices are both in $\cut X$, which contradicts \eqref{o1:minimum}. So
no vertex $L_{j,1}=v_{j-1}$ is in $X$, and none of the edges
$v_0v_1,\dots,v_{r-2}v_{r-1}$ is in $\cut X$. The remaining edges
$v_{r-1}v_r,\dots,v_{k-1}v_k$ of the approach contain at most one nonrim edge,
or two consecutive ones at a hub, and in the second case at most one of the two
is in $\cut X$ by \eqref{o1:minimum}. Hence $f\le1$ and
$c+m+f\le3$, which contradicts \eqref{o1:count}.
\end{proof}

The rows of \Cref{o1:check} are applied in this proof to a violating
set with a boundary of minimum size. This choice is used for both kinds of
approaches, because it excludes two edges of the cut at one vertex.

\section{Rules when all pins are free}\label{sec:rules}

The assumptions at the beginning of \Cref{sec:first} are in force. By
\Cref{fs:mixed,fs:types,fs:matched} the snark $G$ has an orientable
$2$-bisection, or there is a star configuration of type I, J or K all of whose
pins are free. In this section we suppose that such a configuration
$(T,\tau_0)$ is given. We replace $\tau_0$ by a signing with as few agreements
as possible, and then we collect the local restrictions that hold if $G$ has
no orientable $2$-bisection.

\subhd{The choice of the exterior signing}
Let $\mathcal E$ be the set of all signings $\tau$ of $G-T$ with the following
properties.
\begin{enumerate}
\item[(E1)] The pair $(T,\tau)$ is a star configuration, and all its pins are
free.
\item[(E2)] The signing $\tau$ alternates on every auxiliary rim.
\item[(E3)] The number of exterior walls of $\tau$ is at most the number of
exterior walls of $\tau_0$.
\end{enumerate}
The set $T$, the rim system and the hubs are fixed, and $\tau_0\in\mathcal E$.
The conclusions of \Cref{fs:types} on the type hold for all members of
$\mathcal E$.

\begin{lemma}\label{ru:persist}
For every $\tau\in\mathcal E$ the star configuration $(T,\tau)$ is standard
and is of type I, J or K.
\end{lemma}

\begin{proof}
The conditions of \Cref{fs:typedef} that do not mention signs or walls depend
only on $T$ and the rim system, so they hold for $\tau$. By (E2) all exterior
walls of $\tau$ are on $D-T$. A rim edge that joins the exterior to $T$ joins
an outside end to its arm. We apply \Cref{cw:average} to an arbitrary
extension of $\tau$ to $G$ and to the set $V\setminus T$. As $\tau$ is
balanced, the sum of the signs of the exterior hubs, plus the sum of the
signs of the exterior walls, plus half the sum of the signs of the outside
ends, is zero.

Suppose that $(T,\tau_0)$ is of type I. By (E3) there is no exterior wall. The
two pins of the third arm have opposite signs, so the four outside ends
contribute half the sum of the signs of two pins, which is $-1$, $0$ or $1$.
The sum of the signs of the two hubs is $-2$, $0$ or $2$. Hence both sums are
zero. The two hubs have opposite signs, and so do the two outside ends in the
rows of the first two arms. The two paths of $D-T$ alternate since there is no
exterior wall. So $(T,\tau)$ is of type~I.

Suppose that $(T,\tau_0)$ is of type J or K. There is one exterior hub, of
sign $\omega$ say, there are two outside ends, and there is at most one
exterior wall. If there is none, then the half sum of the outside ends is
$-\omega$, so both have sign $-\omega$, and the type is J. If there is one, of
sign $\omega'$, then $\omega+\omega'$ is $-1$, $0$ or $1$. So
$\omega'=-\omega$, the outside ends have opposite signs, and the type is~K.

In type I we have no exterior wall and three arms that are not hubs, and in
the other types at most one exterior wall and two such arms. In both cases
\eqref{ds:standard} holds.
\end{proof}

A configuration with $\tau_0$ of type K may be replaced by one of type J in
this way. From now on, and up to the end of \Cref{sec:six}, $\tau$ denotes a
signing in $\mathcal E$ such that
\begin{equation}\label{ru:min}
  \text{the number of agreements of }\tau\text{ is minimum among all members
  of }\mathcal E .
\end{equation}
Agreements, matched and free vertices, strings and pins refer to
$(T,\tau)$.

\subhd{Orientable changes}
The changes in this section and in the next one are of four kinds.
\begin{itemize}
\item \emph{Short changes.} Every balanced legal filling is orientable by
\Cref{ds:short}, since $(T,\tau)$ is standard.
\item \emph{Path changes.} The flipped set is the vertex set of an
alternating path that starts at a pin. Every pin is allowed as a start,
and every legal filling of the kind described before \Cref{ds:pins} is
orientable by \Cref{o1:path}.
\item \emph{Circuit changes.} These are the changes of \Cref{ds:circuit},
with or without a continuation. They are treated in \Cref{o1:circuit}. If
vertices are added by the continuation, then this theorem requires that the
circuit contains no two mates and that its two free vertices are not
adjacent.
\item \emph{Branch changes.} They are defined in \Cref{o1:branchdef}. The
filling is orientable by \Cref{o1:branch} if the approach is admissible. An
approach that consists of a single pin is admissible.
\end{itemize}
In addition we use changes with three new exterior walls in which no pin is
flipped.

\begin{lemma}[Three boundaries]\label{ru:three}
Let $S$ be a set of exterior vertices that contains no pin, and suppose that
at most three alternating exterior edges leave $S$. If the first filling of
$\flip\tau S$ is balanced and legal, then it is an orientable $2$-bisection.
\end{lemma}

\begin{proof}
All arms have the same sign $t$, and the centre has sign $-t$. So no edge at
the centre is an agreement. A wall with an end in $T$ is therefore the edge
between an arm and an outside end of sign $t$, and the pins have the same
signs in $\tau$ and in $\flip\tau S$. In type I two of the four outside ends
have sign $t$, and there is no exterior wall in $\tau$. In type J there are
two outside ends and no exterior wall. In type K one outside end has sign $t$,
and there is one exterior wall. So in each case at most two walls are present
in the edges at $T$ and in the exterior before $S$ is flipped. At most three
exterior walls are created. The filling has at most five walls, and
$5+\abs\hubs=7$. By \Cref{cw:walls} it is orientable.
\end{proof}

\subhd{The rules}
Recall that a pin is active if it has a matched exterior neighbour and passive
otherwise, and that it is clear if both its exterior neighbours are ordinary.
The rules are collected in the following proposition.

\begin{proposition}[Rules]\label{ru:rules}
Suppose that $G$ has no orientable $2$-bisection. Then the following hold for
$(T,\tau)$.
\begin{enumerate}
\item Let $P$ be the full prefix of a string traversed from a free vertex $u$.
Then the string is a singleton, or $\abs P$ is even, or the far recipient of
$P$ is~$u$.
\item An active pin has no ordinary neighbour. Equivalently, a pin with an
ordinary neighbour is passive.
\item If two passive pins of different rows are adjacent, then their two other
exterior neighbours are the two pins of the third row.
\item If an alternating circuit of the exterior contains exactly one free
vertex, then that vertex is not a pin.
\item Let a string of length at least two have a pin $p$ as a tip. Then its
length is even, it contains no two mates, and its second tip is a pin $q$ with
$\tau(q)=-\tau(p)$ in a row other than the row of $p$. Both exterior
neighbours of $p$ and both exterior neighbours of $q$ are matched.
\end{enumerate}
In particular,
\begin{equation}\label{ru:far}
  \text{no string of length at least two has a pin and an ordinary vertex as
  its tips.}
\end{equation}
\end{proposition}

\begin{proof}
(i) By \Cref{ds:prefixes}(iv) the length of $P$ is at least one. If it is one,
then the far recipient is free, so the string has length one. If it is odd and
at least three, then the far recipient is $u$ by \Cref{ds:odd}.

(ii) If a pin has a matched and an ordinary neighbour, then \Cref{ds:pins}(i)
gives a path change with a balanced legal filling. It is orientable by
\Cref{o1:path}, a contradiction.

(iii) This follows from \Cref{ds:pins}(ii).

(iv) Suppose that $W$ is an alternating circuit, that $p$ is a pin on $W$ and
that all other vertices of $W$ are matched. By \Cref{ds:circuit}(a) flipping
$V(W)$ and the one-pin filling at $p$ give a balanced legal signing. It is
orientable by \Cref{o1:circuit}.

(v) Let $p$ be a tip of a string of length at least two, and let $w$ be the
neighbour of $p$ at this end of the string. Let $w'$ be the other exterior
neighbour of $p$. If $p$ is also the second tip, then $p$ and the string form
an alternating circuit, which contradicts (iv). So the second tip is not $p$.
Let $P$ be the full prefix of the string traversed from $p$, and let $f$
be its far recipient. Then $f\ne p$, because $f$ is a vertex of the string
or its second tip. By (i) the length of $P$ is even, and it is positive.
Therefore \Cref{ds:even} applies. We use the notation $P',f'$ of that lemma.

Suppose first that \Cref{ds:even}(ii) holds. Then $f=f'$ is free, and
$\set{p,f}\cup P\cup P'$ is the vertex set of an alternating circuit $W$, in
which $P'$ is empty or has positive even length. We have $\tau(f)=-\tau(p)$,
as the length of $P$ is even. The set $P\cup P'$ contains no two mates by the
choice of $P'$. All alternating exterior edges at the vertices of $P\cup P'$
and at $p$ are edges of $W$.

If $f$ is ordinary, then $P'\ne\emptyset$, since otherwise the active pin $p$
is adjacent to $f$, contrary to (ii). The third neighbour of $f$ is not on
$W$. We apply \Cref{ds:circuit}(a) with $h=p$ and $r=f$. The only alternating
edge leaving $V(W)$ is the third edge at $f$. In particular $\sib p$ is not
joined to $V(W)$ by another edge, so \Cref{ds:contfill}(i) holds, and we
obtain a balanced legal filling. The vertices $p$ and $f$ are not adjacent,
and $W$ contains no two mates. The filling is orientable by \Cref{o1:circuit},
a contradiction.

If $f$ is a pin in a row other than the row of $p$, then both exterior edges
at $f$ are edges of $W$. No alternating edge leaves $V(W)$, there are no
recipients, and $\tau(V(W))=0$. The flipped pins $p,f$ have opposite signs and
are in different rows. By \Cref{ds:use}(iii) the two-pin filling is balanced
and legal. This is a short change without new exterior walls, again a
contradiction.

Suppose finally that $f=\sib p$. Again no alternating edge leaves $V(W)$. We
consider $\tau'=\flip\tau{V(W)}$. Its agreements are the agreements of $\tau$
with both or no ends on $W$, so $\tau'$ is legal, all pins are free in
$\tau'$, and $\tau'$ has no new wall. It is balanced since $\tau(V(W))=0$. The
pins $p$ and $\sib p$ have exchanged their signs, and the other pins have kept
theirs. Thus $\tau'\in\mathcal E$. By \eqref{ru:min} no agreement of $\tau$
has exactly one end on $W$. So the only edges leaving $V(W)$ are the edges
from $p$ and $\sib p$ to their arm. This contradicts \Cref{cw:small}(ii).

Hence \Cref{ds:even}(i) holds. The length of $P'$ is odd, so $w'$ is matched.
The vertex $f$ is a pin of sign $-\tau(p)$ in a row other than the row of $p$,
and $P$ is the whole string. It has even length and contains no two mates.
We put $q=f$. The string traversed from $q$ satisfies the same hypotheses, and
the argument shows that both neighbours of $q$ are matched. This proves (v),
and \eqref{ru:far} follows.
\end{proof}

\subhd{What the proofs of the rules use}
In \Cref{sec:second} we use the rules for a star configuration that need
not be standard and does not have the minimality \eqref{ru:min}. We therefore
record the assumptions that enter each proof.
\begin{itemize}
\item Rule (i) uses that the configuration is standard, for one short change
with two boundary edges. It does not use \eqref{ru:min}.
\item Rule (ii) uses \Cref{o1:path} for a path that starts at the active pin.
It does not use \eqref{ru:min}.
\item Rule (iii) uses that the configuration is standard, for a short change
that consists of the two pins. It does not use \eqref{ru:min}.
\item Rule (iv) uses \Cref{o1:circuit} for a circuit without continuation. It
does not use \eqref{ru:min}.
\item Rule (v) uses (i), (ii) and (iv), the short changes of \Cref{ds:even}
and \Cref{o1:circuit} for a circuit at a pin with a continuation. The
minimality \eqref{ru:min} is used at one place only, to exclude a circuit that
is formed by $p$, $\sib p$ and two strings of positive even length whose union
contains no two mates. Without \eqref{ru:min} this circuit is the only further
possibility in (v). Statement \eqref{ru:far} holds without \eqref{ru:min}.
\item \Cref{ru:three} uses the types I, J, K and does not use \eqref{ru:min}.
\end{itemize}

\subhd{Circuits at the end of an approach}
The next lemma settles the circuit changes at an ordinary vertex. Approaches
were defined before \eqref{ds:approach}. If the approach has more than one
vertex, then the pin $\sib p$ may be a recipient, and the continuation may
reach it a second time.
The next lemma is the form of the circuit change that we use when $G$ has no
orientable $2$-bisection.

\begin{lemma}\label{ru:circuit}
Suppose that $G$ has no orientable $2$-bisection. Let $h$ be an ordinary
vertex and $p=v_0,\dots,v_k=v$ an approach to $h$. Let $W$ be an alternating
circuit of the exterior that contains $h$ but not the edge $vh$. Suppose that
all other vertices of $W$ are matched, or that all but one of them are matched
and the following holds for the remaining vertex $r$. We have
$\tau(r)=-\tau(h)$, the circuit $W$ contains no two mates, and $r$ is not
adjacent to $h$. Then $\sib p$ is adjacent to a vertex of the approach, and
some ordinary vertex outside the approach is adjacent both to $\sib p$ and to
one of $v_1,\dots,v_k$. In particular such a circuit does not exist for $k=0$.
\end{lemma}

\begin{proof}
The third edge at $h$ is $vh$, so $W$ uses the two other edges at $h$. No
vertex of the approach has a matched neighbour. The circuit $W$ has at least
five vertices, and at most two of them are free, so $r$ has a matched
neighbour on $W$. Hence no vertex of the approach is on~$W$.

If $r$ does not exist, then \Cref{ds:circuit}(b) and \Cref{o1:circuit} give an
orientable $2$-bisection, a contradiction.

Suppose that $r$ is a pin. Then both exterior edges at $r$ are on $W$, and
$hv$ is the only alternating edge leaving $V(W)$. We flip $V(W)$. The
result is legal, $\tau(V(W))=0$, the only flipped pin is $r$, and $v$ is the
only recipient. Its sign is $-\tau(h)=\tau(r)$. By \Cref{ds:use}(ii) the
one-pin filling at $r$ is balanced and legal, also if $v$ is a pin. This is a
short change, a contradiction.

So $r$ is ordinary. Let $r'$ be its neighbour outside $W$ along its third
edge, and put $S=V(W)\cup\set{v_0,\dots,v_k}$. The vertex $r'$ is not on $W$,
since $r$ is not adjacent to $h$ and both alternating edges at a matched
vertex of $W$ are edges of $W$. If $r'$ is on the approach, then $r'\in S$,
and \Cref{ds:circuit} gives a balanced legal filling without a continuation.
If $r'\notin S$, then $(S,rr')$ is open, and \Cref{ds:contfill} applies. In
case (i) of that corollary there is a balanced legal filling. In both cases
the filling is orientable by \Cref{o1:circuit}, a contradiction. So
\Cref{ds:contfill}(ii) holds. The continuation $y_1,\dots,y_t$ ends with
$y_t=\sib p$, and $\sib p$ is joined to $S$ by an alternating edge other than
$rr'$. The other alternating edges that leave $S$ start on the approach, and
$\sib p$ is not adjacent to $p$. Hence $\sib p$ is adjacent to a vertex $v_i$
with $1\le i\le k$. This vertex is ordinary, so $\sib p$ is passive by
\Cref{ru:rules}(ii).

Let $y$ be the vertex before $\sib p$ on the path $r,y_1,\dots,y_t$. It is a
neighbour of $\sib p$, so it is free, and it is not a pin by
\Cref{ds:cont}(iv). Suppose that $y\ne r$. A free vertex is added by the
continuation only if it is an end of an alternating edge that
leaves $S$ and is different from $rr'$. So $y$ is adjacent to a vertex $v_j$
of the approach. Here $j\ne0$, since otherwise $\tau(y)=-\tau(p)=\tau(\sib p)$
while the edge from $y$ to $\sib p$ is alternating. Thus $y$ has the
properties stated in the lemma.

Suppose that $y=r$. We show that this is impossible by using $\sib p$ as the
start. Put $S'=V(W)\cup\set{\sib p}$. The exterior neighbours of $\sib p$ are
$r$ and the ordinary vertex $v_i$, so the single vertex $\sib p$ is an
approach to $r$. We apply \Cref{ds:circuit}(b) to it, with the roles of $h$
and $r$ exchanged. The third neighbour of $h$ is $v$, and $v\notin S'$. So the
pair $(S',hv)$ is open and satisfies the hypotheses of \Cref{ds:contfill} for
the pin $\sib p$. The only alternating edge other than $hv$ that leaves $S'$
is the edge from $\sib p$ to $v_i$, and $v_i\neq p$. So the pin $p$, which is
the sibling of $\sib p$, is not joined to $S'$ by such an edge. Hence
\Cref{ds:contfill}(i) holds and gives a balanced legal filling. It is
orientable by \Cref{o1:circuit}, a contradiction.

For $k=0$ the pin $\sib p$ is not adjacent to a vertex of the approach.
\end{proof}

The case $v_i=v$ is included in the last part of the proof. In this case $v$
has the two neighbours $h$ and $\sib p$ in $S'$, and the continuation
adds~$v$. The proof does not use \eqref{ru:min}. Its circuit changes start at
$p$ and at $\sib p$, and $\sib p$ is used only if both its exterior neighbours
are ordinary.

\section{Ordinary neighbours of clear pins}\label{sec:clear}

We keep the configuration $(T,\tau)$ chosen in \eqref{ru:min}. In this section
we study the ordinary neighbours of the clear pins. Let the \emph{ordinary
subgraph} be the subgraph induced by the ordinary vertices. An ordinary vertex
without ordinary neighbours is \emph{isolated}. Let $K$ be a component of the
ordinary subgraph with at least two vertices. A vertex of $K$ is
\emph{regular} if it has no matched neighbour, and it is a \emph{gate}
otherwise. Every vertex of $K$ has a neighbour in $K$. One configuration is
postponed to the next section.
It is defined as follows.

\begin{definition}\label{cl:three}
The configuration $(T,\tau)$ has \emph{three clear pins with a common
neighbour} if there are an ordinary vertex $f$ whose neighbours are three pins
$p_1,p_2,p_3$ of equal sign, and distinct regular vertices $z,L_1,L_2,L_3$ of
one component of the ordinary subgraph, all different from $f$, such that $z$
is adjacent to $L_1,L_2,L_3$ and $p_i$ is adjacent to $L_i$ for $i=1,2,3$.
\end{definition}

The result of this section is the following theorem.

\begin{theorem}\label{cl:isolated}
One of the following holds.
\begin{enumerate}
\item The snark $G$ has an orientable $2$-bisection.
\item The configuration $(T,\tau)$ has three clear pins with a common
neighbour.
\item Every ordinary neighbour of every clear pin is isolated, and all
matched neighbours of such a vertex are singletons.
\end{enumerate}
\end{theorem}

By \Cref{th:three} the second case implies the first one. In the rest of this
section we assume that $G$ has no orientable $2$-bisection. Every construction
of such a signing is then a contradiction, and the statements of
\Cref{ru:rules} and \Cref{ru:circuit} are available. All free vertices are
joined to their exterior neighbours by alternating edges. In particular the
signs alternate along every path of free vertices, and a circuit of free
vertices has even length, hence length at least six. We write $s=\tau(p)$ for
the pin $p$ under consideration. All its exterior neighbours have sign $-s$.
The pins $p$ and $\sib p$ have no common neighbour in the exterior, since they
have opposite signs.

\subhd{Two matched neighbours}
We begin with the change at an ordinary vertex with two matched neighbours.
It is used for isolated vertices, where the approach is a single pin, and for
gates.

\begin{lemma}\label{cl:two}
Let $h$ be an ordinary vertex of sign $u$ with two matched neighbours
$m_1,m_2$, and let $p=v_0,\dots,v_k=v$ be an approach to $h$. If $k\ge1$, let
$g$ be the exterior neighbour of $p$ other than $v_1$, and suppose that the
following hold.
\begin{enumerate}
\item[(A1)] No vertex $v_i$ with $1\le i<k$ is adjacent to an ordinary
vertex that has a matched neighbour.
\item[(A2)] If $\sib p$ is adjacent to a vertex of the approach, then no
ordinary vertex outside the approach is adjacent both to $\sib p$ and to one
of $v_1,\dots,v_k$.
\item[(A3)] Every matched neighbour of $g$ is a singleton.
\item[(A4)] The approach is admissible for every branch tree with stem
$v_0,\dots,v_k,h$ in which all vertices other than those of the stem are
matched.
\end{enumerate}
Then one of the following holds.
\begin{enumerate}
\item We have $k=0$, and $m_1,m_2$ are singletons.
\item We have $k\ge1$. After exchanging $m_1$ and $m_2$, if necessary, the
full prefix $P_1$, traversed from $h$, of the string of $m_1$ has positive
even length, the vertex $m_2$ is a singleton with tips $h$ and $g$, and the
mate of $m_2$ is not in~$P_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \eqref{ds:approach} no vertex of the approach has a matched neighbour, and
$p$ has no pin as a neighbour, so $p$ is clear. The neighbours of $h$ are
$v,m_1,m_2$. Each of $m_1,m_2$ is an end of its string, because one of its
alternating edges leads to the free vertex $h$.

\subhd{One string}
Suppose that $m_1,m_2$ belong to the same string. They are its two ends, and
$h$ and the string form an alternating circuit through $h$ all of whose other
vertices are matched. By \Cref{ru:circuit} and (A2) this is impossible.

\subhd{Two strings}
So the two strings are different. The far recipient of a full prefix of one of
them, traversed from $h$, is not $h$. Otherwise the second end of the string
would be adjacent to $h$, or the string would be a singleton with two equal
tips. By \Cref{ru:rules}(i) each of the two full prefixes has even length or
belongs to a singleton. We number the two strings so that the first one is not
a singleton if this is possible. Let $P_1$ be the full prefix of the
first string, and let $P_2$ be the prefix of the second string compatible with
$P_1$. Let $j_1,j_2$ be their lengths and $f_1,f_2$ their far recipients. If
$j_1=1$, then both strings are singletons. In this case $j_2=1$, because
$m_1,m_2$ are not mates, as $G$ has no triangle. In all other cases $j_1\ge2$
is even.

As in the proof of \Cref{ds:fork} we have $\tau(f_i)=(-1)^{j_i+1}u$. The
vertex $v$ has no matched neighbour. The vertex $f_i$ is matched, or it is
adjacent to the last vertex of $P_i$. So $v\ne f_1,f_2$, and more generally
$f_1$ and $f_2$ are not on the approach.

\subhd{A common recipient}
Suppose that $f_1=f_2$, and call this vertex $r$. If a far recipient is
matched, it belongs to the string of its prefix. So $r$ is free, and $P_1,P_2$
are the whole strings. The lengths $j_1,j_2$ have the same parity. They are
not both one, since $h\,m_1\,r\,m_2$ is not a circuit of $G$. So both are
even, and they are positive, because $f_2=m_2$ is matched if $j_2=0$. Hence
$\set{h,r}\cup P_1\cup P_2$ is the vertex set of an alternating circuit that
contains no two mates, $h$ and $r$ are not adjacent, and $\tau(r)=-u$. By
\Cref{ru:circuit} and (A2) this is impossible.

\subhd{Equal parity}
Suppose now that $f_1\ne f_2$. If $j_1$ and $j_2$ are even and $j_2\ge2$, we
flip $\set h\cup P_1\cup P_2$. By \Cref{ds:fork}(i) the first filling is
balanced and legal. If $j_1=j_2=1$ and $v$ is ordinary, we flip
$\set{h,m_1,m_2}$, and the first filling is balanced and legal by
\Cref{ds:fork}(ii). In both cases no pin is flipped and three alternating
edges leave the flipped set. This contradicts \Cref{ru:three}. If $j_1=j_2=1$
and $v$ is not ordinary, then $v=p$ and $k=0$, and (i) holds.

\subhd{The first recipient}
In the remaining cases $j_1\ge2$ is even, and $j_2$ is zero or odd. We claim
that $f_1$ is not a pin and that it is not adjacent to a vertex of the
approach. This holds if $f_1$ is matched. Suppose that $f_1$ is free. Then
$P_1$ is a whole string with tips $h$ and $f_1$, and $f_1$ is ordinary by
\eqref{ru:far}. It has a matched neighbour, and $\tau(f_1)=-u=\tau(v)$. So it
is not adjacent to $v$, and by (A1) it is not adjacent to $v_i$ for $1\le
i<k$. If $k\ge1$, then it is not adjacent to $p$ by (A3), since its neighbour
in $P_1$ is not a singleton. This proves the claim.

\subhd{An empty second prefix}
Let $j_2=0$. Then $f_2=m_2$ is matched, so it is not adjacent to a vertex of
the approach. By \Cref{ds:fork}(iii) flipping the vertices of the path
$v_0,\dots,v_k,h$ followed by $P_1$ gives a path change from $p$ with a
balanced legal filling. This contradicts \Cref{o1:path}.

\subhd{An odd second prefix}
Let $j_2$ be odd. Suppose first that $f_2$ is not adjacent to a vertex of the
approach. Then the hypotheses of \Cref{ds:fork}(iv) are satisfied, and we
obtain a branch change with a balanced legal filling. Its flipped set is the
vertex set of a branch tree with stem $v_0,\dots,v_k,h$, and all other
vertices of this tree are matched. By (A4), or since $k=0$, the approach is
admissible. This contradicts \Cref{o1:branch}.

So $f_2$ is adjacent to some $v_i$. Then $f_2$ is free, and $P_2$ is the whole
second string. Its full prefix is $P_2$, so it is a singleton by
\Cref{ru:rules}(i), and $P_2=\set{m_2}$. The vertex $f_2$ has the matched
neighbour $m_2$. If it is a pin, then it is $\sib p$ by \eqref{ds:approach}.
As $\sib p$ is not adjacent to $p$, we have $i\ge1$, and $v_i$ is an ordinary
neighbour of $\sib p$. This contradicts \Cref{ru:rules}(ii). So $f_2$ is
ordinary. It is not adjacent to $v$, since $h\,m_2\,f_2\,v$ is not a circuit
of $G$. By (A1) it follows that $i=0$ and $k\ge1$. Therefore $f_2=g$, since
$f_2$ is not on the approach. As $m_2\in P_2$, the mate of $m_2$ is not in
$P_1$. So (ii) holds.
\end{proof}

\subhd{Isolated neighbours} We begin with the isolated ordinary neighbours of a clear pin.

\begin{lemma}\label{cl:single}
Let $h$ be an isolated ordinary neighbour of a clear pin $p$. Then all matched
neighbours of $h$ are singletons.
\end{lemma}

\begin{proof}
Suppose first that $h$ has two matched neighbours. The other exterior
neighbour of $p$ is ordinary, so the single vertex $p$ is an approach to $h$.
By \Cref{cl:two} with $k=0$ both matched neighbours of $h$ are singletons.

Suppose that $h$ has exactly one matched neighbour $m$. The third neighbour
$q$ of $h$ is neither matched nor ordinary, so it is a pin. We have
$\tau(q)=\tau(p)=s$, so $q$ is in a row other than the row of $p$. By
\Cref{ru:rules}(ii) the pin $q$ is passive. Let $P$ be the full prefix of the
string of $m$ traversed from $h$. Its far recipient $f$ is not $h$, since $h$
has only one matched neighbour and a singleton has distinct tips. By
\Cref{ru:rules}(i) the vertex $m$ is a singleton or $\abs P$ is even. Suppose
that $\abs P$ is even. We flip
\[
  S=\set{p,h,q}\cup P .
\]
The signs of $p,h,q$ are $s,-s,s$, so $\tau(S)=s$. The alternating edges
leaving $S$ are the edge from $p$ to its other neighbour $g_p$, the edge from
$q$ to its other neighbour $g_q$, and the edge from the last vertex of $P$ to
$f$. The vertices $g_p,g_q$ are free and have sign $-s$. They are distinct,
since $p\,h\,q\,g_p$ is not a circuit of $G$. The sign of $f$ is $-\tau(h)=s$,
and $f$ is free or has its mate in $P$. So the three recipients are distinct.
None of them is in $S$, because $p,q$ have no matched neighbour and the only
free vertices in $S$ are $p,h,q$. Hence $\flip\tau S$ is legal. If $f$ is
free, then $P$ is a whole string of length at least two with the ordinary tip
$h$, and $f$ is not a pin by \eqref{ru:far}. So no recipient is a pin of sign
$s$. The flipped pins $p,q$ have sign $s$. By \Cref{ds:use}(i) the first
filling is balanced and legal. The set $S$ is the vertex set of a branch tree
with branch vertex $h$. Its three leaves are $p$, the last vertex of $P$,
whose sign is $-s=\tau(h)$, and $q$, which is free, adjacent to $h$ and of
sign $s$. The approach is the single pin $p$. By \Cref{o1:branch} the filling
is orientable, a contradiction. So $m$ is a singleton.
\end{proof}

It remains to show that a clear pin has no neighbour in a component with at
least two vertices, unless \Cref{cl:three} applies. The first step
concerns such a neighbour itself.

\begin{lemma}\label{cl:direct}
Let $K$ be a component of the ordinary subgraph with at least two vertices.
Then every neighbour in $K$ of a clear pin is regular.
\end{lemma}

\begin{proof}
Suppose that $h\in K$ is adjacent to the clear pin $p$ and to a matched vertex
$m$. The third neighbour $x$ of $h$ is in $K$. Let $g$ be the other exterior
neighbour of $p$. It is ordinary, and $g\ne x$ since $G$ has no triangle. Put
$S=\set{p,h}$. The alternating edges leaving $S$ are $pg$, $hx$ and $hm$. The
pair $(S,hm)$ is open, because $m$ is not a stopping vertex. No pin is joined
to $S$ by an alternating edge other than $hm$. By \Cref{ds:contfill}(i) we get
a path change from $p$ with a balanced legal filling, which contradicts
\Cref{o1:path}.
\end{proof}

\subhd{Exits}
A \emph{route} from a clear pin $p$ is a path $p=v_0,v_1,\dots,v_k$ with
$k\ge1$ such that $v_1,\dots,v_k$ are regular vertices of a component $K$ of
the ordinary subgraph with at least two vertices. We consider two kinds of
\emph{exits} of a route.
\begin{itemize}
\item A \emph{pin exit} is a pin $q$ that is adjacent to $v_k$ and is in a row
other than the row of $p$. Its length is $k+1$.
\item A \emph{matched exit} is an ordinary vertex $h$ that is adjacent to
$v_k$, is not on the route, and has exactly one matched neighbour $m$ and an
ordinary neighbour $x\ne v_k$. Its length is $k+2$.
\end{itemize}
The length is the number of edges of the path from $p$ to $q$ or to $m$.
Exits lead to the configuration of \Cref{cl:three}.

\begin{proposition}\label{cl:exits}
If some route from a clear pin has an exit, then $(T,\tau)$ has three clear
pins with a common neighbour.
\end{proposition}

\begin{proof}
Among all exits of all routes from all clear pins we choose one of minimum
length. If exits of both kinds have this length, we choose a matched exit. Let
$p=v_0,\dots,v_k$ be the route. For $1\le i\le k$ the vertex $v_i$ has at most
one neighbour that is neither on the route nor equal to the exit $q$ or $h$.
It is a pin or an ordinary vertex. We first collect some consequences of the
choice.

\begin{enumerate}
\item[(R1)] \emph{No vertex $v_i$ with $i\ge1$ is adjacent to a pin in a row
other than the row of $p$, except that $v_k$ may be if the exit is a pin
exit.} Such a pin would be a pin exit of length $i+1$ of the route
$v_0,\dots,v_i$.
\item[(R2)] \emph{The route is an induced path. In the case of a matched exit
$h$ is adjacent to no vertex of the route except $v_k$.} An edge $v_iv_j$ with
$j\ge i+2$ gives a shorter route with the same exit. Suppose that $h$ is
adjacent to $v_i$ with $i<k$. For $i=0$ this contradicts \Cref{cl:direct}. For
$i\ge1$ the route $v_0,\dots,v_i$ has the matched exit $h$, whose neighbours
are $v_i$, $m$ and the ordinary vertex $v_k$. It is shorter.
\item[(R3)] \emph{If $\sib p$ is adjacent to some $v_i$, then it is not
clear.} Here $i\ge2$, because $v_1$ is adjacent to $p$. If $\sib p$ is clear,
then $\sib p,v_i,\dots,v_k$ is a route with the same exit, and it is shorter.
A pin exit of the original route is a pin exit of the new one, since $p$ and
$\sib p$ are in the same row.
\item[(R4)] \emph{No ordinary vertex $y$ that is not on the route and is
different from $h$ is adjacent to two vertices of the route.} Let $y$ be
adjacent to $v_i,v_j$ with $i<j$. As $\tau(v_i)=-\tau(y)=\tau(v_j)$, the
number $j-i$ is even, and it is not $2$, since $G$ has no $4$-circuit. So
$j\ge i+4$. The vertex $y$ is in $K$, because it is adjacent to $v_j$. If $y$
is regular, then $v_0,\dots,v_i,y,v_j,\dots,v_k$ is a shorter route with the
same exit. If $y$ has a matched neighbour, then $i\ge1$ by \Cref{cl:direct},
and $y$ is a matched exit of the route $v_0,\dots,v_i$, because its third
neighbour $v_j$ is ordinary. Its length is $i+2<k+1$, a contradiction.
\end{enumerate}

\subhd{A matched exit}
Let the chosen exit be a matched exit $h$, with neighbours $v_k,m,x$. We claim
that $x$ is not adjacent to a vertex of the route. It is not adjacent to
$v_k$, since $G$ has no triangle. Suppose that it is adjacent to $v_i$ with
$i<k$. Since $\tau(x)=\tau(v_k)$, the number $k-i$ is odd, and it is not $1$,
as $v_{k-1}\,v_k\,h\,x$ is not a circuit. So $i\le k-3$. If $x$ is regular,
then $v_0,\dots,v_i,x$ is a route with the matched exit $h$ of length
$i+3<k+2$. If $x$ has a matched neighbour, then $i\ge1$ by \Cref{cl:direct},
and $x$ is a matched exit of the route $v_0,\dots,v_i$ with ordinary neighbour
$h$. Its length is $i+2<k+2$. Both are contradictions.

Put $S=\set{v_0,\dots,v_k,h}$. The alternating edges other than $hm$ that
leave $S$ are the edge $hx$, the edge from $p$ to its other neighbour, and for
$1\le i\le k$ the third edge at $v_i$, which leads to an ordinary vertex or to
$\sib p$ by (R1) and (R2). Their ends outside $S$ are free. The ordinary ones
are distinct by (R4) and the claim. If $\sib p$ is adjacent to $v_i$ and $v_j$
with $i\ne j$, then it is clear, contrary to (R3). So all these ends are
distinct. Each vertex of $S$ is incident with at most one of these edges, no
vertex of $S$ has a mate, and $m$ is not a stopping vertex. Hence $(S,hm)$ is
open. As $S$ is the vertex set of an alternating path from $p$ to $h$ and only
$\sib p$ can be a recipient pin, \Cref{ds:contfill} applies. In case (i) there
is a path change from $p$ with a balanced legal filling, which contradicts
\Cref{o1:path}.

In case (ii) the continuation $y_1,\dots,y_t$ ends with $y_t=\sib p$, and
$\sib p$ is adjacent to some $v_i$ with $i\ge1$. By \Cref{ru:rules}(ii) it is
passive. We have $y_1=m$, so $t\ge2$. The vertex $y_{t-1}$ is a neighbour of
$\sib p$, so it is free, and it is not a pin by \Cref{ds:cont}(iv). So both
exterior neighbours $v_i,y_{t-1}$ of $\sib p$ are ordinary, and $\sib p$ is
clear. This contradicts (R3).

\subhd{A pin exit with two pins}
Now let the chosen exit be a pin exit $q$. Every matched exit has length at
least $k+2$. The vertex $v_k$ has a neighbour in $K$. If $k=1$, this neighbour
is the third neighbour of $v_1$, and it is ordinary. If $k\ge2$, suppose that
the third neighbour of $v_k$ is a pin $q'$. The pins $q,q'$ are passive by
\Cref{ru:rules}(ii), they have the same sign, and $v_{k-1}$ is ordinary. By
\Cref{ds:pins}(iii) flipping $\set{q,v_k,q'}$ is a path change from $q$ with a
balanced legal filling. This contradicts \Cref{o1:path}. So the third
neighbour of $v_k$ is ordinary in all cases. For $1\le i\le k$ let $t_i$ be
the neighbour of $v_i$ outside $\set{v_0,\dots,v_k,q}$. It is ordinary or, for
$i<k$, possibly $\sib p$, and no two of the $t_i$ are equal by (R3) and (R4).

\subhd{A pin exit without a common neighbour}
Let $g_p$ and $g_q$ be the exterior neighbours of $p$ and $q$ other than $v_1$
and $v_k$. The pin $q$ is passive, so $g_q$ is free. Suppose that
$g_p\ne g_q$. We consider $S=\set{v_0,\dots,v_k,q}$, the vertex set of an
alternating path from $p$ to $q$. The alternating edges that leave $S$ lead to
$g_p$, $t_1,\dots,t_k$ and $g_q$, provided that $g_q\notin S$. We show that
$g_q$ is not in $S$ and different from all $t_i$.
\begin{itemize}
\item The vertex $g_q$ is not on the route. It is not $p$, since $p$ is clear,
and it is not $v_i$ with $1\le i<k$ by (R1).
\item Suppose that $g_q=t_i$ is a pin. Then $g_q=\sib p$, and this pin is
passive by \Cref{ru:rules}(ii), since it is adjacent to $v_i$. So $q$ and
$\sib p$ are two adjacent passive pins, and their other neighbours $v_k$ and
$v_i$ are ordinary. This contradicts \Cref{ru:rules}(iii).
\item Suppose that $g_q=t_i$ is ordinary. Then $q$ is clear, and $g_q\in K$.
By \Cref{cl:direct} the vertex $g_q$ is regular. Now
$\tau(v_i)=-\tau(g_q)=\tau(q)=-\tau(v_k)$, so $k-i$ is odd. It is not $1$,
since $v_{k-1}\,v_k\,q\,g_q$ is not a circuit. So
$v_0,\dots,v_i,g_q$ is a route with the pin exit $q$ of length $i+2<k+1$, a
contradiction.
\end{itemize}
The vertex $g_p$ is ordinary and different from all $t_i$ by (R4). So all
recipients are free and distinct, and $\flip\tau S$ is legal. The only
possible recipient pins are $\sib p$ and $g_q$.

If $\tau(q)=\tau(p)=s$, then $\tau(S)=s$, both flipped pins have sign $s$, and
$\sib p$ and $g_q$ have sign $-s$. By \Cref{ds:use}(i) the first filling is
balanced and legal. If $\tau(q)=-s$, then $\tau(S)=0$, and $g_q$ has sign $s$.
At most one pin of the third row is a recipient, namely $g_q$. By
\Cref{ds:use}(iii) the two-pin filling is balanced and legal. In both cases we
have a path change from $p$, which contradicts \Cref{o1:path}.

\subhd{A common neighbour}
So $g_p=g_q$, and we write $f$ for this vertex. It is ordinary. We have
$\tau(p)=\tau(q)=s$ and $\tau(f)=-s$, and both $p$ and $q$ are clear. Since
$\tau(v_k)=-s$, the number $k$ is odd, and $k\ge3$, as $p\,v_1\,q\,f$ is not a
circuit.

The path $q,v_k,\dots,v_1$ is a route from the clear pin $q$, and $p$ is a pin
exit of it with the same length $k+1$. So it is also a possible choice, and
(R1)--(R4) hold for it. By (R1) for this route no vertex $v_i$ with $i\ge2$ is
adjacent to $\sib p$, and $v_1$ is not adjacent to $\sib p$ either. Hence
\begin{equation}\label{cl:nopins}
  t_1,\dots,t_k\ \text{ are distinct ordinary vertices of }K .
\end{equation}
They are different from $f$ by (R4), since $f$ is adjacent to $v_0=p$. Let
$f'$ be the third neighbour of~$f$.

If $f'$ is ordinary, then \Cref{ds:pins}(iii) gives a path change with flipped
set $\set{p,f,q}$ and a balanced legal filling, a contradiction to
\Cref{o1:path}. So $f'$ is matched or a pin.

\subhd{The third neighbour is matched}
Let $m=f'$ be matched. The vertex $f$ is an isolated neighbour of the clear
pin $p$. By \Cref{cl:single} the vertex $m$ is a singleton. Let $g$ be its
second tip. We have $g\ne f$, $\tau(m)=s$ and $\tau(g)=-s$. The vertex $g$ has
a matched neighbour, so it is not on the route and is not $p$ or~$q$.

Suppose that $g$ is none of $t_1,\dots,t_k$. We flip
$S=\set{v_0,\dots,v_k,q,f,m}$. This is the vertex set of an alternating path
from $p$ to $m$, and $\tau(S)=s$. All neighbours of $f$ are in $S$, and so are
both exterior neighbours of $p$ and of $q$. The recipients are $t_1,\dots,t_k$
and $g$. They are free and distinct, so $\flip\tau S$ is legal. If $g$ is a
pin, then its sign is $-s$. By \Cref{ds:use}(i) the first filling is balanced
and legal, and we have a path change from $p$, which contradicts
\Cref{o1:path}.

So $g=t_i$ for some $i$. By \eqref{cl:nopins} it is ordinary and in $K$. Put
$z=v_i$. Then $\tau(z)=s$, so $i$ is even and $2\le i\le k-1$. Let $g'$ be the
neighbour of $g$ other than $m$ and $z$.
\begin{itemize}
\item Suppose that $g'$ is ordinary. Then $g$ is a matched exit of the route
$v_0,\dots,v_i$, with the matched neighbour $m$ and the ordinary neighbour
$g'\ne z$. Its length is $i+2\le k+1$. This contradicts the choice of a pin
exit of length $k+1$, since a matched exit is preferred if the lengths are
equal.
\item Suppose that $g'$ is a pin. Its sign is $s$. It is different from $p$
and $q$, whose exterior neighbours are $v_1,f$ and $v_k,f$. By
\Cref{ru:rules}(ii) it is passive. Let $w$ be its other exterior neighbour. It
is free of sign $-s$. We flip $\set{g',g,m}$, which is the vertex set of a
path starting at $g'$, and its sum is $s$. The recipients are $w$, $z$ and
$f$. We have $w\ne f$ since $g'$ is not a neighbour of $f$, and $\tau(z)=s$.
So they are distinct, all are free, and the change is legal. The recipients
$z,f$ are ordinary and $\tau(w)=-s$. By \Cref{ds:use}(i) the first filling is
balanced and legal. This is a path change from $g'$, a contradiction to
\Cref{o1:path}.
\item Suppose that $g'$ is matched and a singleton. The neighbours of $g$ are
the free vertex $z$ and the singletons $m,g'$, whose strings are different.
These are not mates, and their second tips are different, since $G$ has no
circuit of length three or four. The vertex $z$ is ordinary and has no matched
neighbour. By \Cref{ds:fork}(ii) flipping $\set{g,m,g'}$ and the first filling
give a balanced legal signing. This contradicts \Cref{ru:three}.
\item Suppose that $g'$ is matched and not a singleton. We traverse its string
from $g$. This string does not contain $m$. Its full prefix has a far
recipient different from $g$, since the matched neighbour of $g$ other than
$g'$ is a singleton. By \Cref{ru:rules}(i) the length of the full prefix is
even. Let $P$ be the prefix compatible with $\set m$. We show that $\abs P$ is
even and positive. The $i$th vertex of the string has sign $(-1)^{i+1}s$. If
the mate of $m$, whose sign is $s$, is in the full prefix, then its position
is odd, and it is not the first one, since $m\,g\,g'$ is not a triangle. Then
$P$ ends immediately before it. If the mate of $m$ is not in the full prefix,
then $P$ is the full prefix. This follows from the maximality in
\Cref{ds:prefix} if the full prefix is the whole string. Otherwise the vertex
after the full prefix has its mate in the full prefix, and $P$ ends at the
same place. We flip
\[
  S=\set{p,f,m,g}\cup P .
\]
This is the vertex set of an alternating path that starts at $p$. Its signs
are $s,-s,s,-s$, followed by those of $P$, so $\tau(S)=0$. The set $S$
contains no two mates. The alternating edges leaving $S$ lead from $p$ to
$v_1$, from $f$ to $q$, from $g$ to $z$, and from the last vertex of $P$ to
its far recipient $f''$. The signs of $v_1,q,z,f''$ are $-s,s,s,s$. The vertex
$q$ is a pin and $z$ is ordinary. The vertex $f''$ is matched and has its mate
in $P\cup\set m$, or it is free and has a matched neighbour. In the second
case it is different from $z$, which is regular, and from $q$, which is clear.
So the four recipients are distinct and each of them is free or released. They
are not in $S$, since $p,f,g$ are the free vertices of $S$, $p$ is clear, and
$f$ and $g$ have sign $-s$. Hence $\flip\tau S$ is legal. If $f''$ is free,
then $P$ is a whole string of length at least two with the ordinary tip $g$,
and $f''$ is not a pin by \eqref{ru:far}. The only recipient that is a pin is
$q$, and $\tau(q)=s$. By \Cref{ds:use}(ii) the one-pin filling at $p$ is
balanced and legal. This is a path change from $p$, a contradiction to
\Cref{o1:path}.
\end{itemize}

\subhd{The third neighbour is a pin}
Let $p_3=f'$ be a pin. Its sign is $s$, so $p,q,p_3$ are the three pins of
sign $s$. By \Cref{ru:rules}(ii) the pin $p_3$ is passive. Let $g$ be its
other exterior neighbour. It is free of sign $-s$. It is not on the route.
Indeed $g\ne p$, and $g\ne v_i$ for $1\le i<k$ by (R1), and $g\ne v_k$ because
the third neighbour of $v_k$ is ordinary.

Suppose that $g$ is none of $t_1,\dots,t_k$. We flip
$S=\set{p_3,f,v_0,\dots,v_k,q}$. This is the vertex set of an alternating path
$p_3,f,p,v_1,\dots,v_k,q$, and $\tau(S)=s$. The recipients are $g$ and
$t_1,\dots,t_k$. They are free and distinct, so $\flip\tau S$ is legal. All
three pins of sign $s$ are flipped. By \Cref{ds:use}(i) the first filling is
balanced and legal. This is a path change from $p_3$, a contradiction to
\Cref{o1:path}.

So $g=t_i$ for some $i$, and $g$ is ordinary and in $K$ by \eqref{cl:nopins}.
Then $p_3$ is clear, and $g$ is regular by \Cref{cl:direct}. As
$\tau(v_i)=s$, the number $i$ is even and $2\le i\le k-1$. The route
$v_0,\dots,v_i,g$ has the pin exit $p_3$ of length $i+2$. By the choice of the
exit $i+2\ge k+1$, so $i=k-1$. The route $q,v_k,\dots,v_i,g$ also has the pin
exit $p_3$. The path from $q$ to $v_i$ has $k+1-i$ edges, so the length of
this exit is $k+3-i$. Hence $k+3-i\ge k+1$ and $i=2$. Therefore $k=3$. With
$z=v_2$, $L_1=v_1$, $L_2=v_3$, $L_3=g$ and the pins $p,q,p_3$ we have the
configuration of \Cref{cl:three}. The vertices $z,L_1,L_2,L_3$ are regular
and distinct, and they are different from $f$, which is not in $K$.
\end{proof}

The exits are therefore settled. From now on we assume in addition that
$(T,\tau)$ does not have three clear pins with a common neighbour. So no route
from a clear pin has an exit.

\subhd{The component is a tree}
Let $p$ be a clear pin, and suppose that $p$ has a neighbour in a component
$K$ of the ordinary subgraph with at least two vertices. We show that
this is impossible. The first step describes~$K$.

\begin{lemma}\label{cl:tree}
Let $\Kreg$ be the set of regular vertices of $K$.
\begin{enumerate}
\item Every gate in $K$ has exactly one ordinary neighbour, and this neighbour
is in $\Kreg$. Its two other neighbours are two matched vertices, or a matched
vertex and a pin. The set $\Kreg$ induces a connected subgraph.
\item A pin that is adjacent to a vertex of $\Kreg$ is $p$ or $\sib p$.
\item The component $K$ contains a gate.
\item The component $K$ is a tree, and each of $p$ and $\sib p$ has at most
one neighbour in $K$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $R$ be the set of vertices of $K$ that lie on routes from $p$. By
\Cref{cl:direct} it contains all neighbours of $p$ in $K$, so it is
non-empty. If a vertex of $R$ is adjacent to a pin, then this pin is in the
row of $p$, since routes have no pin exits. Let $h\in K\setminus R$ be
adjacent to a vertex $v\in R$. If $h$ were regular, it would be in $R$. So $h$
is a gate. It is not adjacent to a further ordinary vertex. Otherwise it has
exactly one matched neighbour, and it is a matched exit of a route that ends
at $v$. Such a route does not contain $h$, because its vertices in $K$ are
regular. Hence $v$ is the only ordinary neighbour of $h$. Since $K$ is
connected, every vertex of $K$ is in $R$ or is a gate with exactly one
ordinary neighbour, which is in $R$. So $R=\Kreg$. The other neighbours of a
gate are matched or pins, and at least one of them is matched. The graph $K$
is connected and gates have degree one in it, so the graph induced by $\Kreg$
is connected. This proves (i) and (ii).

If $K$ contains no gate, then $K$ is adjacent to no matched vertex, and by
(ii) to no pin other than $p,\sib p$. This contradicts \Cref{ds:component}.

To prove (iv), suppose that $K$ contains a circuit or that one of $p,\sib p$
has two neighbours in $K$. If $\sib p$ has two neighbours in $K$, then it is
clear. By \Cref{cl:direct} all neighbours in $K$ of the clear ones among
$p,\sib p$ are regular. A \emph{lasso} from a clear pin
$a\in\set{p,\sib p}$ is a sequence $a=v_0,v_1,\dots,v_k$ of distinct vertices
such that $v_1,\dots,v_k\in\Kreg$, consecutive vertices are adjacent, and
$v_k$ is adjacent to a vertex $v_c$ with $0\le c\le k-2$. Its \emph{circuit}
is $C=v_c\,v_{c+1}\cdots v_k\,v_c$ and its \emph{stem} is $v_0,\dots,v_c$.

There is a lasso. If a clear pin $a$ of the two has two neighbours in $K$,
then a path between them in the graph induced by $\Kreg$ gives a lasso with
$c=0$. Otherwise $K$ contains a circuit. A gate is not on it, since it has
only one neighbour in $K$. A shortest path from $p$ to this circuit with inner
vertices in $\Kreg$, followed by the circuit, gives a lasso.

Among all lassos from $p$ or $\sib p$, as far as these pins are clear, we
choose one with the smallest number of vertices. Let $a=v_0,\dots,v_k$ be this
lasso, and put $S=\set{v_0,\dots,v_k}$. We claim that
\begin{equation}\label{cl:norepeat}
  \text{no vertex outside } S \text{ is adjacent to two vertices of }S.
\end{equation}
Suppose that $y\notin S$ is adjacent to $v_i$ and $v_j$, where $i<j$. All
vertices of $S$ are free and have no matched neighbour, so $y$ is free, and by
(ii) it is ordinary or $y=\sib a$. We have $\tau(v_i)=\tau(v_j)$. Every path
of free vertices from $v_i$ to $v_j$ that avoids $y$ therefore has even
length, and its length is not two, since $G$ has no $4$-circuit. So
\begin{equation}\label{cl:dist}
  \text{every path between }v_i\text{ and }v_j\text{ in the lasso has length
  at least }4 .
\end{equation}
The length of $C$ is even and at least six.

\emph{An ordinary vertex.} Let $y$ be ordinary. It is in $K$. If $i=0$, then
$y$ is regular by \Cref{cl:direct}. If $i\ge1$, then $y$ has two ordinary
neighbours and is regular by (i). So $y\in\Kreg$. We obtain a lasso from $a$
with fewer vertices in each of the following cases.
\begin{itemize}
\item Let $j\le c$. We replace the part $v_i,\dots,v_j$ of the stem by
$v_i,y,v_j$ and keep the circuit. At least three vertices are removed by
\eqref{cl:dist}, and one is added.
\item Let $i\ge c$. The vertices $v_i,v_j$ divide $C$ into two paths. We keep
one that contains $v_c$ and replace the inner vertices of the other one by
$y$. By \eqref{cl:dist} at least three vertices are removed. The stem is kept,
and it meets the new circuit only in $v_c$.
\item Let $i<c<j$. The vertices $v_j,v_c$ divide $C$ into two paths. Let $Q$
be one of them that is not longer than the other. The new circuit consists of
$v_i,y,v_j$, the path $Q$ from $v_j$ to $v_c$, and the path
$v_c,v_{c-1},\dots,v_i$. The new stem is $v_0,\dots,v_i$. The other path in
$C$ has length at least three, so at least two vertices are removed, and one
is added.
\end{itemize}
This contradicts the choice of the lasso.

\emph{The sibling.} Let $y=\sib a$. Then $i\ge1$, since siblings are not
adjacent, and both exterior neighbours $v_i,v_j$ of $\sib a$ are regular. So
$\sib a$ is clear. We construct a lasso from $\sib a$ with stem $\sib a$ whose
circuit consists of $\sib a$ and a path $Q'$ in the original lasso from $v_i$
to $v_j$ that does not contain $a$. It suffices that at least two vertices of
$S$, including $a$, are not on $Q'$, since then the new lasso has fewer
vertices.
\begin{itemize}
\item If $j\le c$, let $Q'$ be the path $v_i,\dots,v_j$. It contains neither
$a$ nor the vertices of $C$ other than possibly $v_c$.
\item If $i\ge c$, the vertices $v_i,v_j$ divide $C$ into two paths. If $c=0$,
let $Q'$ be the one that does not contain $a$, and otherwise let it be any of
the two. The inner vertices of the other path are not on $Q'$, and there are
at least three of them by \eqref{cl:dist}. The vertex $a$ is one of them if
$c=0$, and it is on the stem if $c>0$.
\item If $i<c<j$, let $Q'$ consist of $v_i,\dots,v_c$ and a shortest path from
$v_c$ to $v_j$ in $C$. The path of $C$ that is not used has at least two inner
vertices, and $a=v_0$ is not on $Q'$ since $i\ge1$.
\end{itemize}
This contradicts the choice of the lasso as well, and \eqref{cl:norepeat} is
proved.

We flip $S$, which is the vertex set of the alternating path $v_0,\dots,v_k$.
Each of $v_1,\dots,v_{k-1}$ has two neighbours in $S$, and so does $v_k$,
namely $v_{k-1}$ and $v_c$. The pin $a$ has an exterior neighbour in $S$ and
one further exterior neighbour. So every vertex of $S$ is incident with at
most one alternating edge that leaves $S$. By \eqref{cl:norepeat} the
recipients are distinct, and they are free. Hence $\flip\tau S$ is legal. The
only pin in $S$ is $a$, and the only possible recipient pin is $\sib a$. We
have $\tau(S)=(\tau(a)+\tau(v_k))/2$. By \Cref{ds:use}(iv) with $t=\tau(v_k)$
there is a balanced legal filling, and it belongs to a path change from $a$.
This contradicts \Cref{o1:path} and proves (iv).
\end{proof}

By (iv) and \Cref{cl:direct} the pin $p$ has exactly one neighbour in $K$, and
it is regular.

\subhd{The way to a gate}
For every gate $h$ there is a unique path from $p$ to $h$ with inner
vertices in $\Kreg$. The orientation of branch changes requires a path with
few nonrim edges.

\begin{lemma}\label{cl:route}
There are a gate $h$ of $K$ and an approach $p=v_0,v_1,\dots,v_k=v$ to $h$
with $k\ge1$ such that the following hold.
\begin{enumerate}
\item We have $v_1,\dots,v_k\in\Kreg$, and no vertex $v_i$ with $1\le i<k$ is
adjacent to a gate.
\item All edges $v_0v_1,\dots,v_{k-1}v_k$ are rim edges, or exactly one edge
$v_iv_{i+1}$ among them is a nonrim edge, or exactly two of them are nonrim
edges and these are the edges $v_iv_{i+1},v_{i+1}v_{i+2}$ at a hub $v_{i+1}$.
In the second and third case $i\in\set{0,2}$.
\item If $i=2$ in \textup{(ii)}, then there is a path
$Q=p\,w_1\,w_2\cdots w_\ell\,\sib p$ in a rim with $w_1=v_1$, $w_2=v_2$ and
$w_1,\dots,w_\ell\in\Kreg$. None of the vertices $v_3,\dots,v_k,h$ is on $Q$.
\end{enumerate}
Moreover the approach satisfies \textup{(A4)} of \Cref{cl:two}, and the
hypotheses \textup{(A1)}, \textup{(A2)} and \textup{(A3)} hold.
\end{lemma}

\begin{proof}
We construct a path $p,v_1,v_2,\dots$ whose vertices other than $p$ are in
$\Kreg$, and we stop at the first vertex $v_k$ that is adjacent to a gate.
Then $h$ is such a gate. As long as we have not stopped, the current vertex is
adjacent to no gate, and by \Cref{cl:tree}(ii) each of its neighbours is in
$\Kreg$ or is one of $p,\sib p$. The vertex $v_1$ is the only neighbour of $p$
in $K$. If the path never uses an edge twice, then it does not return to an
earlier vertex, since $K$ is a tree.

We use the following observation. Let $x\in\Kreg$ be a vertex of a rim, and
follow the rim from $x$ in one direction. We stop at the first vertex that is
adjacent to a gate or when the next vertex is not in $\Kreg$. In the second
case the next vertex is $p$ or $\sib p$. One of the two cases occurs, since
the vertices of $\Kreg$ on the way are distinct. If the next vertex is $\sib
p$, then the walk ends at the unique neighbour of $\sib p$ in $K$. Since $K$
is a tree, this occurs for at most one of the two directions from $x$.

\subhd{The edge $pv_1$ is a nonrim edge}
If $v_1$ is adjacent to a gate, we stop. Suppose that $v_1$ is not adjacent to
a gate and is not a hub. Then the two edges at $v_1$ other than $pv_1$ are rim
edges. We follow the rim in a direction that does not lead to $\sib p$. It
does not lead to $p$ either, because $v_1$ is the only neighbour of $p$ in
$K$. So we reach a vertex adjacent to a gate, and $pv_1$ is the only nonrim
edge used. Suppose that $v_1$ is a hub that is not adjacent to a gate. It is
not adjacent to $\sib p$, since it is adjacent to $p$. So its two other
neighbours are in $\Kreg$. We choose one of them as $v_2$. It is not a hub. If
it is not adjacent to a gate, we continue along its rim in a direction that
does not lead to $\sib p$. As before we do not reach $p$. The edges
$pv_1,v_1v_2$ at the hub $v_1$ are the only nonrim edges used. In all these
cases $i=0$.

\subhd{The edge $pv_1$ is a rim edge}
We follow the rim from $p$ through $v_1$. If we reach a vertex adjacent to a
gate, we stop there and have used only rim edges. Otherwise we reach
$\sib p$, and we have a path $Q=p\,w_1\cdots w_\ell\,\sib p$ in the rim, where
$w_1,\dots,w_\ell\in\Kreg$ are not adjacent to gates. As $\tau(w_\ell)=s$ and
$\tau(w_1)=-s$, the number $\ell$ is even. We put $v_1=w_1$, $v_2=w_2$ and
leave the rim at $v_2$. The neighbour of $v_2$ along its nonrim edge is not
$p$, because $\ell\geq2$ and $v_1$ is the only neighbour of $p$ in $K$. It is
not $\sib p$, because $w_\ell\sib p$ is a rim edge and $w_\ell$ is the only
neighbour of $\sib p$ in $K$. So it is in $\Kreg$, and we take it as $v_3$.
Since $K$ is a tree, no vertex that we reach from $v_3$ without using the edge
$v_3v_2$ is on $Q$. In particular we do not reach a neighbour of $p$ or of
$\sib p$ in this way. If $v_3$ is adjacent to a gate, we stop. If it is not
adjacent to a gate and is not a hub, we follow its rim in any of the two
directions until we reach a vertex adjacent to a gate. If it is a hub not
adjacent to a gate, then its neighbours other than $v_2$ are in $\Kreg$. We
choose one of them as $v_4$, which is not a hub, and if it is not adjacent to
a gate, we follow its rim in the same way. Here $i=2$. The gate $h$ is not on
$Q$, as the inner vertices of $Q$ are regular. This proves (i)--(iii).

\subhd{The path is an approach}
All vertices of the path are free. Its only pin is $p$, and $h$ is not on it.
No vertex of it has a matched neighbour. The edges that join it to vertices
outside it, other than $vh$, end at free vertices. They do not end at $h$,
because $v$ is the only ordinary neighbour of $h$ and $p$ is not adjacent to a
gate. By \Cref{cl:tree}(ii) no pin other than $\sib p$ occurs among their
ends. No vertex $y$ is an end of two of them. For $y=\sib p$ this holds since
$\sib p$ has at most one neighbour in $K$. If $y$ is ordinary and adjacent to
two of the vertices $v_1,\dots,v_k$, then $K$ contains a circuit. If it is
adjacent to $p$ and to some $v_j$ with $j\ge1$, then $y$ is a second neighbour
of $p$ in $K$. Both contradict \Cref{cl:tree}(iv). So \eqref{ds:approach}
holds.

\subhd{The hypotheses of \Cref{cl:two}}
An ordinary vertex that is adjacent to $v_i$ with $i\ge1$ and has a matched
neighbour is a gate. So (A1) follows from (i). If $\sib p$ is adjacent to a
vertex of the approach, then this vertex is in $K$. An ordinary vertex
adjacent to one of $v_1,\dots,v_k$ is in $K$ too. So (A2) holds because $\sib
p$ has at most one neighbour in $K$. The other neighbour $g$ of $p$ is
isolated, and then (A3) holds by \Cref{cl:single}, or it is in a component
with at least two vertices, and then it has no matched neighbour by
\Cref{cl:direct}.

It remains to verify (A4). Let $F$ be a branch tree with stem
$v_0,\dots,v_k,h$ all of whose other vertices are matched. By (ii) the
condition on the nonrim edges in case (R) of \Cref{o1:admissible} holds.
Suppose that there is a nonrim edge among $v_0v_1,\dots,v_{k-1}v_k$ and that
$p$ is neither an outside end nor a hub. Then both exterior edges at $p$ are
rim edges, so $i\ne0$ and $i=2$. We have $\tau(v_2)=\tau(p)$. The path $Q$ of
(iii) is contained in a rim, all its vertices are free, and all its edges are
alternating exterior edges. So its edges are base edges. It joins $p$ to
$\sib p$ and contains the edges $v_0v_1$ and $v_1v_2$. It does not contain
$v_2v_3$, which is a nonrim edge, and it contains no later edge of the stem,
because $v_3,\dots,v_k,h$ are not on $Q$. Every edge of $F$ that is not on the
stem has a matched end and is not in $Q$. So the approach is admissible.
\end{proof}

\subhd{The last step}
We now reach a contradiction. Let $h$ and $p=v_0,\dots,v_k=v$ be as in
\Cref{cl:route}, and put $u=\tau(h)$. Then $\tau(v)=-u$. By
\Cref{cl:tree}(i) there are two cases.
The next lemma decides between them.

\begin{lemma}\label{cl:gatepin}
The gate $h$ has two matched neighbours.
\end{lemma}

\begin{proof}
Suppose that $h$ is adjacent to $v$, to a matched vertex $m$ and to a pin $q$.
We have $\tau(q)=-u$. By \Cref{ru:rules}(ii) the pin $q$ is passive. We show
that $q$ is neither on the approach nor adjacent to a vertex of it. First
$q\ne p$, since $p$ is not adjacent to a gate. No pin is adjacent to the clear
pin $p$. If $q$ is adjacent to $v_i$ with $i\ge1$, then $q=\sib p$ by
\Cref{cl:tree}(ii), and $\sib p$ has the two neighbours $v_i$ and $h$ in $K$,
contrary to \Cref{cl:tree}(iv).

Let $P$ be the full prefix of the string of $m$ traversed from $h$, and let
$f$ be its far recipient. Then $f\ne h$, since $m$ is the only matched
neighbour of $h$ and a singleton has distinct tips. By \Cref{ru:rules}(i) the
vertex $m$ is a singleton or $\abs P$ is even.

Suppose that $m$ is a singleton. We flip $\set{q,h,m}$, the vertex set of an
alternating path from $q$ to $m$. The signs are $-u,u,-u$, and their sum is
$-u$. Let $w$ be the other exterior neighbour of $q$. It is free. The
recipients are $w$ and $f$, of sign $u$, and $v$, of sign $-u$. We have $w\ne
f$ since $q\,h\,m\,f$ is not a circuit. So the change is legal. The flipped
pin $q$ has sign $-u$, and the only recipient of sign $-u$ is $v$, which is
ordinary. By \Cref{ds:use}(i) the first filling is balanced and legal. This is
a path change from $q$, which contradicts \Cref{o1:path}.

Suppose that $\abs P$ is even. We flip $S=\set{v_0,\dots,v_k,h}\cup P$. This
is the vertex set of an alternating path from $p$, and its last vertex has
sign $u$. So $\tau(S)=(s+u)/2$. The alternating edges leaving $S$ are those
that join the approach to vertices outside it, except $vh$, and the edges from
$h$ to $q$ and from the last vertex of $P$ to $f$. We have $\tau(f)=-u$. We
show that $f$ is different from $q$, is not a pin, is not on the approach and
is not adjacent to a vertex of the approach. If $f$ is matched, then this
holds because the vertices of the approach have no matched neighbour. Suppose
that $f$ is free. Then $P$ is a whole string of length at least two with tips
$h$ and $f$. By \eqref{ru:far} the vertex $f$ is ordinary. It has a matched
neighbour, so it is not on the approach. If it is adjacent to $v_i$ with
$i\ge1$, then it is a gate, so $i=k$ by \Cref{cl:route}(i), but
$\tau(f)=\tau(v)$. If it is adjacent to $p$, then its neighbour in $P$ is a
singleton by (A3), a contradiction. So all ends outside $S$ of the alternating
edges leaving $S$ are distinct and free or released. Each vertex of $S$ is
incident with at most one of these edges, and $S$ contains no two mates. Hence
$\flip\tau S$ is legal. The recipient pins are $q$, of sign $-u$, and possibly
$\sib p$. By \Cref{ds:use}(iv) with $t=u$ there is a balanced legal filling.
It belongs to a path change from $p$, which contradicts \Cref{o1:path}.
\end{proof}

We next exclude the second case of \Cref{cl:two}.

\begin{lemma}\label{cl:collision}
Case \textup{(ii)} of \Cref{cl:two} does not occur for the approach
$v_0,\dots,v_k$ to $h$.
\end{lemma}

\begin{proof}
Suppose that it occurs. We use the notation of \Cref{cl:two} and write $m=m_2$
and $P=P_1$. So $m$ is a singleton with tips $h$ and $g$, where $g\ne v_1$ is
the other exterior neighbour of $p$. The full prefix $P$ has positive even
length, and $P\cup\set m$ contains no two mates. Let $f_1$ be the far
recipient of $P$. We have $u=\tau(h)=\tau(g)=-s$, $\tau(m)=s$ and $\tau(v)=s$.
In particular $k$ is even, so $k\ge2$ and $v\ne v_1$.

The vertex $g$ has the matched neighbour $m$. By \Cref{cl:direct} it is
isolated, so its third neighbour $n$ is matched or a pin, and by
\Cref{cl:single} it is a singleton if it is matched. We put
\[
  S=\set{p,g,m,h}\cup P .
\]
This is the vertex set of an alternating path that starts at $p$ and runs
through $g$, $m$, $h$ and $P$. Its signs are $s,-s,s,-s$, followed by those of
$P$, so $\tau(S)=0$. The set $S$ contains no two mates. The alternating edges
that leave $S$ lead from $p$ to $v_1$, from $g$ to $n$, from $h$ to $v$, and
from the last vertex of $P$ to $f_1$. The signs of $v_1,n,v,f_1$ are
$-s,s,s,s$.

These four vertices are distinct. By the signs $v_1$ is different from the
others. The vertex $v$ is ordinary, so $v\ne n$. The vertex $f_1$ is matched,
or it has a matched neighbour, while $v$ is ordinary without a matched
neighbour. So $v\ne f_1$. If $f_1$ is free, then $P$ is a whole string with
the ordinary tip $h$, so $f_1$ is ordinary by \eqref{ru:far} and different
from $n$. If $f_1$ is matched, then it belongs to a string of length at least
two, and $n$ is a singleton or a pin. So $n\ne f_1$ in this case too. None of
the four vertices is in $S$. For $v_1$ and $v$ this holds because the free
vertices of $S$ are $p,g,h$ and $v_1,v\in\Kreg$. For $f_1$ it holds since
$f_1\notin P$, $f_1\ne m$ by the string to which $m$ belongs, and $f_1\ne p$,
because $p$ has no matched neighbour, while $g,h$ have sign $-s$. For $n$ it
holds since $n$ is not one of the neighbours $p,m$ of $g$, is not in the
string of $P$, and is not $h$, which is ordinary.

\subhd{A path}
Suppose that $n$ is a pin or that $n$ is matched and its mate is in $S$. Then
every recipient is free or released, and $\flip\tau S$ is legal. The only pin
in $S$ is $p$. The only possible recipient pin is $n$, and $\tau(n)=s$. By
\Cref{ds:use}(ii) the one-pin filling at $p$ is balanced and legal. We have a
path change from $p$, which contradicts \Cref{o1:path}.

\subhd{A branch}
So $n$ is a singleton whose mate is not in $S$. Let $t$ be its tip other than
$g$. Then $\tau(t)=-s$. We flip $S'=S\cup\set n$. The set $S'$ contains no two
mates, and $\tau(S')=s$. The alternating edges leaving $S'$ lead to
$v_1,v,f_1,t$. The vertex $t$ is free. It is different from $v_1$, which has
no matched neighbour, and from $v,f_1$ by its sign. It is not in $S'$, because
the free vertices of $S'$ of sign $-s$ are $g$ and $h$, a singleton has
distinct tips, and $h\,m\,g\,n$ is not a circuit of $G$. The vertex $f_1$ is
free, or its mate is in $P$. So all recipients are distinct and free or
released, and $\flip\tau{S'}$ is legal. The only flipped pin is $p$.
Recipients of sign $s$ are $v$ and $f_1$, which are not pins. By
\Cref{ds:use}(i) the first filling is balanced and legal.

The set $S'$ is the vertex set of a branch tree with branch vertex $g$ and the
single pin $p$ as approach. Its even side is $g,m,h$ followed by $P$. The last
vertex of $P$ has sign $-s=\tau(g)$, and the vertices of sign $s$ on this side
are $m$ and vertices of $P$, so they are matched. The odd side consists of $g$
and the matched vertex $n$ of sign $s$. By \Cref{o1:branch} the filling is
orientable, a contradiction.
\end{proof}

\begin{proof}[Proof of \Cref{cl:isolated}]
Suppose that neither (i) nor (ii) holds. If a clear pin $p$ has a neighbour in
a component $K$ of the ordinary subgraph with at least two vertices, then we
obtain $h$ and $v_0,\dots,v_k$ with $k\ge1$ from \Cref{cl:route}. By
\Cref{cl:gatepin} the gate $h$ has two matched neighbours. The hypotheses of
\Cref{cl:two} hold by \Cref{cl:route}. As $k\ge1$, case (ii) of \Cref{cl:two}
holds, which contradicts \Cref{cl:collision}. Hence every ordinary neighbour
of a clear pin is isolated. By \Cref{cl:single} all its matched neighbours are
singletons, and (iii) holds.
\end{proof}

\subhd{What the proofs of this section use}
In \Cref{sec:second} the same arguments are applied to clear pins of another
star configuration. For this purpose we list the facts about $(T,\tau)$ that
have been used, apart from those that hold in every star configuration all of
whose pins are free.
\begin{itemize}
\item The rules (i)--(iii) of \Cref{ru:rules}, statement \eqref{ru:far} and
\Cref{ru:circuit}. The minimality \eqref{ru:min} is not used otherwise.
\item \Cref{ru:three} for the sets $\set h\cup P_1\cup P_2$ and
$\set{h,m_1,m_2}$ in \Cref{cl:two}, and for the set $\set{g,m,g'}$ in
\Cref{cl:exits}.
\item \Cref{o1:path} for path changes that start at the clear pin $p$
considered, at its sibling, or at a further pin. The sibling is used in
\Cref{cl:exits,cl:tree} only if both its exterior neighbours are in $K$. The
further pins are a pin $q$ in \Cref{cl:gatepin} and, in \Cref{cl:exits}, the
pin exit $q$, the pin $g'$ and the pin~$p_3$. Each of them has an ordinary
neighbour.
\item \Cref{o1:branch} for the trees in \Cref{cl:two,cl:single,cl:collision}.
All of them start at~$p$.
\end{itemize}

\section{Three pins with a common neighbour}\label{sec:three}

In this section $(T,\tau)$ is the star configuration of \Cref{sec:rules}. It is
of type I, J or K, and all its pins are free. We treat the exceptional
configuration of \Cref{cl:isolated}. The minimality \eqref{ru:min} is used only
through the results of \Cref{sec:rules,sec:clear} that we quote.

An ordinary vertex is regular if it has no matched neighbour. The
exterior edges at a free vertex are alternating, so all edges in the
subgraph induced by the free vertices are alternating.
In this section we prove the following theorem.

\begin{theorem}\label{th:three}
Suppose that $(T,\tau)$ has three clear pins with a common neighbour, as
defined in \Cref{cl:three}. Then $G$ has an orientable $2$-bisection.
\end{theorem}

The proof occupies the rest of the section. We suppose that $G$ has no
orientable $2$-bisection and derive a contradiction. By \Cref{o1:path} there
is then no path change from any pin that has a balanced legal filling. The
rules of \Cref{ru:rules} are available. By rule (ii),
\begin{equation}\label{th:passive}
  \text{if a pin has an ordinary neighbour, then it has no matched neighbour.}
\end{equation}

\subhd{Levels and columns}
Let $f$ be the common neighbour, let $p_1,p_2,p_3$ be the three pins, let $s$
be their sign, and let $\sib p_i$ be the sibling of $p_i$. The three pins are
in different rows, since siblings have opposite signs. So the pins $\sib
p_1,\sib p_2,\sib p_3$ are the other three pins, and their sign is $-s$.
The proof works with sequences of levels, defined as follows.

\begin{definition}\label{th:levels}
A \emph{level} consists of an exterior vertex, its \emph{centre}, and the
three neighbours of the centre, its \emph{leaves}. A \emph{sequence of levels}
consists of $r\ge2$ pairwise disjoint levels with centres $f_1,\dots,f_r$ and
leaves $L_i^j$, where $1\le i\le3$ and $1\le j\le r$, such that $f_1=f$,
$L_i^1=p_i$, the vertices $L_i^j$ and $L_i^{j+1}$ are adjacent for all $i$ and
all $j<r$, and all vertices other than $p_1,p_2,p_3$ are regular. The path
$L_i^1L_i^2\dots L_i^r$ is the \emph{column} of $p_i$.
\end{definition}

By \Cref{cl:three} there is a sequence of two levels, whose second centre is
the vertex $z$ of that definition. The vertex $f$ is regular, since its
neighbours are the three pins. We choose a sequence of levels with $r$
maximum, denote its vertex set by $\Lev$ and write $L_i$ for $L_i^r$. The
leaves of level $j$ have sign $(-1)^{j-1}s$, and its centre has sign
$(-1)^js$. All neighbours of the centres are in $\Lev$. A leaf $L_i^j$ with
$1<j<r$ has three neighbours in $\Lev$. The pin $p_i$ has the two exterior
neighbours $f_1$ and $L_i^2$. The regular vertex $L_i$ has two neighbours in
$\Lev$, and we denote its third neighbour by $N_i$. Thus the edges $L_iN_i$
are the only exterior edges between $\Lev$ and the rest of the exterior. The
vertex $N_i$ is not in $\Lev$, because $L_1,L_2,L_3$ have the same sign and
the other vertices of $\Lev$ have no further exterior edge. It is free, since
$L_i$ is regular. The vertices $N_1,N_2,N_3$ are distinct, since $G$ has no
$4$-circuit.

The neighbours of $p_1,p_2,p_3$ are ordinary vertices of $\Lev$ and vertices of
$T$. Hence
\begin{equation}\label{th:otherpins}
\begin{minipage}{.8\linewidth}
every pin that is adjacent to an exterior vertex outside $\Lev$ is one of
$\sib p_1,\sib p_2,\sib p_3$, and no two pins are adjacent.
\end{minipage}
\end{equation}
The second statement holds because an edge between two pins is alternating
and would have one of the $p_i$ as an end. So the exterior neighbours of a pin
are ordinary or matched, and by \eqref{th:passive} they are both ordinary if
one of them is.
The next lemma concerns the vertices $N_1,N_2,N_3$.

\begin{lemma}\label{th:outlets}
We have $N_i\ne\sib p_j$ for $i\ne j$, and at least one of $N_1,N_2,N_3$ is
ordinary.
\end{lemma}

\begin{proof}
Suppose that $N_i=\sib p_j$ with $i\ne j$. Then $\tau(L_i)=s$. We flip the
vertex set $S$ of the path that consists of the column of $p_i$ and $\sib p_j$.
Its ends have opposite signs, so $\tau(S)=0$. The other exterior neighbour $g$
of $\sib p_j$ is ordinary. It is not a centre, and it is not $L_i$. The
alternating edges leaving $S$ lead from the vertices of the column to
$f_1,\dots,f_r$ and from $\sib p_j$ to $g$. Their ends are distinct on both
sides, and $f_1,\dots,f_r,g$ are free, so $\flip\tau S$ is legal. No pin is a
recipient. In $\flip\tau S$ both pins in the row of $p_i$ have sign $-s$, both
pins in the row of $p_j$ have sign $s$, and the third row has one pin of sign
$-s$, which is unloaded. By \Cref{ds:fill}(ii), applied to the row of $p_i$,
there is a balanced legal filling. It is a path change from $p_i$, a
contradiction.

If no $N_i$ is ordinary, then $N_i=\sib p_i$ for all $i$. Let $Z$ be the
union of $T$, $\Lev$ and $\set{\sib p_1,\sib p_2,\sib p_3}$. Each $\sib p_i$ is
adjacent to its arm, to $L_i$ and to one further vertex, which is not in $Z$ by
\eqref{th:otherpins}. No other edge leaves $Z$, so $d(Z)=3$. By
\Cref{cw:small} the set $V\setminus Z$ has at most one vertex, and by parity
it has exactly one. This vertex $f_0$ is adjacent to $\sib p_1,\sib p_2,\sib
p_3$. Hence $V$ is the vertex set of $n=r+2$ disjoint stars, namely the star
with centre $f_0$ and leaves $\sib p_i$, the star $T$, and the $r$ levels. In
this cyclic order of the stars, the leaves with index $i$ of consecutive stars
are adjacent, where the arm of $p_i$ has index $i$. All edges of $G$ are
edges of these stars or edges between such leaves. The graph has a
$3$-edge-colouring with colours in $\mathbb Z_3$, as follows. Choose
$t_1,\dots,t_n\in\mathbb Z_3$ such that $t_j-t_{j-1}\in\set{1,-1}$ for all
$j$, where $t_0=t_n$. This is possible because $n\ge4$: we use differences
$1,-1$ alternately if $n$ is even, and three differences $1$ followed by
alternating ones if $n$ is odd. The edge between the leaves with
index $i$ of the stars $j$ and $j+1$ receives the colour $i+t_j$, where star
$n+1$ is star $1$. At the leaf with index $i$ of star $j$ the two colours
$i+t_{j-1}$ and $i+t_j$ are different. The third colour is
$-(2i+t_{j-1}+t_j)=i-t_{j-1}-t_j$, since the three colours have sum zero, and
we give it to the edge from this leaf to the centre. For $i=1,2,3$ these
colours are distinct. This contradicts the choice of $G$.
\end{proof}

\Needspace{8\baselineskip}
\subhd{Routes}
We first exclude that a path starting at a level leads through regular vertices
to certain places.

\begin{lemma}\label{th:pinside}
No ordinary vertex outside $\Lev$ is adjacent to a pin, a matched vertex and an
ordinary vertex.
\end{lemma}

\begin{proof}
Let $h$ be such a vertex with neighbours $q,m,v$, where $q$ is a pin, $m$ is
matched and $v$ is ordinary. By \eqref{th:otherpins} and \eqref{th:passive} the
other exterior neighbour $q'$ of $q$ is ordinary. It is different from
$v$, since $G$ has no triangle. Put $S=\set{q,h}$. The alternating edges that
leave $S$ are $hm$, $hv$ and $qq'$. The vertex $m$ is matched and its mate is
not in $S$, so it is not a stopping vertex. Hence the pair $(S,hm)$ is open.
We have $\tau(S)=0$, and no pin is joined to $S$ by an edge other than $hm$.
By \Cref{ds:contfill} there is a path change from $q$ with a balanced legal
filling, a contradiction.
\end{proof}

Let $\mathcal O$ be the subgraph induced by the ordinary vertices
outside $\Lev$. A \emph{route} is a path $u_0,u_1,\dots,u_m$ in the exterior
with $m\ge2$ and the following properties for some $i\in\set{1,2,3}$.
\begin{enumerate}
\item[(R1)] Either $u_0=L_i$, or $u_0=\sib p_i$ and both exterior neighbours of
$\sib p_i$ are in one component of $\mathcal O$. The vertices
$u_1,\dots,u_{m-1}$ belong to $\mathcal O$, and $u_1,\dots,u_{m-2}$ are
regular.
\item[(R2)] Either $u_{m-1}$ is regular and $u_m=\sib p_j$ with $j\ne i$, or
$u_m$ is matched and the two other neighbours of $u_{m-1}$ are free, and the
one different from $u_{m-2}$ is ordinary.
\end{enumerate}
We call it a \emph{pin route} in the first case of (R2) and a \emph{matched
route} in the second case. The third neighbour of $u_{m-1}$ on a matched route
may belong to $\Lev$.
We show that routes do not exist.

\begin{lemma}\label{th:exits}
There is no route.
\end{lemma}

\begin{proof}
Suppose that there are routes, and choose one of minimum length $m$ among all
of them, for all indices, both kinds of starts and both kinds of ends. We use
the notation of the definition. The vertices $L_1,L_2,L_3$ are the only ones
of $\Lev$ with a neighbour outside $\Lev$, and each has only one. So
\begin{equation}\label{th:once}
\text{every vertex of $\Lev$ has at most one neighbour among
$u_1,\dots,u_m$.}
\end{equation}

\subhd{No chords}
No edge other than the edges of the route joins two of the vertices
$u_0,\dots,u_{m-1}$. Let $u_au_b$ be such an edge, where $a+2\le b\le m-1$.
By \eqref{th:once} we have $u_a\ne L_i$. Then $u_0,\dots,u_a,u_b,\dots,u_m$ is
a shorter route. For a matched route with $b=m-1$ the neighbour of $u_{m-1}$
that is now off the route is $u_{m-2}$, and it is ordinary since $m-2>a\ge0$.

\subhd{Contacts with pins}
Let $1\le a\le m-2$. Then $u_a$ is not adjacent to $\sib p_j$ for $j\ne i$,
since otherwise $u_0,\dots,u_a,\sib p_j$ is a shorter route. Suppose that
$u_0=L_i$ and that $\sib p_i$ is adjacent to $u_a$ and $u_b$, where $1\le
a<b\le m-2$. Then $\sib p_i,u_b,\dots,u_m$ is a route of length $m-b+1<m$. So
$\sib p_i$ is adjacent to at most one of $u_1,\dots,u_{m-2}$.

\subhd{Common neighbours}
No ordinary vertex $g$ off the route is adjacent to two of
$u_0,\dots,u_{m-1}$. Suppose that $g$ is adjacent to $u_a$ and $u_b$ with
$a<b\le m-1$. If $u_a=L_i$, then $g\in\Lev$, since $N_i=u_1$ is on the route.
As $g$ has the neighbour $u_b$ outside $\Lev$, it is one of $L_1,L_2,L_3$, and
these are not adjacent to $L_i$, a contradiction. So $u_a\ne L_i$, and
$g\notin\Lev$ by \eqref{th:once}. The vertices $u_a,u_b$ have equal signs, so
$b-a$ is even, and $b-a\ge4$ since $G$ has no $4$-circuit. If $g$ is regular,
then $u_0,\dots,u_a,g,u_b,\dots,u_m$ is a shorter route. For a matched route
with $b=m-1$ the neighbour of $u_{m-1}$ that is off the new route is
$u_{m-2}$, which is ordinary. If $g$ has a matched neighbour $g'$, then
$u_0,\dots,u_a,g,g'$ is a matched route, because the third neighbour $u_b$ of
$g$ is ordinary. Its length $a+2$ is less than $m$. Both cases are impossible.

\subhd{Matched routes}
Suppose that $u_m$ is matched. If $u_0=L_i$, let $p=p_i$ and let $S$ consist of
the column of $p_i$ and $u_1,\dots,u_{m-1}$. If $u_0=\sib p_i$, let $p=\sib
p_i$ and $S=\set{u_0,\dots,u_{m-1}}$. In both cases $S$ is the vertex set of an
alternating path of free vertices from $p$ to $u_{m-1}$, and $p$ is the only
pin in $S$. The alternating edges leaving $S$ are $u_{m-1}u_m$, the edges from
the column to $f_1,\dots,f_r$ if $u_0=L_i$, and at most one further edge
from each of $u_0,\dots,u_{m-1}$ in either case. By the preceding paragraphs their ends
outside $S$ are distinct. Those other than $u_m$ are free, and $\sib p$ is
the only pin that may occur among them. For $p=\sib p_i$ the sibling $p_i$ does
not occur, by \eqref{th:otherpins}. The mate of $u_m$ is not in $S$, so
$u_m$ is not a stopping vertex. Hence $(S,u_{m-1}u_m)$ is open and satisfies
the hypotheses of \Cref{ds:contfill}. In case (i) of that corollary we have a
path change from $p$ with a balanced legal filling, a contradiction. So case
(ii) holds. Then $p=p_i$, the pin $\sib p_i$ is adjacent to a vertex $u_a$ with
$1\le a\le m-2$, and it is the last vertex added by the continuation. Let $g$
be its other exterior neighbour. It precedes $\sib p_i$ on the added
path, or $g=u_{m-1}$. By \eqref{th:passive} the vertex $g$ is ordinary. All
neighbours of $u_{m-1}$ are ordinary or matched, so $g\ne u_{m-1}$, and $g$ is
an added vertex. Since a free vertex is added only if it is not a
stopping vertex, $g$ is an end of an edge other than $u_{m-1}u_m$ that leaves
$S$, as was shown in the proof of \Cref{ds:cont}. The centres are not adjacent
to $\sib p_i$, so $g$ is adjacent to some $u_b$ with $1\le b\le m-1$. If
$g\in\Lev$, then $g=L_j$ for some $j$, and all neighbours of $g$ except
$u_b$ are in $\Lev$, a contradiction. So $g$ is in $\mathcal O$, and by
\Cref{th:pinside} it is regular.

Now $u_a$ and $g$ are in the same component of $\mathcal O$, since the route
joins $u_a$ to $u_b$ in $\mathcal O$. So $\sib p_i$ may be the first vertex of
a route. If $a\ge2$, then $\sib p_i,u_a,\dots,u_m$ is a shorter route. Let
$a=1$. The closed walk $\sib p_i,u_1,\dots,u_b,g,\sib p_i$ shows that $b-1$ is
odd, since signs alternate along it, and $b\ne2$ since $G$ has no $4$-circuit.
So $b\ge4$, and $\sib p_i,g,u_b,\dots,u_m$ is a route of length $m-b+2<m$. If
$b=m-1$, then the neighbour of $u_b$ off this route is the ordinary vertex
$u_{m-2}$. This is a contradiction in both cases.

\subhd{Pin routes with two pins at the end}
Suppose now that $u_m=\sib p_j$, where $j\ne i$, and put $h=u_{m-1}$. The other
exterior neighbour $g_j$ of $\sib p_j$ is ordinary by \eqref{th:otherpins} and
\eqref{th:passive}. Suppose first that $h$ is adjacent to a second pin
$\sib p_l\ne u_{m-2}$, where $l\ne j$. Its other exterior neighbour $g_l$ is
ordinary as well. The vertex $u_{m-2}$ is ordinary. This holds by
definition if $m\ge3$ or
$u_0=L_i$. If $m=2$ and $u_0=\sib p_i$, then all neighbours of $h$ are pins,
and $h$ is an isolated vertex of $\mathcal O$. This contradicts (R1), since
the two exterior neighbours of $\sib p_i$ are distinct vertices of one
component. We flip $\set{\sib p_j,h,\sib p_l}$. The recipients are $u_{m-2}$,
$g_j$ and $g_l$. They are ordinary. We have $g_j\ne g_l$, since $G$ has no
$4$-circuit, and $\tau(u_{m-2})=-s=-\tau(g_j)=-\tau(g_l)$. So the change is
legal. The flipped set has sum $-s$ and contains two pins, both of sign $-s$,
and no pin is a recipient. By \Cref{ds:use}(i) the first filling applies. This
is a path change from $\sib p_j$, a contradiction.

\subhd{Pin routes with one pin at the end}
There remains the case that $h$ has no pin as a neighbour other than $\sib p_j$
and possibly $u_{m-2}$. We flip the vertex set $S$ of the path that ends at
$\sib p_j$ and begins with the column of $p_i$ if $u_0=L_i$, and at $\sib p_i$
if $u_0=\sib p_i$. We claim that $g_j$ is not in $S$ and is adjacent to no
vertex of $S$ other than $\sib p_j$.

First, $g_j$ is no centre and no vertex $L_i^a$ with $a<r$, as these have no
neighbour outside $\Lev$. If $g_j=L_i$, then $N_i=\sib p_j$, contrary to
\Cref{th:outlets}. If $g_j=u_a$ with $1\le a\le m-2$, then $u_a$ is adjacent to
$\sib p_j$, which was excluded. We have $g_j\ne h$ and $g_j\ne u_0$ if
$u_0=\sib p_i$. So $g_j\notin S$. If $g_j\in\Lev$, then its only neighbour
outside $\Lev$ is $\sib p_j$. So $g_j=L_l$ with $N_l=\sib p_j$, and $l=j$ by
\Cref{th:outlets}. The vertex $L_j$ is not adjacent to the column of $p_i$.
Then the claim holds. Suppose that $g_j\in\mathcal O$ and that $g_j$ is
adjacent to a vertex of $S\setminus\set{\sib p_j}$. This is a vertex $u_a$
with $0\le a\le m-1$, and $u_a\neq L_i$ because $N_i=u_1\in S$. Both $u_a$ and
$\sib p_j=u_m$ have sign $-\tau(g_j)$, so $m-a$ is even, and $m-a\ge4$ since
$G$ has no $4$-circuit. If $u_a$ is ordinary, then $g_j$ is regular by
\Cref{th:pinside}. If $a=0$ and $u_0=\sib p_i$, then $g_j$ is in a component
of $\mathcal O$ with more than one vertex by (R1), so its third neighbour is
ordinary, and $g_j$ is regular. In both cases $u_0,\dots,u_a,g_j,\sib p_j$ is
a route of length $a+2<m$, a contradiction. This proves the claim.

By the claim and the paragraphs on chords, pins and common neighbours, the
alternating edges leaving $S$ have distinct ends outside $S$. These ends are
free. At most one of them is a pin, and this pin is $\sib p_i$, which occurs
only if $u_0=L_i$. Every vertex of $S$ is incident with at most one of
these edges. So $\flip\tau S$ is legal. If $u_0=L_i$, then the ends of the path
have opposite signs and $\tau(S)=0$. In $\flip\tau S$ the row of $p_i$ has two
pins of sign $-s$, the row of $p_j$ has two pins of sign $s$, and the pin of
sign $-s$ in the third row is unloaded. The one-pin filling at the row of
$p_i$ applies by \Cref{ds:fill}(ii). If $u_0=\sib p_i$, then $\tau(S)=-s$, the
two pins in $S$ have sign $-s$, and the third pin of sign $-s$ is not a
recipient. The first filling applies by \Cref{ds:use}(i). In both cases we have
a path change with a balanced legal filling, a contradiction.
\end{proof}

\subhd{Joining two columns}
The next lemma uses that the number of levels is maximum.

\begin{lemma}\label{th:join}
Let $i\ne j$, and let $N_i,N_j$ be ordinary. Then there is no path from $N_i$
to $N_j$ all of whose vertices are regular vertices of $\mathcal O$.
\end{lemma}

\begin{proof}
Suppose that such paths exist, and let $N_i=v_0,v_1,\dots,v_m=N_j$ be a
shortest one among the paths for all pairs of indices. Let $k$ be the third
index. The two ends have the same sign and are distinct, so $m\ge2$ is even,
and $N_k$ is not on the path.

No $v_a$ is adjacent to a pin. If $v_a$ is adjacent to $\sib p_l$ with $l\ne
i$, then $L_i,v_0,\dots,v_a,\sib p_l$ is a route. If $v_a$ is adjacent to $\sib
p_i$, then $L_j,v_m,\dots,v_a,\sib p_i$ is a route. The path has no chords.
Suppose that a vertex $g$ off the path is adjacent to $v_a$ and $v_b$ with
$a<b$. It is free, since the $v_a$ are regular, and it is no pin. By
\eqref{th:once}, which holds for the vertices $v_a$ in the same way, $g$ is
in $\mathcal O$. As before $b-a\ge4$. If $g$ is regular, then we obtain a
shorter path. Otherwise $g$ has a matched neighbour $g'$, and
$L_i,v_0,\dots,v_a,g,g'$ is a matched route. Both are impossible.

Let $S=\Lev\cup\set{v_0,\dots,v_m}$. All vertices of $S$ are free. The
alternating edges leaving $S$ are $L_kN_k$ and one edge from every $v_a$, for
which two neighbours are in $S$. Their ends outside $S$ are free, and those of
the edges at the $v_a$ are distinct.

Suppose that $N_k$ is adjacent to some $v_a$. Then $N_k$ is ordinary, since no
$v_a$ is adjacent to a pin. It is regular. Otherwise it has a matched neighbour
$g'$, and $L_i,v_0,\dots,v_a,N_k,g'$ is a matched route, as $L_k$ is ordinary.
Now $v_0,\dots,v_a,N_k$ and $v_m,\dots,v_a,N_k$ are paths of the kind
considered, so $a+1\ge m$ and $m-a+1\ge m$. Hence $m-1\le a\le1$ and $m=2$,
$a=1$. So $v_1$ is adjacent to $N_1,N_2,N_3$, and these four vertices are
regular. They form a further level after the last one, which contradicts the
maximality of $r$.

So the ends of all leaving edges are distinct, and $\flip\tau S$ is legal.
Level $j$ has sum $(-1)^{j-1}(3s-s)=(-1)^{j-1}2s$. The sum of all levels is
$0$ if $r$ is even and $2s$ if $r$ is odd. The path $v_0,\dots,v_m$ has an odd
number of vertices and its ends have sign $(-1)^rs$, so its sum is $(-1)^rs$.
In both cases $\tau(S)=s$. The pins in $S$ are $p_1,p_2,p_3$, which are all
pins of sign $s$. By \Cref{ds:use}(i) the first filling is balanced and legal.

It remains to show that this is a path change, that is, that the subgraph
induced by $S$ has a spanning path that starts at one of the pins. For two
consecutive levels with centres $f',f''$ and leaves $A_1,A_2,A_3$ and
$B_1,B_2,B_3$ consider the path
\begin{equation}\label{th:traverse}
  A_1\,B_1\,f''\,B_3\,A_3\,f'\,A_2\,B_2 .
\end{equation}
It contains all eight vertices, it starts at a leaf of the first of the two
levels, and it ends at a leaf of the second one. The indices may be permuted,
so it can be made to end in any given column. We show by induction on the
number of levels $a,\dots,r$ that the vertices of these levels and of
$v_0,\dots,v_m$ are spanned by a path starting at a leaf of level $a$. For
$a=r$ this path is $L_k,f_r,L_i,v_0,\dots,v_m,L_j$. For $a=r-1$ we use
\eqref{th:traverse}, ending at $L_i$, and continue with $v_0,\dots,v_m$. For
$a<r-1$ we take the path for the levels $a+2,\dots,r$ and put
\eqref{th:traverse} for the levels $a,a+1$ in front of it, ending in the
column in which that path starts. For $a=1$ we obtain the required path. Its
first vertex is a pin of sign $s$. So $S$ and the first filling form a path
change with a balanced legal filling, a contradiction.
\end{proof}

\subhd{The component of regular vertices}
By \Cref{th:outlets} we may fix an index $i$ such that $N_i$ is ordinary. If
$N_i$ is regular, let $K$ be the component containing $N_i$ of the subgraph
induced by the regular vertices of $\mathcal O$. If $N_i$ has a matched
neighbour, put $K=\emptyset$. Unlike the components in \Cref{sec:clear}, this
graph $K$ contains only regular vertices, and it avoids the levels. In this
section a \emph{gate} is a vertex of $\mathcal O$ that has a matched neighbour
and is either adjacent to $K$ or equal to $N_i$.
The next lemma describes the gates and the edges that leave $K$.

\begin{lemma}\label{th:tree}
\begin{enumerate}
\item Every gate is adjacent to two matched vertices. Its third neighbour is in
$K$ if $K\ne\emptyset$, and it is $L_i$ if $K=\emptyset$.
\item Every exterior edge that leaves $K$ leads to a gate, to $\sib p_i$ or to
$L_i$. The last case occurs only for the edge $L_iN_i$.
\item The graph $K$ contains no circuit, and $\sib p_i$ has at most one
neighbour in $K$.
\item There is a gate.
\end{enumerate}
\end{lemma}

\begin{proof}
If $K=\emptyset$, then $N_i$ is a gate. Its neighbours are $L_i$, a
matched vertex $g'$ and a third vertex. The third vertex is not ordinary, since
otherwise $L_i,N_i,g'$ is a route, and it is not a pin by \Cref{th:pinside}. So
it is matched. The other statements are trivial in this case. Let
$K\ne\emptyset$.

(i) Let $h$ be a gate with a neighbour $v\in K$ and a matched neighbour $g'$.
There is a path in $K$ from $N_i$ to $v$. If the third neighbour of $h$ is
ordinary, then $L_i$, this path, $h$ and $g'$ form a route. It is not a pin
by \Cref{th:pinside}. So it is matched.

(ii) The vertices of $K$ are regular, so all their neighbours are free. A
neighbour of $K$ that is an ordinary vertex outside $\Lev\cup K$ is not
regular, so it is a gate. A neighbour in $\Lev$ is some $L_l$ with $N_l\in K$,
and $l=i$ by \Cref{th:join}. By \eqref{th:otherpins} a neighbour that is a pin
is some $\sib p_l$, and $l=i$, since otherwise a path in $K$ gives a route from
$L_i$ to $\sib p_l$.

(iii) A \emph{lasso} consists of a path $q_0,q_1,\dots,q_a$ and a circuit $C$
that have exactly the vertex $q_a$ in common and satisfy one of the following
conditions.
\begin{enumerate}
\item[(L1)] We have $q_0=L_i$, $a\ge1$, and all other vertices are in $K$.
\item[(L2)] We have $q_0=\sib p_i$, $a\ge0$, and all other vertices are in $K$.
\end{enumerate}
Suppose that (iii) is false. If $K$ contains a circuit, then a shortest path in
$K$ from $N_i$ to this circuit, with $L_i$ added, gives a lasso. If $\sib p_i$
has two neighbours in $K$, then a path in $K$ between them gives a lasso with
$a=0$. We choose a lasso whose number of vertices is minimum, and we denote its
vertex set by $Z$. All its edges are alternating, so $C$ has even length, and
this length is at least six. Let $x,y\in Z$ be distinct vertices that are not
adjacent in the lasso. A \emph{detour} between $x$ and $y$ is an edge $xy$ or a
path $x\,g\,y$ with $g\in K\setminus Z$. Let $d\in\set{1,2}$ be its length. We
show that there is no detour. If there is one, then every path between $x$ and
$y$ in the lasso has length at least $4$, since $G$ has girth at least five and
the parity of the length is that of $d$. The vertex $L_i$ has only one
neighbour outside $\Lev$, so it is not an end of a detour.
\begin{itemize}
\item Let $x=q_c$ and $y=q_e$ with $c<e$. We replace the part of the path
between them by the detour. At least three vertices are removed and at most
one is added.
\item Let $x,y\in C$. One of the two arcs of $C$ between $x$ and $y$ contains
$q_a$, possibly as an end. We replace the inner vertices of the other
arc by the detour. Again at least three vertices are removed and at most one
is added.
\item Let $x=q_c$ with $c<a$ and $y\in C\setminus\set{q_a}$. Let $C'$ be a
longer arc of $C$ between $y$ and $q_a$. Its length is at least three. We
remove the inner vertices of $C'$. The path $q_0,\dots,q_c$ and the circuit
formed by $q_c,\dots,q_a$, the other arc and the detour are a lasso. At least
two vertices are removed and at most one is added.
\end{itemize}
In all cases we obtain a lasso with fewer vertices, of the type (L1) or (L2) of
the original one. This is a contradiction.

Suppose that the lasso satisfies (L1) and that $\sib p_i$ is adjacent to two
vertices $x,y$ of it. They are in $K$, and as they have equal signs, every
path between them in the lasso has length at least four. We take a path $R$
in the lasso between $x$ and $y$ and the circuit formed by $R$ and $\sib p_i$.
This is a lasso of type (L2) with $a=0$. If $x,y$ are both on the path
$q_1,\dots,q_a$, we let $R$ be the part of this path between them. It has at
most $a$ vertices, so the new lasso has at most $a+1$ vertices, while
$\abs Z=a+\abs C$. If $x,y\in C$, we let $R$ be an arc of $C$. It has at
most $\abs C-3$ vertices. If $x=q_c$ with $1\le c<a$ and $y\in
C\setminus\set{q_a}$, we let $R$ consist of $q_c,\dots,q_a$ and a shorter arc
from $q_a$ to $y$. It has at most $a+\frac12\abs C$ vertices, and the new lasso
has at most $a+1+\frac12\abs C<a+\abs C$. In all cases the new lasso is
smaller, a contradiction.

We now flip a set $S$. In case (L1) let $p=p_i$ and let $S$ consist of $Z$ and
the column of $p_i$. In case (L2) let $p=\sib p_i$ and $S=Z$. The set $S$ is
spanned by an alternating path that starts at $p$, passes through
$q_0,\dots,q_a$ and then around $C$ up to a neighbour of $q_a$. Let $\ell$ be
its last vertex. Every vertex of $S$ has at least two neighbours in $S$, except
that $p$ may have only one if $S$ does not contain both its exterior
neighbours. So at most one alternating edge leaves $S$ at every vertex. The
ends of these edges outside $S$ are among the centres $f_1,\dots,f_r$ in case
(L1), vertices of $K$, gates, and $\sib p_i$ in case (L1). Each of them
receives only one edge. For the vertices of $K$ this holds because there is no
detour, for the gates by (i), for the centres because they have only one
neighbour in the column, and for $\sib p_i$ by the preceding paragraph. In
case (L2) there may be two further ends. The first one is $L_i$, if $N_i\in
Z$. It is free, and $N_i$ is its only neighbour outside $\Lev$. The second one
is the second exterior neighbour of $\sib p_i$, if $a\ge1$. It is ordinary by
\eqref{th:passive}. If it is not in $K$, then it has no neighbour in $K$.
Otherwise it would be a gate or $L_i$ by (ii), but no gate is adjacent to a
pin by (i), and $L_i$ is not adjacent to $\sib p_i$. All these ends are free. Hence $\flip\tau S$ is legal. We have
$\tau(S)=(\tau(p)+\tau(\ell))/2$, the only pin in $S$ is $p$, and $\sib p$ is
the only pin that may be a recipient. By \Cref{ds:use}(iv) there is a balanced
legal filling, which is a path change from $p$. This contradiction proves
(iii).

(iv) By (iii) the graph $K$ is a tree. If it has $n$ vertices, then the number
of edges leaving $K$ is $3n-2(n-1)=n+2\ge3$, since ordinary vertices are not
adjacent to $T$. One of them is $L_iN_i$ and at most one leads to $\sib p_i$.
By (ii) at least one leads to a gate.
\end{proof}

\subhd{An approach to a gate}
We choose a path from the column of $p_i$ to a gate that has few nonrim edges.

\begin{lemma}\label{th:route}
There are a gate $h$ and a path $L_i=w_0,w_1,\dots,w_n$ with $n\ge0$ and
$w_1,\dots,w_n\in K$ such that $w_n$ is adjacent to $h$, no $w_j$ with $1\le
j<n$ is adjacent to a gate, and all edges of the path are rim edges, except for
at most one edge or for two consecutive edges whose common vertex is a hub. If
$n\ge1$, then $w_1=N_i$.
\end{lemma}

\begin{proof}
If $K=\emptyset$, we take $n=0$ and $h=N_i$. Let $K\ne\emptyset$. It suffices
to find a path in $K$ that starts at $N_i$ and ends at a vertex with a
neighbour that is a gate, such that the edges of this path and $L_iN_i$
satisfy the condition on rim edges. We can then end the path at its first
vertex that is adjacent to a gate.

Let $x\in K$ be a vertex that is not a hub. We go along the rim of $x$ in one
of the two directions as long as the vertices are in $K$. As $K$ is a tree, we
do not return to $x$, and we leave $K$ along a rim edge. By \Cref{th:tree}(ii)
this edge leads to a gate, to $\sib p_i$ or to $L_i$. The two directions at
$x$ leave $K$ along different edges.

Suppose first that $L_iN_i$ is a nonrim edge and $N_i$ is not a hub. Starting
from $x=N_i$ we do not leave $K$ along $L_iN_i$, and by \Cref{th:tree}(iii) at
most one of the two directions leads to $\sib p_i$. The other direction leads
to a gate, and we follow it. The only nonrim edge is $L_iN_i$.

Suppose next that $N_i$ is a hub. If $N_i$ is adjacent to a gate, we take the
path that consists of $N_i$ alone. Otherwise one of the two neighbours of $N_i$
other than $L_i$ is not $\sib p_i$, so it is a vertex $x\in K$. It is not a
hub, since the hubs are not adjacent. The rim directions at $x$ do not return
to $N_i$, which is on no rim, so they do not lead to $L_i$. One of them leads
to a gate. The nonrim edges are $L_iN_i$ and $N_ix$, which meet at the hub
$N_i$.

Suppose finally that $L_iN_i$ is a rim edge. We follow the rim from $N_i$ in
the direction away from $L_i$. If this leads to a gate, there is no nonrim
edge on the path. Otherwise it leads to $\sib p_i$ along a rim edge, and by
\Cref{th:tree}(iii) this is the only edge between $K$ and $\sib p_i$. Let $x$
be the neighbour of $N_i$ along its nonrim edge. It is not $L_i$ or $\sib
p_i$, so it is a gate or is in $K$. If it is a gate, we take the path that
consists of $N_i$ alone. Let $x\in K$, and let $R$ be the path along the rim
from $N_i$ to $\sib p_i$ that we have followed. Its vertices other than $\sib
p_i$ are in $K$, and its last edge is the only edge between $K$ and $\sib
p_i$. Let $y\in K$ be a vertex off $R$ that is not a hub. A rim direction from
$y$ meets no vertex of $R$ as long as it stays in $K$, because a rim enters $R$
only from $L_i$ or from $\sib p_i$. So it leads neither to $L_i$ nor to $\sib
p_i$, and hence to a gate. The vertex $x$ is off $R$, since otherwise a part
of $R$ and the nonrim edge $N_ix$ would form a circuit in $K$. If $x$ is not a
hub, we take $y=x$, and the only nonrim edge is $N_ix$. If $x$ is a hub that is
adjacent to a gate, we take the path $N_i,x$. If $x$ is a hub and is not
adjacent to a gate, let $x'$ be a neighbour of $x$ other than $N_i$. It is not
$\sib p_i$, because the edge between $K$ and $\sib p_i$ is a rim edge. So it
is in $K$, it is not a hub, and it is off $R$ since $K$ is a tree. We take
$y=x'$, and the nonrim edges are $N_ix$ and $xx'$.
\end{proof}

Let $h$ and $w_0,\dots,w_n$ be as in \Cref{th:route}, put $v=w_n$ and
$p=p_i$. The path
\begin{equation}\label{th:approach}
  p_i=L_i^1,\dots,L_i^r=w_0,w_1,\dots,w_n=v
\end{equation}
is an approach to $h$ in the sense of \eqref{ds:approach}. All its vertices are
free, and $p_i$ is its only pin. The edges other than $vh$ that join it to
vertices outside it lead to the centres $f_1,\dots,f_r$, to vertices of $K$, to
gates and to $\sib p_i$. By \Cref{th:tree} no gate, no vertex of $K$ off the
path and no centre is adjacent to two vertices of it, and $\sib p_i$ is
adjacent to at most one. The gate $h$ is adjacent only to $v$. So the ends of
these edges are distinct, free and different from $h$. In addition we have the
following property.
\begin{equation}\label{th:gates}
  \text{A gate is adjacent to no vertex of the approach other than $v$.}
\end{equation}
The vertex $v$ is ordinary, and $v=L_i$ if $n=0$.

\subhd{The change at the gate}
By \Cref{th:tree}(i) the gate $h$ has two matched neighbours $m_1,m_2$. We
apply \Cref{cl:two} to $h$ and the approach \eqref{th:approach}, which has
$k=r-1+n$. So $k\ge1$, since $r\ge2$. The exterior neighbour of $p_i$ off the
approach is $f_1$. We verify the four hypotheses.

(A1) A vertex of the approach is regular or equal to $p_i$. The neighbours of
the column off the approach are the centres, which are regular, and $N_i=h$ if
$n=0$. In the latter case $L_i=v$ is the last vertex of the approach. An
ordinary vertex off the approach that has a matched neighbour and is adjacent
to some $w_j$ with $1\le j\le n$ is a gate, so $j=n$ by \eqref{th:gates}. This
proves (A1).

(A2) Suppose that $\sib p_i$ is adjacent to a vertex of the approach, and that
an ordinary vertex $g$ off the approach is adjacent to $\sib p_i$ and to a
vertex of the approach other than $p_i$. The centres are not adjacent to $\sib
p_i$, and all neighbours of $L_i^j$ with $j<r$ are in $\Lev$. If $\sib p_i$
were adjacent to $L_i$, then $N_i=\sib p_i$. So $\sib p_i$ is adjacent to some
$w_a$ with $a\ge1$. In particular $n\ge1$, so $N_i$ is on the approach, and
$g$ is adjacent to some $w_b$ with $b\ge1$. Hence $g$ is in $K$ or is a gate,
or $g\in\Lev$. The first case is impossible, since $\sib p_i$ has only one
neighbour in $K$. The second one is impossible, since by \Cref{th:tree}(i) no
gate is adjacent to a pin. The third one is impossible by \Cref{th:tree}(ii),
since $L_i$ is on the approach.

(A3) The neighbours of $f_1$ are pins, so it has no matched neighbour.

(A4) Let $F$ be a branch tree with the stem $p_i,\dots,v,h$ in which all other
vertices are matched. The approach is a column approach for $F$ in the sense of
\Cref{o1:admissible}(C), with the levels chosen above. All these levels are in
the exterior and are disjoint. The vertices of $\Lev$ are free, so $F$
contains no centre and no vertex of the two other columns. After $L_i$ and
before the edge $vh$ the approach has no nonrim edge, one nonrim edge, or two
consecutive nonrim edges at a hub, by \Cref{th:route}.

By \Cref{cl:two} one of $m_1,m_2$ is a singleton with the tips $h$ and $f_1$.
This is impossible, since $f_1$ has no matched neighbour. The contradiction
completes the proof of \Cref{th:three}. \qed

\section{The six pins of the first star}\label{sec:six}

In this section $(T,\tau)$ is again the star configuration of \Cref{sec:rules},
chosen with \eqref{ru:min}. We describe the exterior near the six pins by a
finite set of patterns, and we eliminate all but seven of them. The
elimination is done by computer. We describe the cases and the tests in such
detail that the enumeration can be repeated from the text.

We use the pin numbers introduced before \eqref{fs:normal}. The arms are
numbered by their rows. A pin is negative if its number is even. We negate
$\tau$ and exchange the rows $0$ and $1$ where necessary such that the outside
ends are those of \eqref{fs:normal}, and such that the exterior wall is
positive in type K. For type K this is possible because negation followed by
the exchange of these rows preserves the outside ends $0,3$. The hubs in the
exterior then have the following signs.
\begin{equation}\label{sx:hubsigns}
  1\text{ and }-1\ \text{ in type I},\qquad 1\ \text{ in type J},\qquad
  -1\ \text{ in type K}.
\end{equation}
Suppose that $G$ has no orientable $2$-bisection. Then the rules of
\Cref{ru:rules} hold. By \Cref{cl:isolated,th:three} we have moreover the
following.
\begin{equation}\label{sx:isolated}
\begin{minipage}{.8\linewidth}
Every ordinary neighbour of a clear pin is isolated, and all its matched
neighbours are singletons.
\end{minipage}
\end{equation}

\subhd{Links}
A \emph{link} is one of the following subgraphs of the exterior. All its edges
are alternating.
\begin{itemize}
\item $\Lk A$: an edge between two pins.
\item $\Lk O$: an edge between a pin and an ordinary vertex.
\item $\Lk B$: a singleton with its two edges to its tips, if both tips are
pins.
\item $\Lk X$: a singleton with its two edges to its tips, if one tip is a pin
and the other one is ordinary.
\item $\Lk E$: a string of positive even length without two mates, with
the edges to its tips, if both tips are pins.
\end{itemize}
The links $\Lk A,\Lk B,\Lk E$ join two pins, and $\Lk O,\Lk X$ belong to one
pin. The ordinary vertex of a link $\Lk O$ or $\Lk X$ is its \emph{open end}.
Open ends of different links may coincide. We write $\Lk A_{03}$ for a link
$\Lk A$ between the pins $0$ and $3$, and $\Lk O_1$ for a link $\Lk O$ at the
pin $1$, and similarly for the other types.
The links have the following elementary properties.

\begin{lemma}\label{sx:links}
\begin{enumerate}
\item Every exterior edge at a pin is in exactly one link.
\item Links $\Lk A$ and $\Lk E$ join pins of opposite signs in different rows.
Links $\Lk B$ join pins of equal signs.
\item A pin with a link $\Lk O$ is in no link $\Lk B$, $\Lk X$ or $\Lk E$. A
pin with a link $\Lk E$ is in no link $\Lk A$ or $\Lk O$.
\item Two pins are joined by at most one link $\Lk A$ and at most one link $\Lk
B$. They do not have two common neighbours that are pins. If they have a common
neighbour that is a pin, then they are not joined by a link $\Lk B$.
\end{enumerate}
\end{lemma}

\begin{proof}
All pins are free. An exterior edge at a pin $p$ leads to a pin, to an ordinary
vertex or to a matched vertex, and a matched vertex is in one string. A string
of length one gives a link $\Lk B$ or $\Lk X$, and its tips are distinct. A
longer string gives a link $\Lk E$ by \Cref{ru:rules}(v). This proves (i). In
(ii) the statement on signs follows since all edges alternate, adjacent pins
are not siblings, and \Cref{ru:rules}(v) gives the statement for $\Lk E$.
Statement (iii) is \Cref{ru:rules}(ii),(v), and (iv) holds because $G$ is
simple and has no $4$-circuit.
\end{proof}

Links of type $\Lk E$ are restricted as follows.

\begin{lemma}[Chains]\label{sx:chain}
Let $C$ be the string of a link $\Lk E$ that joins $p$ and $q$.
\begin{enumerate}
\item If $m$ is the exterior neighbour of $p$ outside $C$, then $m$ is matched
and its mate is not in $C$.
\item The other link at $p$ and the other link at $q$ are both of type $\Lk B$,
and they lead to the two pins of the row that contains neither $p$ nor $q$. In
particular no pin is in two links $\Lk E$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \Cref{ru:rules}(v) the other exterior neighbours of $p$ and $q$ are matched.
Let $A$ and $B$ be the strings that contain them. Suppose that $A=B$. Then $C$,
$A$, $p$ and $q$ form an alternating circuit $W$, no alternating exterior edge
leaves $V(W)$, and $\tau(V(W))=0$. The only pins on $W$ are $p$ and $q$, and
there are no recipients. By \Cref{ds:use}(iii) the two-pin filling applies, and
this is a short change. The filling is an orientable $2$-bisection by
\Cref{ds:short}, a contradiction. So $A\ne B$. By
\Cref{ru:rules}(iv) the second tip of $A$ is not $p$, and it is not $q$, since
$A\ne B$. Similarly the second tip of $B$ is neither $p$ nor $q$.

We apply \Cref{ds:even} to $p$ and the string $C$. The full prefix is $C$, and
its far recipient is $q$. Case (ii) of that lemma does not hold, since $q$ is
not adjacent to $p$ and is not a tip of $A$. So the prefix of $A$ compatible
with $C$, traversed from $p$, has odd length $k$. In particular it is not
empty, which gives (i). By symmetry the prefix of $B$ compatible with $C$,
traversed from $q$, has odd length $l$. Let these prefixes be $a_1,\dots,a_k$
and $b_1,\dots,b_l$. Neither contains two mates, and
$\tau(a_1)=-\tau(p)=\tau(q)=-\tau(b_1)$. By \Cref{ds:corner} there is a
feasible pair $(i,j)$ with $i,j$ odd such that neither $(i+1,j)$ nor $(i,j+1)$
is feasible. We flip
\[
  S=C\cup\set{p,q}\cup\set{a_1,\dots,a_i}\cup\set{b_1,\dots,b_j}.
\]
It contains no two mates. The vertices $a_1,\dots,a_i$ have sum $\tau(a_1)$ and
$b_1,\dots,b_j$ have sum $-\tau(a_1)$, so $\tau(S)=0$. Only two alternating
edges leave $S$. They lead from $a_i$ and $b_j$ to the far recipients $g_a$ and
$g_b$ of the two segments. We have $\tau(g_a)=\tau(p)=-\tau(g_b)$, so
$g_a\ne g_b$, and neither is in $S$. If $i=k$, then $g_a$ is free or has its
mate in $S$ by \Cref{ds:prefixes}(iii). If $i<k$, then $g_a=a_{i+1}$ has its
mate among $b_1,\dots,b_j$, as $(i+1,j)$ is not feasible. The same holds for
$g_b$. So $\flip\tau S$ is legal, and $S$ is a short change. By
\Cref{ds:use}(iii) there is a balanced legal filling unless $g_a$ and $g_b$ are
the two pins of the third row. Since $G$ has no orientable $2$-bisection, this
exception holds. The pins are free, so $a_1,\dots,a_i$ is the whole string $A$
and $b_1,\dots,b_j$ is the whole string $B$. They have odd lengths and pins as
their tips, so they are singletons by \Cref{ru:rules}(v). This proves (ii).
\end{proof}

For a link of type $\Lk A$ we compare the other links at its two pins.

\begin{lemma}[Adjacent pins]\label{sx:adjacent}
Let $p,q$ be joined by a link $\Lk A$, and consider the other link at $p$ and
the other link at $q$.
\begin{enumerate}
\item If both are of the types $\Lk A,\Lk O$, then both are of type $\Lk A$ and
they lead to the two pins of the third row.
\item If both are of the types $\Lk B,\Lk X$, then both are of type $\Lk B$ and
they lead to the two pins of the third row.
\end{enumerate}
\end{lemma}

\begin{proof}
In (i) both pins are passive, and the statement is \Cref{ru:rules}(iii). In
(ii) let $m_p,m_q$ be the singletons and $g_p,g_q$ their second tips. We flip
$S=\set{p,q,m_p,m_q}$. We have $\tau(m_p)=-\tau(p)=\tau(q)=-\tau(m_q)$, so
$m_p,m_q$ are not mates, and $\tau(S)=0$. The alternating edges leaving $S$
are $m_pg_p$ and $m_qg_q$. The tips are free, and
$\tau(g_p)=\tau(p)=-\tau(g_q)$, so they are distinct. Neither is in $S$, since
the exterior neighbours of $p$ and $q$ are in $S$ and the two tips of a
singleton are distinct. So the change is legal and short. By
\Cref{ds:use}(iii) there is a balanced legal filling unless $g_p,g_q$ are the
two pins of the third row.
\end{proof}

\subhd{Contact patterns}
A \emph{contact pattern} is a multiset of links on the pins $0,\dots,5$ such
that every pin is in exactly two links, counted with multiplicity, and such
that \Cref{sx:links}(ii),(iii) hold and two pins are joined by at most one
link $\Lk A$ and at most one link $\Lk B$. A pair of pins may be joined by two
links $\Lk E$, and a pin may have two links $\Lk O$ or two links $\Lk X$.
Permutations of the rows and the reversal of all signs act on the contact
patterns. There are $12$ such symmetries. Up to symmetry there are $1195$
contact patterns, and $224$ of them satisfy \Cref{sx:links}(iv),
\Cref{sx:chain}(ii) and \Cref{sx:adjacent}.

Many of these patterns admit a change that can be described by the pattern
alone. Let $Q$ be a non-empty set of pins. Let $S$ be the union of $Q$, the
singletons of all links $\Lk B$ and $\Lk X$ at pins of $Q$, and the strings of
all links $\Lk E$ at pins of $Q$. We call $S$ \emph{admissible} if the
following conditions hold. In these conditions we count only alternating
exterior edges leaving $S$. They are the edges of links that join $S$ to a
pin outside $Q$ or to an open end.
\begin{enumerate}
\item[(C1)] We have $\abs{\tau(S)}\le1$, where $\tau(S)$ is the sum of the
signs of the pins in $Q$, minus the sum of $\tau(p)$ over all links $\Lk B$
and $\Lk X$ that contain a pin $p\in Q$, where each link is counted once.
\item[(C2)] Every pin is an end of at most one edge leaving $S$.
\item[(C3)] If two links have open ends of equal sign joined to $S$, then
these links are at the same pin.
\item[(C4)] Let $m,m'$ be two singletons in $S$ of equal sign. Then $m$ and
$m'$ have a common neighbour in $Q$, or no edge leaves $S$ at $m$ and none
leaves $S$ at $m'$.
\item[(C5)] If an edge leaves $S$ at a vertex of the string $C$ of a link $\Lk
E$, then $C$ is the only such string in $S$ and $S$ contains no
singleton. If $S$ contains the string of a link $\Lk E$ and an edge leaves $S$
at a singleton $m\in S$, then $m$ is adjacent to a pin of $Q$ in this link.
\end{enumerate}
Let the arms have signs $t_0,t_1,t_2$, and let the centre have the sign
$c=2\tau(S)-t_0-t_1-t_2$. We call this a \emph{suitable} filling if
$c\in\set{1,-1}$, if every vertex of $T$ is incident with at most one agreement
of the resulting signing, and if every pin that agrees with its arm in the
resulting signing is not an end of an edge leaving $S$. This applies to the
pins in $Q$ and to the pins outside $Q$.
The next lemma shows that these conditions suffice.

\begin{lemma}\label{sx:change}
If $S$ is admissible, then every suitable filling of $\flip\tau S$ is balanced
and legal.
\end{lemma}

\begin{proof}
The filling is balanced by the choice of $c$. It remains to show that
$\flip\tau S$ is legal in the exterior, since the conditions on $T$ and on the
pins then give the rest. We verify \Cref{ds:legal}. All exterior edges at the
flipped pins are in links, and so are all alternating exterior edges at the
flipped singletons and strings. By (C2) every pin in $S$ or outside $S$ is
incident with at most one alternating edge leaving $S$. Two open ends
that are joined to $S$ have opposite signs, or they belong to two links of
one type at one pin by (C3) and \Cref{sx:links}(iii). They are distinct in the
second case as well, since $G$ is simple and has no $4$-circuit. So every
open end is joined to $S$ by at most one edge, and it is free.

Let $m\in S$ be a singleton at which an edge leaves $S$. One of its neighbours
is in $Q$, so there is only one such edge. We have to show that the mate of
$m$ is not in $S$. It has the same sign as $m$. If the mate is a singleton
$m'\in S$, then by (C4) the vertices $m,m'$ have a common neighbour and $G$
contains a triangle, a contradiction. If the mate is in the string $C$ of a
link $\Lk E$ with $C\subseteq S$, then by (C5) the vertex $m$ is adjacent to a
pin of this link, which contradicts \Cref{sx:chain}(i). Finally let an edge
leave $S$ at a vertex of a string $C$. This is an end of $C$, and only one
such edge is at it, because one of the two pins of the link is in $Q$ and $C$
has at least two vertices. By (C5) the set $S$ contains no matched vertices
outside $C$. As $C$ contains no two mates, the mate of this vertex is not in
$S$. All other vertices of $S$ are not incident with alternating edges that
leave $S$, and no matched vertex outside $S$ is a recipient.
\end{proof}

If there is an admissible set $S$ left by at most two edges and with a suitable
filling, then this is a short change and $G$ has an orientable $2$-bisection by
\Cref{ds:short}.
This excludes $62$ of the $224$ patterns, and $162$ patterns remain.

\subhd{Position of the rims}
We now take into account which edges are rim edges. For the outside ends, one
of the two exterior edges is a rim edge and the other one is the nonrim edge.
For a pin that is neither an outside end nor a hub, the edge to its arm is its
nonrim edge, and both exterior edges are rim edges. If a pin is a hub, then the
type is I, the pin is not an outside end, and all its edges are nonrim edges.
By \eqref{sx:hubsigns} it is the pin $1$ or $2$. We use the following
observation for a matched vertex $m$ of the exterior.
\begin{equation}\label{sx:matched}
\begin{minipage}{.82\linewidth}
If $m$ is not a hub and not an end of the exterior wall, then both alternating
edges at $m$ are rim edges. If $m$ is an end of the exterior wall, then exactly
one of them is a rim edge. If $m$ is a hub, then none of them is a rim edge,
and every matched vertex joined to $m$ by an alternating edge is an end of the
exterior wall.
\end{minipage}
\end{equation}
The agreement at $m$ is a nonrim edge in the first case and the wall in the
second case. In the third case the edge between $m$ and the other matched
vertex is an alternating nonrim edge, and the other vertex is not a hub, since
the hubs are not adjacent.
The links are classified as follows.

\Needspace{4\baselineskip}
\begin{lemma}\label{sx:kinds}
Every link is of one of the following kinds.
\begin{enumerate}
\item A link $\Lk A$ or $\Lk O$ is a rim edge, kind $\kd r$, or a nonrim edge,
kind $\kd n$. The two pins of a link $\Lk A$ are not both hubs.
\item For the singleton $m$ of a link $\Lk B$ or $\Lk X$ there are three
kinds. Kind $\kd r$: both edges of the link are rim edges. Kind $\kd h$: $m$
is a hub, both edges are nonrim edges, and the sign of $m$ is one of the signs
in \eqref{sx:hubsigns}. Kind $\kd w$: the type is K, $m$ is an end of the
exterior wall and is positive, and exactly one edge is a rim edge.
\item A link $\Lk E$ is of kind $\kd r$, and all its edges are rim edges, or
the type is K and exactly one of its two edges at the pins is a nonrim edge.
Let $p$ be the pin at this edge. If $\tau(p)=-1$, the neighbour of $p$ in the
link is an end of the exterior wall and all other edges of the link are rim
edges. This is kind $\kd w$. If $\tau(p)=1$, the neighbour of $p$ is the
exterior hub, the next vertex is an end of the exterior wall, and all edges
after this vertex are rim edges. This is kind $\kd{hw}$.
\end{enumerate}
A pin that is a hub is only in links $\Lk A$ and $\Lk O$. No hub and no end of
the exterior wall is in two links, where a hub that is a pin is not counted in
its own links.
\end{lemma}

\begin{proof}
Statements (i) and (ii) follow from \eqref{sx:matched} and the fact that the
hubs are not adjacent. The exterior wall is positive in type K, and there
is no exterior wall in types I and J.

Consider a link $\Lk E$ with the string $c_1,\dots,c_k$ from the pin $p$ to the
pin $q$. Suppose first that the string contains a hub $c_i$. By
\eqref{sx:matched} those of $c_{i-1},c_{i+1}$ that exist are ends of the
exterior wall. They are not both ends of it, since the string contains no two
mates, and $k\ge2$. So exactly one of them exists, and by symmetry we may
assume that $i=1$ and that $c_2$ is an end of the wall. The type is K, there
is only one hub in the exterior, and $c_1$ is negative by \eqref{sx:hubsigns},
so $\tau(p)=1$. The string does not contain the other end of the wall. The
edges $pc_1$ and $c_1c_2$ are nonrim edges, so all other edges are rim edges
by \eqref{sx:matched}. This is kind $\kd{hw}$. Suppose next that the string
contains no hub but an end $c_i$ of the wall. Exactly one of its two
alternating edges is a nonrim edge. This edge does not lead to a matched
vertex, since that vertex would be a hub or the other end of the wall by
\eqref{sx:matched}. So it leads to $p$ or $q$, say to $p$, and $i=1$. As $c_1$
is positive, $\tau(p)=-1$. All other edges are rim edges. This is kind $\kd
w$. If the string contains neither a hub nor an end of the wall, then all its
edges are rim edges.

If a pin $p$ is a hub, then the type is I and there is no wall. A matched
neighbour of $p$ is not a hub, and one of its alternating edges is the nonrim
edge to $p$, contrary to \eqref{sx:matched}. Hence $p$ has no matched
neighbour. A matched vertex is in at most one string, so the last statement
follows from the fact that a string is in at most one link.
\end{proof}

A \emph{geometry} consists of the following data.
\begin{enumerate}
\item[(G1)] A type I, J or K and a contact pattern with labelled pins.
\item[(G2)] In type I a subset of $\set{1,2}$, the set of the pins that are
hubs. All links at these pins are of type $\Lk A$ or $\Lk O$.
\item[(G3)] For each outside end one of its two links, whose edge at this pin
is the nonrim edge. If the two links are of the same type $\Lk O$ or $\Lk X$,
we fix one of them for this purpose.
\item[(G4)] For each link a kind that is allowed by \Cref{sx:kinds} for the
rim and nonrim edges at the pins given by (G2) and (G3). No two of the
hubs in the exterior are equal, that is, the signs of the pins that are hubs,
of the singletons of kind $\kd h$ and, for each link of kind $\kd{hw}$, the
sign $-1$ are distinct. At most two links are of kind $\kd w$ or $\kd{hw}$.
\end{enumerate}
In addition we require a condition on the rims. Consider the graph whose
vertices are the pins that are not hubs and whose edges are the links $\Lk
A,\Lk B,\Lk E$ of kind $\kd r$. Its components are paths and closed components.
They correspond to segments of rims.
\begin{enumerate}
\item[(G5)] A closed component contains no outside end. If all its links are
of type $\Lk A$, it contains all six pins. In type K a component contains at
most one outside end. In type I it contains at most two outside ends, and it
contains neither both of $0,3$ nor both of $4,5$.
\end{enumerate}
These conditions are necessary. An outside end is incident with a rim edge that
leads to its arm, so it is not on a rim in the exterior. A closed component
with only links $\Lk A$ is a rim of even length, so it has at least six
vertices. By \Cref{fs:typedef} the paths of $D-T$ join each of the ends $0,3$
to one of $4,5$ in type I. In type K the pins $0,3$ are on different sides of
the exterior wall, and this wall is in no link.

We place each of the $162$ patterns in all possible ways. For each type we
apply the $12$ symmetries to the pattern, and we identify two of the resulting
patterns with labelled pins if they differ by a symmetry preserving the normal
form. In type I the only
non-trivial such symmetry exchanges the pins $0,3$, the pins $1,2$ and the
pins $4,5$. In type J it exchanges the rows $0$ and $1$. In type K there is
none. In this way we obtain $6867$ geometries. If two links of the same type at
a pin that is not an outside end have different kinds, then the two ways of
assigning these kinds to them count as two geometries. At an outside end the
link of (G3) is fixed, and no second geometry arises.

\subhd{Wall counts for a geometry}
For an admissible set $S$ and a suitable filling the number of walls is at most
the sum of the following numbers.
\begin{enumerate}
\item[(W1)] $1$ in type K, and $0$ otherwise. It is reduced to $0$ if the
geometry has exactly one link of kind $\kd w$ or $\kd{hw}$ and this link
contains a pin of $Q$. Then one end of the exterior wall is flipped and the
other end is not.
\item[(W2)] The number of edges leaving $S$ that are rim edges. For a link of
kind $\kd r$ the edge is a rim edge, and for kinds $\kd n$ and $\kd h$ it is a
nonrim edge. For a link $\Lk B$ or $\Lk X$ of kind $\kd w$ it is a rim edge
exactly if the edge at the pin in $Q$ is the nonrim edge. For a link $\Lk E$
of kind $\kd w$ or $\kd{hw}$ with exactly one pin in $Q$ we count $1$.
\item[(W3)] The number of outside ends that agree with their arms.
\item[(W4)] The number of the arms $0,1$ that agree with the centre.
\end{enumerate}
In (W1) the other end of the wall is not flipped, because all matched vertices
of $S$ are in links. If the sum is at most five, then the filling is an
orientable $2$-bisection by \Cref{cw:walls}. If the sum is at most seven, then
by \Cref{fs:centre} the same holds if the centre agrees with one of the arms
$0,1$ and, in type I, the arm $2$ agrees with one of its pins. We discard a
geometry if some set $Q$ and some suitable filling satisfy one of these
conditions. There remain $1700$ geometries.

\subhd{The ordinary neighbours of clear pins}
A clear pin is a pin with two links $\Lk O$. Their open ends are isolated
ordinary vertices by \eqref{sx:isolated}. We call these vertices the
\emph{isolates}. Each of the three neighbours of an isolate $f$ is a pin or
a singleton. If it is a pin, then $f$ is the open end of a link $\Lk O$ at
this pin. If it is a singleton whose second tip is a pin, then $f$ is the open
end of a link $\Lk X$ at this pin. We call $f$ the \emph{end} of these links.
The other neighbours of $f$ are singletons whose second tip is ordinary, and
we call the edges from $f$ to them \emph{slots}. For a geometry we enumerate
all \emph{assignments}. An assignment is a set of pairwise disjoint sets $F$
of one, two or three links $\Lk O$ and $\Lk X$, one for each isolate, such
that each link $\Lk O$ at a clear pin is in one of the sets and each set
contains at least one such link. Thus $3-\abs F$ is the number of slots of the
isolate. Two links of the same type at one pin are distinguished in an
assignment. The following conditions are necessary.
\begin{enumerate}
\item[(I1)] The open ends of the links in $F$ have the same sign. This is
$-\tau(p)$ for a link $\Lk O$ at $p$ and $\tau(p)$ for a link $\Lk X$ at $p$.
The links in $F$ are at different pins.
\item[(I2)] No two isolates have two common neighbours that are pins. If
$F$ contains a link $\Lk X$ at $p$ and a link $\Lk O$ at $q$, then $p$ and $q$
are not joined by a link $\Lk A$.
\item[(I3)] Each isolate has one of the following kinds. The edge of a link at
its open end is a nonrim edge for the kinds $\kd n$ and $\kd h$, and for a
link $\Lk X$ of kind $\kd w$ whose edge at the pin is a rim edge. In all other
cases it is a rim edge. Let $\nu$ be the number of links in $F$ with a nonrim
edge at the open end, and let $\epsilon$ be the sign of the isolate.
\begin{itemize}
\item Kind $\kd r$: $\nu=1$. The isolate is not a hub, and all slots are rim
edges.
\item Kind $\kd h$: $\nu=0$ and $\abs F\le2$. The isolate is not a hub. One
slot is its nonrim edge and leads to a singleton that is a hub of sign
$-\epsilon$. The other slot, if it exists, is a rim edge.
\item Kind $\kd w$: $\nu=0$, $\abs F\le2$, $\epsilon=-1$, and the type is K.
The isolate is not a hub. One slot is its nonrim edge and leads to an end of
the exterior wall. The other slot, if it exists, is a rim edge.
\item Kind $\kd u$: the isolate is a hub of sign $\epsilon$, $\nu=\abs F\ge2$,
no link in $F$ is of kind $\kd h$ or is at a pin that is a hub. If $\abs F=2$,
then $\epsilon=-1$, the type is K, and the slot leads to an end of the
exterior wall.
\end{itemize}
\item[(I4)] The hubs and the ends of the exterior wall suffice. A hub that
occurs for the kinds $\kd h$ or $\kd u$ has one of the signs in
\eqref{sx:hubsigns} and is not one of the hubs in (G4). For each sign there
are at most two isolates of kind $\kd h$ whose slot leads to the hub of this
sign. If an isolate of kind $\kd u$ is the hub of a sign, then it is the only
isolate of kind $\kd u$ of this sign and no slot leads to this hub. The number
of links of kind $\kd w$ and $\kd{hw}$ plus the number of slots leading to an
end of the wall by (I3) is at most two.
\end{enumerate}
In (I3) we use \eqref{sx:matched}. A nonrim edge from an isolate to a singleton
$m$ is alternating, so $m$ is a hub or an end of the exterior wall. An isolate
that is not a hub has exactly one nonrim edge. A hub that is an isolate is not
adjacent to a hub, and its matched neighbours are ends of the exterior wall.
There is at most one of these, since $G$ has no triangle, and hence $\abs
F\ge2$. The limits in (I4) hold because a matched hub has only two alternating
edges and an end of the exterior wall has only one alternating nonrim edge.
The $1700$ geometries have $45944$ assignments, where an assignment includes
the kinds of the isolates.

\subhd{Layouts}
The singleton at a slot is of kind $\kd r$, $\kd h$ or $\kd w$, with the same
meaning as in \Cref{sx:kinds}(ii). For the nonrim slots of isolates of the
kinds $\kd h$, $\kd w$, $\kd u$ the kind is $\kd h$, $\kd w$, $\kd w$,
respectively. For a slot that is a rim edge the kind is $\kd r$, or it is $\kd
w$ if the type is K, the isolate is negative and it is not of kind $\kd w$.
An isolate of kind $\kd w$ cannot also have a singleton of kind $\kd w$
at a rim slot, since it would be adjacent to both ends of the wall. The
second tip of the singleton is an ordinary vertex. It is another isolate, and
then two slots of two isolates lead to the same singleton, or it is not an
isolate, and then we call it an open end as well. It is not a pin by the
definition of a slot. A \emph{layout} consists of an assignment, a kind for
each slot, and a set of disjoint pairs of slots that lead to the same
singleton, such that the following hold.
\begin{enumerate}
\item[(L1)] The two slots of a pair have the same kind and belong to different
isolates of the same sign. Two isolates are joined by at most one pair. For
kind $\kd w$ exactly one slot of the pair is a nonrim edge.
\item[(L2)] Two slots of kind $\kd h$ at isolates of the same sign form a pair.
\item[(L3)] The number of links of kind $\kd w$ and $\kd{hw}$ plus the number
of different singletons of kind $\kd w$ at slots is at most two.
\end{enumerate}
There are $295493$ layouts. Layouts that differ only in the order of the slots
of one isolate are counted once, and the links remain distinguished.

For each layout we draw a graph. Its vertices are the four vertices of $T$, the
pins, the singletons of all links $\Lk B$ and $\Lk X$, the isolates, the
singletons at the slots, and one vertex for each open end that is not an
isolate. All edges between them that we have described are drawn, and each is
marked as a rim edge or a nonrim edge. If two singletons are ends of the
exterior wall, then the wall is drawn as a rim edge. The strings of links $\Lk
E$ are not drawn. In types J and K the arm $2$ is a hub. A layout is
\emph{possible} if the following conditions hold.
\begin{enumerate}
\item[(D1)] The graph has no multiple edge, no triangle and no $4$-circuit.
\item[(D2)] At most two of the vertices are hubs. If there are two, then their
distance in the graph is at least four, and all paths of length four between
them have the same first edge and the same last edge.
\item[(D3)] Consider the graph formed by all rim edges and one additional edge
between the pins of each link $\Lk E$ of kind $\kd r$. It has maximum degree
at most two and no circuit of odd length. A circuit with fewer than six
vertices contains one of the additional edges. A circuit that contains an
outside end or an end of the exterior wall contains all outside ends and all
drawn ends of the wall.
\item[(D4)] If the three neighbours of a hub are drawn and are in one
component of the graph in (D3), then they are not all in the same class of its
bipartition.
\end{enumerate}
A graph with these data comes from subgraphs of $G$. So (D1) holds, and (D2)
and (D4) follow from \Cref{pr:split}. A link $\Lk E$ of kind $\kd r$ is a path
of odd length on a rim, and all rims are even. All outside ends and both ends
of the exterior wall are on $D$. This gives (D3). Of the $295493$ layouts
$64559$ are possible.

\subhd{Direct changes for a layout}
Let $Q$ be a non-empty set of at most eight pins and isolates, none of which
is a pin of a link $\Lk E$. Let $S$ be the union of $Q$ and the set of all
singletons adjacent to $Q$. All exterior edges at $Q$ and all alternating
exterior edges at these singletons are drawn. Call $S$ \emph{admissible} for
the layout if the following hold. Distances are taken in the graph drawn for
the layout. Suitable fillings are defined as before, with the present set
$S$.
\begin{enumerate}
\item[(S1)] $\abs{\tau(S)}\le1$, and every drawn exterior vertex is an end of
at most one alternating exterior edge leaving $S$.
\item[(S2)] If two open ends of the same sign are joined to $S$, then their
neighbours in $S$ have distance at most two.
\item[(S3)] Let $m\ne m'$ be singletons in $S$ of the same sign, and let an
edge leave $S$ at $m$ or at $m'$. Then exactly one of $m,m'$ is an end of the
exterior wall, or neither of them is and their distance is at most three.
\end{enumerate}
For layouts the analogue of \Cref{sx:change} holds.

\begin{lemma}\label{sx:direct}
If $S$ is admissible for a layout, then every suitable filling of $\flip\tau S$
is balanced and legal.
\end{lemma}

\begin{proof}
Let $g,g'$ be two different open ends in the drawing that are joined to
vertices $x,x'\in S$. If they are the same vertex of $G$, then they have the
same sign, and by (S2) the vertices $x,x'$ have distance at most two in the
graph. If $x=x'$, there is a double edge. If $x\ne x'$, then $G$ has a
triangle or a $4$-circuit. This is a contradiction. An open end is not an
isolate, since all links and all slots that end at isolates are recorded, and
it is not a pin. So by (S1) every free vertex is an end of at most one leaving
edge. The set $S$ contains no other matched vertices than the drawn
singletons. If an edge leaves $S$ at $m$, then it is the only one by (S1). The
mate of $m$ is not in $S$. Otherwise it is a singleton $m'\in S$ of the same
sign, and it is an end of the exterior wall if and only if $m$ is one, since
the wall joins its ends and is the agreement at them. By (S3) neither of them
is an end of the wall and they have distance at most three. Together with the
edge $mm'$, which is not drawn, this gives a multiple edge, a triangle or a
$4$-circuit in $G$. This is a contradiction. Finally, a matched vertex outside
$S$ is no recipient. The matched neighbours of the vertices in $Q$ are drawn
singletons, since no vertex of $Q$ is a pin of a link $\Lk E$, so they are in
$S$, and the alternating edges at singletons lead to free vertices. Hence
$\flip\tau S$ is legal by \Cref{ds:legal}, and the suitable fillings are
balanced and legal as in \Cref{sx:change}.
\end{proof}

The number of walls of such a filling is at most the sum $\omega$ of the
following numbers. We count $1$ for the exterior wall in type K, except if
exactly one of the drawn vertices is an end of the wall and belongs to $S$, or
if two are drawn and exactly one belongs to $S$. We add the number of rim
edges among the alternating exterior edges that leave $S$, and the numbers
(W3) and (W4). If $\omega\le5$, then the filling is an orientable
$2$-bisection. Suppose that $\omega$ is $6$ or $7$. The actual number of walls
is even by \Cref{cw:walls}, so it is at most six. If the filling is not
orientable, then there are exactly six walls, and \Cref{cw:eight} applies. Let
$X$ be the violating set with positive sum. It has the following properties.
\begin{enumerate}
\item[(V1)] A hub is in $X$ if and only if its new sign is positive, and the
same holds for both ends of every rim edge whose ends have equal new signs.
\item[(V2)] The ends of a nonrim edge are both in $X$ or both outside $X$.
\item[(V3)] If a rim edge has a positive end $x$ and a negative end $y$, then
$y\in X$ implies $x\in X$, and $x\notin X$ implies $y\notin X$.
\item[(V4)] The edges leaving $X$ form a matching with four edges.
\end{enumerate}
We apply these properties to the graph drawn for the layout, including the
vertices of $T$ with the signs of the filling and the edges at $T$. The
additional edges of (D3) are not used. We start with the vertices whose side
is given by (V1), and we derive further sides by (V2) and (V3) as long as
possible. An edge is forced to leave $X$ if its two ends have received
different sides. The filling is an orientable $2$-bisection if some vertex is
forced to both sides, or if more than four edges or two edges with a common
end are forced to leave $X$.
We say that a layout has a \emph{direct change} if for some $Q$ and some
suitable filling we have $\omega\le5$, or $\omega\le7$ and this test succeeds.
The layouts were examined by computer, with the following result.

\Needspace{4\baselineskip}
\begin{lemma}[Finite check]\label{sx:check}
Of the $64559$ possible layouts $61372$ have a direct change. The remaining
$3187$ layouts belong to $215$ geometries. One of them is of type K with the
links
\begin{equation}\label{sx:exception}
  \Lk B_{04},\ \Lk B_{15},\ \Lk B_{24},\ \Lk B_{35},\ \Lk E_{03},\ \Lk E_{12},
\end{equation}
where $\Lk B_{04}$ is of kind $\kd w$ with the nonrim edge at the pin $0$, the
link $\Lk E_{03}$ is of kind $\kd{hw}$ with the nonrim edge at the pin $3$,
and the other links are of kind $\kd r$. In each of the other $214$ geometries
the contact pattern is one of the seven patterns in \hyperlink{gp:tab:sx:table}{Table~4}, up to a
permutation of the rows and the reversal of all signs.
\end{lemma}

\begin{table}
\tabtarget{sx:table}%
\centering
\small
\begin{tabular}{clccccccc}
\toprule
 & links & \multicolumn{2}{c}{link types at the pins} &
 \multicolumn{4}{c}{geometries}\\
\cmidrule(lr){3-4}\cmidrule(lr){5-8}
 & & $1$; $3$; $5$ & $0$; $2$; $4$ & I & J & K & all\\
\midrule
1 & $\Lk A_{03}\Lk A_{12}\Lk A_{14}$, $\Lk O_3\Lk O_5\Lk O_5$, $\Lk X_0\Lk
X_2\Lk X_4$
 & $\Lk{AA};\Lk{AO};\Lk{OO}$ & $\Lk{AX};\Lk{AX};\Lk{AX}$ & 8 & 1 & 29 & 38\\
2 & $\Lk A_{05}\Lk A_{12}\Lk A_{34}$, $\Lk O_1\Lk O_3\Lk O_5$, $\Lk X_0\Lk
X_2\Lk X_4$
 & $\Lk{AO};\Lk{AO};\Lk{AO}$ & $\Lk{AX};\Lk{AX};\Lk{AX}$ & 5 & 1 & 11 & 17\\
3 & $\Lk A_{03}\Lk A_{12}$, $\Lk O_1\Lk O_3\Lk O_5\Lk O_5$,
 $\Lk X_0\Lk X_2\Lk X_4\Lk X_4$
 & $\Lk{AO};\Lk{AO};\Lk{OO}$ & $\Lk{AX};\Lk{AX};\Lk{XX}$ & 4 & 2 & 18 & 24\\
4 & $\Lk A_{05}\Lk A_{12}$, $\Lk O_1\Lk O_3\Lk O_3\Lk O_5$,
 $\Lk X_0\Lk X_2\Lk X_4\Lk X_4$
 & $\Lk{AO};\Lk{OO};\Lk{AO}$ & $\Lk{AX};\Lk{AX};\Lk{XX}$ & 8 & 3 & 35 & 46\\
5 & $\Lk A_{03}\Lk A_{12}\Lk B_{04}$, $\Lk O_1\Lk O_3\Lk O_5\Lk O_5$,
 $\Lk X_2\Lk X_4$
 & $\Lk{AO};\Lk{AO};\Lk{OO}$ & $\Lk{AB};\Lk{AX};\Lk{BX}$ & 8 & 3 & 19 & 30\\
6 & $\Lk A_{03}\Lk A_{14}\Lk B_{02}$, $\Lk O_1\Lk O_3\Lk O_5\Lk O_5$,
 $\Lk X_2\Lk X_4$
 & $\Lk{AO};\Lk{AO};\Lk{OO}$ & $\Lk{AB};\Lk{BX};\Lk{AX}$ & 8 & 3 & 20 & 31\\
7 & $\Lk A_{03}\Lk A_{14}\Lk B_{24}$, $\Lk O_1\Lk O_3\Lk O_5\Lk O_5$,
 $\Lk X_0\Lk X_2$
 & $\Lk{AO};\Lk{AO};\Lk{OO}$ & $\Lk{AX};\Lk{BX};\Lk{AB}$ & 7 & 3 & 18 & 28\\
\midrule
 & & & & 48 & 16 & 150 & 214\\
\bottomrule
\end{tabular}
\caption{The seven residual contact patterns, up to permutations of the rows
and the reversal of all signs, and the numbers of their
geometries.}\label{sx:table}
\end{table}
\ifnum\value{table}=4\relax\else
  \PackageError{graph-puzzles}{Check references to sx:table}{}\fi

The check is a finite enumeration with the definitions given above. The numbers
in \hyperlink{gp:tab:sx:table}{Table~4} use the same convention. If the two ways of assigning
different kinds to two links $\Lk X$ at one pin are counted once, then $202$
geometries remain.

\subhd{The exceptional geometry}
The geometry \eqref{sx:exception} is excluded by \Cref{pr:split}(i). Let $H$
be the hub in the exterior. Since $\Lk E_{03}$ is of kind $\kd{hw}$, the pin
$3$ is adjacent to $H$, and $H$ is adjacent to an end $w'$ of the exterior
wall. The singleton $w$ of $\Lk B_{04}$ is an end of the wall as well. It is
not in the string of $\Lk E_{03}$, so $w\ne w'$, and $ww'$ is the wall. The
arm of the row $\set{4,5}$ is the hub in $T$. Let $\alpha_1$ be the arm of the
row $\set{2,3}$. The two paths
\[
  \alpha_2\;b\;\alpha_1\;3\;H\qquad\text{and}\qquad
  \alpha_2\;4\;w\;w'\;H,
\]
where $\alpha_2$ is the arm $2$ and $b$ is the centre, have length four and
join the two hubs. Their first edges are different, which contradicts
\Cref{pr:split}(i).

We summarise the result.

\begin{theorem}\label{sx:seven}
Let $G$ satisfy the assumptions of \Cref{sec:first}, and let $(T,\tau)$ be the
star configuration of \Cref{sec:rules}, chosen with \eqref{ru:min}. Then $G$
has an orientable $2$-bisection, or $(T,\tau)$ has one of the $214$ geometries
of \Cref{sx:check}. In the second case the contact pattern is one of the seven
patterns in \hyperlink{gp:tab:sx:table}{Table~4}, up to a permutation of the rows and the reversal
of all signs. In particular the following hold for one sign $s$.
\begin{enumerate}
\item Every link is of type $\Lk A$, $\Lk B$, $\Lk O$ or $\Lk X$. Links $\Lk
O$ occur only at pins of sign $s$, and links $\Lk B$ and $\Lk X$ only at pins
of sign $-s$.
\item Every ordinary neighbour of a clear pin is isolated, and all its matched
neighbours are singletons.
\end{enumerate}
\end{theorem}

\begin{proof}
Suppose that $G$ has no orientable $2$-bisection. By
\Cref{sx:links,sx:chain,sx:adjacent,sx:change} the links form one of the $162$
contact patterns. By \Cref{sx:kinds} and the discussion of (G5) and (W1)--(W4)
the pattern, after the normalisation of signs and rows, is part of one of the
$1700$ geometries. The isolates and their neighbours give an assignment with
(I1)--(I4) and a layout with (L1)--(L3), and this layout is possible.
By \Cref{sx:direct} and the wall count it has no direct change. The assertion
now follows from \Cref{sx:check}, the exclusion of the exceptional geometry
and \eqref{sx:isolated}.
\end{proof}

\section{The second star}\label{sec:second}

The assumptions of \Cref{sec:first} remain in force. In this section and in
the next one we suppose that $G$ has no orientable $2$-bisection, and we
derive a contradiction. Let $(T,\tau)$ be the star configuration of
\Cref{sec:rules}, chosen with \eqref{ru:min}. By \Cref{sx:seven} it has one of
$214$ geometries, and its contact pattern is one of the seven patterns of
\hyperlink{gp:tab:sx:table}{Table~4}. We negate $\tau$ if necessary, so that links $\Lk O$ occur
only at positive pins and links $\Lk B$ and $\Lk X$ only at negative pins. If
$\tau$ is negated here, then all signs of the normal form of \Cref{sec:six}
are reversed: the pins with even numbers are positive, the hubs in the
exterior have the signs opposite to \eqref{sx:hubsigns}, and the exterior wall
is negative in type K. From now on we refer to the pins by their signs and
their links, and the pin numbers are not used. The
centre is denoted by $b$. We call the arms, the pins and the singletons of the
links $\Lk B$ and $\Lk X$ of this configuration \emph{old}.

We move the centre of the star to a negative pin. The new star has pins that
are ordinary vertices of the old exterior, and the local rules at such a pin
give information on its neighbours.

\subhd{The positive filling}
Let $\Sigma$ be the signing of $G$ that extends $\tau$, is positive on the old
arms and negative at $b$. The signs on the arms and the centre have sum
$2$. Since $\tau$ is balanced, we have
$\Sigma(V)=2$. Each arm agrees with its positive pin and with no other vertex,
so $\Sigma$ is legal. The matched vertices of $\Sigma$ are the matched
vertices of $\tau$, the arms and the positive pins. The centre and the
negative pins are incident with no agreement of $\Sigma$. All rims other than
$D$ alternate in $\Sigma$, since the vertices of $T$ that are not hubs are on
$D$. Hence all walls of $\Sigma$ are on $D$.

Let $w_+$ and $h_+$ be the numbers of positive walls and positive hubs
of~$\Sigma$.
The next lemma bounds the walls of $\Sigma$.

\begin{lemma}\label{sc:sigma}
The signing $\Sigma$ has at most two walls, and $w_++h_+\le3$. If $\Sigma$ has
fewer than two walls, then it has no walls, the type is J, and both hubs are
positive.
\end{lemma}

\begin{proof}
A wall of $\Sigma$ is an exterior wall of $\tau$, or it joins an arm to a
positive outside end. In type I there are no exterior walls. One pin of the
third arm is positive, and exactly one of the outside ends in the two other
rows is positive. So there are two walls, both positive, and one positive hub.
In type J the outside ends have the sign opposite to the sign $\omega$ of the
hub in the exterior, and the hub in $T$ is positive. If $\omega=-1$, there are
two positive walls and one positive hub. If $\omega=1$, there is no wall and
$h_+=2$. In type K exactly one outside end is positive. Together with the
exterior wall this gives two walls. The sign of the exterior wall is opposite
to the sign of the exterior hub, and the hub in $T$ is positive. So
$w_++h_+=3$.
\end{proof}

\Needspace{4\baselineskip}
We call a negative vertex \emph{full} if its three neighbours are positive and
matched in $\Sigma$. A full vertex is incident with no agreement of~$\Sigma$.
Full vertices have the following properties.

\begin{lemma}\label{sc:full}
\begin{enumerate}
\item No full vertex is a hub. The edge of a full vertex that is a nonrim edge
leads to a positive hub or to an end of a positive wall of $\Sigma$. A
positive hub that is matched in $\Sigma$ is joined to at most two full
vertices, and an end of a positive wall to at most one full vertex by a nonrim
edge. Hence there are at most $2w_++2h_+\le6$ full vertices.
\item The centre $b$ and the three negative pins are full.
\item If an ordinary vertex is adjacent to a pin with two links $\Lk O$, then
it is full.
\item The signing $\Sigma$ has exactly two walls.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $y$ be a neighbour of a full vertex $f$ along a nonrim edge, and let
$y$ be no hub. The edge $fy$ is alternating, so the agreement at $y$ is a rim
edge, and $y$ is an end of a positive wall. If $f$ were a hub, then all its
neighbours would be ends of positive walls, since the hubs are not adjacent.
There are at most two walls, so two neighbours of $f$ would be the ends of one
wall, and $G$ would contain a triangle. So $f$ is not a hub and has exactly
one nonrim edge. A matched hub is incident with two alternating edges, and an
end of a wall with one nonrim edge. A positive wall has two ends. This gives
the bound.

(ii) The neighbours of $b$ are the arms. The neighbours of a negative pin are
its arm and, by the choice of signs, positive pins and singletons of links
$\Lk B$ and $\Lk X$. These singletons are positive, and all these vertices are
matched in $\Sigma$.

(iii) By \Cref{sx:seven}(ii) such a vertex is isolated and all its matched
neighbours are singletons. So its neighbours are pins and matched vertices. It
is negative, and its neighbours are positive because its exterior edges are
alternating.

(iv) Suppose that this is false. By \Cref{sc:sigma} there is no wall, the type
is J, and both hubs are positive. Let $H$ be the hub in the exterior. By
\Cref{fs:typedef} the two outside ends are negative. They are the pins
$q_0,q_1$ of the two arms that are joined to $b$ by rim edges. Let $\alpha$ be
the third arm, which is a hub. By (i) and (ii) the nonrim edges at $b$, $q_0$,
$q_1$ and the third negative pin lead to positive hubs. The neighbours of
$\alpha$ are $b$ and its two pins. So $q_0$ and $q_1$ are adjacent to $H$. In
type J the hub $H$ is not a pin, so it is the singleton of a link $\Lk B$, and
its third edge is an agreement. By \hyperlink{gp:tab:sx:table}{Table~4} a pattern with a link $\Lk
B$ has a pin with two links $\Lk O$. Let $f$ be the ordinary vertex of one of
them. It is full by (iii), and its nonrim edge leads to $\alpha$ or $H$. All
neighbours of $\alpha$ and all alternating edges at $H$ are already known, and
$f$ does not occur there, a contradiction.
\end{proof}

\subhd{Construction}
Let $q$ be a negative pin whose links are of types $\Lk A$ and $\Lk X$, or
$\Lk A$ and $\Lk B$, or $\Lk B$ and $\Lk X$. By \Cref{sc:full} it is full and
is not a hub. The \emph{second star} with centre $q$ is the set $\Ts$ that
consists of $q$ and its three neighbours. We put
$\ts=\Sigma|_{V\setminus\Ts}$. The new arms are
\begin{itemize}
\item the old arm $\alpha$ of $q$,
\item for a link $\Lk A$ the positive pin $p$ joined to $q$,
\item for a link $\Lk B$ or $\Lk X$ its singleton $m$.
\end{itemize}
The new row of $\alpha$ consists of $b$ and the old sibling $\sib q$ of $q$ in
$(T,\tau)$. The new row of $p$ consists of the old arm of $p$ and the other
exterior neighbour of $p$. The latter is an old negative pin if $p$ has two
links $\Lk A$, and it is the ordinary vertex of a link $\Lk O$ otherwise. The
new row of $m$ consists of the mate $\rel m$ of $m$ and the second tip of $m$.
This tip is an old negative pin for a link $\Lk B$ and an ordinary vertex for
a link~$\Lk X$. We call $\rel m$ a \emph{released mate}. A new negative pin
that is ordinary with respect to $(T,\tau)$ is called a \emph{target}. By
\hyperlink{gp:tab:sx:table}{Table~4} every positive pin with links $\Lk A$ and $\Lk O$ is joined to
a pin $q$ of one of the first two kinds. So the ordinary vertex of its link
$\Lk O$ is a target of the second star with centre~$q$. The ordinary vertex of
a link $\Lk X$ at a pin with links $\Lk A,\Lk X$ or $\Lk B,\Lk X$ is a target
as well.

The following vertices of $V\setminus\Ts$ are called \emph{fixed}: the vertex
$b$, the old arms, the old pins, and the old singletons. The vertex $b$ and
the two old negative pins other than $q$ are called \emph{inner}. In this
section \emph{matched}, \emph{free}, \emph{ordinary}, \emph{pin},
\emph{sibling}, \emph{string} and so on refer to $(\Ts,\ts)$ if nothing else
is said.
The second star is described by the following theorem.

\begin{theorem}\label{sc:star}
The pair $(\Ts,\ts)$ is a star configuration, all its pins are free, and it
has at most two exterior walls. Let $c$ be the new arm that is joined to $q$
by a nonrim edge, and let $a_1,a_2$ be the two other new arms. Then $a_1,a_2$
are not hubs, and one of the following holds.
\begin{enumerate}
\item The configuration is standard and of type I, J or K.
\item \emph{Type L.} No arm is a hub, and there is exactly one exterior wall.
The outside ends are both pins of $c$ and the negative pins of $a_1$ and
$a_2$. The edge from $c$ to its positive pin is a wall of~$\Sigma$.
\item \emph{Type M.} The arm $c$ is a hub, and there are exactly two exterior
walls. The outside ends are the negative pins of $a_1$ and $a_2$. The hub in
the exterior is not a pin.
\end{enumerate}
\end{theorem}

\begin{proof}
The three neighbours of $q$ are positive and matched in $\Sigma$. So the sum
of $\Sigma$ on $\Ts$ is $2=\Sigma(V)$, and $\ts$ is balanced. It is legal,
since $\Sigma$ is legal. A new arm is incident with one agreement of $\Sigma$.
Its second neighbour outside $\Ts$ is therefore negative, and the two pins of
every row have opposite signs. The positive pin of a row is the mate of its
arm, so it is free in $\ts$. The negative pins are $b$, old negative pins and
vertices that are ordinary with respect to $(T,\tau)$. None of them is
incident with an agreement of $\Sigma$. So all pins are free. The exterior
walls of $\ts$ are walls of $\Sigma$, and there are at most two of them.

Suppose that $c$ is not a hub. The edge $cq$ is an alternating nonrim edge, so
the agreement at $c$ is a rim edge. It joins $c$ to its positive pin and is a
wall of $\Sigma$, and the other edge at $c$ is a rim edge too. So both pins of
$c$ are outside ends, and there is at most one exterior wall. The vertices
$a_1$ and $a_2$ are joined to $q$ by rim edges, so they are not hubs, and
exactly one pin of each is an outside end. This is the positive pin if the
agreement at the arm is a wall, and the negative pin otherwise. By
\Cref{sc:full}(iv) there are exactly two walls. Suppose that there is no
exterior wall. Then exactly one of $a_1,a_2$, say $a_1$, is an end of a wall.
So $a_1$ is on $D$, hence also $q$ and $a_2$, and $c$ is on $D$ as well. The
outside ends in the rows of $a_1$ and $a_2$ have opposite signs, and so do the
pins of $c$. We apply \Cref{cw:average} to $\Sigma$ and the set
$V\setminus\Ts$, on which the sum is zero. The outside ends contribute zero,
so the two hubs have opposite signs. The set $\Ts\cap D$ consists of the path
$a_1\,q\,a_2$ and the vertex $c$. So $D-\Ts$ consists of two paths, each of
which joins the outside end of $a_1$ or $a_2$ to a pin of $c$, and they
alternate. This is type I. If there is an exterior wall, then neither $a_1$
nor $a_2$ is an end of a wall, and we have type L.

Suppose that $c$ is a hub. The pins of $c$ are not outside ends. The other hub
is in the exterior. It is not a pin, because then the distance between the
hubs would be at most three, contrary to \Cref{pr:split}(i). If there are two
exterior walls, then $a_1$ and $a_2$ are not ends of walls, their negative
pins are outside ends, and we have type M. Otherwise at least one of $a_1,a_2$
is an end of a wall, and $a_1,q,a_2$ are on $D$. Then $D-\Ts$ is a path that
joins the two outside ends. If there is no exterior wall, both outside ends
are positive and the exterior hub is negative by \Cref{cw:average}. This is
type J. If there is one exterior wall, the outside ends have opposite signs,
and by \Cref{cw:average} the wall and the exterior hub have opposite signs.
This is type K. In these cases and in type I the inequality
\eqref{ds:standard} holds.
\end{proof}

Types L and M are not standard, since the left-hand side of
\eqref{ds:standard} is six. The seven patterns with their $214$ geometries
give $572$ choices of a geometry and a pin $q$. In $244$ of them the second
star is standard, and in $328$ of them it is of type L ($268$) or M ($60$).
These numbers come from a computer enumeration. The proof refers to the
$328$ choices with a second star of type L or M only in \Cref{sc:check}.

\subhd{Fixed vertices} We first describe the fixed vertices and their neighbours.

\begin{lemma}\label{sc:fixed}
\begin{enumerate}
\item All neighbours of an inner vertex are fixed or in $\Ts$, and those that
are fixed are positive. Every inner vertex is free.
\item Every fixed vertex that is not inner is positive, and it is a pin or a
matched vertex. If it is matched, then it is a singleton. Its tips are inner
or not fixed.
\item If a matched fixed vertex is not adjacent to an inner vertex, then it is
an old positive pin with two links $\Lk O$. If it is an old arm, then both its
tips are inner.
\item Every vertex that is not fixed and is ordinary or matched with respect
to $(\Ts,\ts)$ is ordinary or matched, respectively, with respect to
$(T,\tau)$. The mates of matched vertices are the same.
\item Every pin with a neighbour that is neither fixed nor in $\Ts$ is a
target, a released mate, or $\sib q$. The pin $\sib q$ and all fixed released
mates are passive. A target is not adjacent to an inner vertex, and a released
mate that is not fixed is not adjacent to an inner vertex.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The neighbours of $b$ are the old arms. The neighbours of an old negative
pin are its arm, old positive pins and old singletons. Inner vertices are
incident with no agreement of $\Sigma$.

(ii) The fixed vertices that are not inner are the old arms, the old positive
pins and the old singletons that are not in $\Ts$. They are positive and
matched in $\Sigma$. If the mate of such a vertex is in $\Ts$, the vertex is a
pin, and otherwise it is matched in $\ts$. The two other neighbours are
negative. For an old arm they are $b$ and its negative pin. For an old
positive pin they are the other vertices of its links $\Lk A$ and $\Lk O$. For
an old singleton they are its tips with respect to $(T,\tau)$. In all cases
they are incident with no agreement of $\Sigma$. So they are free, and the
vertex is a singleton if it is matched.

(iii) The singletons of links $\Lk B$ and $\Lk X$ are adjacent to an old
negative pin. It is inner, because the singletons adjacent to $q$ are in
$\Ts$. The other statements follow from the description in the proof of (ii),
since a matched old positive pin is not adjacent to $q$ and an old arm
different from $\alpha$ is adjacent to $b$ and to an old negative pin
different from $q$.

(iv) A vertex that is not fixed and not in $\Ts$ is not in $T$ and is not an
old pin. If it is incident with an agreement of $\ts$, then this is an
agreement of $\Sigma$ outside $T$, hence an agreement of $\tau$. If it is
ordinary with respect to $(\Ts,\ts)$, then it is free and is not a released
mate, so it is incident with no agreement of $\Sigma$.

(v) By (i) an inner vertex has only fixed neighbours outside $\Ts$. The pins
that are not inner are the targets and the positive pins. A positive pin is
$\sib q$, an old arm or a released mate, and by the proof of (ii) the
neighbours of an old arm outside $\Ts$ are inner. The exterior neighbours of
$\sib q$ and of a fixed released mate are free, again by the proof of (ii).
The last statement follows from (i), since these pins are not fixed.
\end{proof}

By (i) and (ii) every string of length at least two consists of vertices that
are not fixed, and its tips are not inner. A fixed ordinary vertex is inner by
(ii), and by (i) and (ii) it has no ordinary neighbour. So a component of the
ordinary subgraph with at least two vertices contains no fixed vertex. We call
the targets, the released mates and $\sib q$ the \emph{usable} pins.

\subhd{Short changes} The next lemma lists four situations in which a balanced legal filling is
orientable.

\begin{lemma}\label{sc:walls}
Let $S$ be a set of exterior vertices, and let $\rho$ be a balanced legal
filling of $\flip{(\ts)}S$. In each of the following cases $\rho$ is an
orientable $2$-bisection.
\begin{enumerate}
\item All arms are positive in $\rho$, no negative pin is in $S$, and at most
three alternating exterior rim edges are in $\cut S$.
\item There is exactly one pin $x$ in $S$, $\rho$ is the one-pin filling at
$x$, and at most two alternating exterior rim edges are in $\cut S$.
\item All arms are negative in $\rho$. The set $S$ consists of one or two
initial segments of strings, each of length at least two, and possibly of one
negative pin. It contains no fixed vertex and no two mates, and at most two
alternating exterior rim edges are in~$\cut S$.
\item All arms are negative in $\rho$, and $S=\set{h,m_1,m_2}$, where $h$ is a
positive ordinary vertex and $m_1,m_2$ are two neighbours of $h$ that are
singletons.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) An arm agrees in $\rho$ with at most one pin and not with the centre. If
it agrees with a pin, then this is a positive pin outside $S$, and the arm
agrees with this pin in $\Sigma$. So every wall of $\rho$ with an end in $\Ts$
is a wall of $\Sigma$. An exterior wall of $\rho$ is a wall of $\Sigma$ or one
of the at most three rim edges in $\cut S$. So $\rho$ has at most five walls
and is orientable by \Cref{cw:walls}.

If $(\Ts,\ts)$ is standard, then (ii) and (iii) follow from \Cref{ds:short}.
In case (iv) no pin is flipped, the filling is the first filling, and three
alternating edges leave $S$. The proof of \Cref{ru:three} uses only that the
type is I, J or K, so it applies here. From now on let the type be L or M.

(ii) Put $s=\ts(x)$. The arm $r$ of $x$ and the centre have sign $s$ and
agree, and the other arms have sign $-s$. In type L there are at most $1+2$
exterior walls and three arms, in type M at most $2+2$ exterior walls and two
arms that are not hubs. By \Cref{cw:walls} we may assume that there are
exactly six walls. Then every arm that is not a hub is an end of a wall. The
edge $cq$ is a nonrim edge. If $r=c$ in type L, then the only agreement at $c$
is $cq$, and $c$ is not an end of a wall, a contradiction. If $r=a_i$, then
$a_iq$ is a wall. The vertex $c$ has sign $-s$. In type L it is an end of a
wall, and in type M it is a hub. So $qc$ is a nonrim edge between two vertices
of opposite signs as in \Cref{cw:forced}, and $\rho$ is orientable. Finally
let $r=c$ in type M, and suppose that $\rho$ is not orientable. We use
\Cref{cw:eight}. The complement of a violating set is violating, so there is a
violating set $X$ with $\varepsilon=s$. It contains the hub $c$, hence also
$q$, since $cq$ is a nonrim edge. The arms $a_1,a_2$ have sign $-s$ and are
ends of walls, so they are not in $X$. The two edges $qa_1,qa_2$ of $\cut X$
have a common end, contrary to \Cref{cw:eight}(i).

(iii), (iv) The centre is positive and agrees with no arm. The walls with an
end in $\Ts$ join arms to outside ends that are negative in $\rho$. In type L
these are at most three edges, one for each arm, and there is one exterior
wall in $\ts$. In type M there are at most two such edges and two exterior
walls. So $\rho$ has at most $4+2$ walls in case (iii) and at most $4+3$ walls
in case (iv). The number of walls is even by \Cref{cw:walls}. So we may assume
that it is six and that $\rho$ is not orientable. In case (iv) the set $S$
contains no fixed vertex either. Indeed $m_1,m_2$ are negative and matched and
$h$ is positive, ordinary and adjacent to them, while by \Cref{sc:fixed} the
negative fixed vertices are free and the positive ones are pins or matched. We
use these assumptions as follows.

\emph{No positive matched vertex in $S$ is a hub or an end of an exterior
wall.} In case (iv) the vertices $m_1,m_2$ are negative. In case (iii) the
mate of a matched vertex in $S$ is not in $S$. If an end of an exterior wall
of $\ts$ is in $S$, then this wall is not a wall of $\rho$, and there are at
most five walls. Let a matched hub be in $S$. It has a neighbour in $S$ in its
string. This neighbour is matched, it is not a hub, and it is joined to the
hub by an alternating nonrim edge. So its agreement is a rim edge. It is an
end of an exterior wall in $S$, and we are in the preceding case.

\emph{In case} (iii) \emph{no outside end is in $S$.} If a negative pin that
is an outside end is in $S$, then both pins of its row are positive in $\rho$,
and its arm is an end of no wall. So there are at most five walls.

\emph{In case} (iv) \emph{the vertex $h$ is not a hub.} Otherwise the edges
$hm_1,hm_2$ are nonrim edges, and $m_1,m_2$ are ends of negative walls of
$\Sigma$. All walls of $\Sigma$ that join an arm to an outside end are
positive, so a negative wall of $\Sigma$ is the exterior wall of $\tau$, and
there is at most one. So $m_1,m_2$ are its two ends and form a triangle with
$h$, a contradiction.

Hence all positive hubs in the exterior of $\ts$ and all ends of positive
exterior walls of $\ts$ are outside $S$. They have the same sign in $\rho$,
and the walls are walls of $\rho$. By \Cref{cw:eight} there is a violating set
$X$ with $\varepsilon=-1$. It has the following properties.
\begin{enumerate}
\item[(X1)] No positive exterior hub and no end of a positive exterior wall of
$\ts$ is in $X$.
\item[(X2)] The two ends of every nonrim edge are on the same side of the cut.
\item[(X3)] No edge of $\cut X$ is incident with a vertex of $X$ that is
positive in $\rho$.
\item[(X4)] A negative arm that is a hub, and both ends of a wall between an
arm and an outside end, are in $X$.
\end{enumerate}
Here (X2) and (X3) follow from \Cref{cw:eight}(ii), and (X1) and (X4) from
\Cref{cw:eight}(iii). In types L and M every negative outside end of $\ts$ is
joined to its arm by a wall of $\rho$, because the arm is negative and the
outside end is not in $S$.

Let $\alpha_2$ be the old arm that is joined to $b$ by a nonrim edge. Recall
that $\alpha$ is the old arm of $q$ and is a new arm, with negative pin $b$.
We first assume that the edge $\alpha b$ is a rim edge. Then
$\alpha\ne\alpha_2$. The vertex $\alpha$ is not a hub, so in types L and M its
negative pin $b$ is an outside end, and $\alpha b$ is a wall of $\rho$. By
(X4) we have $b\in X$, and by (X2) $\alpha_2\in X$. The vertex $\alpha_2$ is
in the exterior, since the only old arm in $\Ts$ is $\alpha$. It is positive,
and as a fixed vertex it is not in $S$. If $(T,\tau)$ is of type J or K, then
$\alpha_2$ is a hub, which contradicts (X1). So let $(T,\tau)$ be of type I.
Both pins of $\alpha_2$ are outside ends with respect to $(T,\tau)$. Let $p_2$
be the positive and $q_2$ the negative one. The edge $\alpha_2p_2$ is a
positive wall of $\Sigma$. If $p_2\notin\Ts$, then it is a wall of $\ts$,
which contradicts (X1). So $p_2$ is a new arm. It is joined to its positive
pin $\alpha_2$ by a rim edge. The hubs are in the exterior with respect to
$(T,\tau)$ and $p_2$ is not a hub. In types L and M the positive pins of
$a_1,a_2$ are not outside ends, so $p_2=c$, and the type is L. The edge
$\alpha_2q_2$ is a rim edge and is not in $\cut X$ by (X3). So $q_2\in X$. We
have $q_2\ne q$, since the old arm of $q$ is $\alpha$. So $q_2$ is a fixed
vertex, and it is full. By \Cref{sc:full}(i) its nonrim edge leads to a
positive hub or to an end of a positive wall of $\Sigma$. Call this neighbour
$y$. By (X2) we have $y\in X$. In type L all hubs are in the exterior, so by
(X1) $y$ is not a hub. It is an end of a positive wall. This is not
$\alpha_2p_2$, since $\alpha_2q_2$ is a rim edge and $\alpha_2,p_2,q_2$ do not
form a triangle. The other wall of $\Sigma$ is the exterior wall of $\ts$.
This contradicts (X1).

Now let $\alpha b$ be a nonrim edge, so that $\alpha=\alpha_2$. If $\alpha$ is
not a hub, then $(T,\tau)$ is of type I, and both pins $q,\sib q$ of $\alpha$
are outside ends with respect to $(T,\tau)$. The edges $\alpha q$ and
$\alpha\sib q$ are rim edges. So $\alpha$ is one of $a_1,a_2$, and its
positive pin $\sib q$ is an outside end with respect to $(\Ts,\ts)$. This does
not occur in types L and M. So $\alpha$ is a hub, $\alpha=c$, and the type is
M. By (X4) and (X2) we have $c\in X$ and $\sib q\in X$. The vertex $\sib q$ is
positive and fixed, so by (X3) its two exterior neighbours are in $X$. Let
$y'$ be one of them. We choose it as an old negative pin if $\sib q$ has a
link $\Lk A$. Otherwise $\sib q$ has two links $\Lk O$. In both cases $y'$ is
full, by \Cref{sc:full}(ii),(iii). It is negative and free, so it is not in
$S$ in case (iv), and in case (iii) it could only be a pin in $S$. A pin in
$S$ is not an outside end, so it would be the negative pin of $c=\alpha$,
which is $b$, but $b$ is fixed. The nonrim edge of $y'$ leads to a vertex
$y\in X$ that is a positive hub or an end of a positive wall of $\Sigma$. In
type M both walls of $\Sigma$ are exterior walls of $\ts$. The hub $c$ is not
adjacent to $y'$, since its neighbours are $q,\sib q,b$. So $y$ is an exterior
hub or an end of an exterior wall, both of positive sign. This contradicts
(X1).
\end{proof}

\subhd{Changes in the second star}
We use the $(p,t)$-fillings defined before \eqref{o1:sum}. For a standard
second star the theorems of \Cref{sec:orient1} apply, since they are stated
for all star configurations of type I, J or K with free pins. For types L and
M we have to restrict the changes. The edges between fixed vertices are taken
into account individually, and the alternating ones have an inner end. So most
changes will avoid the inner vertices.
The paths that we allow are defined as follows.

\Needspace{7\baselineskip}
\begin{definition}\label{sc:tame}
An alternating exterior path is \emph{tame} if it starts at a usable pin and
one of the following holds.
\begin{enumerate}
\item It contains no inner vertex.
\item It has the form $p,\dots,x,g$ or $p,\dots,x,g,\beta$, where $p$ is a
usable pin, $g$ is an inner vertex that is ordinary and adjacent to $p$,
$\beta$ is the old arm of $g$, $x$ is the third neighbour of $g$, and $g$ is
the only inner vertex of the path.
\item It has the form $p',\dots,p,g,\beta$, where $p'$ and $p$ are different
usable pins, $g$ is an inner vertex that is ordinary, $\beta$ is its old arm, and $g$
is the only inner vertex of the path.
\end{enumerate}
\end{definition}

The fillings that we use at the second star are covered by the following
theorem.

\begin{theorem}\label{sc:orient}
In each of the following cases the stated filling of $\flip{(\ts)}S$ is
balanced and orientable. If it is legal, then it is an orientable
$2$-bisection.
\begin{enumerate}
\item The set $S$ is the vertex set of a tame path from $p$ to $\ell$, and the
filling is the $(p,\ts(\ell))$-filling.
\item We have $S=V(W)\cup V(P)$, where $W$ is an alternating circuit of the
exterior and $P$ is empty or an alternating exterior path from a pin $p$ to a
vertex $\ell$ that is disjoint from $W$. The pin $p$ is usable, and $W$ and
$P$ contain no inner vertex. The filling is the $(p,-\ts(p))$-filling if $P$
is empty, and the $(p,\ts(\ell))$-filling otherwise.
\item The set $S$ is the set flipped in \Cref{ds:circuit} after a continuation
that adds the vertices $y_1,\dots,y_t$ with $t\ge1$. The start $p$ is usable,
$S$ contains no inner vertex, the matched vertices of $W$ are not fixed, no
two vertices of $W$ are mates, and $r$ is not adjacent to $h$. The filling is
the $(p,\ts(y_t))$-filling.
\item The set $S$ is the vertex set of a branch tree containing no inner
vertex and having stem $p=v_0,\dots,v_k,h$, and the filling is the
$(p,-\ts(h))$-filling. If $k=0$, then $p$ is any usable pin. If $k\ge1$, then
$p$ is a target, and the approach is admissible and has the following
property.
\begin{equation}\label{sc:leave}
\begin{minipage}{.8\linewidth}
Among the edges $v_0v_1,\dots,v_{k-1}v_k$ there is no nonrim edge, or there is
exactly one, or there are exactly two and they are the consecutive edges at a hub.
If $v_iv_{i+1}$ is the first nonrim edge, then $i$ is even.
\end{minipage}
\end{equation}
\end{enumerate}
\end{theorem}

If the second star is standard, then all statements follow from
\Cref{o1:path,o1:circuit,o1:branch}, where for $k=0$ the approach is a rim
approach. The rest of the subsection contains the proof for types L and~M. The
fillings are balanced by the calculations in \Cref{sec:orient1}, which do not
depend on the type.

\subhd{Recorded data}
Let $X\subseteq V$ be a set that does not contain the centre $q$, let
$\varepsilon\in\set{1,-1}$, and put $Y=X\setminus\Ts$. Positive and negative
refer to direction $\varepsilon$ if this is said. Let $R$ be the set of the
following vertices: the six pins, the fixed vertices, the hubs in the exterior
and the ends of the exterior walls. We call the exterior walls and the
edges between fixed vertices specified by the geometry the \emph{recorded
edges}. In particular a nonrim agreement between old singletons is not
recorded. Such an edge saves one whenever it crosses the cut.
By \Cref{sc:fixed}(i),(ii)
every recorded edge that is alternating is incident with an inner vertex.
\emph{Special} vertices are the hubs in the exterior and the ends of the
exterior walls. We define the following numbers.
\begin{itemize}
\item Let $\pi\in\set{0,1}$ be the parity of the sum of $\miss(v)$ over the
vertices $v\in Y$ that are not hubs plus the number $\nu$ of recorded base
edges in $\cut X$. By \Cref{fl:base} the number of base edges in $\cut X$ that
are not recorded is congruent to $\pi$ modulo~$2$.
\item For a usable pin $p$ and $t\in\set{1,-1}$ let $\cbd$ be the number
defined in \eqref{o1:cbd}, with $\ts$ in place of $\tau$, and let
\begin{equation}\label{sc:value}
  \rec=\corb(Y)-\sum_e\sav_0(e)-\sum_{\beta}\row_\beta+\cbd .
\end{equation}
Here $e$ runs over the recorded edges in $\cut X$, $\sav_0$ is the saving
\eqref{fl:sav} for $\varphi=0$, and $\beta$ runs over the arms. The arm of $p$
has the new sign $\ts(p)$, and the two other arms have the new sign~$t$.
\end{itemize}
These numbers are determined by the second star, the start $p$, the signs
$t,\varepsilon$ and the intersection of $X$ with $R$ and with the set of arms.
We call such a choice of data a \emph{row}.

Consider a change as in \Cref{sc:orient} that selects no recorded edge, with a
selection for which $\cors(Y)\le\cbd$. Let $\Sigma'$ be the total saving of
the exterior edges in $\cut X$ that are not recorded. By \eqref{fl:id} we have
\begin{equation}\label{sc:difference}
  \varepsilon\sigma'(X)-d(X)\le\rec-\Sigma' .
\end{equation}
The next lemma bounds $\Sigma'$ from below in two situations.

\begin{lemma}\label{sc:lower}
Let $\varphi$ take only the values $0$ and $1$ and vanish on the recorded
edges. Suppose that no outside end is in $X$ and that no exterior wall is in
$\cut X$.
\begin{enumerate}
\item Suppose that both ends of some exterior wall are in $X$, and that
$b\notin X$ or $\alpha$ is not a hub. Then $\Sigma'\ge\frac12(2-\nu)$.
\item Suppose that an exterior hub $H$ that is positive in direction
$\varepsilon$ is in $X$, that no pin in $X$ is positive in direction
$\varepsilon$, that $b\notin X$, and that no recorded edge is in $\cut X$.
Then $\Sigma'\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the following observation. Let $v\in X$ be an exterior vertex on $D$,
and suppose that some exterior vertex of $D$ is not in $X$, or that $D$ meets
$\Ts$. We follow $D$ from $v$ in both directions until we leave $X$ for the
first time. Before we reach a vertex of $\Ts$ we pass an outside end, which is
not in $X$. So in each direction we leave $X$ along an exterior rim edge. It
is not a wall, so it is a base edge. The two base edges are different.

(i) The vertex $b$ is on $D$. If $b\in X$, then $\alpha$ is not a hub, so it
is an old arm on $D$ and in $\Ts$. We apply the observation to an end of the
wall. At least two base edges are in $\cut X$, and at most $\nu$ of them are
recorded. The others save at least $\frac12$ each by \Cref{fl:savings}.

(ii) The hub $H$ is not a pin, since it would be a pin in $X$ that is positive
in direction $\varepsilon$. So its three contacts are in the exterior. Let $x$
be its contact on $D$. If $x\notin X$, then the edge $Hx$ is in $\cut X$. It
is not recorded. It is an agreement or its positive end is in $X$, and it is
not a base edge. So it saves at least $1$. If $x\in X$, we apply the
observation to $x$ and $b\notin X$ and obtain two base edges in $\cut X$ that
are not recorded.
\end{proof}

Let $\mu$ be the least non-negative integer with $\mu\equiv\pi\pmod2$ that
satisfies the following conditions. Suppose that no outside end is in $X$ and
that no exterior wall is in $\cut X$. Then $\mu\ge2-\nu$ if the hypotheses of
\Cref{sc:lower}(i) hold, and $\mu\ge2$ if those of \Cref{sc:lower}(ii) hold. If $\varphi$ takes only the values $0$
and $1$ and vanishes on the recorded edges, then
\begin{equation}\label{sc:mu}
  \Sigma'\ge\tfrac12\mu .
\end{equation}
Indeed each base edge in $\cut X$ that is not recorded saves $\frac12$ or
$\frac32$, and the number of these edges has the parity of $\pi$. The other
savings are non-negative integers. So $2\Sigma'$ is a non-negative integer
congruent to $\pi$, and \eqref{sc:mu} follows from \Cref{sc:lower}.

We call a row \emph{exceptional} if there are a hub $H$ in the exterior and an
end $w$ of an exterior wall with the following properties. Both are neither
fixed nor pins, $\ts(H)=-\ts(w)$, exactly one of them is in $X$, and this one
is negative in direction~$\varepsilon$.
The following bounds hold for all rows; they are verified by computer.

\begin{lemma}[Finite check]\label{sc:check}
Let the second star be of type L or M. The following hold for all rows.
\begin{enumerate}
\item We have $\rec\le2+\frac12\pi$. Suppose that equality holds. Then
$\pi=0$, no outside end is in $X$, no exterior wall is in $\cut X$, $\nu=0$
and $b\notin X$. Moreover both ends of some exterior wall are in $X$, or the
following holds. The set $X$ contains no end of an exterior wall, it contains
an exterior hub that is not fixed and is positive in direction $\varepsilon$,
no pin in $X$ is positive in direction $\varepsilon$, and no recorded edge is
in $\cut X$.
\item If the row is exceptional, then $\rec\le\frac12\pi$.
\item Let $g$ be an inner vertex that is ordinary and adjacent to a usable
pin. For a path in \textup{(ii)} or \textup{(iii)} of \Cref{sc:tame} with last
vertex $\ell$ let $\rec'$ be the number obtained from \eqref{sc:value} as
follows. The start is the first vertex of the path, and $t=\ts(\ell)$. The
number $\cbd$ is replaced by the correction \eqref{fl:pathcor} of the path,
and $\sav_0$ by the saving that takes the selected recorded edges into
account. Then $\rec'\le1+\frac12\pi$.
\end{enumerate}
Put $\spare=2(\rec-1)$ and consider the rows with $\spare\ge\mu$. For each of
them the following hold.
\begin{enumerate}[resume]
\item We have $\spare\le2$. No special vertex in $X$ is negative in direction
$\varepsilon$. If $\varepsilon t=1$, then every special vertex that is
positive in direction $\varepsilon$ is in~$X$.
\end{enumerate}
Suppose in addition that some positive integer at most $\spare$ is congruent
to $\pi$ modulo~$2$, and let $m$ be the largest one. Let $c$ be the number of
recorded edges in $\cut X$ and of edges in $\cut X$ that are incident with a
vertex of $\Ts$.
\begin{enumerate}[resume]
\item No exterior wall is in $\cut X$. If the edges counted by $c$ form a
matching, then $c+m\le3$.
\item If moreover $c+m=3$ and $p$ is a target, then $\varepsilon t=-1$,
$\varepsilon\ts(p)=-1$, and every exterior hub that is positive in direction
$\varepsilon$ is in $X$. If in addition $p\in X$, then $m=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
The assertions are tested by a computer for each of the $328$ choices of a
geometry of \Cref{sx:check} and a pin $q$ for which the second star is of type
L or M. A geometry determines the signs of $\Sigma$ on the old star and at the
links, the recorded edges between fixed vertices, and for each of these
edges whether it is a rim edge. In type K the ends of the exterior wall of $\tau$ that are
not determined by the geometry are represented by additional vertices, and the
same is done for exterior hubs. No edge between such a vertex and another
vertex is used, except for the walls. If such a vertex coincides with another
vertex of $R$, then the rows of the actual configuration are among the rows in
which the two vertices are on the same side. If an old singleton is a new
arm, its released mate is the other end of its wall or, for a nonrim
agreement, is represented by an additional vertex. With these separate
representatives the set $R$ has between
$11$ and $16$ vertices. For each star all usable pins $p$ are taken as starts,
$1214$ in total. All subsets of $R$ and of the set of arms and all signs
$t,\varepsilon$ are considered. There are $1790$ choices of a star, $p$, $t$,
$\varepsilon$ and $X\cap R$ with equality in (i) for suitable arms, and in
$214$ of them both ends of an exterior wall are in $X$.

For (iii) there are $256$ choices of a star and an edge $pg$ specified by
the geometry from a usable pin to an ordinary inner vertex. There are also
$407$ choices in which a released mate $p$ on a nonrim agreement may
coincide with an old singleton $y$ in the exterior. We pair every such
representative $p$ with every edge $yg$ for which $g$ is ordinary and inner
and $y$ is an old singleton that is neither a designated pin nor a known
end of the old exterior wall. We require $p\in X$ if and only if $y\in X$
in this test. In \Cref{sc:tame}(ii) we take $x$ to be the neighbour of
$g$ other than $y$ and $\beta$. In \Cref{sc:tame}(iii) we use $yg$ as
the selected edge $pg$. These $663$ choices cover every actual incidence.
Indeed, by \Cref{sc:fixed}(i),(v) any released mate adjacent to $g$ is
fixed, and a released mate on a rim edge is already identified by its wall.
On a nonrim agreement a fixed released mate must be an old singleton,
since each old arm is paired with its old positive pin in $\Sigma$.

There are $13449$ rows with $\spare\ge\mu$. For $5896$ of them the
number $m$ exists, and for $5218$ of these the edges counted by $c$ form a
matching. Among these there are $973$ rows with $c+m=3$, and $96$ of them have
a target as the start. All numbers in these tests are integers after
multiplication by two.
\end{proof}

\subhd{Paths and circuits without continuation}
\begin{proof}[Proof of \Cref{sc:orient}, cases \textup{(i)} and \textup{(ii)}, for types L and M]
We select the edges of the path in (i), and the edges of $W$ and $P$ in (ii).
As in the proofs of \Cref{o1:path} and \Cref{o1:circuit}(i),(ii) we get
$\cors(Y)\le\cbd$. Suppose first that $S$ contains no inner vertex. Then no
recorded edge is selected, and \eqref{sc:difference} holds. If
$\rec<2+\frac12\pi$, then $\Sigma'\ge\frac12\pi$ gives a difference smaller
than~$2$. If equality holds in \Cref{sc:check}(i), then $\pi=0$, and
\Cref{sc:lower} gives $\Sigma'\ge1$. In both cases
$\varepsilon\sigma'(X)-d(X)<2$ for all $X$ and $\varepsilon$, and the filling
is orientable.

Let $S$ belong to a tame path with an inner vertex $g$. In case (ii) of
\Cref{sc:tame} the selected recorded edges are $xg$ and possibly $g\beta$. The
edge $pg$ is not selected. In case (iii) they are $pg$ and $g\beta$. All other
selected edges have no inner end. So $\varepsilon\sigma'(X)-d(X)\le
\rec'-\Sigma'\le1$ by \Cref{sc:check}(iii).
\end{proof}

\subhd{Circuits with a continuation} We first describe the circuit $W$ of \Cref{sc:orient}(iii).

\begin{lemma}\label{sc:closing}
Let the second star be of type L or M, and let $W$, $h$ and $r$ be as in
\Cref{sc:orient}(iii). At most one exterior wall has an end that is not fixed.
If there is such a wall, then at most one matched hub is not fixed. The
circuit $W$ is an exterior rim different from $D$, or it contains exactly one
end $w$ of an exterior wall and has the structure described in
\Cref{o1:closing}(ii).
\end{lemma}

\begin{proof}
A wall of $\Sigma$ that is not the exterior wall of $\tau$ joins an old arm to
an old pin. So at most one exterior wall of $\ts$ has an end that is not
fixed. If there is one, then $(T,\tau)$ is of type K, one hub is an old arm,
and if it is in the exterior, then it is fixed.

The matched vertices of $W$ are not fixed. If such a vertex is not a hub and
is incident with an alternating nonrim edge, then it is an end of an exterior
wall, and by the first statement and the absence of mates there is at most one
such vertex $w$ on $W$. It is incident with only one nonrim edge. Suppose that
$h$ or $r$ is a hub. Its two neighbours on $W$ are not in $\set{h,r}$ and are
not hubs, so both of them are ends of exterior walls, a contradiction. Let a
matched hub $H$ be on $W$. Its two neighbours on $W$ are not both in
$\set{h,r}$, because $\ts(h)=-\ts(r)$. So one of them is $w$ and the other one
is in $\set{h,r}$. There is only one such hub on $W$, since the edge $wH$ is
the only nonrim edge at~$w$. A nonrim edge of $W$ without a hub joins $w$ to
$h$ or $r$. So either all edges of $W$ are rim edges, or $W$ has exactly one
nonrim edge $wz$, or exactly the two nonrim edges $wH,Hz$, with
$z\in\set{h,r}$. In the first case $W$ is a rim without a wall. If it were
$D$, then $D$ would contain no exterior wall, but types L and M have one, and
it is on $D$. In the other cases the rest of $W$ is a path of base edges
between $w$ and $z$, as in \Cref{o1:closing}(ii).
\end{proof}

\begin{proof}[Proof of \Cref{sc:orient}\textup{(iii)} for types L and M]
We use the selection of \Cref{fl:circuit}(ii). As in \Cref{sec:orient1} we
have $\cors(Y)\le\cbd$. No recorded edge is selected, so \eqref{sc:difference}
holds. Suppose first that $W$ is a rim different from $D$. All edges of $W$
are base edges and have non-negative savings, and all other savings are as in
\Cref{fl:savings}. If $\pi=1$, then an odd number of base edges in $\cut X$ is
not recorded. An even number of them is on $W$, so one of them is not on $W$
and saves at least $\frac12$. Thus $\Sigma'\ge\frac12\pi$. In the proof of
\Cref{sc:lower} only edges of $D$ and edges at a hub are used, and they are
not on $W$. So $\Sigma'\ge1$ if equality holds in \Cref{sc:check}(i), and we
conclude as for paths.

Let $W$ have the structure of \Cref{o1:closing}(ii), with the path $I$ from
$z$ to $w$ on $D$ and the closing connection $wz$ or $w\,H'\,z$. Let
$\zeta=\tv{\text{exactly one of }z,w\text{ is in }X}$, and let $\Sigma_0$ be
the total saving of the edges of the closing connection in $\cut X$. The proof
of \eqref{o1:closingsav} uses only the values of the selection. So
$\Sigma_0\ge\frac12\zeta$, or $\Sigma_0\ge\frac12\zeta-1$ and the closing
connection is $w\,H'\,z$ and exactly one of $H',w$ is in $X$, and this one is
negative in direction $\varepsilon$. In the second case the row is
exceptional, since the matched vertices of $W$ are neither fixed nor pins. The
number of edges of $I$ in $\cut X$ is congruent to $\zeta$. If $\pi=1$, then
either $\zeta=1$, or an odd number of base edges in $\cut X$ is neither
recorded nor on $I$, and each of them saves at least $\frac12$. All edges
outside the closing connection have non-negative savings. Therefore
$\Sigma'\ge\frac12\pi$, or the row is exceptional and
$\Sigma'\ge\frac12\pi-1$. In the second case \Cref{sc:check}(ii) gives a
difference of at most~$1$. In the first case the difference is smaller than
$2$ unless equality holds in \Cref{sc:check}(i) and $\Sigma'=0$. We show that
this is impossible.

Suppose that it holds. Then $\pi=0$, $b\notin X$, no outside end is in $X$,
and no exterior wall is in $\cut X$. The row is not exceptional by
\Cref{sc:check}(ii). All savings contributing to $\Sigma'$ are non-negative
and hence zero. In particular every base edge in $\cut X$ is on $I$, because $\nu=0$ and
the other ones save at least $\frac12$. We claim the following for an exterior
vertex $v\in X$ of $D$.
\begin{equation}\label{sc:interval}
  v\text{ is on } I \text{ and is not an end of the path } I .
\end{equation}
As in the proof of \Cref{sc:lower} we leave $X$ from $v$ in both directions of
$D$ along base edges $e_1,e_2$. Let $A$ be the path of $D$ between them that
contains $v$. All its vertices are in $X$. The edges $e_1,e_2$ are on the path
$I$, so $I$ contains $A$ or the other path $D-V(A)$. The second path contains
$b$, which is not in $X$. But $b$ is an inner vertex and is not on $W$. So $I$
contains $A$ together with $e_1$ and $e_2$, and \eqref{sc:interval} holds.

If both ends of an exterior wall are in $X$, then \eqref{sc:interval} gives a
contradiction, since an end of a wall is incident with only one base edge. So
by \Cref{sc:check}(i) the set $X$ contains no end of an exterior wall and
contains a hub $H$ that is not fixed and is positive in direction
$\varepsilon$. No pin in $X$ is positive in this direction, so $H$ is not a
pin. No recorded edge is in $\cut X$. If $H$ is on $W$, then $H=H'$, and $wH$
is in $\cut X$ with its positive end in $X$. It saves $\frac52$, a
contradiction. So $H$ is not on $W$. An edge at $H$ in $\cut X$ would save at
least $1$, so all three contacts of $H$ are in $X$. They are in the exterior.
As shown in the proof of \Cref{o1:interval}(ii), where only (F1), the legality
of the exterior signing at $H$ and the fact that all rims other than $D$
alternate are used, some contact $y$ of $H$ is on $D$ and has sign $-\ts(H)$.
By \eqref{sc:interval} it is on $I$ and $y\ne w,z$. The edge $Hy$ is an
alternating nonrim edge, and $y$ is neither a hub nor an end of an exterior
wall. So $y$ is not matched, and it is the vertex of $\set{h,r}$ different
from $z$. It is negative in direction $\varepsilon$. We follow $I$ from $y$ to
$w$. The values of $\varphi$ on the edges are $\frac12,\frac32,\frac12,\dots$.
As $w\notin X$, some of these edges are in $\cut X$. Let the first of them be
the $j$-th edge. If $j$ is odd, it has the value $\frac12$ and saves $1$. If
$j$ is even, then its end in $X$ is positive in direction $\varepsilon$ and it
saves $2$. This contradicts $\Sigma'=0$.
\end{proof}

\subhd{Branches}
\begin{proof}[Proof of \Cref{sc:orient}\textup{(iv)} for types L and M]
Put $u=\ts(h)$ and $t=-u$, and let $e$ and $o$ be the even and the odd leaf.
Suppose that the filling $\sigma'$ is not orientable. As in the proof of
\Cref{o1:branch} we choose a violating set $X$ with $q\notin X$ for which
$d(X)$ is minimum, and we let $\varepsilon$ be the sign of $\sigma'(X)$. Then
\eqref{o1:minimum} holds. We select the edges of the tree. No recorded edge is
selected. If $\cors(Y)\le\cbd$, then we get a contradiction as for paths. So
by \Cref{fl:branch} we have $\cors(Y)=\cbd+1$, and \eqref{o1:sides} holds. By
\eqref{fl:id} we have $2\le\rec+1-\Sigma'$, that is,
$\Sigma'\le\frac12\spare$. As $\Sigma'\ge\frac12\mu$, \Cref{sc:check}(iv)
applies, and $\Sigma'\le1$.

A selected nonrim edge whose end in $X$ is positive in direction $\varepsilon$
saves $2$. So the end in $X$ of every nonrim edge of the tree in $\cut X$ is
negative in direction $\varepsilon$. As in the proof of \Cref{o1:branch} it
follows that no such edge is on the even side, on the odd side, or equal to
$v_kh$. That argument uses only \eqref{o1:sides}, the statement on special
vertices in \Cref{sc:check}(iv), and the fact that a matched vertex with an
alternating nonrim edge is special.

By \eqref{o1:sides} the even side has an edge in $\cut X$. It is a base edge
that is not recorded. Let $n\ge1$ be the number of base edges in $\cut X$ that
are not recorded. Then $n\equiv\pi\pmod2$ and $n\le\spare$. So the number $m$
exists, and $n\le m\le2$. An edge in $\cut X$ that is an agreement or is
neither in the tree nor in the base, and is not recorded, saves $1$. Together
with the edge on the even side this contradicts $\Sigma'\le1$. So every edge
of $\cut X$ is counted by $c$, is one of the $n$ base edges, or is a nonrim
edge among $v_0v_1,\dots,v_{k-1}v_k$. Let $f$ be the number of edges of the
last kind. By \eqref{o1:minimum} the edges of $\cut X$ form a matching, so
$c+m\le3$, and
\[
  4\le d(X)=c+n+f\le3+f .
\]
For $k=0$ this is a contradiction. Let $k\ge1$. By \eqref{sc:leave} and the
matching property $f\le1$. Hence $f=1$, $c+m=3$ and $n=m$. By
\Cref{sc:check}(vi) we have $\varepsilon u=1$, $\varepsilon\ts(p)=-1$, and
every positive exterior hub in direction $\varepsilon$ is in $X$. So $h\in X$.
The even side starts in $X$ and ends outside $X$, so it contains an odd number
of the $n$ base edges.

Suppose that $p\in X$. Then $n=m=1$, and the only base edge in $\cut X$ that
is not recorded is on the even side. The path $v_0,\dots,v_k,h$ starts and
ends in $X$, and exactly one of its edges is in $\cut X$, a contradiction.

So $p\notin X$. The path $v_0,\dots,v_k,h$ has an odd number of edges in $\cut
X$. One of them is a nonrim edge, and at most $n-1\le1$ of them are rim edges.
So none of them is a rim edge. Let $v_iv_{i+1}$ be the first nonrim edge of
the approach. As $i$ is even, $\varepsilon\ts(v_i)=\varepsilon\ts(p)=-1$, and
$v_{i+1}$ is positive in direction $\varepsilon$. We have $v_i\notin X$. If
there is only one nonrim edge in the approach, then it is in $\cut X$, and its
end $v_{i+1}$ in $X$ is positive in direction $\varepsilon$, a contradiction.
Otherwise $v_{i+1}$ is an exterior hub that is positive in direction
$\varepsilon$, so $v_{i+1}\in X$. Again $v_iv_{i+1}$ is in $\cut X$ and its
end in $X$ is positive, a contradiction.
\end{proof}

\subhd{The rules in the second star}
We now show that the arguments of \Cref{sec:rules,sec:clear} are valid for
$(\Ts,\ts)$ in the form in which we need them. Recall that $G$ is assumed to
have no orientable $2$-bisection.
The first step concerns continuations.

\begin{lemma}\label{sc:continue}
Let $S$ be a set of exterior vertices without inner vertices, and let $(S,xy)$
be an open pair to which \Cref{ds:contfill} is applied with a usable pin $p$.
Suppose that $S$ contains no matched fixed vertex. Let $y_1,\dots,y_t$ be the
vertices added by the continuation. If $p$ is adjacent to no inner vertex,
then no added vertex is inner. If $p$ is adjacent to an inner vertex $g$, and
both exterior neighbours of $p$ are ordinary, then either no added vertex is
inner, or the sequence $y_1,\dots,y_t$ ends with $x',g$ or with $x',g,\beta$,
where $\beta$ is the old arm of $g$ and $x'$ is the third neighbour of $g$.
\end{lemma}

\begin{proof}
Let $y_i$ be the first added vertex that is inner. It is free. By the
definition of the continuation it has two neighbours in the set
$S\cup\set{y_1,\dots,y_{i-1}}$. One of them is the preceding vertex $x'$ of
the path, and we call the other one~$x''$. By \Cref{sc:fixed}(i),(ii) both are
fixed, and each of them is a pin or a matched singleton. Suppose that $x''$ is
matched. Then it is not in $S$. It was entered and left by the continuation
before $y_i$ was added, so its two tips are not inner. But $x''$ is adjacent
to the inner vertex $y_i$ by an alternating edge, a contradiction. Hence $x''$
is a pin. The continuation adds a pin only as its last vertex, so $x''\in S$,
and $x''=p$, since $p$ is the only pin in $S$. This proves the first
statement.

Now let both exterior neighbours of $p$ be ordinary. Then $g=y_i$ is ordinary.
If $x'$ were a pin, the same argument would give $x'=p=x''$, but $x'\ne x''$.
So $x'$ is matched. It is not in $S$, and it has been entered from a vertex
that is not inner. By \Cref{sc:fixed}(iii) it is not an old arm. The usable
pin $p$ is not an old arm either. So the third neighbour of $g$ is its old arm
$\beta$. If it is a stopping vertex, then the continuation ends with $x',g$.
Otherwise $\beta$ is added. A pin is added only if it has two neighbours in
the current set. The neighbours of $\beta$ are $b$, $g$ and a mate or a new
arm, and $b$ is not in the set. So $\beta$ is matched, and its second tip is
$b$. The exterior neighbours of $b$ are old arms. An old arm other than
$\beta$ in the current set would be matched and would have been entered from
an inner vertex, but $g$ is the first inner vertex. So $b$ has only the
neighbour $\beta$ in the set and is a stopping vertex.
\end{proof}

By \Cref{sc:continue} all path changes that arise from \Cref{ds:contfill}
belong to tame paths, if $S$ is the vertex set of an alternating path from
$p$ that satisfies the hypotheses of the lemma, and if the start $p$ is usable
and has no inner neighbour or two ordinary neighbours.
The rules of \Cref{ru:rules} then take the following form.

\begin{lemma}\label{sc:rules}
The following hold for $(\Ts,\ts)$.
\begin{enumerate}
\item Let $P$ be the full prefix of a string traversed from a free vertex $u$.
Then the string is a singleton, or $\abs P$ is even, or the far recipient of
$P$ is~$u$.
\item An active pin has no ordinary neighbour.
\item Let $x$ and $y$ be two adjacent passive pins that are usable. Then their
other exterior neighbours are the two pins of the third row.
\item If an alternating circuit of the exterior contains exactly one free
vertex, then that vertex is not a pin.
\item No string of length at least two has a pin and an ordinary vertex as its
tips.
\item Let $P_1,P_2$ and $h$ be as in \Cref{ds:fork}, where $h$ is an ordinary
vertex with a neighbour $v$ that is ordinary or a target. Then $j_1$ and $j_2$
are not both even and positive. If $v$ is ordinary, then they are not both
equal to one.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Suppose that $\abs P$ is odd and at least three and that the far recipient
is not $u$. As in the proof of \Cref{ds:odd} the first filling of
$\flip{(\ts)}P$ is balanced and legal, its arms have the sign $s=\ts(P)$, and
at most two alternating edges leave $P$. No vertex of $P$ is fixed or a pin.
So \Cref{sc:walls}(i) for $s=1$ and \Cref{sc:walls}(iii) for $s=-1$ give an
orientable $2$-bisection. If $\abs P=1$, the string is a singleton by
\Cref{ds:prefixes}(iv).

(ii) Let the pin $p$ have a matched neighbour $w$ and an ordinary neighbour
$g$. Inner pins have only positive fixed neighbours in the exterior, which are
pins or matched, so $p$ is not inner. If $p$ is an old arm, its exterior
neighbours are inner and free. So $p$ is usable. It is active, so it is a
target or a released mate that is not fixed, by \Cref{sc:fixed}(v), and it is
not adjacent to an inner vertex. \Cref{ds:pins}(i) gives a path change from
$p$ with a balanced legal filling. By \Cref{sc:continue} the path contains no
inner vertex. So the filling is orientable by \Cref{sc:orient}(i).

(iii) If this is false, then \Cref{ds:pins}(ii) gives a balanced legal two-pin
filling of $\flip{(\ts)}{\set{x,y}}$. It is the $(x,\ts(y))$-filling or the
$(y,\ts(x))$-filling, and $x,y$ and $y,x$ are tame paths.

(iv) Let $W$ be such a circuit with the pin $p$. The other vertices of $W$
form a string of length at least five, so they are not fixed. The pin $p$ is
active and has a neighbour that is not fixed. By \Cref{sc:fixed}(v) it is a
target or a released mate that is not fixed. In particular no vertex of $W$ is
inner. By \Cref{ds:circuit}(a) the one-pin filling at $p$ is balanced and
legal, and it is orientable by \Cref{sc:orient}(ii).

(v) Let the pin $p$ and the ordinary vertex $h$ be the tips of a string of
length at least two. Its vertices are not fixed. So $p$ is active and has a
neighbour that is not fixed, and it is a target or a released mate that is not
fixed. By (ii) both exterior neighbours of $p$ are matched or pins. Let $P$ be
the full prefix of the string traversed from $p$, and let $f$ be its far
recipient. It is a vertex of the string or $h$. By (i) the length of $P$ is
even. We define $P'$ and $f'$ as in \Cref{ds:even}. As in the proof of that
lemma, $S=P\cup\set p\cup P'$ contains no two mates.

Suppose that $f\ne f'$. The proof of \Cref{ds:even} shows that $S$ has a
balanced legal filling. This is the first filling with all arms of sign
$\ts(p)$ if $\abs{P'}$ is even, and the one-pin filling at $p$ if $\abs{P'}$
is odd and $f$ is not a pin of another row. The last condition holds, because
$f$ is matched or $f=h$. At most two alternating edges leave $S$. If
$\abs{P'}$ is odd, then \Cref{sc:walls}(ii) applies. If $\abs{P'}$ is even,
then every vertex of $P'$ is in a string of length at least two and is not
fixed. Then \Cref{sc:walls}(i) applies for $\ts(p)=1$ and \Cref{sc:walls}(iii)
for $\ts(p)=-1$.

Suppose that $f=f'$. Then $f=h$ is free, $P$ and $P'$ are whole strings, and
$\set{p,h}\cup P\cup P'$ is the vertex set of an alternating circuit $W$
without two mates. By (ii) the vertex $h$ is not adjacent to $p$, so $P'$ is
not empty, and its length is even and positive. As in the proof of
\Cref{ru:rules}(v) we apply \Cref{ds:circuit}(a) with $r=h$ and the pin $p$ in
the role of $h$, and \Cref{ds:contfill}(i) gives a balanced legal filling
after a continuation. The matched vertices of $W$ are not fixed. By
\Cref{sc:continue} the flipped set contains no inner vertex. So the filling is
orientable by \Cref{sc:orient}(ii) or (iii).

(vi) Put $u=\ts(h)$, and let $f_1\ne f_2$ and $v\notin\set{f_1,f_2}$ as in
\Cref{ds:fork}. Let both lengths be even and positive. If $u=1$, then
\Cref{ds:fork}(i) gives a balanced legal filling with positive arms. No pin is
flipped, and \Cref{sc:walls}(i) applies. Let $u=-1$. Then $\ts(v)=1$, so $v$
is not a target and is ordinary. We make this change in the first star. All
vertices of $P_1\cup P_2$ are in strings of length at least two and are not
fixed. The vertex $h$ has two matched neighbours that are not fixed, so it is
not inner, and neither is $v$, which is adjacent to it. So $h$ and $v$ are
ordinary and the vertices of $P_1\cup P_2$ are matched with respect to
$(T,\tau)$, with the same mates. The far recipient $f_i$ has its mate in
$P_1\cup P_2$, or it is free with respect to $(\Ts,\ts)$. In the second case
$P_i$ is a whole string with tips $h$ and $f_i$, so $f_i$ is not a pin by (v),
and it is ordinary. It is adjacent to a matched vertex that is not fixed, so
it is not inner, and it is ordinary with respect to $(T,\tau)$. So $P_1$ and
$P_2$ are prefixes as in \Cref{ds:fork} with respect to $(T,\tau)$, and
\Cref{ds:fork}(i) gives a balanced legal filling at the old star. It is
orientable by \Cref{ru:three}.

Let $j_1=j_2=1$, and let $v$ be ordinary. Then \Cref{ds:fork}(ii) gives a
balanced legal filling of $\flip{(\ts)}{\set{h,m_1,m_2}}$ with arms of sign
$-u$, and no pin is flipped. Both $m_1$ and $m_2$ are singletons. Indeed $f_1$
is free by \Cref{ds:prefixes}(iv), and $f_2$ is free, because its mate would
be $m_1$ and $h\,m_1\,f_2\,m_2$ is not a circuit of $G$. For $u=-1$ we apply \Cref{sc:walls}(i), and for
$u=1$ we apply \Cref{sc:walls}(iv).
\end{proof}

\subhd{Clear pins} The arguments of \Cref{sec:clear} apply to the clear targets of the second
star.

\begin{proposition}\label{sc:clear}
Every ordinary neighbour of a clear target is isolated, and all its matched
neighbours are singletons.
\end{proposition}

\begin{proof}
We follow \Cref{sec:clear} for $(\Ts,\ts)$ and check each change. The proofs
there use the following facts, as listed at the end of that section:
statements (i)--(iii) of \Cref{ru:rules}, \eqref{ru:far} and
\Cref{ru:circuit}, the three boundary changes, path changes and branch
changes. Statements (i), (ii) and \eqref{ru:far} are
\Cref{sc:rules}(i),(ii),(v). In \Cref{cl:exits} statement (iii) is used for
two pins that have ordinary neighbours $v_i,v_k$ in a component with at least
two vertices. These neighbours are not fixed, so the pins are usable, and
\Cref{sc:rules}(iii) applies. The three boundary changes are those of
\Cref{sc:rules}(vi).

\emph{Starts.} In every path change of \Cref{sec:clear} the start is a pin
with an ordinary neighbour that is not fixed, with one possible exception
discussed below. Such a pin is usable by \Cref{sc:fixed}(v). The vertices of
routes and all gates are in a component of the ordinary subgraph with at least
two vertices. So they are not fixed. A clear pin that is adjacent to such a
component is $\sib q$ or a released mate or a target.

\emph{\Cref{ru:circuit}.} We need this lemma only for approaches that start at
a target $p$. The target has no inner neighbour, and the other vertices of an
approach are ordinary vertices of a component as above. In \Cref{sec:clear}
the circuit $W$ consists of $h$ and one string, or of $h$, $r$ and two strings
of positive even length. In the first case the string has length at least
five. So all matched vertices of $W$ are not fixed, and $h$ and $r$ are not
inner, since they have neighbours that are not fixed. If $r$ does not exist,
then \Cref{sc:orient}(ii) applies. The vertex $r$ is not a pin by
\Cref{sc:rules}(v). If $r$ is ordinary, then the continuation adds no inner
vertex by \Cref{sc:continue}, and \Cref{sc:orient}(ii),(iii) apply. In the
last part of the proof the start is the pin $\sib p$, whose exterior
neighbours $r$ and $v_i$ are not inner and not fixed. So $\sib p$ is usable,
and the same argument applies.

\emph{\Cref{cl:two,cl:single}.} We use \Cref{cl:two} for approaches that start
at a target. Its path change and its branch change have no inner vertices,
because the prefix $P_1$ has length at least two, and $P_2$ is empty, a
singleton or part of a longer string. For the branch change we use
\Cref{sc:orient}(iv), whose hypothesis is verified below. In \Cref{cl:single}
for an isolated vertex $h$ with one matched neighbour the clear pin $p$ may be
any usable pin. The branch tree $\set{p,h,q}\cup P$ has $k=0$. If $h$ is
inner, then its matched neighbours are fixed and are singletons by
\Cref{sc:fixed}(ii), and there is nothing to prove. Otherwise $h$ is not fixed. The pin
$q$ is adjacent to $h$, so it is not inner, and the vertices of $P$ are in a
string of length at least two. So the tree has no inner vertex, and
\Cref{sc:orient}(iv) applies. \Cref{cl:single} for a vertex
with two matched neighbours is needed only if $p$ is a target.

\emph{\Cref{cl:direct,cl:exits}.} Here $p$ may be any clear pin that is
adjacent to a component as above. The continuations are treated by
\Cref{sc:continue}, since $p$ is clear. A pin exit $q'$ is adjacent to a
vertex of the component, so it is usable and is not inner. If
$\ts(q')=-\ts(p)$, then the two-pin filling for the path from $p$ to $q'$ is
the $(p,\ts(q'))$-filling or the $(q',\ts(p))$-filling. In the second case we
traverse the path from $q'$. Consider a pin exit $q'$ and the
common neighbour $f$ of $p$ and $q'$. If $f$ is not inner, then all paths in
this part of the proof have no inner vertex: the vertices $g$ and $g'$ that
occur there are a vertex $t_i$ of the component and a neighbour of it. Suppose
that $f$ is inner. The usable pins $p$ and $q'$ are two of its neighbours, and
its third neighbour is its old arm $\beta$. The change in the first paragraph
for an ordinary third neighbour does not occur. If $\beta$ is matched, then it
is a singleton with second tip $b$, and $b$ is none of the vertices $t_i$. So
the proof uses only the path $v_0,\dots,v_k,q',f,\beta$. This is a tame path
by \Cref{sc:tame}(iii). If $\beta$ is a pin, then its other exterior neighbour
is $b$, which is again none of the vertices $t_i$. The proof uses the path
$\beta,f,v_0,\dots,v_k,q'$. This is the exception mentioned above. We traverse
this path from the usable pin $q'$. It is the tame path
$q',v_k,\dots,v_0,f,\beta$ with $v_0=p$. All arms are positive in the first
filling, so it is the $(q',\ts(\beta))$-filling, and \Cref{sc:orient}(i)
applies.

\emph{Three clear pins.} \Cref{cl:exits} ends with three clear pins with a
common neighbour as in \Cref{cl:three}. We show that this does not occur. The
three pins have the same sign and are in different rows. The pin $b$ is
negative, and its exterior neighbours are old arms. These are pins or matched,
so $b$ is not clear. So the three pins are positive. An old arm that is a pin
is adjacent to the pin $b$ and is not clear. So $q$ has links $\Lk B$ and $\Lk
X$, and one of the three pins is $\sib q$. It is adjacent to the common
neighbour $f$ and to a regular vertex $L$. If $\sib q$ has a link $\Lk A$,
then it is adjacent to an inner vertex. This is not $L$, so it is $f$. But the
old arm of $f$ is not a pin, since the new pins that are old arms belong to
the rows of links $\Lk A$ at $q$. This contradicts that all neighbours of $f$
are pins. If $\sib q$ has two links $\Lk O$, then $L$ is an ordinary neighbour
of a clear pin with respect to $(T,\tau)$, and it is isolated there by
\Cref{sx:seven}(ii). But $L$ has an ordinary neighbour in its component. This
neighbour is ordinary with respect to $(T,\tau)$ by \Cref{sc:fixed}(iv), a
contradiction.

\emph{\Cref{cl:tree,cl:route}.} Let $p$ be a clear target with a neighbour in
a component $K$ with at least two vertices. The path changes of \Cref{cl:tree}
start at $p$ or at $\sib p$, and all other vertices are in $K$. The proof of
the existence of a gate uses \Cref{ds:component}, which holds for every star.
The construction in \Cref{cl:route} uses only \Cref{cl:tree}. By
\Cref{cl:route}(ii) the first nonrim edge of the approach is $v_iv_{i+1}$ with
$i\in\set{0,2}$. So \eqref{sc:leave} holds, and the approach is admissible by
the same lemma.

\emph{\Cref{cl:gatepin,cl:collision}.} The path changes start at the target
$p$ or at a pin that is adjacent to a gate. Their other vertices are ordinary
vertices with a neighbour that is not fixed, and matched vertices. In
\Cref{cl:collision} the vertex $g$ is adjacent to the target $p$, so it is not
inner, and the branch tree starts at $p$ with $k=0$. So
\Cref{sc:orient}(i),(iv) apply.

The proof of \Cref{cl:isolated} now shows that every ordinary neighbour of the
clear target $p$ is isolated. By \Cref{cl:single} its matched neighbours are
singletons.
\end{proof}

\hyperlink{gp:tab:sc:table}{Table~5} lists all changes that have been used, the pins at which they
start, and the statements that replace the wall counts and theorems for the
first star. The minimality \eqref{ru:min} was used in \Cref{sec:rules} only to
exclude an even string between two siblings in \Cref{ru:rules}(v). In the
second star we use the weaker statement \Cref{sc:rules}(v), whose proof does
not need it. So the minimality of the exterior is used for no change in the
table. The last two rows belong to \Cref{sec:hom}.

\begin{table}
\tabtarget{sc:table}%
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\begin{tabular}{L{.27\linewidth}L{.15\linewidth}L{.34\linewidth}L{.16\linewidth}}
\toprule
change & start & walls before the change and reason for the orientation &
fixed vertices in $S$\\
\midrule
Odd prefix of length at least $3$ and sum $1$, \ref{sc:rules}(i) & no pin &
at most $2$, at most $2$ new; \ref{sc:walls}(i) & none\\
Odd prefix of length at least $3$ and sum $-1$, \ref{sc:rules}(i) & no pin &
at most $4$, at most $2$ new; \ref{sc:walls}(iii) & none\\
Active pin with an ordinary neighbour, \ref{sc:rules}(ii) & target, released mate &
path; \ref{sc:orient}(i) & singletons\\
Two adjacent passive pins, \ref{sc:rules}(iii) & usable pin &
path; \ref{sc:orient}(i) & the pins\\
Circuit through one pin, \ref{sc:rules}(iv) & target, released mate &
circuit; \ref{sc:orient}(ii) & none\\
Pin between two prefixes, the second one even, \ref{sc:rules}(v) & target, released
mate & at most $2$ or $4$, at most $2$ new; \ref{sc:walls}(i),(iii) & none\\
Pin between two prefixes, the second one odd, \ref{sc:rules}(v) & target, released
mate & at most $4$, at most $2$ new; \ref{sc:walls}(ii) & singleton\\
Circuit with an ordinary common recipient, \ref{sc:rules}(v), \ref{ru:circuit} &
target, released mate & circuit, continuation; \ref{sc:orient}(ii),(iii) &
singletons in the continuation\\
Two even prefixes at $h$, $h$ positive, \ref{sc:rules}(vi) & no pin & at most $2$, at
most $3$ new; \ref{sc:walls}(i) & none\\
Two even prefixes at $h$, $h$ negative, \ref{sc:rules}(vi) & no pin & change in the
first star; \ref{ru:three} & none\\
Two singletons at $h$, $h$ negative, \ref{sc:rules}(vi) & no pin & at most $2$, at
most $3$ new; \ref{sc:walls}(i) & singletons\\
Two singletons at $h$, $h$ positive, \ref{sc:rules}(vi) & no pin & at most $4$, at
most $3$ new; \ref{sc:walls}(iv) & none\\
Even and empty prefix, \ref{cl:two} & target & path; \ref{sc:orient}(i) & none\\
Even and odd prefix, \ref{cl:two} & target & branch; \ref{sc:orient}(iv) &
singleton\\
Isolated vertex between two pins, \ref{cl:single} & usable pin & branch, $k=0$;
\ref{sc:orient}(iv) & a pin\\
Neighbour of a clear pin, matched exit, \ref{cl:direct}, \ref{cl:exits} & usable pin
& path, continuation; \ref{sc:orient}(i) & see \ref{sc:continue}\\
Pin exits, \ref{cl:exits} & usable pin & path; \ref{sc:orient}(i) & pins, singleton,
$f$ and $\beta$\\
Lassos, \ref{cl:tree} & target, its sibling & path; \ref{sc:orient}(i) & the sibling\\
Gate with a pin, \ref{cl:gatepin} & target, usable pin & path; \ref{sc:orient}(i) &
singleton, pin\\
Last step, \ref{cl:collision} & target & path, or branch with $k=0$;
\ref{sc:orient}(i),(iv) & singletons\\
Passive target and active released mate, \ref{hm:cases} & released mate &
path; \ref{sc:orient}(i) & none\\
Two singletons at a neighbour of a target, \ref{hm:cases} & no pin &
change in the first star; \ref{ru:three} & none\\
\bottomrule
\end{tabular}
\caption{The changes of \Cref{sec:rules,sec:clear} in the second star. The numbers
refer to the statements of this paper. For changes without a flow argument the third
column gives the number of walls of the filling before the exterior is changed, and
the number of new exterior walls.}\label{sc:table}
\end{table}
\ifnum\value{table}=5\relax\else
  \PackageError{graph-puzzles}{Check references to sc:table}{}\fi

\section{The homogeneous case}\label{sec:hom}

We keep the assumptions and the notation of \Cref{sec:second}. In particular
$G$ has no orientable $2$-bisection, and $\Sigma$ is the positive filling of
the first star. We show that all targets are full. This gives six incidences
with at most two further full vertices, and these vertices bound a set with at
most three leaving edges.

\subhd{Targets that are not full} We list the ways in which a target can fail to be full.

\begin{lemma}\label{hm:cases}
Let $q$ be the centre of a second star, and suppose that some target of this
star is not full. Then one of the following holds.
\begin{enumerate}
\item A target $t$ is adjacent to a released mate $\rel m$ in another row. The
other exterior neighbour of $t$ is ordinary. The other exterior neighbour $n$
of $\rel m$ is a singleton.
\item The pin $q$ has links $\Lk B$ and $\Lk X$ with singletons $m_1,m_2$, and
$t$ is the only target. The exterior neighbours $f_1,f_2$ of $t$ are ordinary.
For $i=1,2$ the other neighbours of $f_i$ are singletons $n_i,n_i'$. The
second tip of $n_i$ is $\rel{m_1}$ or $\rel{m_2}$, a different one for $i=1$
and $i=2$. The second tips of $n_1',n_2'$ are ordinary.
\end{enumerate}
In case \textup{(i)} the second tip of $n$ is ordinary, or $q$ has links $\Lk
B$ and $\Lk X$ and this tip is the other released mate.
\end{lemma}

\begin{proof}
A target is negative and incident with no agreement of $\Sigma$. Its arm and
its exterior neighbours are positive. A positive vertex outside $\Ts$ is
matched in $\Sigma$ if and only if it is matched in $\ts$ or a pin. So a
target is full if and only if it has no ordinary neighbour. A target is not
adjacent to an inner vertex by \Cref{sc:fixed}(v), so its ordinary neighbours
are not fixed.

We need a remark on tips. Let $n$ be a negative singleton. It is not fixed.
Let $y$ be a tip of $n$. If $y$ is a pin, it is a positive and active pin. By
\Cref{sc:fixed}(v) it is neither $\sib q$ nor an old arm, since the exterior
neighbours of an old arm that is a pin are inner. So $y$ is a released mate.
If $y$ is not a pin, then it is ordinary and not fixed. This proves the last
statement of the lemma, because there is a second released mate only if $q$
has links $\Lk B$ and $\Lk X$.

\subhd{One ordinary neighbour}
Let $t$ be a target with exactly one ordinary neighbour, and let $x$ be the
other exterior neighbour. By \Cref{sc:rules}(ii) it is not matched, so it is a
pin. It is not in the row of $t$, and $t$ is passive. The pin $x$ has the
neighbour $t$, which is not fixed, so $x$ is usable. If $x$ is passive, then
\Cref{sc:rules}(iii) gives a contradiction. So $x$ is active, and it is a
released mate that is not fixed. Let $n$ be its other exterior neighbour. It
is matched. Let $P$ be the full prefix of the string of $n$ traversed from
$x$, and let $f'$ be its far recipient. We have $f'\ne x$, because $n$ is the
only matched neighbour of $x$. If the string is not a singleton, then $\abs P$
is even by \Cref{sc:rules}(i). We flip $\set x\cup P$. The recipients are $t$
and $f'$, both of sign $-1$. They are different, since $t$ has no matched
neighbour. So the change is legal, the sum on the set is $1$, and $x$ is the
only pin in the set. By \Cref{ds:use}(i) the first filling is balanced and
legal. The set is the vertex set of a path from the usable pin $x$ without
inner vertices, and \Cref{sc:orient}(i) gives a contradiction. So $n$ is a
singleton, and (i) holds.

\subhd{Two ordinary neighbours}
Suppose that (i) does not hold. Then a target that is not full is clear. Let
$t$ be such a target, with ordinary neighbours $f_1,f_2$. By \Cref{sc:clear}
they are isolated, and their matched neighbours are singletons. A neighbour of
$f_i$ that is a pin is negative and is not inner, so it is a target. We use
two facts about an ordinary neighbour $f$ of a target $t'$.

\emph{Two singletons.} Let $n,n'$ be the two other neighbours of $f$, and let
them be singletons. Then the second tip of $n$ or $n'$ is a released mate.
Suppose that this is false. Then the second tips of $n$ and $n'$ are ordinary
and not fixed. By \Cref{sc:fixed}(iv) these tips, $f$ and $t'$ are ordinary
with respect to $(T,\tau)$, where $t'$ is ordinary by definition. The vertices
$n,n'$ are matched with respect to $(T,\tau)$, and they are singletons, since
the ends of their alternating edges are free. By \Cref{ds:fork}(ii) for the
first star, with $h=f$ and $v=t'$, flipping $\set{f,n,n'}$ and the first
filling with negative arms give a balanced legal signing. It is orientable by
\Cref{ru:three}, a contradiction.

\emph{A common released mate.} There are no two different ordinary neighbours
$f,g$ of targets such that $f$ is adjacent to a singleton $n$ and $g$ to a
singleton $n'$, and $n,n'$ have the same released mate $\rel m$ as their
second tip. Suppose that there are. The tips of $n$ are $f$ and $\rel m$, so
$n\ne n'$. With respect to $(T,\tau)$ the vertex $\rel m$ is matched, with the
mate $m$. So $n,\rel m,n'$ is a string of length three with respect to
$(T,\tau)$, and its tips $f$ and $g$ are different. It contains no two mates,
since $n$ and $n'$ are not adjacent. This contradicts \Cref{ru:rules}(i).

Let $q$ have a link $\Lk A$. Then there is only one released mate. By the two
facts at most one of $f_1,f_2$ is adjacent to two singletons. So one of them,
say $f_2$, is adjacent to another target $z$. Then $f_1$ is not adjacent to
$z$, since $G$ has no $4$-circuit, and there are at most two targets. So $f_1$
is adjacent to two singletons, and the released mate is the second tip of one
of them. The target $z$ is not full, so it is clear. Let $f_3\ne f_2$ be its
other ordinary neighbour. It is isolated. It is not adjacent to $t$, because
$f_3\ne f_1$. So it is adjacent to two singletons, and the released mate is
the second tip of one of them. This contradicts the second fact for $f_1,f_3$.

So $q$ has links $\Lk B$ and $\Lk X$. There is one target, and $f_1,f_2$ are
both adjacent to two singletons. By the two facts each of them leads to
exactly one of the two released mates, and these are different. By the remark
on tips the other second tips are ordinary. So (ii) holds.
\end{proof}

\subhd{The exceptional configurations}
We exclude the two cases of \Cref{hm:cases} by computer. For each of the $214$
geometries of \Cref{sx:check} we list all possibilities.
\begin{enumerate}
\item[(E1)] A positive pin $p$ with links $\Lk A$ and $\Lk O$ is given, $q$ is
the pin joined to $p$, $m$ is the singleton of the other link at $q$, and $t$
is the ordinary vertex of the link $\Lk O$ at $p$. Case (i) of \Cref{hm:cases}
holds.
\item[(E2)] The pin $q$ has links $\Lk B$ and $\Lk X$, $m$ is the singleton of
the link $\Lk B$, and $t$ is the ordinary vertex of the link $\Lk X$. Case (i)
holds, and the second tip of $n$ is ordinary.
\item[(E3)] As (E2), but the second tip of $n$ is the released mate of the
singleton of the link~$\Lk X$.
\item[(E4)] The pin $q$ has links $\Lk B$ and $\Lk X$, and case (ii) of
\Cref{hm:cases} holds.
\end{enumerate}
In case (i) the target $t$ and $\rel m$ are in different rows. So $t$ is not
the second tip of $m$, and these are all possibilities. In (E1)--(E3) the
vertices $q,p,t,\rel m,m$ form a pentagon, where $p$ is the singleton of the
link $\Lk X$ in (E2) and (E3).

For each case we draw a graph $\Delta$ with the following vertices: $b$, the
old arms and pins, the old singletons, one vertex for the ordinary vertex of
each link $\Lk O$ and $\Lk X$, and
\begin{itemize}
\item in (E1)--(E3) the vertices $\rel m$ and $n$, the ordinary neighbour of
$t$, and the second tip of $n$,
\item in (E4) the vertices $\rel{m_1},\rel{m_2}$, $f_i,n_i,n_i'$ and the
second tip of $n_i'$, for $i=1,2$.
\end{itemize}
All edges between them that are described in \Cref{hm:cases} and by the
geometry are drawn. The edges with an end in $T$ and the edges of the links
are marked as rim edges or as nonrim edges, as the geometry determines. For
each released mate listed above we draw its edge to the corresponding old
singleton. We mark it as a rim edge if the singleton is an end of the
exterior wall in the geometry, and as a nonrim edge otherwise. We also draw
the wall as a rim edge when both ends are old singletons in the geometry.
All other edges are unmarked.
The signs of $\Sigma$ are known at all vertices of $\Delta$.

The \emph{rigid} vertices are the ordinary vertices of the links other than
$t$, in (E1)--(E3) the ordinary neighbour of $t$ and the second tip of $n$,
and in (E4) the vertices $\rel{m_1},\rel{m_2}$ and the second tips of
$n_1',n_2'$. All other vertices are \emph{movable}. The neighbours of the
movable vertices are drawn, except for the mates of some singletons. The
movable vertices are distinct. The only new matched ones are $\rel m,n$ and
$n_i,n_i'$. A released mate that is adjacent to a matched vertex is not an old
singleton by \Cref{sc:fixed}(v). The vertices $n_i,n_i'$ are negative, unlike
the old singletons, and they are different from each other by their tips,
since $G$ has no $4$-circuit. The vertices $f_i$ and $t$ are different from
the rigid vertices because all their neighbours are known. Two rigid vertices
may coincide only if both are free and have the same sign.
The four kinds of cases were examined by computer, with the following result.

\Needspace{4\baselineskip}
\begin{lemma}[Finite check]\label{hm:check}
There are $407$ cases (E1), and $89$ cases each of (E2), (E3) and (E4). In
$137$ of these $674$ cases more than two different vertices would be ends of
the exterior wall of $\tau$, namely singletons that are ends of this wall in
the geometry and drawn mates of such singletons. In each of the other $537$
cases $G$ has an orientable $2$-bisection.
\end{lemma}

\begin{proof}
The proof is a computer enumeration. In the $537$ cases it considers all sets
$S$ of movable vertices with $\Sigma(S)=1$ and tests the following conditions.
In this proof \emph{matched} and \emph{ordinary} refer to $(T,\tau)$. An
end of the exterior wall is called \emph{known} if it is identified by the
geometry or is the specified mate of such a vertex. The \emph{unknown}
vertices are the matched vertices of $\Delta$ whose edges to their mates
are not drawn. An agreement is an edge of $\Delta$ whose ends have
equal signs in $\flip\Sigma S$. Distances are taken in $\Delta$. By the
construction of $\Delta$ every rigid ordinary vertex has exactly one neighbour
in $\Delta$.
\begin{enumerate}
\item[(M1)] Every vertex of $\Delta$ is incident with at most one agreement.
\item[(M2)] No unknown vertex outside $S$ is incident with an agreement.
\item[(M3)] If two unknown vertices of equal sign are both in $S$ and have
distance more than three, and if neither of them is a known end of the
exterior wall, then neither is incident with an agreement.
\item[(M4)] If two rigid ordinary vertices have equal sign, and if the
neighbour of the one in $\Delta$ and the neighbour of the other have distance
more than two, then at most one of the two vertices is incident with an
agreement.
\end{enumerate}
Under these conditions $\flip\Sigma S$ is balanced and legal. The sum of
$\Sigma$ is two, so the new sum is zero. Two unknown vertices can be mates
only if they have equal signs and distance more than three, since $G$ has no
circuit of length three or four. If both ends of the exterior wall are
known, their edge is drawn. A single known end is positive. Its mate cannot
be drawn, since the positive matched vertices drawn are old singletons and
specified released mates, and it is known which of them lie on the wall.
All other possible pairs in $S$, including
two new negative singletons, are tested by (M3). Thus (M2) and (M3)
cover all undrawn agreements with mates. Two
rigid ordinary vertices of equal sign can coincide only if their neighbours
have distance more than two, and then (M4) is used. All other edges with an
end in $S$ are drawn.

By \Cref{sc:full}(iv) the signing $\Sigma$ has two walls. The number of walls
of $\flip\Sigma S$ is at most
\[
  2+e_1-e_2 ,
\]
where $e_1$ is the number of edges of $\Delta$ in $\cut S$ that are
alternating in $\Sigma$ and are rim edges or unmarked, and $e_2$ is the number
of edges of $\Delta$ in $\cut S$ marked as rim edges that are agreements
in $\Sigma$. If exactly one end of the exterior wall of $\tau$ is known
and it is in $S$, then this wall is counted in $e_2$ as well. Its other
end is not drawn and hence is not in $S$. If the bound is
at most five, then $\flip\Sigma S$ is an orientable $2$-bisection by
\Cref{cw:walls}.

If the bound is six or seven, then we may assume that there are six walls, and
we derive consequences of the existence of a violating set $X$ from
\Cref{cw:eight}. We may take $\varepsilon=1$. All signs are those of
$\flip\Sigma S$. A \emph{drawn wall} is an edge of $\Delta$ that is marked as
a rim edge and whose ends have equal signs. Every drawn hub and every end of
a drawn wall is in $X$ if its sign is positive, and outside $X$ otherwise.
The ends of an edge that is marked as a nonrim edge are on the same side. If
an edge that is marked as a rim edge has an end in $X$ with negative sign, or
an end outside $X$ with positive sign, then its two ends are on the same
side. If these rules
force some vertex to both sides, then $\flip\Sigma S$ is orientable.

In each of the $537$ cases there is a set $S$ that satisfies (M1)--(M4) and
has one of these two properties. The bound is at most five for some $S$ in
$468$ cases, and the second criterion is needed in $69$ cases. The number of
movable vertices is $16$, $17$ or $20$.
\end{proof}

From \Cref{hm:cases,hm:check} we obtain full vertices at the following links.

\begin{corollary}\label{hm:targets}
Let a positive pin have a link $\Lk O$, or let a negative pin have a link $\Lk
X$ and a further link of type $\Lk A$ or $\Lk B$. Then the ordinary vertex of
this link is full.
\end{corollary}

\begin{proof}
If the pin has two links $\Lk O$, this is \Cref{sc:full}(iii). In all other
cases the ordinary vertex is a target of a second star, as shown in the
construction of the second star. By \Cref{hm:cases,hm:check} all targets are
full.
\end{proof}

\subhd{The last cut} We can now prove the theorem on snarks with a non-removable pair and no
critical edge.

\begin{theorem}\label{hm:final}
Let $G$ be a snark that has a non-removable pair and no critical edge. Then $G$
has an orientable $2$-bisection.
\end{theorem}

\begin{proof}
By \Cref{pr:split} we may suppose that the assumptions of \Cref{sec:first}
hold. Suppose that $G$ has no orientable $2$-bisection. Then all results of
\Cref{sec:second} and of this section are available. We call a link $\Lk X$
\emph{single} if the other link at its pin is of type $\Lk A$ or $\Lk B$. The
seven patterns of \hyperlink{gp:tab:sx:table}{Table~4} have the following link types and numbers of
links.
\begin{center}
\begin{tabular}{llcc}
\toprule
positive pins & negative pins & links $\Lk O$ & single links $\Lk X$\\
\midrule
$\Lk{AO};\Lk{AO};\Lk{AO}$ & $\Lk{AX};\Lk{AX};\Lk{AX}$ & $3$ & $3$\\
$\Lk{AA};\Lk{AO};\Lk{OO}$ & $\Lk{AX};\Lk{AX};\Lk{AX}$ & $3$ & $3$\\
$\Lk{AO};\Lk{AO};\Lk{OO}$ & $\Lk{AX};\Lk{AX};\Lk{XX}$ & $4$ & $2$\\
$\Lk{AO};\Lk{AO};\Lk{OO}$ & $\Lk{AB};\Lk{AX};\Lk{BX}$ & $4$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
In all cases there are six links $\Lk O$ and single links $\Lk X$. By
\Cref{hm:targets} their ordinary vertices are full. By \Cref{sc:full} there
are at most six full vertices, and four of them are $b$ and the negative pins.
So the six links end at no more than two vertices. The last edges of the six
links are different. A vertex has three edges, so there are exactly two such
vertices $u$ and $v$, and their six edges are the last edges of the six links.

Suppose first that no pin has two links $\Lk X$. Let $Z$ consist of $b$, the
three old arms, the six old pins, $u$, $v$ and the singletons of all links
$\Lk B$ and $\Lk X$. There are three such singletons, so $\abs Z=15$. All
neighbours of $b$, of the arms and of $u,v$ are in $Z$. All links at the pins
are of type $\Lk A$, $\Lk B$, $\Lk O$ or single $\Lk X$, so the neighbours of
the pins and the two tips of each singleton are in $Z$. An edge that leaves
$Z$ is therefore the agreement at one of the three singletons, and $d(Z)\le3$.
The number of vertices of $G$ is even, so the complement of $Z$ is not empty.
If it consisted of one vertex, this vertex would be incident with three
agreements of $\Sigma$. So it has at least two vertices, and
\Cref{cw:small}(ii) gives a contradiction.

Now let one pin $q_0$ have two links $\Lk X$. Let $Z$ consist of $b$, the
three old arms, the five old pins other than $q_0$, $u$, $v$ and the
singletons of the two single links $\Lk X$. Again all neighbours of $b$, $u$,
$v$ are in $Z$. The pin $q_0$ is in no link $\Lk A$ and there are no links
$\Lk B$. So an edge that leaves $Z$ is the edge from $q_0$ to its arm or the
agreement at one of the two singletons, and $d(Z)\le3$. The complement of $Z$
contains $q_0$ and its two exterior neighbours. This contradicts
\Cref{cw:small}(ii).
\end{proof}

\section{Proofs of the main results}\label{sec:cor}

\begin{proof}[Proof of \Cref{thm:pair}]
Let $G$ be a snark other than the Petersen graph, and let $G$ have a
non-removable pair. If $G$ has a critical edge, then \Cref{thm:adjpair}
applies. Otherwise \Cref{hm:final} applies.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main}]
A snark of oddness two has a non-removable pair, as shown at the beginning of
\Cref{sec:pairs}. So the theorem follows from \Cref{thm:pair}.
\end{proof}

\begin{proof}[Proof of \Cref{cor:classes}]
(i) The ends of a critical edge form a non-removable pair, and
\Cref{thm:pair} applies. In a critical snark every edge is critical. In a
bicritical snark the two ends of every edge form a non-removable pair, so
every edge is critical as well.

(ii) Let $G$ be hypohamiltonian and let $w$ be a vertex. A Hamilton circuit
of $G-w$ is a circuit of $G$ that contains all vertices of $G$ but $w$. So it
suffices to consider a snark $G$ with a circuit $C$ that contains all
vertices but one vertex $w$. Let $u$ be a neighbour of $w$. The number of
vertices of $G$ is even, so $C-u$ is a path with an even number of vertices.
We colour its edges alternately with $1$ and $2$. The other edges of
$G-\set{u,w}$ are chords of $C$. Every
vertex of $C$ is incident with at most one chord, so these edges form a
matching, and we give them colour~$3$. This is a $3$-edge-colouring of
$G-\set{u,w}$. Hence $uw$ is a critical edge, and (i) applies.

(iii) Let $C_1$ and $C_2$ be the two circuits of the $2$-factor. The number of
vertices of $G$ is even, so their lengths have the same parity. If both were
even, we could colour the edges of $C_1$ and $C_2$ alternately with $1$
and~$2$ and the remaining edges, which form a perfect matching, with
colour~$3$. So both circuits are odd, $G$ has oddness two, and
\Cref{thm:main} applies.

(iv) A snark has no bridge by \Cref{cw:small}. By
\citep[arXiv version, Corollary~2.4]{JS17} the oddness of $G$ is at most $10/3$.
It is even and at least two, so it is equal to two, and \Cref{thm:main}
applies.
\end{proof}

\Needspace{10\baselineskip}
\begingroup
\setlength{\bibsep}{2pt}

\endgroup
\end{document}